\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The List Edge Colouring Conjecture Holds for Bipartite or Unicyclic Colour Supports},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother
\newcommand{\dd}{\delta}

\title[List Edge Colouring for Bipartite or Unicyclic Colour Supports]{The List Edge Colouring Conjecture Holds for Bipartite or Unicyclic Colour Supports}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25821335}{December 31, 2026, 04:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LSNFP.ZXJHZ}{mathpreprints.org/LSNFP.ZXJHZ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
The list edge colouring conjecture asserts that every finite loopless multigraph admitting a proper $k$-edge colouring can be properly edge coloured from arbitrary fixed lists of at least $k$ colours per edge. Extending Galvin's method, Fleiner proved sufficiency whenever every colour support (edges listing that colour) is bipartite. We prove sufficient conditions across broad nonbipartite colour supports, sharp regular-factor thresholds, obstructions, and a large-girth reduction. First, for every $k\ge 1$, the lists suffice if every nonbipartite component of each colour support is unicyclic (arbitrary trees, multiplicities of names sharing a core, and cycle overlaps), alongside criteria for ordered cactus supports and marked bipartite attachments. Second, via \emph{affine transport}, the lists suffice whenever any $m\ge 2$ nonbipartite support components lose at most $m-2$ dimensions upon adding their rational cycle spaces (allowing arbitrary overlapping supports of unbounded cycle rank), together with a quotient cactus test and a forest-normalized slope criterion for at most two colours per edge outside the forest. Third, combining unicyclic supports with reserved colours via \emph{consecutive suppliers}, under covered-core hypotheses we preserve incidence-rank bounds after processing unreserved colours and prove for $k=3$ with one unrestricted reserved colour and bipartite or unicyclic remaining supports that $3$-lists suffice whenever deleting at most one vertex leaves the occurrence digraph on varying covered odd cycles acyclic (covering any two overlapping varying covered cycles plus arbitrary constant ones); separately, with at most two reserved colours per list alongside bipartite supports, at most two odd candidate cycles in total across all reserved pairs suffice (for every $k$-edge-colourable multigraph, and for $k=3$ with lists of size at least $3$ and exact-$3$ candidates on any subgraph of a bridgeless cubic multigraph without assuming $3$-edge-colourability), and subcubic multigraphs are $3$-list-colourable when each edge lists a colour whose support component has maximum degree at most $2$. Fourth, via Tan's stable partitions and joint rank selection, we handle one unrestricted colour alongside either an ordered family avoiding earlier colours and coverable outside paths (where edge-disjoint odd cycles within each support suffice for the second condition while cross-colour ordering remains required) or pairwise edge-disjoint exceptional components of at most $11$ edges or matching number at most $4$ (by hand to $9$ and $3$; computer-assisted to $11$ and $4$ via a finite check specified in full). Fifth, for all $2\le h<k$ (all parities) we determine the exact largest local group size guaranteeing a compatible $h$-factor---matching the uniform-probability threshold $h/k$---giving an exact closed-form threshold for simple $k$-regular $k$-edge-connected graphs with $hn$ even (equal when $k\ge 2(h+1)^2$ to $\lfloor k/(h+1)\rfloor$ if $k$ is odd and $h$ is even, and $\lfloor(k+1)/(h+1)\rfloor$ otherwise) and $\lfloor(2\lfloor k/h\rfloor+1)/3\rfloor$ for $k$-regular $k$-edge-connected multigraphs with $hn$ even (sharp even on simple $k$-regular graphs under the whole-set odd-cut connectivity hypothesis), and apply compatible factors on regular and irregular graphs. Finally, we prove exchange-path and conflict-owner criteria, exhibit factor rank barriers, and reduce the full conjecture to simple $k$-regular graphs of arbitrarily large girth with induced supports. The unrestricted conjecture remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/LSNFP.ZXJHZ}{mathpreprints.org/LSNFP.ZXJHZ} and \href{https://github.com/david44hello/paper_list_edge_colouring_colour_supports/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 04:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25821335}{doi:10.5281/zenodo.25821335} (latest \href{https://doi.org/10.5281/zenodo.25821334}{25821334}) \textperiodcentered{} \href{https://github.com/david44hello/paper_list_edge_colouring_colour_supports/tree/v1}{GitHub v1}
\item \textbf{2027-01-01, 09:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25862467}{doi:10.5281/zenodo.25862467} (latest \href{https://doi.org/10.5281/zenodo.25821334}{25821334}) \textperiodcentered{} \href{https://github.com/david44hello/paper_list_edge_colouring_colour_supports/tree/v2}{GitHub v2}
\item \textbf{2027-01-03, 04:50 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25915280}{doi:10.5281/zenodo.25915280} (latest \href{https://doi.org/10.5281/zenodo.25821334}{25821334}) \textperiodcentered{} \href{https://github.com/david44hello/paper_list_edge_colouring_colour_supports/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_list_edge_colouring_colour_supports/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

Given a finite loopless multigraph $G$ with an assignment of a finite colour list $L(e)$ to each edge $e$, a proper list edge colouring assigns to every edge $e$ a colour in $L(e)$ so that distinct incident edges receive different colours. The \emph{list edge colouring conjecture} predicts that whenever $G$ admits an ordinary proper $k$-edge colouring and $|L(e)|\ge k$ for every edge $e$, a proper list edge colouring always exists. Galvin~\cite{Galvin} proved the conjecture for bipartite multigraphs via stable matchings, and Fleiner~\cite{Fleiner} extended Galvin's method to arbitrary $k$-edge-colourable multigraphs under the hypothesis that for every colour $c$, its \emph{support}---the subgraph formed by all edges $e$ with $c\in L(e)$ and their endpoints---is bipartite.

This paper systematically extends Fleiner's incidence-rank and stable-matching paradigm beyond bipartite colour supports, developing six complementary groups of results alongside sharp structural thresholds and limitations. Throughout, we distinguish carefully between hypotheses placed on the support of each individual colour, hypotheses placed on a subgraph defined by conflict owners, and structural restrictions on the underlying multigraph $G$. None of our theorems resolves the unrestricted list edge colouring conjecture, which remains open.

\subsection*{Summary of main results}
\begin{enumerate}[leftmargin=1.5em]
\item \textbf{Unicyclic, cactus, and marked-attachment colour supports (Sections~\ref{H:sec1}--\ref{F:sec:cactus_and_bip}).}
For any $k$-edge-colourable multigraph with $|L(e)|\ge k$, the lists suffice whenever every nonbipartite connected component of each colour support is unicyclic, with no restriction on attached trees, multiplicities of colour names sharing a core, or overlaps among cycles (Theorem~\ref{H:main}), yielding an immediate girth corollary (Corollary~\ref{H:girth}). Separate criteria permit an ordered family of cactus support components in which no earlier component uses an edge of a later odd cycle (Theorem~\ref{F:cactus_thm}), and a marked-edge variant allowing even cycles inside bipartite attachments to distinct odd cycles (Theorem~\ref{G:branch}).

\item \textbf{Affine transport on overlapping nonbipartite colour supports (Sections~\ref{AQ:sec1}--\ref{AQ:local}).}
Representing each colour by vertex points transported along edges by common affine maps (Theorem~\ref{AQ:transport}, under a nonzero signed permutation sum), we prove that the lists suffice whenever for every $m\ge 2$ nonbipartite components of the individual colour supports the sum of their rational cycle spaces loses at most $m-2$ dimensions upon addition (Theorem~\ref{AQ:main}), permitting arbitrarily many overlapping nonbipartite components of unbounded cycle rank (Corollary~\ref{AQ:easy}). A quotient theorem modulo a cactus subspace handles shared cycles by testing the projected cycle spaces of \emph{all} support components (Theorem~\ref{AQ:thm:aqslopes}, Lemma~\ref{AQ:lem:aqcactus}, Corollary~\ref{AQ:cactusapp}), a two-choices switching formula evaluates the signed coset sum (Proposition~\ref{AQ:switch}), and after normalizing along a forest (and omitting tree supports, adding an auxiliary colour where required), when at most two remaining colours occur per edge outside the forest ($|S_e|\le 2$), an exact graph-rank criterion characterizes independent affine slopes (Theorem~\ref{AQ:localtest}, noting that a partial marking can yield only a partial colouring with a retained nonzero sum).

\item \textbf{Reserving colour supports alongside unicyclic or bipartite supports and subcubic criteria (Sections~\ref{AU:sec1}--\ref{M:loads}).}
First, extending Theorem~\ref{H:main} to allow a reserved family of colours alongside bipartite or unicyclic unreserved supports, we retain incidence-rank bounds after colouring all unreserved names under the covered-core conditions of Theorems~\ref{AU:thm:reserve}, \ref{AU:thm:turn}, and~\ref{AU:thm:extendedturn} (no covered core, or protected/extended comparison certificates), and conditional on those residual rank bounds we complete the colouring for one reserved colour or under the cycle-space dimension test of Theorem~\ref{AQ:main} (Corollary~\ref{AU:cor:finish}). At $k=3$ with exact $3$-lists and one unrestricted reserved colour alongside bipartite or unicyclic remaining supports, postponing initially directed constant covered cores and scheduling final matchings via consecutive suppliers handles all constant covered cores with one varying covered core (Theorem~\ref{AU:thm:triples}, Corollary~\ref{AU:cor:constant}), and adding trial vertices for an acyclic family proves that the lists suffice whenever deleting at most one vertex leaves the directed occurrence graph on varying covered odd cycles acyclic---in particular for any two arbitrarily overlapping varying covered odd cycles alongside arbitrarily many constant covered odd cycles (Theorem~\ref{AX:thm:one}). Second, partitioning colours into ordinary colours (with bipartite supports) and reserved colours (at most two per edge), let a \emph{candidate} be an odd cycle of edges with list size exactly $k$ carrying the same reserved pair. The lists suffice whenever there are at most two candidates in total across all reserved pairs (possibly overlapping)---in every $k$-edge-colourable multigraph for every $k\ge 1$ (combining Theorem~\ref{I:main} for $k\ne 3$ with Theorem~\ref{L:main} for $k=3$), and at $k=3$ (with lists of size at least $3$ and candidates formed by exact $3$-lists) more strongly in every subgraph of a bridgeless cubic multigraph without assuming an ordinary $3$-edge colouring (Theorem~\ref{L:main}). For unbounded families of edge-disjoint candidates of length at least five at even $k\ge 4$, deleting the candidates while keeping $G$ connected suffices (Theorem~\ref{I:connected}). Independently, every subcubic multigraph with lists of size at least $3$ is list-colourable if each edge lists at least one colour whose support component has maximum degree at most $2$, again without requiring a $3$-edge colouring (Theorem~\ref{M:main}), contrasting with the mixed list-size criterion of Juvan, Mohar, and \v{S}krekovski~\cite[Theorem 3.4]{JMS}.

\item \textbf{Stable partitions and edge-disjoint exceptional supports (Sections~\ref{AJ:sec1}--\ref{AL:sec:conclude}).}
Using Tan's stable partitions~\cite{Tan} (proved directly here for multigraphs with parallel incidences), we allow one completely unrestricted colour alongside an ordered family of nonbipartite supports whose odd cycles avoid earlier colours in the sequence and avoid coverable outside paths (Theorem~\ref{AJ:thm:ordered}); having no two odd cycles sharing an edge within each support, or having every nonbipartite block be either an odd cycle or a bipartite graph with one added edge in one side whose opposite side has degree two throughout the support, suffices for the second (no-coverable-outside-path) condition while the ordering condition across colours remains required (Corollary~\ref{AJ:cor:blocks}). We also establish two-ended improvements, order tests, and a fixed-rank last-common-colour criterion (Theorem~\ref{AJ:thm:last}). For a family of pairwise edge-disjoint exceptional supports alongside one arbitrary colour and arbitrary bipartite supports, successive matching-class pair reductions handle components of at most $7$ edges or short alternating pieces (Theorem~\ref{AK:thm:main}) and local chord layers inside odd cycle parties (Theorem~\ref{AK:thm:local}), with a sharp prescribed-rank obstruction at $8$ edges (Proposition~\ref{AK:prop:seven}, Theorem~\ref{AK:thm:limit}). Choosing ranks jointly across the supports and exterior paths raises the componentwise threshold to at most $11$ edges or matching number at most $4$ (Theorem~\ref{AL:thm:main}), proved by hand for $9$ edges or matching number $3$ and by a finite check for $11$ and $4$, alongside a $10$-edge local-pairing obstruction overcome by a recursive strategy (Propositions~\ref{AL:prop:ten} and~\ref{AL:prop:extend}).

\item \textbf{Sharp group sizes for compatible regular factors---uniform probabilities, existence across all parities, odd cuts, and irregular list applications (Sections~\ref{AM:sec1}--\ref{AN:lists}).}
Independently partitioning incident edges into groups at each vertex, we characterize general edge-probability vectors on compatible $h$-factors (using at most one edge per group) by projecting Edmonds' matching polytope~\cite{Edmonds} via the auxiliary construction of \v{C}ada, Furuya, Kimura, Ozeki, Purcell, and Yashima~\cite{Cada} (Theorem~\ref{AM:thm:poly}). For even integers $2\le h<k$, Theorem~\ref{AM:thm:main} establishes the sharp uniform-probability thresholds in $k$-regular $k$-edge-connected graphs (both simple and multigraphs), and Theorem~\ref{AM:thm:list} applies compatible factors with flexible position inequalities to break odd cycles simultaneously across many overlapping colour supports without assuming an ordinary $k$-edge colouring. Extending to \emph{all} integers $2\le h<k$ (all degree parities) and to mere \emph{existence} of a single compatible $h$-factor, Theorem~\ref{AN:main} proves that the universal existence threshold equals the uniform-probability threshold on $k$-regular graphs: $\min(S,T)$ for simple $k$-regular $k$-edge-connected graphs of order $n$ with $hn$ even (with the parity refinement $S=\lfloor k/(h+1)\rfloor$ when $k$ is odd and $h$ is even, and $S=\lfloor(k+1)/(h+1)\rfloor$ otherwise; equal to $S$ for $k\ge 2(h+1)^2$) and $M=\lfloor(2\lfloor k/h\rfloor+1)/3\rfloor$ for $k$-regular $k$-edge-connected multigraphs of order $n$ with $hn$ even, while under the weaker hypothesis that every odd vertex set (including the whole vertex set when $n$ is odd) has cut size at least $k$, the multigraph threshold $M$ is sharp even on simple $k$-regular graphs; every bound remains sharp when an ordinary proper $k$-edge colouring is required (though existence and uniform probability can differ on individual graphs). Finally, Theorem~\ref{AN:list} extends the compatible-factor list-colouring application to arbitrary finite loopless graphs of irregular degrees admitting a proper $k$-edge colouring.

\item \textbf{Exchange-path stable matchings, conflict-owner criteria, and large-girth reduction (Sections~\ref{D:sec1}--\ref{A:reduction}).}
Building on the ranked exchanges of Wu and Peng~\cite[Theorem 4.1]{WP}, we use a stable matching on alternating exchange paths to allow $h$ exceptional colours omitted on independent sets under a bipartiteness test on active edges, assuming all supports outside those $h$ colours are bipartite when $h<k$ (Theorem~\ref{D:sweep}, Corollary~\ref{A:main_cor}), give fractional-matching and orientation criteria for inserting a single matching without a full ordinary colouring (Theorem~\ref{D:insert}, Proposition~\ref{D:oriented}), and establish pseudoforest and cactus criteria on the subgraph of edges incident to conflict owners (Theorems~\ref{D:pseudo} and~\ref{D:cactus}). Finally, we show that allocating exceptional colours to separated ordinary factors can preclude any valid incidence-rank assignment even when list colourings exist (Proposition~\ref{A:barrier}), and prove that the full list edge colouring conjecture reduces to simple connected $k$-regular graphs of arbitrarily large girth with induced (and optionally connected) colour supports and widely separated list-variation vertices (Theorem~\ref{A:girth}), adapting regular completion~\cite{Ulam} and two-connector parity~\cite{Galie}.
\end{enumerate}

\paragraph{Computer-assisted step.}
All results in this paper are proved entirely by hand except for Theorem~\ref{AL:thm:four} and its dependent extension in Theorem~\ref{AL:thm:main} from $(9,3)$ to $(11,4)$ (at most $11$ edges or matching number at most $4$). That extension is computer-assisted: a finite exhaustive search over reduced configurations of at most $19$ vertices verifies the remaining base cases in Theorem~\ref{AL:thm:four}, and every reduction rule, canonical traversal order, and enumeration count is specified in full in Section~\ref{AL:sec:finite} (together with the size reduction of Section~\ref{AL:sec3}) so that an independent implementation can verify it directly.

\paragraph{Acknowledgements of prior work.}
This paper builds throughout on Fleiner~\cite[Theorem 2 in the EGRES version]{Fleiner}, Galvin~\cite{Galvin}, and Gale and Shapley~\cite{GS}, and uses classical matching and representative results of Hall~\cite{Hall}, Rado~\cite{Rado}, Tutte~\cite[Theorem IV and p.~111]{Tutte}, Edmonds~\cite{Edmonds}, and Tan~\cite{Tan}. Specific debts to Raz and Wigderson~\cite{RW} (for Lov\'asz's generic hyperplane formula), Wu and Peng~\cite{WP} (including their citation of Chetwynd and H\"aggkvist), Juvan, Mohar, and \v{S}krekovski~\cite{JMS}, \v{C}ada et al.~\cite{Cada}, Ulam.ai~\cite{Ulam}, and Gali\'e~\cite{Galie} are noted where used.

\paragraph{Companion papers from this series.}
In companion work, we establish complementary criteria for the list edge colouring conjecture and related rainbow-matching problems across regimes not subsumed by the colour-support theorems of this paper. We prove that incident edge lists sharing at most two colours always suffice for $k\ge 4$ without assuming an ordinary $k$-edge colouring, and for every $k\ge 1$ under an ordinary $k$-edge colouring (and at $k=3$ whenever a matching covers all degree-$3$ vertices)~\cite{GoelTwoCommon}; we develop a unified theory of common-palette block networks, nested-list spoke colourings, vertex-cover list edge colouring, cycle list edge multicolouring, and fixed-direction determinant tests~\cite{GoelCommonPalettes}; we give $3$-list crossing-graph and mixed-multigraph cycle conditions~\cite{GoelCrossingsCycles}; we prove that distinct incident $3$-lists suffice for every $3$-edge-colourable multigraph and every bridgeless cubic multigraph alongside local incident-list, union, and girth bounds~\cite{GoelDistinctLists}; we prove star-omission, vertex-ban, matroid missing-colour, and odd-cycle preference criteria~\cite{GoelStarOmission}; we establish preference-order splitting criteria, polynomial-time prescribing and switching algorithms, local-partition repair theorems for cubic multigraphs, and modulo-$3$ signed incidence-labelling counts~\cite{GoelPreferenceSplits}; we improve the same-sign permutation rainbow-matching threshold to $2r-3$ for all even $r\ge 6$ together with cyclic rainbow-cycle packings~\cite{GoelRainbowMatchings}; and we give circuit criteria for cubic multigraphs with repeated $3$-lists in the two-label regime~\cite{GoelRepeatedTriples}.

\section{Idea of the proof}

The common backbone of the paper is Fleiner's incidence-rank inequality~\cite{Fleiner}: assign distinct positive integer ranks $r(v,e)$ to the incidences at each vertex $v$ (smaller preferred) such that every edge $e=uv$ satisfies
\[
  r(u,e) + r(v,e) \le |L(e)| + 1.
\]
Pairing the $k$ ordinary matching classes into alternating paths and even cycles (with a leftover class of rank $(k+1)/2$ when $k$ is odd) produces initial ranks with sum $k+1$ on every edge and no odd cycle having the same unordered pair of ranks throughout. Whenever a colour has bipartite support, Gale--Shapley proposals select a stable matching; giving that colour to the matching and shifting worse ranks at matched vertices down by one preserves the rank inequality on every surviving edge because each uncoloured edge of the support is dominated by a strictly preferred matched neighbour.

The fundamental obstacle for nonbipartite colour supports is a \emph{blocked} directed odd cycle: one on which every edge is tight ($r(u,e)+r(v,e)=|L(e)|+1$), preferences run cyclically around the cycle, and the local rank gaps $g_i=b_i-a_i$ (arriving rank minus departing rank at each vertex $i$) are constant. No such cycle admits a stable matching. Each part of the paper develops a distinct mechanism to break, defer, or bypass blocked odd cycles while preserving the rank accounting:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Unicyclic, cactus, and marked supports (Sections~\ref{H:sec1}--\ref{F:sec:cactus_and_bip}):} On any non-blocked directed odd cycle, exposing a vertex with a slack arriving edge (keeping its slots fixed) or a rising gap (exchanging its two cycle slots) reduces every surviving tight edge (Lemma~\ref{F:exchange}). When repeated cores interact, we track a directed trial graph on active groups (excluding passive groups), initially including nonparity arrows and outside sources and reducing to parity arrows once active groups are blocked of gap one; if all initial trials (mutual, shallow, and two-name clean moves) would create a blocked closed set, rigidity forces every ready active group to have multiplicity two with rises from gap one, where single clean moves swapping adjacent slots then succeed. At termination, distinct blocked cores are edge-disjoint and independently reversible, and a delayed-second-occurrence ordering plus a one-endpoint preferred-neighbour excess count finishes the colouring.
\item \emph{Affine transport on overlapping supports (Sections~\ref{AQ:sec1}--\ref{AQ:local}):} We introduce \emph{affine transport} (Theorem~\ref{AQ:transport}): represent each marked colour by one point $z(v,c)$ at each site $v$ such that on every edge $e=uv$ a common affine map $z(u,c)=q_e z(v,c)+b_e$ carries all marked colours from one end to the other. Weighting rank-preserving permutations by the slopes $q_e^{i_e-1}$ defines a signed sum $Z(q)$; whenever $Z(q)\ne 0$ (which is an additional hypothesis, established via independent slopes or a nonzero coset sign sum, since cancellation can occur as in Proposition~\ref{AQ:switch}), Theorem~\ref{AQ:transport} produces a proper partial colouring by marked colours that preserves a nonzero signed sum on the uncoloured edges (completing the colouring when $t(e)\ge s(e)-1$ everywhere). A direct proof of Lov\'asz's generic hyperplane separation (Lemma~\ref{AQ:lem:aqhyper}) and a rank-preserving deformation of the linear system (Theorem~\ref{AQ:thm:aqslopes}) construct compatible affine maps with $Z(q)\ne 0$ whenever the cycle-space deficiency bound holds (and modulo a cactus subspace via Lemma~\ref{AQ:lem:aqcactus}), while after normalizing along a forest with $|S_e|\le 2$ outside it, Rado's linear selection theorem characterizes independent slopes (Theorem~\ref{AQ:localtest}).
\item \emph{Reserved colours alongside unicyclic or bipartite supports (Sections~\ref{AU:sec1}--\ref{L:loc}) and subcubic degree-two witnesses (Sections~\ref{M:sec1}--\ref{M:loads}):} When reserving colours alongside bipartite or unicyclic unreserved supports under the covered-core hypotheses, replacing reserved names temporarily by private placeholders runs the unicyclic reductions while tracking protected comparisons and (for $k=3$) postponing initially directed repeated covered cores. In the final stage (Section~\ref{AU:sec:consec}), we use \emph{consecutive suppliers}: each requesting single needs its supplier earlier or immediately afterwards, while each double requires its supplier before its second name; breaking every directed cycle containing a double (putting its requested supplier first in that double), running remaining single cycles consecutively in request order, and processing incoming trees with suppliers first guarantees that whenever a designated exception actually occurs, the supplier still sees its required blank edge. To allow an acyclic family of varying covered odd cycles plus one extra core (Section~\ref{AX:sec1}), each acyclic single core receives its own additional vertex in the trial graph; if all trials failed, the same-successors argument would force a directed cycle among those additional vertices, contradicting acyclicity. For reserved colours alongside bipartite ordinary supports (Sections~\ref{I:sec1}--\ref{L:loc}), processing all bipartite ordinary supports first leaves a reserved subgraph of paths and cycles controlled by balanced Euler-tour orientations and, for subgraphs of bridgeless cubic multigraphs with $3$-lists, by Tutte's matching theorem yielding $5$-edge cuts on cyclically $4$-edge-connected pieces that force incompatible arrivals. Separately, for subcubic multigraphs where every edge lists a colour whose support component has maximum degree at most $2$ (Sections~\ref{M:sec1}--\ref{M:loads}), ordinary supports may contain odd cycles of maximum degree $2$; locally cyclic comparisons postpone intact coherent odd cycles while Rado's forest-of-representatives criterion chooses compatible orientations.
\item \emph{Stable partitions and joint rank selection (Sections~\ref{AJ:sec1}--\ref{AL:sec:conclude}):} For a general nonbipartite support, Tan's stable partition decomposes the support into matched edges, odd cycles, and singleton vertices. Choosing exposed vertices inside a single sink strongly connected component yields a local rank reduction whenever no odd cycle has a coverable outside path and each odd cycle carries positive slack or a strict gap rise (supplied in Theorem~\ref{AJ:thm:ordered} because the cross-colour ordering hypothesis preserves the original paired ranks on surviving odd cycles). For pairwise edge-disjoint exceptional supports, layer-by-layer matching reductions handle two ordinary classes at a time (up to $7$ edges), and choosing ranks simultaneously on the supports and their exterior alternating paths extends the threshold to $11$ edges or matching number $4$ via recursive replies and bounded-size reduction.
\item \emph{Compatible regular factors and exchange paths (Sections~\ref{AM:sec1}--\ref{A:reduction}):} Projecting Edmonds' matching polytope on the auxiliary split graph of \v{C}ada et al.\ characterizes distributions on compatible $h$-factors across all degree parities; to prove that the same sharp thresholds govern mere existence of a single compatible $h$-factor (Section~\ref{AN:sec1}), we use \emph{terminal averaging} (Lemma~\ref{AN:join}): joining $k$ cyclically colour-shifted copies of a local gadget through one new vertex per terminal forces an average of $mh/k$ selected terminals per copy, so that if every compatible local selection uses strictly more than $mh/k$ terminals (or every selection uses strictly fewer), no global compatible $h$-factor can exist. Selecting a compatible factor avoids an edge on every odd cycle of an early colour family while real potentials $p_v$ reserve insertion slots for the remaining edges (including irregular graphs via alternating nonintegral slot choices in Theorem~\ref{AN:list}). Finally, for independent-set omissions and conflict owners, stable matchings on alternating exchange paths (or orientations on pseudoforests and cacti of conflict owners) construct valid residual ranks directly.
\end{itemize}

\section{Unicyclic nonbipartite colour supports}\label{H:sec1}

A proper edge colouring assigns distinct colours to edges sharing
a vertex. The list edge colouring conjecture asks whether every
graph admitting a proper $k$-edge colouring can be properly edge
coloured from arbitrary fixed lists of size $k$.
Here graphs are finite loopless multigraphs, $k$ is a positive
integer and the lists $L(e)$ are finite sets. We distinguish
parallel edges. Two parallel edges form a cycle of length two.
A cycle has no repeated vertices apart from the return to its start.

For each colour $c$ its \emph{support} consists of the edges $e$
with $c\in L(e)$ and their endpoints. A connected graph is
\emph{unicyclic} if it has exactly one cycle.

\begin{theorem}\label{H:main}
Let $G$ admit a proper $k$-edge colouring and suppose $|L(e)|\ge k$
for each edge. If each connected component of each colour support
is bipartite or unicyclic, $G$ has a proper edge colouring assigning
to each edge $e$ a colour in $L(e)$.
\end{theorem}

In particular, the theorem allows every support to be a pseudoforest,
that is, a graph with at most one cycle per component.
It puts no bound on the number of cycles in a bipartite component.
The condition concerns each colour separately. The odd cycles
for distinct colours may even coincide, with different trees
attached. The case of a nonbipartite support component with more than
one cycle is outside the theorem.

\begin{corollary}\label{H:girth}
Suppose every odd cycle of $G$ has length at least $h$ and every
even cycle has length at least $s$, where $h,s$ are positive
integers. Under the ordinary colouring and list size assumptions
of Theorem~\ref{H:main}, the lists suffice if every nonbipartite component of
each support has fewer than $\min\{2h,h+s/2\}$ edges.
\end{corollary}

\begin{proof}
A connected nonbipartite graph with two or more cycles contains
an odd cycle $C$ and another cycle. A second edge-disjoint cycle
gives at least $h+\min\{h,s\}$ edges. Otherwise take a path
off the edges of $C$ between two distinct vertices of $C$ with
no internal vertex there, using the second cycle. It and the two
arcs of $C$ form three paths whose pairwise unions are two odd
cycles and an even one. Their lengths count each path twice.
The result follows from Theorem~\ref{H:main}.
\end{proof}

\paragraph{Method.}
Fleiner \cite[Theorem 2 in the EGRES version]{Fleiner} extended Galvin's
method to bipartite colour supports. We use his pairing of ordinary
matching classes to obtain preferences and his count of strictly
preferred neighbours.\footnote{In the EGRES version, read the
comparisons in the count (1) as strict, excluding the edge itself
at each end. A matched neighbour of an uncoloured edge is
necessarily different from it.} We give these arguments below.
A cyclic order of preferences on an odd cycle can preclude a stable
matching. We change the preferences while assigning some colours,
using a graph on the cycles to decide which assignment to make.
The graph records when the edges of one colour on another cycle
fail to split into consecutive pairs with a better alternative
at each pair's centre.

We first describe the graph and the moves. When a move would
violate the condition on the graph, we identify which previously
available cycles it would block. If all the first moves fail,
these cycles force one another to have exactly two remaining
colours in common along each cycle and tightly constrained ranks.
This makes a second kind of move possible. Finally, when no such
cycle is available, we either make a reduction or complete the
colouring by delaying the second colour on certain cycles.

\section{Ranks and repeated cycles}\label{H:ranks}

Use a separate \emph{name} for each original component of each
support. The components for a given colour have disjoint vertex
sets, so these names can be identified at the end. Keep the names
fixed even if their supports split. A step assigns one or more
names, each to a matching of edges listing it, with these matchings
edge-disjoint. Delete the coloured edges and erase each assigned
name at its matched vertices. Further deletions from lists
will be specified explicitly. Thus no step can conflict with a
later one. We always use the current lists and supports.

Give the incidences at each vertex distinct positive integer
ranks, smaller preferred. Require
\begin{equation}\label{H:ineq}
 r(u,e)+r(v,e)\le |L(e)|+1\qquad(e=uv).
\end{equation}
Call the right side minus the left side the \emph{slack}, and
an edge of zero slack \emph{tight}. In particular lists are
nonempty. A \emph{slot} at a vertex is a rank occupied before
the step. A decrease of a rank improves that incidence. If a surviving
edge loses $t$ names and its rank sum decreases by $\delta$,
the change in its slack is
\[
                         \delta-t.
\]

Pair the $k$ ordinary matching classes, leaving one over for
odd $k$. Orient the paths and even cycles of each pair consistently.
In pair $i$, $1\le i\le\lfloor k/2\rfloor$, give each edge ranks
$i$ at its tail and $k+1-i$ at its head. Use $(k+1)/2$ at both
ends in the leftover class. These ranks are locally distinct with
sum $k+1$ on each edge. No odd cycle uses the same unordered pair
of ranks throughout, since it would be contained in one pair
of matching classes or in the leftover matching.

\paragraph{Groups.}
The unique odd cycle of each originally nonbipartite name is its
\emph{core}. Group these names by the edge sets of their cores.
We also use a core's letter for its group. A name retains its
core when every core edge still lists it. The \emph{multiplicity}
of a group is the number of its names retaining the core.
Call a group \emph{active} when this number is at least two.
Colouring any core edge breaks the core for the whole group.
A name losing its core has only a forest left.
A step using names of $A$ cannot change the multiplicity of
another group $B$ unless it breaks $B$.

A cycle is \emph{directed} if in some cyclic traversal each
departing edge is preferred to the arriving edge. This compares
only those two edges. Write $a_i,b_i$ for the departing and
arriving ranks at vertex $i$ in cyclic order and $g_i=b_i-a_i$
for the gap. Call the cycle \emph{blocked} if it is directed,
tight throughout and has constant gap. Otherwise call it
\emph{ready}. In a fixed traversal the signed gaps are the
arriving ranks minus the departing ranks, of either sign.
No odd cycle is blocked initially. Indeed a constant positive gap
$g$ would give $a_{i-1}+a_i=k+1-g$ throughout, forcing all
$a_i$ equal by oddness. This would give the same unordered rank
pair throughout.

\paragraph{The graph.}
Among active groups set aside exactly the blocked groups of
multiplicity two and gap at least two. Call these \emph{passive}.
The vertices of our directed graph are all other active groups.
In particular every ready active group is a vertex.

For each name $c$ of a group $D$ of \emph{original} multiplicity
at least two, and every vertex $B\ne D$ of the graph, the
\emph{contact} of $c$ on $B$ consists of the edges of $B$
still listing $c$. This is a proper subset, by unicyclicity.
Its maximal nonempty runs are paths. Two consecutive edges of a
run form a \emph{pair} if some third edge listing $c$ at their
common vertex is preferred to both.
Draw an arrow labelled $c$ into $B$ when the contact has no
partition into pairs. The empty set has a partition.
An odd run always gives an arrow, called a \emph{parity arrow}.
For an even run the only possible pairing starts with its first
two edges and continues in order.
The origin is $D$ if $D$ is a vertex and $c$ retains $D$.
Otherwise it is an outside source. Thus even a passive group
can supply arrows through its names.

Call a nonempty set of vertices \emph{closed} if there is no
arrow entering it from outside the set, including outside sources.
We maintain the condition
\begin{equation}\label{H:inv}
 \text{Every closed set contains a ready group.}
\end{equation}
This holds initially. A \emph{witness} to failure after a proposed
step is a closed set all of whose members are then blocked.
Every reduction we take preserves \eqref{H:ineq} and \eqref{H:inv}
and strictly decreases the total size of the lists.

The multiplicity distinction matters for this ranked argument.
Give a triangle the same three colours on each edge. At each
vertex add a pendant edge with the same two of these colours.
Ranks $1,3$ cyclically on the triangle and $2,1$ from centre to
leaf on the pendants satisfy \eqref{H:ineq}. The third colour would
have to cover all three triangle vertices exactly once, which is
impossible. Excluding all blocked groups of gap at least two
would miss this obstruction. The lists in this example fail the
size hypothesis of Theorem~\ref{H:main}.

\section{One name and the effect on other cycles}\label{H:global}

A matching in a graph with incidence orders is \emph{stable}
when every edge outside it has an endpoint matched along a
strictly preferred edge. A bipartite graph has such a matching
by the Gale--Shapley algorithm. Free vertices on one side
propose in order, once per edge. Each receiver keeps its best
proposal so far. At termination a rejected proposal has lost to a
better one and an unmade proposal has a better one retained at
the proposer. This also handles parallel edges.

At a matched vertex use the following \emph{global shift} unless
otherwise specified. Decrease by one every rank worse than the match,
including ranks outside the name being assigned. This preserves
distinctness and all comparisons among surviving incidences.
We can thus assign the name on a stable matching in any nonempty
bipartite component of its support, erasing it on that entire
component. Each surviving edge losing the name improves at least
once. We can also assign the name on just one \emph{mutual} edge,
meaning one ranked first within the name at both ends, erasing the
name only at those ends.

\paragraph{When there is no mutual edge.}
For a nonempty name with an originally unicyclic nonbipartite
support, follow the first edge of this name from each vertex
of its current support. Without a mutual edge these choices must
reach a cycle. Thus the support is connected, retains its core,
and has each departure first on the directed core and every
tree edge first at the end farther from the core. In particular
every edge of the name is first at one end. Call an edge from a
core vertex to a child a direct child edge.

If some direct child edge precedes the arrival at its root,
use just the core and the direct child edges. Omit that arrival
temporarily and take a stable matching of the resulting tree.
Since the child ranks its edge to the root first, the root is
matched at least as well as that edge, so the omitted arrival
is dominated too. Use this matching with global shifts and erase
the name only at matched vertices. This is the \emph{shallow step}.
At a selected child the edge to the root is first even in the
full support, so the shifts there pay also for deeper erasures.
Call a name with an intact core \emph{clean} if it has no mutual
edge and both core slots precede all direct children everywhere.

If the core $A$ of a name retaining it is ready, a mutual or
shallow step leaves it ready whenever unbroken. A mutual edge
off the core meets it at most once and decreases both ranks equally
there. In a shallow step missing all cycle edges, every departure
stays fixed since first, and every arrival decreases by one by
stability. To end tight throughout requires old tightness, and
in both cases a constant directed gap would have required an old one.
If $A$ was passive, a step with this name matching a vertex of
$A$ breaks $A$ or costs it that occurrence, making it inactive.
A step away from its vertices leaves it passive.

\paragraph{A calculation on erased edges.}
Consider a surviving cycle $B$ blocked both before and after a
step on a name $c$. Suppose the edges of $B$ losing $c$ form
a proper subset, each such edge has rank sum decrease one, and
both incidences of every other edge of $B$ are fixed.
In the old preferred traversal let $q$ be the constant change
in signed gap, allowing the final direction to differ.
Write $z_i$ and $z_i-q$ for the decreases of the departure and
arrival at vertex $i$, allowing negative decreases.
On a maximal run of erasures we have
\[
  z_{\rm start}=q,\qquad z_{i+1}=1+q-z_i,\qquad z_{\rm end}=0 .
\]
Thus the values alternate $q,1$ and end at zero. Every run is
even and $q=0$, also clear in the absence of erasures.
Both ranks decrease by one at alternating internal vertices
starting with the first, and all remaining incidences stay fixed.

\paragraph{Persistence.}
For all the global shifts above, on a surviving target $B$ ending
blocked, every edge losing the name was tight and improves exactly
once. No other incidence of $B$ changes. This follows from final
tightness and the guarantee of at least one improvement per loss.
If $B$ was blocked too and the contact is proper, the calculation
applies. Its pairs of erased edges have an earlier matched edge at
their common vertex. A partition of the remaining contact into
pairs would have been valid before the move, since comparisons
persist and available third edges can only disappear.
Adding the erased pairs gives a partition of the old contact.
This preserves each old arrow of the moving name into $B$,
possibly with origin now outside. Other labels retain their arrows
by the same comparison argument. The calculation also applies
to a name of $B$ that has already lost part of $B$, even though
it sends no arrow there.

\paragraph{A newly blocked target.}
Now take a mutual or shallow step on an intact name $c$ of an
active ready $A$. Suppose a different active $B$ survives and
changes from ready to blocked. We claim that $c$ gives an arrow
to $B$ before or after the step, provided $B$ remains a vertex.
In the mutual case a parity arrow suffices.

For a mutual step assume all old and remaining runs are even.
Each old run then loses an even number of edges. No surviving
contact edge can join the two matched vertices, since it would
improve twice. A single erasure at a matched vertex on a run
would thus require a single erasure at the other matched vertex
on the same run. These vertices must be its ends, as an internal
vertex loses both incident entries. One would decrease the
departure alone in the final preferred traversal. This is
impossible for a global shift. Hence all changes preserve gaps
and $B$ was already blocked.

For a shallow step suppose both contacts admit partitions into
pairs. A run confined to a tree contains at most one matched
vertex. The only possibilities there are the root and a child
matched to it, and the path between them would contain their
matched edge. Thus any erasures in this run come in a pair at
one vertex by parity.

Any other run consists of a segment of $A$ with possible tree
arms at its ends, since a tree cannot connect different core
vertices. Traverse the segment in the direction of $A$. Every
shared edge loses $c$ and improves at its head by stability and
first choice at its tail. An arm loses just its first edge,
which improves at the root. Indeed the root must be matched by
stability with a direct child present, and choosing the child
on this arm would break $B$. No other vertex on the arm is
matched. An initial arm therefore has odd length by residual
parity. Its edge at the root would have to pair with the departure
in the old partition, impossible since the departure is first.
Without an initial arm the first two segment edges would have
to pair if the segment had length at least two, again impossible.
Only one shared edge with an arm at its head remains, giving
equal decreases there. All changes therefore preserve gaps and
all edges were tight. This proves the claim.

\section{Moves with clean names}\label{H:two}

\paragraph{Two names.}
Let $c,d$ be two clean names retaining $A$.
Choose an edge $e=uv$ in the preferred direction of $A$ such
that $g_v$ plus the slack of $e$ is at least two.
There is such a choice if $A$ is ready, or if $A$ is blocked
with gap at least two. Alternate $c,d$ along the even path
$A-e$, starting in either order. At the internal vertices
compress out both cycle slots, subtracting one from each
remaining rank for each deleted smaller slot. At $u$ keep $e$
in its lower slot and compress out the higher one.

At $v$ write $a<b$ for the departing and arriving slots.
The departure has been coloured. Use the following shifts.
\begin{itemize}
\item If $e$ has slack, decrease every surviving rank above $a$
by one, including that of $e$.
\item If $e$ is tight, move $e$ to $b-2$. Decrease each other
rank in $(a,b-2]$ or above $b$ by one. Leave $b-1$ fixed if
occupied.
\end{itemize}
In the second case $b-2\ge a$. In both cases the new ranks are
positive and distinct at $v$. Each direct child edge of a used
name follows both cycle slots and meets $A$ only once, so it
improves at least as much as the number of names lost.
The two erasures on $e$ are covered by its improvement and slack.
The only possible change of comparison among surviving edges
is that $e$ passes the occupant of $b-1$ at $v$ in the tight case.
We call this the \emph{overtake}.

\paragraph{Other targets under this move.}
Let $B\ne A$ be active and survive blocked. Except on $e$,
each positive decrease on $B$ must exactly account for erasures
there. Indeed a change on an edge listing neither name would
give slack, and a child edge meeting $A$ has its other endpoint
outside $A$. Thus at an internal vertex every positive decrease
on $B$ is two and costs both names. A rank strictly between the
cycle slots could not have decreased on $B$, by cleanliness.
At either endpoint a positive decrease off $e$ is one and costs
the name used there. Each edge of $B$ other than $e$ was tight.

Some vertex of $B$ has both ranks fixed. A vertex outside $A$
will do. If all its vertices lie on $A$, no edge of $B$ off $A$
can list either name, so any vertex off $e$ will do.
Thus if $B$ was blocked, its signed gap is unchanged. It cannot
contain $e$, since $e$ either had slack or drops two at $v$
while the other incidence drops at most one.
The two decreases at each site of $B$ are equal, so the same
names are lost there on both edges. For each name the paired
erasures have a preferred matched edge at their centre.
No new pair can be qualified by the overtake. For this, $e$
would have to pass the lower $B$ rank $b-1$, with the higher
$B$ rank above $b$ decreasing, contrary to equal decreases.
Thus all arrows persist into a target blocked both times,
by extending residual partitions as before.

If $B$ was ready and remains a vertex, one of $c,d$ must give
a parity arrow into $B$ before or after the move. Otherwise
every old run of each name loses an even number of entries.
If $B$ avoids $e$, each run lies in a tree with at most one
site on $A$. Erasures of each name therefore come in pairs
there, giving equal decreases and contradicting readiness.
If $B$ contains $e$, it shares no other edge with $A$.
Each name loses $e$, so it must lose a second entry on that run.
This can only be the adjacent child at the end using that name,
since no tree continuation can return to $A$. But $e$ then
precedes its neighbours on $B$ at both ends, contradicting
directedness.

\paragraph{One clean name.}
Here is a second move, whose use we defer.
For a clean name retaining a ready active $A$, suppose $e=xy$
departs a vertex of gap one and arrives at a vertex of larger
gap. Expose $x$, meaning that we match alternate edges of $A$
covering every vertex except $x$. Use the name on this matching.
Swap the two adjacent cycle slots at $x$. At $y$ use the
second shift above, moving $e$ from $b$ to $b-2$ whether or
not it is tight. At all other matched vertices use global shifts.
Erase the name only at matched vertices.
Every surviving cycle edge loses the name and improves by one
in sum. Indeed $e$ gains two at $y$ and loses one at $x$,
the arrival at $x$ improves there, and all other survivors
improve at their heads. The children at covered sites again
improve as required. Only the adjacent swap and the possible
overtake at $y$ can change comparisons.

\section{Choosing a move when a ready active group exists}\label{H:plan}

For the next three sections assume there is such a group.
At each ready active $A$ consider the following \emph{initial trials},
all starting from the very same state. Use only names retaining $A$.
\begin{itemize}
\item For each name with a mutual edge try the mutual step.
Otherwise if it has a child before an arrival try the shallow step.
\item For every two clean names try the two-name step with
every eligible survivor $e$, in both alternating orders.
\end{itemize}
There is at least one trial at each $A$. We shall add the one-name
clean steps later.

\paragraph{A graph for selecting trials.}
We test \eqref{H:inv} after a move with \emph{all} the arrows
of Section~\ref{H:ranks}. For choosing the move, form a \emph{fixed}
\emph{planning graph} from the starting graph. Keep all parity
arrows and all arrows into blocked targets. Omit an arrow among
the remaining ones, say with label $r$ into a ready $B$, exactly
when the following configuration occurs at some vertex $v$ of $B$.
\begin{itemize}
\item There is a different ready active core $C$ with a clean
name $c$ retaining it. Its arrival $p$ at $v$ has rank $b$.
Its departure has rank less than $b-1$.
\item The two $B$ edges at $v$ are $\ell$ of rank $b-1$
and $h$ of rank greater than $b$. The edge $h$ is a direct
child edge of $c$ there.
\item All of $\ell,p,h$ list $r$, and $\ell$ is first for $r$
at $v$.
\end{itemize}
The planning graph still satisfies \eqref{H:inv}, since no input
to a blocked vertex has been omitted.

This configuration accounts for any loss of an unused label's
arrow into a surviving, formerly ready, now blocked target by
an overtake of Section~\ref{H:two}. Indeed the label's contact
is unchanged, and third edges can only disappear. To qualify a
new pair by this overtake, $p$ has to pass the lower edge $\ell$
of the pair and be earlier than the higher edge $h$. The old
ranks are as displayed in the test, and there was no $r$ edge
earlier than $\ell$. The higher edge drops one and must lose
the clean name $c$ used at $v$, by final tightness. It cannot
be a core edge of $C$, so it is a direct child. Parity arrows
of unused labels can never be lost on a surviving target.
The adjacent swap in the one-name clean step will be treated
separately.

\paragraph{Two properties of witnesses.}
All references to old arrows below use the planning graph.
Let $W$ be any witness after an initial trial at $A$.
\begin{enumerate}
\item[(I)] Every member of $W$ was a vertex before the trial,
and $A\notin W$. Every old arrow entering $W$ came from $A$
on a name used by the trial, with a formerly ready target.
\item[(II)] Each formerly ready member of $W$ received an old
arrow from $A$.
\end{enumerate}
For (I), $A$ either leaves the graph or stays ready.
A different passive group cannot enter $W$ since its multiplicity
is unchanged if it survives and its gap persists if it stays
blocked. Each old arrow into a target blocked both times persists
by Sections~\ref{H:global} and~\ref{H:two}. For other targets the
only possible loss for an unused name by a changed comparison
is covered by the omission above. In using persistence, an old
origin outside $W$ remains outside $W$ or gives an outside source.
In particular an old outside label whose group becomes a vertex
from passive status cannot be internal to $W$.

For (II), a residual arrow on a name used by $A$ would enter
$W$ from outside. Thus the mutual and two-name arguments give
old parity arrows. The shallow step on $r$ gives an old arrow
in the full graph by Section~\ref{H:global}. We must check that
it was kept.

Suppose it was omitted, using $C,c,v,p,\ell,h$ above. The
group $C$ differs from $A$, since the departure of $C$ at $v$
cannot list $r$, which ranks $\ell$ first there.
The edge $h$ cannot be paired in the $c$ contact on $B$.
It is first for $c$ at its far end, and $\ell$ cannot list $c$
since it lies strictly between the two $C$ slots. Thus $c$
supplies a full-graph arrow into $B$. It persists under the
actual shallow step on $r$, which preserves comparisons.
Consequently $C$ must be in $W$, or this arrow would enter
from outside. In particular $p$ survives.

Both $p$ and $h$ are first for $r$ at their far ends since
neither is first at $v$ and $r$ has no mutual edge. Now $v$
cannot be matched in the shallow step. Otherwise $p$ would
lose $r$ and have to improve at $v$, where the only earlier
$r$ edge is $\ell$, which survives. Then $h$ retains $r$ too,
as it could improve at neither end if erased.
It still cannot pair at its far end, nor with $\ell$ at $v$
since $\ell$ has either lost $r$ or remains first.
This gives a residual arrow on $r$, a contradiction proving (II).

\section{Consequences of failure}\label{H:rigid}

Here we assume all the initial trials fail. We first deduce a
fact about any family of failed trials, at least one at each
ready vertex, with properties (I) and (II) for a fixed planning
graph. Readiness in the graph argument refers to the old state.
Every witness has a ready member, since otherwise (I) makes it
an old closed set of blocked vertices.

\paragraph{Location of the ready vertices.}
Call a source strongly connected component \emph{free} if it
has no input from outside sources. Each free component contains
a ready vertex. Every ready vertex belongs to a free component.
Indeed, otherwise take a nonfree component $X$ containing a ready
vertex with no such component further downstream. Use an entering
arrow and span $X$ by a directed tree from its head.
Choose a deepest ready vertex $A$ of that tree and a witness
for a trial there. A ready member $B$ of this witness lies in
$X$ by (II), since no free component can receive an arrow from
$A$. The tree path to $B$ can be prefixed by the entering arrow
and an upstream path from an outside source or a ready vertex of
a free component, by finiteness and strong connectivity within
components. This start is outside the witness, by (II) in the
upstream ready case. By (I) the path must enter the witness
from $A$. Thus $A$ is a proper ancestor of $B$, a contradiction.

\paragraph{The same successors for every trial.}
Fix a free component $X$. For each ready $i$ in $X$ independently
choose a trial and a witness $W_i$. Form a digraph $T$ on its
ready vertices, drawing $i\to j$ for every ready $j$ in $W_i$.
All such $j$ are in $X$ by (II) and the location just proved.
These arcs are old arrows with labels suppressed. The graph $T$
is loopless with positive outdegrees.

In the old graph, paths with blocked interiors link the ready
vertices of $X$ strongly, by splitting paths at their ready
vertices. Take a sink strong component of $T$. It has at least
two vertices and each member $j$ has a predecessor $i$ there.
Any old path with blocked interior from a ready $k$ outside
this sink to $j$ would start outside $W_i$ and have to enter
from $i$. But $i$ is absent from such a path. Thus the sink
contains all ready vertices of $X$, so $T$ is strongly connected.

For $i\to j$ in $T$, an old arrow $k\to j$ from a different
ready $k\ne i$ forces $k\in W_i$ by (I), hence $i\to k$ in $T$.
Thus two distinct $T$ predecessors of the same vertex point to
one another. If $T$ contains a bidirected pair, take a maximal
set of at least two vertices joined both ways on every pair.
A vertex outside it pointing to a member shares that target
with every other member. It therefore has arcs both ways with
each of them. It now shares one of those other targets with
the original member too, contradicting maximality.
By strong connectivity $T$ is then complete in both directions.
Otherwise every indegree is one, so $T$ is a directed cycle.
An extra old arrow $k\to j$ between ready vertices in this last
case would force the predecessor of $j$ to point also to $k$,
impossible.

Hence $T$ is exactly the old graph on the ready vertices of $X$
with labels and parallel copies suppressed. This description
is independent of the choices. In particular, we may change
the trial and witness at just one vertex while keeping all
other choices fixed. Each ready $i$
has a ready successor $j$, and \emph{every} witness of a trial
at $i$ contains $j$. By (I) every old arrow from $i$ to $j$
must bear a name used by \emph{every} trial at $i$.

\paragraph{Multiplicity.}
Apply this to the initial trials. There cannot be two names
giving single trials at one ready group. With at least three
intact names we would have two such names, a single trial and
a disjoint pair of clean names, or three clean names with all
three possible pairs available. In each case no name is used
in every trial. Thus each ready group has exactly two intact
names, at least one clean. In particular it is directed.

\paragraph{The two gap values.}
Take any ready vertex $B$ and a ready predecessor $A$.
Every initial trial at $A$ leaves $B$ in a witness.
The multiplicity of $B$ remains two, so its new gap is
\emph{one}. A larger gap would make it passive. We show
that all its edges were tight and its old gaps took exactly
the values $1,2$ or exactly the values $1,3$, with no two
higher values consecutive around $B$.

\emph{A mutual trial at $A$.}
The shifts preserve comparisons and a gap can change only
by the arrival decreasing alone. Thus old gaps are one or two.
Two adjacent higher sites would be the ends of the match.
Their shared $B$ edge would lose the name and improve twice,
impossible. Some site is untouched and both values occur since
all edges were tight and $B$ was ready.

\emph{A shallow trial on $d$ at $A$.}
The gaps are again one or two, with old tightness. Let $c$ be
the unused clean companion. Each shared edge of $A,B$ still
lists $c$ and must pair in the residual $c$ contact on $B$,
since otherwise a $c$ arrow enters the witness from $A$ or
from outside. It cannot pair at its $A$ tail, since first,
nor with the next $A$ departure, also first.
It must pair at its $A$ head with a later $c$ child edge.
The shared edge improves at that head in the shallow step,
so the child improves there too by the global shift.

Hence a lone arrival decrease on $B$ is on a tree edge of $d$.
Its far end is unmatched. From a matched root it leads to an
unselected child, and from a selected child it leads farther
into the tree. Thus every higher site has an unchanged preceding
site. Again both values occur by readiness.

\emph{Two clean names at $A$.}
If $B$ shares an edge with $A$ it is the only common edge and
the only eligible survivor $e=uv$, since every trial must
preserve $B$. Thus $g_u=1$ on $A$ by ineligibility of the
arrival at $u$. At least one end of $e$ has its other $B$ edge
outside both names, since otherwise $e$ would precede both its
neighbours after the step. If the other end has a child of
either name on $B$, that edge must list both names to pay for
its decrease in both alternating orders.
A fixed name would then lose just $e$ on its run in one order
and $e$ and that child in the other. No continuation can return
to $A$. One residual run would be odd, giving an arrow entering
a witness, impossible.

Thus the two neighbouring ranks at $u,v$ are unchanged and
below the respective old upper $A$ slots. At $u$ the other
rank is even below the lower slot since $g_u=1$. Thus $e$
arrives there on $B$ after the trial. At $v$ it departs on $B$,
so the other rank is above the new rank of $e$ but below its
old one. This reverses just one comparison on $B$, impossible
since $B$ is directed before and after.

Consequently $B$ avoids $A$ in edges. At each site on $B$ the
decreases are equal or the higher rank alone decreases, by
the shifts in Section~\ref{H:two} and the exclusion of improvements
between the two cycle slots. A lone decrease at $u$ or $v$
would again require a child listing both names to pay in both
orders, with the unchanged edge listing neither. A fixed name
would lose one entry on that tree run in one order and none
in the other, contradicting residual parity.
All lone decreases therefore lower an arrival by two at an
internal vertex. Its far endpoint is outside $A$ with unchanged
ranks. This gives old tightness and the two values one and
three, both attained, with independent higher sites as required.

\section{Using the single clean moves}\label{H:single}

Continue under the failure assumption of Section~\ref{H:rigid}.
Each ready vertex now has a rise from gap one to a higher gap.
Add the one-name clean trials of Section~\ref{H:two} at such rises,
using the same planning graph. We verify (I) and (II) for them.

Take such a trial at $A$ on $c$, exposing $x$ with $e=xy$.
A surviving target ending blocked has old tightness and exactly
one unit of rank sum decrease on every edge losing $c$. All other
incidences there are fixed. Indeed the only increase is on $e$
at $x$, with net decrease one on $e$, and the other swapped
edge also loses $c$. Every other change is a decrease.

On a target blocked both times the run calculation in
Section~\ref{H:global} therefore applies. In particular the gap
persists, so a passive target cannot enter a witness.
The calculation excludes $e$ by its increase at $x$, then
excludes the other swapped edge by its lone decrease there.
Every erased pair has a preferred matched edge at its centre.
At $y$ this holds because any improving incidence other than $e$
on the target is a child after both cycle slots.
A new pair qualification by the overtake at $y$ is impossible
by equal decreases, just as for the two-name step.
Thus all arrows to targets blocked both times persist.

Let $B$ be a formerly ready member of a witness. It ends with
gap one by multiplicity two. We claim $e$ is absent from $B$.
The old and new directions on $B$ agree, since some vertex off
$x,y$ keeps its comparison. In particular both swapped edges
cannot be on $B$. If $e$ arrives at $x$ on $B$ afterwards, its
companion there must occupy the slot just below it, which is
now on the other swapped edge. If $e$ departs $x$ on $B$, its
companion at $x$ is unchanged. At $y$ the other $B$ rank is
below the new rank of $e$ and cannot have decreased. A shifted
intermediate slot would have improved without losing $c$, since
no $c$ child precedes the old arrival. Thus the old gaps at
$x,y$ were two and three respectively. This contradicts the
two alternatives of Section~\ref{H:rigid}.

Consequently the swap at $x$ cannot make any new pair possible
on $B$. Indeed the only edge newly preferred over another by
this swap passes $e$, which is absent from $B$. The overtake
at $y$ was already covered in Section~\ref{H:plan}. Since $A$
breaks, this proves (I).

For (II) suppose there was no old arrow from $A$ into this $B$.
The old $c$ contact runs are even, since all parity arrows were
kept. The remaining runs are even too, since a residual arrow
would enter the witness from outside. In a run confined to a
tree, parity forces two equal decreases at its root or none.
Any other run has just one shared core edge. Indeed the only
adjacent surviving $A$ edges meet at $x$ and one of them is $e$.
This shared edge decreases by one at its $A$ head, including
when that head is $x$. Exactly one child edge at one end of
the shared edge is also erased from the contact, by parity.
Only the first edge of either arm can lose $c$ since the trees
do not return to $A$.

A child at the head gives equal decreases. For a child erased
at the tail, the shared edge departs there also on $B$ because
it precedes the child. The two ends then both have lone arrival
decreases. Indeed the other incidence at the head cannot
decrease without another erasure. This would give adjacent old
higher sites, impossible. Thus all changes preserve signed gaps,
contrary to the former readiness of $B$. This proves (II).

If all trials fail, the graph argument in Section~\ref{H:rigid}
applies again to the enlarged family. At each ready vertex we
now have single trials on two distinct names. They cannot both
use the label of a fixed arrow to a ready successor. This
contradiction proves that whenever there is a ready active
group we can make a reduction.

\section{When no active group is ready}\label{H:stop}

Suppose all active groups are blocked, allowing the possibility
that there are none. Any mutual, shallow or bipartite component
step of Section~\ref{H:global} is safe. Indeed a passive group
cannot enter a witness. For an intact name of its own this
was checked there, and a separate bipartite component is disjoint
from that core. For a name missing part of the core the calculation
on a proper contact applies. For other groups the same calculation
preserves the gap on surviving blocked targets. Thus all members
of a new witness would have been vertices and blocked before.
An old entering arrow is required by \eqref{H:inv} and persists by
Section~\ref{H:global}, a contradiction. This also accounts for
arrows previously from outside, since an origin becoming a vertex
from passive status cannot belong to the witness.

If none of these steps is available, every nonempty name is
clean with connected unicyclic support. At any active group
of gap at least two use the two-name step. It breaks that core
and preserves gaps and arrows on other targets blocked both
times by Section~\ref{H:two}, so it is safe by the same argument.
We are left with all active gaps one and no passive groups.

\paragraph{Reversals.}
To reverse a directed constant-gap cycle $C$, interchange its
two slots at every vertex.
If its gap is $g$, each edge of $C$ gains $g$ at one end and
loses $g$ at the other. Thus all rank sums stay fixed and
the preferred direction on $C$ reverses.

If a different directed constant-gap odd cycle $D$ shares an edge with $C$,
write $s_i$ along $D$ in its old preferred direction.
Set $s_i=0$ off $C$, $s_i=1$ for an edge traversed as on $C$
before the reversal and $s_i=-1$ for the opposite traversal.
The change of the signed gap on $D$ at vertex $i$ is
\[
                      -g(s_{i-1}+s_i).
\]
The sequence $s_i$ is nonconstant, since one cycle cannot
properly contain another. The changes are also nonconstant,
since otherwise $s_{i-1}=s_{i+1}$ and $D$ is odd.
Thus $D$ no longer has constant signed gaps, even on reversing
its traversal.
In particular a reversal of one blocked cycle makes any
distinct blocked cycle sharing an edge ready.

\paragraph{Passing to parity.}
For now reverse only an active $B$, of gap one.
The adjacent swaps cannot change the pair tests on targets
edge-disjoint from $B$. Into $B$ itself they preserve the
test too, since the lower of the two ranks at each site
is unchanged as a value. Targets sharing an edge with $B$
become ready, so they cannot enter a witness. Thus \eqref{H:inv}
is preserved.

If some arrow into $B$ is not a parity arrow, some pair of the
forced consecutive pairing of an even run has no earlier edge
of its label there. The lower $B$ edge is first for that name.
Reverse $B$. If this first edge was in a tree, it pointed
towards its own core and has ceased to be first. This forces
a mutual edge by Section~\ref{H:global}. Otherwise it was a core
departure of the name. The higher $B$ edge must have been
the arrival on that same core, since it was consecutive in
rank and all children followed both core slots. The reversal
changes this comparison but leaves another comparison on that
core unchanged, since the two cycles differ and all swaps are
adjacent. This destroys directedness, again forcing a mutual
edge. Either there is now a ready active group or the mutual
step is safe. In both cases we have a reduction.

\paragraph{Freedom to change ranks.}
In the remaining case the graph on \emph{all} active groups
using only parity arrows has no nonempty closed set, since
all active groups were blocked and all arrows were parity
arrows. This fact is independent of the ranks. It implies
\eqref{H:inv} for any ranks satisfying \eqref{H:ineq}, since
removing passive vertices retains their arrows from outside,
and extra arrows only help. Thus if any such ranks give a
ready active group or a reduction above, we may proceed.
In particular we can assume all active groups remain blocked
with gap one under every feasible choice of ranks.

We can also reduce if some remaining name has a ready core $C$
of multiplicity one. We may assume the name is clean.
If some edge of $C$ has slack, expose its head. Otherwise take a strict
rise $g_i<g_{i+1}$ and expose $i$. Match alternate edges covering
the other vertices of $C$, erasing the name only at covered sites.
At each covered site give the surviving cycle edge the lower
cycle slot. Take the direct child edges there in increasing rank order.
Give each the preceding child slot, the first taking the old
upper cycle slot. All other incidences are fixed, except that in
the strict rise case we interchange the slots at the exposed
vertex.

Without the interchange every surviving cycle edge improves
at its head except the arrival at the exposed vertex, which
stays fixed. With the interchange that arrival gains $g_i$
and the departure gains $g_{i+1}-g_i$ in sum. Thus
\eqref{H:ineq} holds. A member of any witness was tight on
every edge before and after. It cannot contain an edge
retaining its ranks by virtue of positive old slack while
losing the name. Its erasures therefore have unit decrease
in sum, and its other incidences are fixed.
By Section~\ref{H:global} the erasures split into consecutive
pairs, so any old odd run leaves an odd run. Unused labels
also preserve their parity arrows into surviving targets.
An entering parity arrow would persist, excluding a witness.

Each reduction strictly decreases the total list size.
The preparatory changes of ranks above are used only to obtain
a reduction. It remains to finish a nonempty instance in which
under every feasible assignment of ranks each nonempty name
is clean and has a connected unicyclic support with blocked core.
The parity graph on all active groups has no nonempty closed set.

\section{Delaying the second occurrence}\label{H:endgame}

By Section~\ref{H:stop}, distinct remaining cores are edge-disjoint.
They can be reversed independently, since even at a common vertex
they swap disjoint pairs of slots.
On an edge of one core, call a name with a different core
a \emph{visitor}. It uses this edge in an attached tree.
Say it arrives at the endpoint nearer its own core.
The edge is first for this name at its farther endpoint under
every combination of reversals by Section~\ref{H:global}.

Each active group receives a parity arrow, by considering its
singleton set. Its label must visit some edge of the target
cycle $B$ in isolation, meaning that neither of the neighbouring
edges on $B$ lists it. Indeed two successive visited edges
must both arrive at their common vertex. Otherwise one is
the first edge there towards the visitor's own core, and
reversing $B$ contradicts that forced choice. Thus there are
no three consecutive visits by that name and an odd run has
length one.

\paragraph{Choosing directions.}
Use the lists at this point for all subsequent counts. Once
we have fixed the directions below, we only restrict the
orders to surviving edges, without any further rank changes.
For a core $C$ with $m$ remaining names let $a_v$ be its lower
rank at $v$ and $g$ its common gap. On $e=uv$ let $n_u(e),n_v(e)$
count visitors by arrival endpoint. Tightness gives
\[
              n_u(e)+n_v(e)=|L(e)|-m=a_u+a_v+g-1-m .
\]
When $m=1$ we may choose an edge with an end $u$ at which
$n_u(e)>a_u-1$. For $m=2$ the same choice is possible unless
$g=1$ and on every edge both counts equal the respective
lower ranks minus one. Call that last case a balanced double.
When the strict excess is available, orient $C$ by reversal
if needed so that the chosen edge departs from $u$.
Designate this edge as the possible exception of the first
name to be used on $C$.

For a balanced double $B$ choose a visitor $d$ on an isolated
edge $e$ as above, with arrival $v$. Write $f$ for the other
edge of $B$ at $v$. Orient $B$ so that $e$ departs from $v$
and $f$ arrives. Their respective ranks there are $a_v$
and $a_v+1$. Designate $f$ as the possible exception of the
first name on $B$. Require $d$ to be processed before the
second name on $B$. Now fix all incidence orders.

\paragraph{Ordering the names.}
First process groups of size at least three, then all singles
and unbalanced doubles. For the remaining balanced doubles
draw an arc from each to the group supplying its required
visitor if that group is also a balanced double. Each vertex
has at most one outgoing arc. Hence the directed cycles are
vertex-disjoint. On each such cycle choose one arc and put
its required name first in the supplying group. There is no
conflict in these choices. Choose the remaining first names
arbitrarily and process all first names in this part before
the seconds. Ignoring the chosen arcs leaves an acyclic graph,
so take second names with suppliers before dependants.
This meets every requirement, even if a group loses its core
in the course of these assignments.

\paragraph{Choosing the matchings.}
At each turn consider only still uncoloured edges.
In a group of size at least three with intact cycle,
colour the cycle properly with three of the names.
For each name in the group in turn take a stable matching
in its remaining forest after excluding the endpoints of
its own prescribed cycle edges. An edge so excluded is
dominated by its preferred prescribed neighbour.
If the cycle was already broken take stable matchings on the
forests in succession.

For a first name of a single or double with intact cycle,
expose the head of its designated edge and match alternate
cycle edges elsewhere. Every other surviving cycle edge has a
preferred match at its head. Exclude the endpoints of the
prescribed matches and extend by a stable matching of the remaining
forest, including the exposed site. Every excluded tree edge
has a preferred prescribed neighbour since both cycle slots
precede all direct child edges. Only the designated edge
can lack a preferred matched neighbour among survivors.
If a cycle is broken use stability alone. In particular
the second name of a double always sees a forest.

\paragraph{Counting preferred neighbours.}
Suppose an edge stays uncoloured. If no exception was used
on it, Fleiner's count gives a distinct preferred neighbour
for each of its names, since the matchings are edge-disjoint.
There are at most $r(u,e)+r(v,e)-2\le |L(e)|-1$ such
neighbours, a contradiction. For an exception with strict
excess, each of the $n_u(e)$ visitors arriving at $u$ needs
a distinct preferred neighbour at $u$, since $e$ is first at
the other end and any exception of that visitor lies on
another core. Only $a_u-1$ slots are available.

Finally consider an exception $f$ at a balanced double.
If $f$ stays uncoloured the second name on $B$ must have
been assigned to $e$. Indeed $f$ is first at its tail for
that name, and only $e$ precedes it at $v$. Thus $e$ was
still present when $d$ was processed. It survived that
step and was not the exception of $d$. Its preferred
matched neighbour for $d$ had to be at $v$ below $a_v$.
Yet $f$ does not list $d$.
The $a_v-1$ visitors to $f$ arriving at $v$ need distinct
preferred neighbours there. Of the $a_v$ slots before $f$,
one was taken by $e$ and another by the edge assigned $d$.
This requires $a_v+1$ distinct edges in $a_v$ slots, which is
impossible and proves Theorem~\ref{H:main}.

\section{Ordered cactus supports and marked bipartite attachments}\label{F:sec:cactus_and_bip}

Beyond unicyclic nonbipartite colour supports, two additional support criteria preserve the incidence-rank framework of Section~\ref{H:ranks} under separate structural assumptions: an ordered family of cactus components, and a marked-edge variant permitting even cycles in bipartite attachments. Recall that a \emph{cactus} is a graph in which no edge belongs to more than one cycle; here the cactus condition applies to individual colour-support components (in contrast to the conflict-owner cactus subgraph in Theorem~\ref{D:cactus}).

\begin{theorem}\label{F:cactus_thm}
Suppose $G$ has a proper $k$-edge colouring and $|L(e)|\ge k$ for all edges $e$. If the nonbipartite connected components of colour supports are cacti and can be ordered $H_1,\ldots,H_m$ so that for $i<j$ no edge of $H_i$ belongs to an odd cycle of $H_j$, then $G$ has a proper colouring from the lists.
\end{theorem}

In particular, a single exceptional cactus component is allowed regardless of its number of cycles, while bipartite components remain arbitrary.

\subsection{Local cycle exchange and tree extension}\label{F:local}

Call a cycle \emph{directed} if it has a cyclic orientation in
which, at each vertex, the departing edge is preferred to the
arriving edge. This compares only those two edges.
Use cyclic indices and write $e_i$ for the edge from $i$ to $i+1$,
and $a_i,b_i$ for the ranks of the departing and arriving edges
at $i$. Write $g_i=b_i-a_i>0$ for the gap.
Call an odd cycle \emph{blocked} if it is directed, all its
edges are tight and all its gaps are equal.

No odd cycle is blocked in the initial ranks. Indeed, constant gap
$g$ on a directed cycle gives $a_{i-1}+a_i=k+1-g$ at every vertex.
The $a_i$ repeat with period two and hence are constant by oddness.
This would give the same unordered rank pair throughout.

\begin{lemma}\label{F:exchange}
On a directed odd cycle of length $2t+1$ choose vertex $0$ and
match $e_1,e_3,\ldots,e_{2t-1}$. At each covered vertex give
its surviving cycle edge the lower cycle slot.
\begin{enumerate}
\item Keeping both ranks at $0$ unchanged decreases every surviving
rank sum by at least one except that of $e_{-1}$, which stays fixed.
Every surviving cycle edge except $e_{-1}$ has a preferred
matched neighbour in the old orders.
\item If $g_0<g_1$, exchanging the two slots at $0$ instead
decreases every surviving rank sum by at least one.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case every survivor except $e_{-1}$ gains $g_i$
at its head $i$, where the departing edge is matched. Tail ranks
stay fixed. The exchange gives $e_{-1}$ a gain of $g_0$ and
leaves $e_0$ a net gain of $g_1-g_0$.
\end{proof}

Thus we may expose any vertex with a slack arriving edge or
a strict increase of gaps to the next vertex. At least one such
vertex exists on a directed odd cycle that is not blocked.

\begin{lemma}\label{F:trees}
Consider one exceptional unicyclic support with no edge first at
both ends in this support.
Its cycle is directed and every vertex off the cycle ranks the
edge towards the cycle first in the support.
If a child edge at a cycle vertex precedes the arriving edge,
the support has a stable matching. Otherwise the cycle matching
of Lemma~\ref{F:exchange} with any exposed vertex extends to
a matching dominating every off-cycle edge outside the matching
by a preferred matched neighbour.
\end{lemma}
\begin{proof}
Point from each vertex along its first edge. Iteration reaches a
cycle, since a return along the very same edge is excluded.
The only possible cycle is the given one, forcing the directions
also in its attached trees.

If a child edge precedes the arriving edge at a vertex, omit
that arriving edge temporarily and take a stable matching in
the resulting tree. The child ranks its edge to the vertex first.
Thus the vertex is matched at least as well as that edge and
dominates the omitted edge too.

Otherwise both cycle edges precede every child edge there at
each cycle vertex. Match the exposed vertex to its best child
if it has one. All remaining child edges at cycle vertices are
dominated, as are all other edges at that selected child.
Delete the cycle vertices and the selected child, if any, and
finish by a stable matching in the remaining forest.
\end{proof}

The last construction gives a local rank reduction when the
cycle is not blocked. At each vertex covered by the cycle matching move the
child incidences down one position starting with the higher
cycle slot. If the exposed vertex has children, match it to
its most preferred child. Shift the remaining child incidences
at the exposed vertex and all remaining incidences at that
child, in each case starting with the vacated slot.
If the exposed vertex has no children, leave it unmatched.
In the residual forest use the usual
shifts restricted to its own edges. This works
also for the exchange at the exposed vertex, which uses just
the two cycle slots.

\subsection{Ordered cactus components}\label{F:sec:cactus}

Here is a local lemma that also permits slack left by previous
steps. For a graph with ranks as before, assign each edge a
nonnegative integer slack, independently of any lists, and
call zero-slack edges tight. Use the same definition of blocked.

\begin{lemma}\label{F:cactus}
Let $H$ be a cactus with no blocked odd cycle.
There is a matching $M$ and an assignment at each vertex of
distinct old slots there to its surviving incidences in $H-M$,
such that no surviving rank sum increases and every surviving
tight edge has strictly smaller sum. Moreover every vertex
having a neighbour of degree one is covered by $M$.
\end{lemma}
\begin{proof}
Induct lexicographically on the number of cycles and then the
number of edges, working separately on components. Retain the
ranks and slack of edges kept for induction.
On a forest a stable matching and the shifts of Section~\ref{H:global} (restricted to the slots of $H$, as in Section~\ref{F:local}) work.
A vertex with a leaf neighbour must be covered since otherwise
the leaf edge would block stability.

\paragraph{Pruning.}
At a vertex with a leaf neighbour retain its best leaf edge
and temporarily remove all worse edges there, if any.
Induction covers this vertex, leaving at least one free retained
slot. Reinsert the removed edges there in rank order, using
that free slot and then the preceding removed slot for each
successive edge. Restore the original slots at the other ends.
All reinserted edges improve. A vertex other than the pruning
vertex could lose a leaf neighbour in this step only if the
pruning vertex itself had degree one, in which case nothing
was removed.

An edge first at both ends can be matched immediately.
Delete its endpoints for induction and shift the other incidences
there down one position. Keep the other ends at their old ranks
if they survive the vertex deletion. A parallel edge improves
at both ends. No surviving vertex has lost a leaf neighbour,
since any deleted leaf had only its matched neighbour.

Consequently we may assume that a vertex with a leaf neighbour
has just one and ranks its edge last. If such a vertex $v$ has
degree two, remove that leaf edge temporarily. If induction
matches the remaining edge at $v$, put the leaf edge into its
slot at $v$. Otherwise that remaining edge still has its old
rank at $v$, since it had just one slot. Add the leaf edge to
the matching. This covers $v$ either way. The original leaf
had no coverage requirement of its own.

\paragraph{A terminal cycle.}
Root the tree of blocks and vertices at a vertex, using each
cycle and each bridge as a block. This incidence graph is a
tree in a connected cactus, since a path around a block between
two of its vertices would put an edge on two cycles or bypass
a bridge. Take a cycle farthest from the root, and let $r$ be
its rootward vertex. The trees hanging at the other cycle
vertices consist only of pendant edges. Otherwise a deepest
nonleaf vertex of such a tree off the cycle would have two leaf
children or a leaf child and degree two. Both were excluded.
At each nonroot cycle vertex any pendant edge thus comes last.

Traverse the nonroot vertices in order between the two visits
to $r$. Each of these vertices points left or right along
its better cycle edge. A right arrow followed by a left arrow
would give mutual first choices. Therefore either both ends
point to $r$ or the arrows all agree. On a two-cycle consider
its two edges separately. Denote the slots at $r$ by $\alpha<\beta$.

\paragraph{A cycle that is not directed odd.}
Remove the cycle apart from $r$, including the nonroot pendants.
Add two temporary pendant edges at $r$ using $\alpha,\beta$ there,
rank one at the new leaves and zero slack. This removes one
cycle and changes no other cycle. Apply induction.

If neither temporary edge is chosen, both have strictly improved
slots at $r$, since they have just one slot each at the leaves.
Put those slots on the corresponding cycle edges and keep the
old ranks at their far ends. Finish the nonroot path and its
pendants by stable matching and shifts. Exclude the two boundary
incidences from the path orders here and in the forest steps
below. Any nonroot vertex with a pendant is covered.

If a temporary edge is chosen, the other returns a slot
strictly below $\beta$ at $r$. In both cases below the $\alpha$-edge
is matched and the $\beta$-edge gets the returned slot.
If the far end of the $\alpha$-edge
points along that edge, match it and give the returned slot to
the $\beta$-edge. At the matched far end shift all worse
incidences down one position. This can include the other edge
of a two-cycle. Leave other boundary incidences at their old
ranks and finish the remaining nonroot forest as above.

Otherwise the arrow description forces a directed cycle,
with the $\alpha$-edge departing from $r$. In the present case
it is even. Match alternate edges starting with the
$\alpha$-edge. Use the returned slot for the arriving edge at
$r$, and at every other vertex give the survivor its lower
cycle slot. Every survivor gains at its head. Each nonroot
pendant moves to the higher cycle slot at its cycle vertex.
These steps preserve the coverage at $r$ and cover all
required nonroot vertices.

\paragraph{A directed odd cycle.}
Call a vertex eligible if the arriving edge has slack or
the gap strictly increases at the next vertex.
There is an eligible vertex by hypothesis.
If $r$ is eligible, simply remove the cycle and the nonroot
pendants for induction, retaining $r$ and reserving its two
cycle slots. Expose $r$ in Lemma~\ref{F:exchange}, using the
exchange only if needed. Each nonroot pendant moves into
the higher cycle slot. Any original leaf at $r$ remained
in the induction graph and so its coverage requirement holds.

Otherwise choose an eligible $x\ne r$. Replace the cycle and
nonroot pendants by just one temporary pendant at $r$ with slot
$\beta$, rank one at its leaf and zero slack. Reserve $\alpha$.
If the pendant is chosen by induction, expose $x$ in
Lemma~\ref{F:exchange}. The cycle matching now covers $r$ and
its surviving edge uses $\alpha$. Match $x$ to its pendant
if present. At each other nonroot cycle vertex move any
pendant to the higher cycle slot.

If the temporary pendant is unchosen, its new slot is strictly
below $\beta$. Expose $r$ instead, without exchanging slots.
Keep $\alpha$ on the departing edge and give the returned
slot to the arriving one. The latter now improves at $r$ and
every other survivor at its head. Again each nonroot pendant
moves into the higher cycle slot. In both cases original
coverage requirements hold. This completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F:cactus_thm}]
Process the exceptional components in the given order using
Lemma~\ref{F:cactus}, with slack from \eqref{H:ineq}. At each step
the live graph for that name is a subgraph of a cactus.
Each surviving odd cycle has its original ranks, since none
of its edges lay in any earlier component and only slots
within a processed support were used. Thus no such cycle is
blocked. The lemma maintains \eqref{H:ineq} after erasing the
name. Finally process the bipartite supports by stable matching.
\end{proof}

The arguments can also be used in succession. For instance, an ordered cactus family as in Theorem~\ref{F:cactus_thm} may be followed by any family satisfying the hypotheses of Theorem~\ref{G:branch} (in particular, unicyclic nonbipartite components with distinct odd cycles), with unrestricted intersections between the two families. After the first family, \eqref{H:ineq} still holds and the surviving odd cycles of the second family remain distinct (retaining their marks and $2$-core condition).

\subsection{A marked-edge variant with bipartite attachments}\label{G:bip}

For this section we relax the assumption of unicyclicity.
For a graph $K$, its $2$-core is the subgraph left by repeatedly
deleting vertices of degree less than two. This is the largest
subgraph of minimum degree at least two, with the empty graph
permitted. It is different from our term core for an odd cycle.

\begin{theorem}\label{G:branch}
Let $G$ have fixed lists admitting ranks satisfying \eqref{H:ineq}.
Suppose each nonbipartite connected component of a colour support (called an \emph{exceptional component}) has exactly one \emph{odd}
cycle, possibly also even cycles, and these odd cycles have
distinct edge sets. Suppose one can mark one edge of each
of these cycles so that in every other exceptional component
containing a marked edge, that edge either lies on its odd
cycle or lies outside its $2$-core. Then the lists suffice.
\end{theorem}

If every exceptional component has just one cycle and these
cycles have distinct edge sets, any choice of marks works. With a proper $k$-edge colouring and lists of
size at least $k$, Section~\ref{H:ranks} supplies the required ranks.

\begin{proof}
An exceptional component $K$ consists of its odd cycle $C$
with bipartite graphs attached at single vertices.
Indeed a path off $C$ between distinct cycle vertices would
give another odd cycle with one of the two arcs, even for
a path of length one. The remaining edges contain no odd cycle.

We first show how to process $K$ when $C$ is ready. Combine
all attachments at a vertex $r$ as one bipartite graph $J$
with that vertex. Run the proposal algorithm in $J$ with $r$
on the proposing side, delaying each proposal by $r$ until
every other free proposer has exhausted its possibilities.
If $r$ finishes free, use the resulting matching in $J$.
All edges incident to $r$ in $J$ are dominated at their other
ends. Keep their slots at $r$ and shift only off $r$.

Otherwise let $p$ be its final matched edge. Immediately
before the proposal on $p$, the retained edges form a stable
matching on $J-r$. Indeed $r$ is then free, and every other
proposer with unmade offers is held along a better edge.
The edges preferred to $p$ at $r$ have all been rejected.
Each is dominated at its far end in this matching and also
in the final matching.

At $r$ replace the suffix of its $J$-edges starting with $p$
by temporary pendants, one per edge with its slot at $r$ and
rank one at its new leaf. Omit the rest of $J$ for now.
For $r$ finishing free use no pendants. Do this at every cycle
vertex. The resulting graph is a cycle with pendant edges.
Treat every temporary edge as tight and use the original
slacks on $C$.

We can choose a matching and use the local slots so that
all unchosen pendants strictly improve and the cycle meets
the rank bounds after the loss of one name. Indeed a mutual
first choice either breaks the cycle on deleting its endpoints
or is absent. In the former case take it and use shifts there
and stability on the residual forest. Otherwise use
Lemma~\ref{F:trees} and the stable shifts if a child precedes
the arrival. In the remaining case use the slack or gap
construction on $C$, matching the exposed vertex to its best
pendant if present. At the vertices covered by the cycle matching move the
pendants down one position starting with the higher cycle
slot. At the exposed vertex shift any remaining pendants
starting with the slot of the selected pendant.

For a vertex $r$ that finished matched to $p$ in the proposal
algorithm, restore its attachment as follows. If none of the
temporary pendants at $r$ was chosen, give
the returned slots to their corresponding suffix edges and
use the matching just before the proposal on $p$. Every
returned slot is strictly better than its original slot,
since there was no change possible at its temporary leaf.
If pendant $j$ was matched, use the final matching of $J$,
including $p$, in its place. Give the remaining returned
slots, in order of original index skipping $j$, to the suffix
edges after $p$ in order. The edge of index $i\ge2$ receives
the improved slot of index $i-1$ or $i$. In both cases
keep the slots of the $J$-edges preceding $p$ at $r$ unchanged. At the other
vertices of $J$ use the stable shifts in the full local orders,
including all edges to $r$. These improve the prefix edges
at their far ends. This completes the reduction, with no
use of slots of other supports outside $K$.

Take a counterexample of minimum total list size.
The hypotheses persist under deletions, since a surviving
odd cycle retains its mark, and the $2$-core can only shrink.
We may therefore exclude bipartite components, mutual first
choices and, by the preceding reduction, any ready odd cycle
under any permissible ranks. All remaining odd cycles are
blocked. By reversal they are pairwise edge-disjoint.
Thus in any other name listing a marked edge, that edge lies
outside the $2$-core. In a connected graph with a nonempty
$2$-core every such edge belongs to a tree attached at a
single vertex to that subgraph, as one sees by reversing the
leaf deletions. At the farther endpoint the marked edge is
first in this name. Following a first choice away from the
$2$-core would force a mutual first choice in the tree.

Now use the strict excess argument of Section~\ref{H:endgame}
on the marked edge of each odd cycle with $m=1$. The forced
first choices persist under simultaneous reversals.
Fix the resulting orders. For each name omit its marked
edge from consideration and take a stable matching of its
remaining uncoloured edges. This graph is bipartite.
Every surviving edge except possibly the mark has a preferred
matched neighbour for that name. The ordinary and strict
excess counts of Section~\ref{H:endgame} complete the proof.
\end{proof}

\section{Affine transport on overlapping colour supports}\label{AQ:sec1}
\begin{itemize}
\item We give a dimension condition on the nonbipartite
parts of the colour supports, extending the bipartite
support theorem of Fleiner \cite{Fleiner}.
\item We give a second test that allows several colours
on a common cycle. It uses a signed count with prescribed
edge sums, for which we give two explicit evaluations.
\item With at most two colours per edge outside a forest
once we normalize along it and set aside colours with forest supports,
a graph rank condition characterizes the existence of affine
coordinates with independent slopes.
\end{itemize}

Let $G$ be a finite loopless multigraph, $k\ge1$ an integer,
and $L(e)$ a finite set of colours for each edge. A proper
edge colouring assigns different colours to distinct incident
edges, including parallel edges. A colouring from the lists
assigns to $e$ a member of $L(e)$. The list edge colouring
conjecture asks whether the existence of an ordinary proper
$k$-edge colouring suffices for all lists of size at least $k$.

The support of a colour consists of the edges listing it
and their endpoints. We may rename a colour separately on each
connected component of its support, since these components
have disjoint vertex sets. Fix a direction on every edge.
By the cycle space of a subgraph we mean its space of rational
circulations, extended by zero to the other edges. Equivalently
it is spanned by the signed vectors of traversals of simple
cycles, counting a parallel pair as a cycle. This follows by
subtracting fundamental cycles of a spanning forest until
only a circulation on the forest remains, necessarily zero.

\begin{theorem}\label{AQ:main}
Suppose $G$ admits a proper ordinary $k$-edge colouring and
$|L(e)|\ge k$ for every edge. Index the nonbipartite components
of the individual colour supports by $i$ and write $V_i$
for their cycle spaces. If for every set $J$ of at least two
indices
\begin{equation}\label{AQ:defcond}
 \sum_{i\in J}\dim V_i-\dim\Bigl(\sum_{i\in J} V_i\Bigr)
 \le |J|-2,
\end{equation}
then $G$ has a proper edge colouring from the lists.
\end{theorem}

For two components the condition says that their common edges
form a forest. It allows one dependence among three components.
There is no bound on the size of a list intersection at a
vertex. Condition~\eqref{AQ:defcond} fails whenever two colours
share an odd cycle. Section~\ref{AQ:sec:aqslopes} gives a
quotient test for this case.

\begin{corollary}\label{AQ:easy}
It suffices that the nonbipartite components admit an order
such that any two have a forest in common and the edges
of each component occurring in the union of the preceding
components have cycle space of dimension at most one.
\end{corollary}
\begin{proof}
In any subfamily take the induced order. The first two spaces
sum directly. Each subsequent space meets the sum so far in
circulations supported on the overlap, increasing the
left side of~\eqref{AQ:defcond} by at most one.
\end{proof}

In particular, any family satisfying~\eqref{AQ:defcond} can
be enlarged by any number of unicyclic nonbipartite components
whose cycles are distinct and contained in none of the old
components. In a subfamily with at least two old members each
new one adds at most one to the deficiency. With one old
member and at least one new one, the first new line adds a
dimension to the span. With only new lines any two span a
plane. These observations prove the assertion.

The proof combines the pairing and stable matching method
of Fleiner \cite[Theorem 2 in the EGRES version]{Fleiner}
with a weighted determinant expansion. In the latter, a colour
is represented by a point at each vertex of its support.
All the points on one edge are transported by the same
affine map. The key is to make the slopes vary while keeping
the transported points distinct. We give the details, including
the linear algebra used to choose these maps.

\section{Affine transport}\label{AQ:sec:transport}

Give the incidences at each vertex distinct positive integer
ranks. Write $s(e)$ for the sum of the two ranks of $e$.
We assume $s(e)\le |L(e)|+1$, where $L(e)$ is the fixed
list of $e$. For a proper ordinary $k$-edge colouring
and lists of size at least $k$ such ranks always exist.
Pair the ordinary classes, leaving one class if $k$ is odd.
In pair $i$ direct the paths and even cycles consistently,
giving rank $i$ to departures and $k+1-i$ to arrivals.
Use the middle rank on the remaining matching, if present.
Then every sum is $k+1$.

At each vertex we may partition the incidences into groups
and retain the rank set of each group. Split the vertex into
these groups, here called sites. Sites of the same original vertex thus
retain disjoint rank sets. A site may have any finite
set of distinct positive ranks, one per incidence. Each
original edge still has two ends, now sites. At every edge
mark a subset $X(e)$ of $t(e)$ listed colours. Occurrences of
the same marked colour at any one original vertex must lie in
a single site there. Thus proper use of the marked colours on
the split graph also respects their conflicts before splitting.

Fix orientations of the edges for bookkeeping and write
$e=uv$ from its tail $u$ to its head $v$. Choose nonzero
scalars $q_e$ in a field of characteristic zero. Consider
all permutations $\pi$ of the ranks at the sites with every
edge sum preserved. Write $i_e$ for the resulting tail rank.
With signs relative to the initial orders define
\begin{equation}\label{AQ:Z}
 Z(q)=\sum_{\pi}\left(\prod_v \operatorname{sgn}(\pi_v)\right)
                         \prod_e q_e^{i_e-1}.
\end{equation}
The initial assignment contributes a monomial that no other
assignment has, since the sums determine the opposite ranks.
In particular, independent indeterminates give $Z(q)\ne0$.

\begin{theorem}\label{AQ:transport}
Suppose $Z(q)\ne0$. At each site let $z(v,c)$ be distinct
nonzero points for its different marked colours. Suppose
there are scalars $b_e$ such that on every edge $e=uv$,
\begin{equation}\label{AQ:affine}
 \begin{aligned}
 z(u,c)&=q_e z(v,c)+b_e &&(c\in X(e)),\\
 b_e&=0 &&\text{if }t(e)<s(e)-1.
 \end{aligned}
\end{equation}
Then one can properly colour some edges by marked colours
and assign the remaining incidences distinct ranks from
their respective original sites, with new sums satisfying
\[
                  s'(e)\le s(e)-t(e).
\]
Moreover the remaining sites with those ranks and sums
have a nonzero signed sum \eqref{AQ:Z} for the same edge weights.
In particular the lists suffice if $t(e)\ge s(e)-1$ everywhere.
\end{theorem}

\begin{proof}
For an edge with $t=t(e)>0$, write $s=s(e)$ and form
\[
 B_e(i,j)=\sum_{c\in X(e)}w_e(c)z(u,c)^{i-1}z(v,c)^{j-1}.
\]
If $t\ge s-1$, choose $s-1$ of the distinct head points.
Use interpolation weights extracting the leading coefficient
in degree $s-2$ from values on these points, setting the
remaining weights to zero. The polynomial for entry $i,j$ is
$(q_e x+b_e)^{i-1}x^{j-1}$. Thus $B_e$ vanishes below
$i+j=s$ and takes value $q_e^{i-1}$ at equality.
Use $H_e=B_e$ in this case.

If $0<t<s-1$, the translation is zero. Choose weights with
\[
 \sum_{c\in X(e)}w_e(c)z(v,c)^l=
 \begin{cases}
 1& l=s-2,\\
 0& s-t-1\le l<s-2 .
 \end{cases}
\]
This is a Vandermonde system of $t$ consecutive powers
at distinct nonzero points. Define $H_e$ from $B_e$ by
erasing all entries with $i+j\le s-t$. Indeed
$B_e(i,j)=q_e^{i-1}\sum_c w_e(c)z(v,c)^{i+j-2}$,
so $H_e$ has the same vanishing and equality properties
as in the previous case. For $t=0$ use just $H_e(i,j)$
equal to $q_e^{i-1}$ at $i+j=s$ and zero elsewhere.

Sum the products of the $H_e$ entries with the permutation
signs over \emph{all} permutations within sites. A nonzero
product requires every edge sum to be at least the original
one. The total is unchanged, so all sums are equalities.
The answer is therefore $Z(q)$.

Expand each marked-edge matrix as its individual colour
terms in $B_e$ and, where necessary, a blank term equal to
the negative of the erased part. At an unmarked edge
$H_e$ itself is the blank term. Keep together the whole
signed sum for each fixed choice of terms. If two edges
at a site choose the same colour $c$, swapping the ranks
on those two incidences reverses the sign and preserves
the product, since both use the same powers of $z(v,c)$.
Thus any nonzero summand gives a proper partial colouring.

In such a summand now fix the ranks on coloured incidences
and the sums on blank edges, choosing a nonzero part.
Coloured entries are fixed. Each blank entry is its tail
weight $q_e^{i-1}$ times a scalar depending only on the
edge and its new sum. Only sums at most $s(e)-t(e)$ can
occur there. Remove the coloured incidences and their ranks.
The signs change by a common factor, because the deleted
positions and their values are fixed. Hence this part is a
nonzero constant times the signed sum on the remaining ranks
and sums. This proves both conclusions.
\end{proof}

\subsection{Prescribing the products on cycles}

For each marked colour take the subgraph of edges marking
it, on the split graph. Call its connected components the
supports of that colour. Use a signed vector in integer
edge coordinates for each traversal of a cycle, with entry
$1$ along the edge orientation and $-1$ against it.
Parallel pairs count as cycles. Let $\Lambda$ be the subgroup
generated by all cycle vectors of individual supports.

\begin{corollary}\label{AQ:integer}
Group the permutations in \eqref{AQ:Z} by the coset of the
vector $(i_e)_e$ modulo $\Lambda$. If the sum of signs in
some coset is nonzero, Theorem~\ref{AQ:transport} applies with
zero translations throughout.
\end{corollary}
\begin{proof}
Use a unit complex character of the quotient of the integer
edge group by $\Lambda$, taking $q_e$ to be its value on
the class of the unit vector for $e$. Some such character
has $Z(q)\ne0$. Indeed decompose the quotient into cyclic
factors. Independently and uniformly choose the image of
each generator among the roots of unity of its order, or
on the unit circle for an infinite factor. Distinct classes
give orthogonal functions of these choices by summing a
geometric progression or integrating an exponential.
The average of $|Z(q)|^2$ is therefore the sum of the squares
of the coset sums. Subtracting one in the exponents just
translates the cosets.

Propagate the points by $z(u,c)=q_e z(v,c)$ from one root
per support. The products around its cycles are one,
so the choices are consistent. Use different positive
moduli for different colours to ensure local distinctness.
\end{proof}

\subsection{Leaving pairs of colours}\label{AQ:sec:lastpairs}

Suppose we reserve a set of colours $Y$ and mark every
occurrence of every other colour. Assume each edge has at
most two reserved entries. Whenever all edges of an odd
cycle have the same reserved pair, require the two cycle
incidences at each vertex to lie in the same site there.
Adjoin the vectors of just these additional cycles to
$\Lambda$. If the coset test of Corollary~\ref{AQ:integer}
holds for the enlarged subgroup, the lists suffice.

Indeed use the partial colouring and retained nonzero sum
of Theorem~\ref{AQ:transport} with zero translations. Blank
edges have sum at most one plus their number of reserved
entries. Thus every blank edge has a colour left and both
ranks at most two. The original blank graph has maximum
degree two. A path of $m$ edges has total rank at least
$3(m-1)+2$, so at most one edge has just one colour left.
Start there, or at an end if there is no such edge, and
colour outwards. On a cycle all edges have two entries,
all sums are three, and each vertex uses ranks one and two.
An even cycle of identical pairs alternates. If two
neighbouring pairs differ, start with a colour absent
from the last pair and proceed around the cycle.

An odd cycle with a constant pair would force cancellation.
In every assignment in the retained sum interchange ranks
one and two at all its vertices. The interchange respects
the sites and the edge sums. Its weight ratio is the product
around this cycle or its inverse, since the ranks one and
two give a consistent orientation. This ratio is one by the
additional cycle condition. The sign reverses, contradicting
nonvanishing. Thus all blank edges can be coloured from $Y$,
disjoint from all previously used colours.

\section{Choosing the affine maps}\label{AQ:sec:aqslopes}

A cycle common to two marked colours imposes a restriction on
the slopes. Transporting the difference of their two points
around the cycle shows that the product of the slopes is one,
using reciprocals against the orientation. We give a criterion
that leaves the other slopes free up to specified cycle products.

Use the split graph, so that each site is a vertex.
If some edge has $t(e)<s(e)-1$, introduce one auxiliary colour
on precisely these edges. It is used only in the equations
for the affine maps and does not enter $t(e)$. Index the
connected components of the individual marked supports,
including the auxiliary support, by $i$, and denote them by
$H_i$. Write $V_i\subseteq\mathbb Q^E$ for the circulation
space of $H_i$, extending its vectors by zero. For a rational
subspace $L$ of the circulation space of the graph (distinct
from the notation $L(e)$ for a list), put
\[
 U_i=(V_i+L)/L,\qquad B_i=V_i\cap L.
\]
For a family of subspaces $U_i$ write
\[
 \delta(J)=\sum_{i\in J}\dim U_i-
                    \dim\Bigl(\sum_{i\in J} U_i\Bigr).
\]
This is the dimension of the kernel of addition on their
external direct sum over $J$.

\begin{theorem}\label{AQ:thm:aqslopes}
Suppose the following conditions hold.
\begin{enumerate}
\item For every set $J$ of at least two indices with $U_i\ne0$
for all $i\in J$, we have $\delta(J)\le |J|-2$.
\item The kernel of addition on $\bigoplus_i B_i$ is spanned
by tuples $(x_i)_i$ with the following property. Every
circulation supported on $\bigcup_i\operatorname{supp} x_i$
belongs to $L$.
\item Among assignments preserving the given edge sums, group
the vectors of tail ranks by their cosets modulo $L$. In some
coset the sum of the assignment signs is nonzero.
\end{enumerate}
Then there are nonzero slopes $q_e$, translations $b_e$ and
distinct nonzero local points for the marked colours satisfying
\[
 z(u,c)=q_e z(v,c)+b_e\qquad(e=uv\text{ directed from }u
 \text{ to }v,\ c\text{ marked on }e)
\]
with $b_e=0$ whenever $t(e)<s(e)-1$, and $Z(q)\ne0$.
\end{theorem}

For $L=0$ the second condition holds automatically.
The third holds as soon as a rank assignment exists,
since the tail ranks determine the head ranks. For example,
the first condition holds for any number of distinct cycle
lines, since any two span a plane. One may also include
one space of arbitrary dimension containing none of those
lines. Indeed adding any nonempty family of the lines to
that space increases its dimension by at least one.

\subsection{Separating the components}

We use a special case of the generic hyperplane formula of
Lov\'asz, also known as Dilworth truncation. See
Raz and Wigderson \cite[Theorem 5.2 and Section 7]{RW}. We give a direct proof including
the separation needed here.

\begin{lemma}\label{AQ:lem:aqhyper}
Let $U_i$ be a finite family of nonzero subspaces of a finite-dimensional
rational vector space. Take a linear functional $a$ whose
coordinates in a rational basis of the dual are independent
indeterminates and work over their rational function field.
If $\delta(J)\le |J|-1$ for all nonempty $J$, the spaces
$W_i=U_i\cap\ker a$ sum directly.
If also $\delta(J)\le |J|-2$ for $|J|\ge2$, there is a
linear functional $d$ with
\[
 d|_{U_i}=\lambda_i a|_{U_i}
\]
for pairwise distinct nonzero scalars $\lambda_i$.
\end{lemma}

\begin{proof}
Otherwise, for the first assertion choose a minimal dependent
subfamily of the $W_i$ and a relation $\sum_i x_i=0$ on it
with $0\ne x_i\in W_i$. Restrict attention to these indices.
Any functional $d$ killing their $W_i$ restricts to a multiple
$\lambda_i a$ on each $U_i$. Differentiate the relation in
one coordinate $a_j$ and then apply $d$. The derivatives
remain in the $U_i$ because these have rational bases.
Differentiating $a(x_i)=0$ gives
\[
 a\left(\frac{\partial x_i}{\partial a_j}\right)=-x_i(j),
\]
where $x_i(j)$ is the corresponding primal coordinate. Thus
$\sum_i\lambda_i x_i=0$. Subtracting a multiple of the first
relation eliminates one term, so minimality forces the
$\lambda_i$ equal. It follows that on the sum of the $U_i$
the annihilator of the sum of the $W_i$ is exactly the line
spanned by the restriction of $a$. Consequently
\[
 \dim\Bigl(\sum_i W_i\Bigr)
 =\dim\Bigl(\sum_i U_i\Bigr)-1
 \ \ge\ \sum_i(\dim U_i-1)=\sum_i\dim W_i,
\]
a contradiction.

For the second assertion merge any two $U_i,U_j$ into
$U_i+U_j$. Their intersection is zero by the two-index bound.
Merging preserves the weaker bound, since a family using the
merged space loses one index and has unchanged deficiency.
Thus the intersections with $\ker a$ in the merged family sum
directly. The merged intersection has one more dimension
than $W_i+W_j$. Some functional killing all the original
$W_i$ is therefore nonzero on this extra dimension, which
forces $\lambda_i\ne\lambda_j$. Also $a$ itself gives all
multipliers one. Avoid the finitely many proper subspaces
defined by a zero multiplier or an equality of two of them.
\end{proof}

\subsection{Lifting the equations}

\begin{proof}[Proof of Theorem~\ref{AQ:thm:aqslopes}]
Choose a rational basis $a_1,\ldots,a_m$ of the annihilator
of $L$ in the dual of $\mathbb Q^E$, clearing denominators
so each has integer entries. With independent indeterminates
$t_1,\ldots,t_m,T$ put
\[
 a=\sum_{j=1}^m t_j a_j,\qquad
 q_e=\prod_{j=1}^m(1+Tt_j)^{a_j(e)},\qquad
 A_e(T)=\frac{q_e-1}{T}.
\]
The functions $A_e$ are regular at zero with $A_e(0)=a(e)$.
The slope products around cycles in $L$ are one. Two integral
exponent vectors give equal monomials in the $q_e$ exactly
when their difference belongs to $L$. Distinct resulting
Laurent monomials in the $1+Tt_j$ are linearly independent
over $\mathbb Q$, by algebraic independence of these elements.
Thus the third condition gives $Z(q)\ne0$, since subtracting
one from each tail exponent is a common shift.

Apply Lemma~\ref{AQ:lem:aqhyper} in $\mathbb Q^E/L$ and pull
the resulting functional $d$ back to the edge space. We have
$d|_{V_i}=\lambda_i a|_{V_i}$. For zero images $U_i$ choose
further distinct nonzero $\lambda_i$ freely.
Choose a root in each $H_i$. For the colour $c_i$ there seek
points $z(v,c_i)=h_i+T y(v,i)$, with $y$ zero at the root.
Write $b_e=T d_e$. We must solve
\begin{equation}\label{AQ:eq:aqlift}
 y(u,i)-q_e y(v,i)=A_e(T)h_i+d_e
        \qquad(e=uv\in E(H_i)).
\end{equation}
At zero take $h_i=-\lambda_i$ and $d_e=d(e)$. The right
side then sums to zero with signs around every cycle of $H_i$,
so propagation from its root gives the $y(v,i)$.
The $d_e$ are free unknowns in~\eqref{AQ:eq:aqlift}. We require
them to annihilate $L$ only at zero.

At zero the coefficients of a row relation on each support
form a circulation $x_i$, by the $y$ columns and conservation
at the omitted root. The $h_i$ columns give $a(x_i)=0$,
and the $d_e$ columns give $\sum_i x_i=0$. Modulo $L$ these
vectors lie in the spaces $W_i$ of Lemma~\ref{AQ:lem:aqhyper}.
Directness puts every $x_i$ in $B_i$. Conversely every
addition relation on the $B_i$ is a row relation at zero.

For a spanning relation in the second condition take $R$ to
be the union of its edge supports. On $R$ choose $p_v$ with
$p_v=q_e p_u$ on $e=uv$ and $p_v(0)=1$. This is possible
by propagation from one root per component since every cycle
of $R$ lies in $L$. In the relation replace each $x_i(e)$
on $e=uv$ in $R$ by $p_u x_i(e)$, keeping zeros off $R$.
The $y$ columns cancel by conservation after factoring out
the common $p_v$ at a site $v$. The $d_e$ columns cancel by
the addition relation. For the $h_i$ column use
\[
 \sum_{e=uv\in R} p_u x_i(e) A_e(T)
 =\frac1T\sum_{e=uv\in R} x_i(e)(p_v-p_u)=0.
\]
Thus a basis of row relations at zero chosen from the
spanning family lifts to row relations independent by
specialization. Rank cannot increase, and a maximal nonzero
minor at zero shows that it cannot decrease.

Use the rows and columns of that minor to solve the system,
keeping the other unknowns at their initial values.
The remaining rows hold by rank equality. This gives
rational functions regular at zero with the prescribed
values there. The distinct nonzero initial values of the
$h_i$ ensure that the points at each vertex are distinct
and nonzero.

Finally let $s_v$ be the auxiliary point at each vertex
where present and zero elsewhere. Subtract $s_v$ from all
genuine points there, replacing $b_e$ by $b_e-s_u+q_e s_v$
on $e=uv$. This gives zero translation on every edge
carrying the auxiliary colour and preserves the required
distinctions and nonvanishing. All choices lie in a rational
function field over $\mathbb Q$, so they can also be
specialized to complex numbers avoiding finitely many zeros
and poles.
\end{proof}

\subsection{Proof of the dimension criterion}\label{AQ:sec:dim}

\begin{proof}[Proof of Theorem~\ref{AQ:main}]
Begin with the ranks from the ordinary colouring in
Section~\ref{AQ:sec:transport}. In fact we may start with any
distinct positive incidence ranks at each vertex satisfying
$s(e)\le |L(e)|+1$. Use one site per vertex.
Separate the components of each colour as above.
Process all bipartite supports first, one colour at a time.
On its remaining support take a stable matching, preferring
smaller ranks. To see existence, have one shore propose along
edges in preference order, a free proposer using the next
untried edge. Each receiver keeps its best proposal so far.
On termination each unchosen edge was either rejected in
favour of a better offer or left untried by a proposer holding
a better match. These strict preferences also work for
parallel edges.

Colour the matching, delete its edges and erase this colour
from all remaining lists. At each matched vertex consider
the old ranks on the current support in increasing order.
Move each incidence after the chosen one to its predecessor's
old rank in this order. Ranks stay distinct and every edge
losing a colour improves at least once by stability.
Thus $s(e)\le |L(e)|+1$ persists for the new sums and lists.

Condition~\eqref{AQ:defcond} persists as well. Take any
subfamily of the surviving components. Each descends from
an originally nonbipartite component, even if it is now
bipartite. Those from one parent
have disjoint edge sets and their spaces sum directly into
the parent space. If there are several parents, the kernel
of addition injects into the corresponding kernel for the
parents. The bound for the parents is at least as strong as
the one required for the children. With just one parent the
kernel is zero.

Mark every remaining entry on each edge. No auxiliary
colour is needed. Theorem~\ref{AQ:thm:aqslopes} with zero
subspace gives the affine maps and a nonzero signed sum,
since~\eqref{AQ:defcond} is precisely the first condition for
the nonzero spaces. Apply Theorem~\ref{AQ:transport}.
\end{proof}

\paragraph{An example with large cycle spaces.}
Take any number $n\ge3$ of sufficiently long paths between two poles, internally
disjoint. On the $j$th path put two colours $c_j,c_{j+1}$,
with indices modulo $n$. To give each colour as many additional
cycles as desired, use disjoint segments of three successive
edges strictly inside its own path, separated by at least
one edge. At the middle edge of each such segment add a
second route of length two between its ends, with a fresh
internal vertex. Put only $c_j$ on this new route for path
$j$. Complete every list to size $n$ with private colours.
The underlying graph has an ordinary $n$-edge colouring.
Give the edges at each pole distinct colours and extend along
the paths so that every specified three-edge segment has
three different colours. For example, leave at least two
unprescribed edges between successive specified segments
and between them and the pole edges. Each gap can then be
filled from three colours, avoiding the adjacent colours.
On each additional route use the colours of the two outside
edges of its segment in reverse order.

The support of $c_j$ consists of paths $j-1,j$ and the
additional routes in path $j$. Each added triangle has
private edge coordinates, so a relation among the spaces
involves only the original two-path cycles. These are
successive differences of path vectors directed between
the poles. Their only relation up to scaling is their sum.
Thus~\eqref{AQ:defcond} holds. The private list entries make
the colouring problem easy here. The example illustrates
the absence of any size bound on the overlapping spaces.

\subsection{Shared cycles}

The second condition of Theorem~\ref{AQ:thm:aqslopes} holds
when $L$ is the circulation space of any subgraph. More
generally take the sum of the circulation spaces of any
edge-disjoint subgraphs. Restriction to their edge sets
splits each $B_i$ and the kernel of addition accordingly.
Relations on each summand separately have the required
support property. In particular one may use the span of
edge-disjoint cycles even when their union has further cycles.

\begin{lemma}\label{AQ:lem:aqcactus}
Use the complementary ranks obtained by pairing the classes
of an ordinary proper $k$-edge colouring, with one group per
vertex. Let $L$ be spanned by edge-disjoint cycles whose union
is a cactus with at most one odd cycle per component.
Then all assignments in the coset of the initial tail ranks
have the same sign.
\end{lemma}

\begin{proof}
Here any two distinct simple cycles of a cactus share at most
one vertex. Write $K=k+1$. Fix an assignment in the coset.
Ranks off the selected cycles are unchanged. Along each
selected cycle in traversal order all departing ranks change
by the same $g$ and all arriving ranks by $-g$, by edge
disjointness and the definition of $L$. Write $r_j$ for
the initial departing ranks in cyclic order. Where all other
slots are fixed, a change with $g\ne0$ must transpose the
two local ranks, giving
\[
 r_j+r_{j-1}=K-g.
\]

In each component remove leaf cycles toward the unique odd
cycle, or toward any chosen cycle if all are even.
Indeed the incidence graph of the cycles and their shared
vertices is a tree. A shortest circuit in it would yield a
new simple cycle using arcs of several cycles and meeting
one of them at two vertices. On an even leaf the displayed
recurrence, if needed, holds except possibly at the one
attachment. Alternation around an even cycle forces it
there too. Thus the pair of ranks is preserved at every
site and the sign on the leaf is positive. At the attachment
we may now set aside those two occupied slots, since the
permutation factors over them and the remaining slots.

A final even cycle works in the same way. On a final odd
cycle a nonzero change would force the $r_j$ all equal.
The middle rank would violate local distinctness, and
otherwise all edges would belong to a single pair of
ordinary matching classes, which cannot contain an odd
cycle. Hence every component contributes positive relative
sign.
\end{proof}

\begin{corollary}\label{AQ:cactusapp}
Suppose $G$ has a proper ordinary $k$-edge colouring and all
lists have size at least $k$. Choose a cactus as in
Lemma~\ref{AQ:lem:aqcactus} and project the cycle spaces of
\emph{all} support components modulo the span of its cycles.
If the nonzero images satisfy~\eqref{AQ:defcond}, the lists
suffice. In particular they may be distinct lines, together
with one larger space containing none of them.
\end{corollary}
\begin{proof}
Mark all entries and apply Theorems~\ref{AQ:thm:aqslopes}
and~\ref{AQ:transport}. The cactus supplies the last condition
of Theorem~\ref{AQ:thm:aqslopes}. The claim about lines follows
from the dimension count after Corollary~\ref{AQ:easy}.
\end{proof}

\subsection{Two choices per edge}

Here is a different way to evaluate the third condition of
Theorem~\ref{AQ:thm:aqslopes}. Use the cycle space of a subgraph
$R$ for $L$, allowing arbitrary sites and edge sums.
The assignments in the original coset are precisely those
fixing all incidences off $R$. Indeed the differences of
two tail vectors form a circulation, since each head
difference is the negative of the corresponding tail
difference and the sum at each site is fixed.

At each site retain only the ranks used on $R$ by the original
assignment. For each edge of $R$ take all ordered pairs from
the two retained sets having the required sum.
Suppose every edge has at most two choices. For example this
holds if every edge has at least one end of degree at most
two in $R$, as in a graph with every edge subdivided at
least once.

For every edge with two choices draw an arrow at each end
from its original rank to its other rank, using a separate
graph on the ranks at each site. Give the edge a single bit
for switching at both ends. Identify bits on the same local
directed cycle and take the equivalence classes generated by
these identifications. Freeze a class at zero if any arrow
of a member is outside the local cycles. For a remaining
class $D$ let $p(D)$ be the sum of $|C|-1$ over all local
cycles $C$ of that class.

\begin{proposition}\label{AQ:switch}
The sum of signs relative to the original assignment in this
coset is
\[
              \prod_{D\ \mathrm{not\ frozen}} (1+(-1)^{p(D)}).
\]
\end{proposition}
\begin{proof}
Each local graph has outdegree at most one. The chosen arrows
must permute their own set of tails, hence must form a union
of directed cycles. Conversely local cycles are disjoint
at each site and any union permutes the required ranks.
Thus the unfrozen classes can switch independently, with
each switched local cycle contributing its permutation sign.
\end{proof}

Cancellation is possible. Take $R=K_{2,3}$, with ranks
$1,2,3$ on the two vertices of degree three, sums four
and any reference assignment with distinct ranks at each
site. For instance colour the edges from one pole by
$1,2,3$ and those from the other by a cyclic shift, then
use the paired ranks. Along each path of length two the
two ranks at the poles are distinct since the ranks at
the intervening vertex are distinct. The only possible
change on this path exchanges its pole ranks, transposing
the two internal ranks. At one pole these three exchanges
give a derangement of three ranks, hence a three-cycle.
At the other pole they give its inverse. Thus one class
has $p=2+2+3=7$. This example concerns the coset test alone.

\subsection{What translations add}

Take $K_{3,3}$ with rows and columns indexed from one to
three, writing $ij$ for an edge directed from row $i$ to
column $j$. Subdivide $11$ and $12$ once each, continuing
the directions. Put a separate colour on each of five cycles,
using both segments of every subdivided edge it traverses.
Use the three squares on equal pairs of row and column
indices, the off-diagonal six-cycle, and the square on rows
$1,2$ and columns $2,3$, all described before subdivision.
Complete each list to size three with private colours.
Use one site per vertex, with ranks $1,2,3$ on the original
vertices, $1,3$ at the two new ones and sums four.
Mark all entries.

The five cycle lines are distinct, so the affine criterion
with $L=0$ works. Yet for these ranks and marks
Corollary~\ref{AQ:integer} cannot work. First the five cycles
generate the full integral circulation lattice. Suppress
the subdivisions, whose two coordinates must agree.
An integral matrix with zero row and column sums is determined
freely by its upper left two by two entries. Squares on
indices $13,23$ give the two diagonal units there. The last
square gives one off-diagonal unit modulo them and the
square on indices $12$ gives the other modulo these three.
Thus there is only one coset of assignments.

To evaluate its sign sum, rank two must occupy a perfect
matching of the original graph avoiding $11,12$, so it
uses $13$. There are two choices. In either case the remaining
edges form an eight-cycle after subdivision, admitting two
orientations for ranks one and three. This also gives an
ordinary three-edge colouring. Reversing the cycle makes
eight transpositions. To compare the matchings, suppress
the two subdivisions. Tail ranks transmit unchanged, and
the two removed sites contribute constant relative sign in
product, since the two ranks on $11,12$ at row one are
always one and three in some order. On suppression swap
columns one and two. This exchanges the matchings and
transposes two incidences in each of the three row orders,
with column orders by row unchanged. Hence the two matching
contributions cancel. With zero translations the slope
product would have to equal one on each marked cycle and
all assignment weights would therefore be equal.

\section{An exact slope test after fixing a forest}\label{AQ:local}

Consider the affine equations with all translations free,
independent indeterminates $q_e$ as slopes and one point
per local colour at each site. In a partial step include
the auxiliary colour on edges requiring zero translation,
using the final shift in the proof of
Theorem~\ref{AQ:thm:aqslopes}. A solution with distinct nonzero
points gives the conclusion of Theorem~\ref{AQ:transport}
because independent slopes distinguish all assignments.
These points suffice for a partial colouring with a retained
nonzero sum. The colouring is complete if $t(e)\ge s(e)-1$
on every edge. Conversely, to pass from the equations with
the required zero translations to the auxiliary formulation,
place each auxiliary point at zero and translate all points
by a common constant avoiding zeros, adjusting the translations.

For example take a triangle directed cyclically with ranks
one on departures and two on arrivals. List $\{a,b\}$ on
every edge, marking $a$ on two edges and $b$ on the third.
Both marked supports are trees. With independent slopes
and zero translations propagate each marked point along its
tree, avoiding zeros and coincidences by the choice of root
values. The partial conclusion applies although two colours
cannot properly colour the triangle. This example uses the
general rank assumptions of Theorem~\ref{AQ:transport}. The
triangle has no ordinary two-edge colouring.

First one may omit any components of colour supports that
are trees. Once all maps are specified, propagate each omitted
colour from a root in its tree. At every site the propagated
point is an affine function of the root point with nonzero
slope, so one may avoid all local collisions and zeros.
Translations left free on empty edges may be chosen before
propagation. Write $S_e$ for the colours still under
consideration on edge $e$.

Choose a forest $D$ of edges, allowing arbitrary $|S_e|$
on $D$. Normalize its maps to the identity by local changes
of coordinates $z'_v=l_v z_v+t_v$. The new slope on $uv$ is
$q'_e=l_u q_e/l_v$ and its translation is
$l_u b_e+t_u-q'_e t_v$. Starting at one root per tree, first
choose the nonzero scales using only the forest slopes to
make $q'_e=1$ on $D$, then the shifts to make $b'_e=0$ there.
A common shift on each tree avoids zeros. The slopes off
$D$ are still independent over the field of the forest
slopes. Conversely for these normalized slopes invert the
scale changes alone, as the original translations are free.
Thus we identify the two variables for each $c\in S_e$
along every $e\in D$, keeping all other identifications
generated by these. Distinct colours remain distinct variables.

Suppose $|S_e|\le2$ off $D$, and let $E_2$ consist of
the edges there with two colours. For $J\subseteq E_2$
form a graph on the resulting variables. For each $e\in J$
join the variables for its two colours at the tail, and
also join those at the head. Write $\rho(J)$ for the number
of vertices minus the number of components, counting isolates.

\begin{theorem}\label{AQ:localtest}
The independent slopes admit distinct nonzero local points
if and only if
\[
               \rho(J)\ge |J|+1
               \qquad(\varnothing\ne J\subseteq E_2).
\]
\end{theorem}
\begin{proof}
After normalization drop the primes on the independent
slopes. For each $e\in E_2$ write $x_e,y_e$ for the two
coordinate difference rows, in the same colour order at
tail and head. Subtracting equations for the two colours
gives the single row $x_e-q_e y_e$. This suffices since
the translation is free. Edges with at most one colour give
no such constraint. The rank of the endpoint rows for $J$
is $\rho(J)$, since their common kernel consists of the
vectors constant on each graph component.

For necessity let $R$ be the matrix of the subtracted rows
for $J$ and $z$ a solution with local distinctions.
We can work in the rational function field itself. Indeed
row reduction gives a basis there, and each required
inequality excludes just a proper subspace if it can be
satisfied over any extension. Differentiating $Rz=0$
in $q_f$ for each $f\in J$ gives
\[
 R\,\frac{\partial z}{\partial q_f}
      =\mathbf e_f\, y_f(z).
\]
As $y_f(z)\ne0$ the row rank is $|J|$. The endpoint span
is strictly larger since it does not annihilate $z$.

Conversely let $h$ be any difference of two distinct local
colours at one site after identification. Modulo this
nonzero row, the endpoint options for every $J$ have rank
at least $|J|$. By the linear case of Rado's theorem
\cite{Rado} we may select one option for each edge so that
the selected rows remain independent modulo $h$.
Indeed if a proper nonempty subfamily attains equality,
select for it by induction, then pass to the quotient by
its whole span. The remaining inequalities follow by adjoining
that subfamily. Otherwise select any one nonzero option and
pass to the quotient by its line. Strictness for proper
nonempty subfamilies absorbs the lost dimension, with the
empty family immediate.

Choose a nonzero maximal row minor of these selections
together with $h$. In the corresponding determinant with
rows $x_e-q_e y_e$ and $h$, the monomial using precisely
the slopes for selected head rows has this minor as
coefficient up to sign. Hence $h$ does not vanish on the
solution space. Avoid all these proper subspaces simultaneously,
then shift all points by a common constant to avoid zeros.
When no difference is required there are no two-colour
constraints and the conclusion is immediate.
\end{proof}

\section{Reserving colour supports alongside bipartite or unicyclic supports}\label{AU:sec1}

\begin{itemize}
\item For lists of size three we allow any number of
odd cycles carrying one identical triple along each cycle,
in addition to at most one with varying lists among the
covered cycles. See Corollary~\ref{AU:cor:constant}.
\item Under the covered-core conditions below (Theorems~\ref{AU:thm:reserve}, \ref{AU:thm:turn}, and~\ref{AU:thm:extendedturn}), we retain rank bounds for an arbitrary family of
reserved colours after processing the other colours, allowing odd
cycles of the latter to coincide or overlap.
\item In particular we allow one unrestricted colour along
with bipartite and unicyclic supports if the unrestricted
colour does not cover a whole unicyclic odd cycle.
\item For $k\ge4$ we can also allow one such covered cycle
if it shares no edge with any different unreserved odd
cycle. We give a separate test with no lower bound on $k$.
\end{itemize}

Sections~\ref{AU:sec1}--\ref{AU:sec:choices} establish the general reserved-colour
reduction and protected-comparison criteria, and Section~\ref{AU:sec:stronger} strengthens
the order and overlap conditions to prove the three-colour result stated above.
The initial pairing and preferences come from Fleiner~\cite{Fleiner} via Sections~\ref{H:sec1}--\ref{H:endgame}.

Let $G$ be a finite loopless multigraph with a proper ordinary
$k$-edge colouring for some $k\ge1$. Give each edge $e$
a finite list $L(e)$ of at least $k$ colours. A proper
colouring from the lists chooses one listed colour on each
edge with different colours on distinct incident edges.
Parallel edges are distinct. A cycle is simple and may
consist of a parallel pair.

The support of a colour consists of the edges listing it
and their endpoints. Give different connected components
of each support separate names, except that a single
reserved colour may keep its name on all components.
Components of a colour have disjoint vertex sets,
so their names may be reunited at the end. Set aside a family
$U$ of names, called reserved. We assume that each unreserved
name has bipartite or unicyclic support. Call the unique
odd cycle of a nonbipartite unreserved support its
\emph{core}. Use the same core for equal edge sets. A core
is \emph{covered} if every edge on it lists at least one
reserved name, which may vary along the cycle.

\begin{theorem}\label{AU:thm:reserve}
If there is no covered core, one can properly colour some
edges by unreserved names and erase all unreserved names,
giving distinct positive integer ranks to the remaining
incidences at each vertex so that on each blank edge
$e=uv$,
\[
 r(u,e)+r(v,e)\le 1+|L(e)\cap U|.
\]
\end{theorem}

\begin{corollary}\label{AU:cor:covered}
The conclusion of Theorem~\ref{AU:thm:reserve} also holds when
there is just one covered core $C$ and either of the following
conditions holds.
\begin{enumerate}
\item $k\ge4$ and no edge of $C$ belongs to a different core.
\item There are consecutive edges $e,f$ of $C$ lying on
no different core. Each has just one reserved name and they
have at most $k-2$ unreserved names in common.
\end{enumerate}
In particular the second test applies with one reserved
name and two different lists of size $k$ at such a turn.
\end{corollary}

\begin{corollary}\label{AU:cor:finish}
Under either result the lists suffice with one reserved
name. More generally, orient the edges arbitrarily and
write $V_i$ for the rational circulation spaces of the
nonbipartite reserved support components in common edge coordinates.
It suffices that for every set $J$ of at least two such indices
\[
 \sum_{i\in J}\dim V_i-\dim\Bigl(\sum_{i\in J}V_i\Bigr)
 \le |J|-2.
\]
\end{corollary}

\begin{proof}
For one reserved name the bound forces both ranks on each
blank edge to be one. These edges form a matching and all
list that name. For the general statement use the proof of
Theorem~\ref{AQ:main} and Section~\ref{AQ:sec:dim}, which starts with any
distinct positive ranks obeying the indicated bounds.
The dimension condition descends under edge deletion.
Indeed the left side is the dimension of the kernel of
addition on the external direct sum. The remaining components
of one parent have disjoint edge sets, so their spaces sum
directly into the parent space. Thus the new kernel injects
into the kernel for the parents. For a single parent it is
zero, and for several the bound for the parents is at
least as strong. The remaining lists consist only of
reserved names, so completion introduces no conflict.
\end{proof}

\paragraph{Rank choices.}
We start with the paired ranks of Section~\ref{H:ranks}.
Pair the ordinary matching classes, leaving one if $k$ is
odd. In pair $i$ direct each path or even cycle consistently
and give each edge rank $i$ at its tail and $k+1-i$ at
its head. Give the leftover class the middle rank at both
ends. Smaller ranks are preferred. A cycle is directed in
these preferences if in some traversal every departure is
preferred to the corresponding arrival. At a vertex of a
core call the comparison of its two incident edges
\emph{protected} if neither edge belongs to a different core.

\begin{theorem}\label{AU:thm:turn}
Theorem~\ref{AU:thm:reserve} still holds if the initial paired
ranks can be chosen with the following properties on
the covered cores. Each such core has one of the two
certificates below.
\begin{enumerate}
\item[(a)] Two protected comparisons disagree in a fixed
traversal. That is, one site prefers its departure and
the other prefers its arrival.
\item[(b)] At a protected comparison of $e,f$ at $v$
each edge lists just one reserved name and
\begin{equation}\label{AU:eq:turn}
 \min\{r(v,e),r(v,f)\}>
 |(L(e)\cap L(f))\setminus U|.
\end{equation}
\end{enumerate}
At all but at most one of the comparisons chosen in (b),
no name of another unreserved core may occur on both edges.
\end{theorem}

\begin{proof}[Proof of Corollary~\ref{AU:cor:covered} assuming
Theorem~\ref{AU:thm:turn}]
In the first case some three consecutive edges of $C$ use
three different ordinary classes. Otherwise the classes
repeat at distance two, impossible on an odd cycle. Put
the first class with a fourth class in pair 1, and the
second and third classes together in pair 2. At the first
comparison the edge of pair 1 has rank one or $k$, so we
can choose that comparison by directing its component.
Independently choose the opposite comparison at the next
site by directing the component of pair 2. This gives (a).

In the second case for $k\ge4$ put the classes of $e,f$
in separate pairs 1 and 2, directing both edges into $v$.
For $k=3$ leave one of the classes unpaired and direct the
other edge into $v$. The lower rank is $k-1$ in both cases,
giving (b). For $k\le2$ there is no odd cycle.
\end{proof}

\section{The reductions with reserved colours}\label{AU:sec:red}

We use the proof of Sections~\ref{H:ranks}--\ref{H:stop}. The relevant
point is what that proof achieves before its final matching
count. We describe the reduction and justify the changes
needed for reserved names and protected comparisons.

Keep the current full lists, including the reserved entries,
in the inequalities
\begin{equation}\label{AU:eq:rank}
 r(u,e)+r(v,e)\le 1+|L(e)| \qquad(e=uv).
\end{equation}
Here and until completion $L(e)$ denotes the current list.
An edge is tight at equality and the difference between
right and left sides is its slack. A step uses some unreserved
names on disjoint sets of edges, each a matching, then deletes
those edges and erases each used name at its matched vertices.
Additional erasures of these names are allowed as in Sections~\ref{H:sec1}--\ref{H:endgame}.
Reserved names are never used or erased.

An intact name retains its whole core in its current support.
The multiplicity of a core counts its intact names. Cores of
multiplicity at least two are active. A core is blocked if
directed and tight throughout with constant positive gap,
the arrival rank minus the departure rank. Otherwise it is
ready. No odd core is blocked initially. A constant gap and
the constant edge sums would force the departure ranks to
alternate between two values, hence to be constant by oddness.
The core would then lie in a single pair of matching classes
or in the leftover matching.

A clean name has a connected unicyclic support with a directed
core. Each departure is first for that name at its tail and
both core edges precede all child edges there. Every tree edge
is first for that name at its endpoint farther from the core.
Reversing a blocked core means interchanging its two ranks
at every site. This preserves edge sums by the constant gap.

\begin{lemma}\label{AU:lem:stop}
We can reach a state satisfying~\eqref{AU:eq:rank} in which the
following assertions hold.
\begin{enumerate}
\item Every nonempty unreserved name is clean with blocked
core, also after any sequence of blocked-core reversals.
Distinct remaining cores are edge-disjoint.
\item Each remaining active core has gap one. For each such
core there is a name of a different remaining core which
occurs on an odd run of its edges, maximal among consecutive
occurrences on that cycle.
\item No core with certificate (a) remains. At any surviving
core with certificate (b), inequality~\eqref{AU:eq:turn}
still holds with the current ranks and lists.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first two assertions temporarily replace each occurrence
of a reserved name by a separate private placeholder, without
taking any step on the placeholders. This keeps all lengths
in~\eqref{AU:eq:rank} unchanged. The graph of Section~\ref{H:ranks}
takes arrows only from labels of originally repeated cores.
The placeholders have no such labels. In particular the
invariant that every nonempty closed set contains a ready
core is initially satisfied. The trials and witness arguments
of Sections~\ref{H:global}--\ref{H:single} when a ready active core exists
use only names of active cores. None needs a placeholder
step or alters a placeholder.

When no active core is ready, use Section~\ref{H:stop},
looking for mutual edges, shallow steps and bipartite component
steps on the unreserved names only. Their persistence proofs
are unchanged. In the absence of such a step the first-choice
argument gives cleanliness for every nonempty unreserved name.
The step on two names of a blocked active core of gap at
least two is still available. Otherwise every active gap
is one. The reversal used to treat a nonparity arrow forces
a mutual edge for the label of that arrow, again unreserved.

In the remaining case the graph on all active cores using
parity arrows alone has no nonempty closed set. This is
independent of ranks. As in Section~\ref{H:stop} it ensures
the required invariant for every feasible rank choice.
Here we need try only ranks reached by reversals of blocked
unreserved cores. If these give a reduction we take it.
For a ready single we use the single-name reduction at the
end of that section, with the following modification.
At a covered vertex put the surviving cycle edge in the
lower cycle slot and decrease by one \emph{every} rank
above the old upper cycle slot. Leave intermediate ranks
unchanged. This uses the vacated upper slot and improves
every direct child by one because the name is clean.
Use the original rule at the exposed vertex.

To check this change, each erased edge still improves in sum
by at least one, except possibly an old slack arrival at
the exposed vertex. That edge cannot lie on a previously
blocked target. The only possible increase is on an erased
edge in the swap case. Consequently on a target blocked both
before and after, each erasure gives exactly one unit of
improvement, and on the other edges both ranks are fixed.
The calculation on erased runs in Section~\ref{H:global} therefore
applies as before, preserving an incoming parity arrow.
This is all that is needed for the witness argument in the
single-name reduction.

Each reduction decreases the total number of unreserved
entries. At termination the first two assertions now follow
as in Sections~\ref{H:stop}--\ref{H:endgame}. In detail, two distinct blocked
cores sharing an edge cannot both stay blocked after reversing
one of them. On the second the changes in signed gaps are
a nonzero constant times the sums of consecutive entries of
the signed overlap sequence, with entries zero off the first
cycle and $\pm1$ on it according to traversal. Constant
changes would force this sequence to have period two, hence
to be constant on an odd cycle, which is impossible. Finally
each singleton set of active cores has an incoming parity
arrow. Its label is a surviving unreserved name of another
core since all remaining names under consideration are
intact. Restore the reserved names.

Consider a core $C$ surviving from the initial lists to this
state, and a protected comparison on it. In all steps preserving
$C$ the relative order of its two tested incidences is unchanged,
except that a reversal of $C$ reverses both comparisons in (a).
Indeed mutual, shallow and bipartite steps compress ranks
globally at matched sites, preserving comparisons. A clean
cycle move on $C$ itself breaks it. In a clean move on another
core neither tested edge is a moving cycle edge. The possible
overtake and the swap in Sections~\ref{H:two} and~\ref{H:single} change
only comparisons involving such an edge. The modified move
above preserves the order off its moving cycle as well.
No reversal of another core touches a tested edge.
This rules out survival in case (a).

For (b) let $h$ be the lower of the two tested ranks and
$N$ the number of common unreserved names there. Both edges
finish tight. Neither can lose slack in a reduction preserving
$C$. In a global shift every erased entry is paid for, and in
a clean move on a different core the only possible erasures
on either edge are on direct children after the cycle slots.
These improve by at least the number of names lost. Reversals
preserve sums. Thus the two edges are tight throughout,
and every improvement is paid for exactly by erasures.

Each decrease of $h$ by $j$ erases at least $j$ common
unreserved names from the two lists. For a global shift
lowering $h$, both tested ranks decrease and both lists
lose the moving name. In a clean move, a noncycle edge
meeting the moving core at the tested site cannot lose a
moving name at the opposite end alone. Indeed if it lists
a moving name it is a tree edge of that name and cannot
join two vertices of its core. At a matched site of a
two-name move a noncycle rank between the cycle slots
cannot decrease on either tested edge, since it could lose
neither name by cleanliness. This also excludes a decrease
there from the special shift at the head of the exceptional
edge of that move. Above the upper slot both ranks decrease
by the same amount whenever the lower one does. The amount
is two at an internal site of the alternating path and one
at an endpoint, costing both names or the name used there,
respectively. The same argument applies to the special
shift of a one-name move, and the modified single move
shifts all ranks above the old upper slot together.
An exposed swap involves no tested incidence. A reversal
of $C$ leaves $h$ fixed. It follows that $h-N$ never
decreases, proving the third assertion.
\end{proof}

\section{A final payment for each missed comparison}\label{AU:sec:final}

\begin{proof}[Proof of Theorems~\ref{AU:thm:reserve}
and~\ref{AU:thm:turn}]
Use Lemma~\ref{AU:lem:stop}. If no unreserved entries remain
there is nothing more to do. Otherwise work with the ranks
and lists now reached. For a remaining core write $m$ for
its multiplicity, $a_v$ for its lower rank at $v$, and $g$
for its common gap. We call a group of one or two remaining
names a single or a double, respectively.

A \emph{visitor} on an edge of a core is an unreserved name of
a different core. The edge lies in a tree of the visitor.
Say it arrives at the end nearer its own core. At the other
end the edge is first for that name. Distinct cores may be
reversed independently, since even at a shared vertex they
exchange disjoint pairs of slots. Thus two consecutive visits
by the same name must both arrive at the common site. Otherwise
one of the two edges would have to be first there for that
name in both orders. In particular there are no three
consecutive visits by one name.

On a core edge $e=uv$ write $n_u(e),n_v(e)$ for the numbers
of visitors arriving at the respective ends and put
$b(e)=|L(e)\cap U|$. Tightness gives
\begin{equation}\label{AU:eq:visit}
 n_u(e)+n_v(e)=a_u+a_v+g-1-m-b(e).
\end{equation}

\paragraph{Singles.}
If some edge $e=uv$ has $n_u(e)>a_u-1$, orient it to
depart from $u$ and designate it as the possible exception
of that name. Call this a strict excess. For a single with
any edge $e$ satisfying $b(e)<g$, one end has a strict
excess by~\eqref{AU:eq:visit}. In particular this works on
every uncovered core.

A single with no strict excess must therefore have certificate
(b). Use its protected comparison of $e,f$ at $v$.
Each edge has one reserved name. Equation~\eqref{AU:eq:visit}
forces $g=1$ and exactly $a_v-1$ visitors arriving at $v$
on each of these two edges. At most $N-1$ can be common to
both, since the single's own name is common. Here $N$ is
as in the proof of Lemma~\ref{AU:lem:stop}, with $a_v>N$.
Consequently, interchanging $e,f$ if necessary, there is
a visitor $d$ arriving at $v$ on $f$ and absent from $e$.
Indeed a visitor on both must arrive at $v$ on both.
Orient $e$ to arrive at $v$, so $f$ departs there, and
designate $e$ as the possible exception. Require $d$ to be
processed before all visitors common to $e,f$. By the last
hypothesis of Theorem~\ref{AU:thm:turn} at most one single
has a nonvacuous requirement of this kind.

\paragraph{Doubles.}
Use the odd run given by Lemma~\ref{AU:lem:stop}. It consists
of just one edge $e$, since there are no three consecutive
visits. Let $d$ be this visitor, $v$ its arrival end on $e$,
and $f$ the other cycle edge there. In particular $f$ does
not list $d$. Orient $e$ to depart from $v$. Designate $f$
as the possible exception of the first name of the double.
Require $d$ before the second name of this double. We use
this rule for every double, irrespective of $b(e)$ and
$b(f)$.

\paragraph{Order of the names.}
As in Section~\ref{H:endgame}, among doubles draw an arrow to
the group supplying the required visitor if that group too
is a double. The outdegree is at most one and there are no
loops. On each directed cycle choose one arrow and use its
required visitor first in the supplying group. If one
single has the extra priority requirement above and its
visitor belongs to a double, prescribe that visitor first in
its double as well. This is consistent since each directed
cycle has at least two vertices, so we can choose its arrow
to avoid that one supplier.

Process all singles, groups of size at least three and
first names of doubles before the second names. Within this
first part give the one priority visitor, if needed, the
very first turn. If it belongs to a larger group, handle
that group first with its forest extension first among the
members, as described below. No prescribed edge of this
group's core is on the single's core. After omitting the
chosen arrows the remaining graph on doubles is acyclic.
Process second names with suppliers before dependants.
All the requirements are met.

\paragraph{The matchings.}
Fix the orders of the incidences at their current ranks
after the chosen reversals. Use only uncoloured edges.
For an intact group of at least three names, colour its
cycle by three of them and set aside those edges. Extend
each prescribed matching, in turn, by stable matching on the
remaining forest after excluding the vertices covered by
that name. For the first name of a single or double with
intact cycle, expose the head of its designated edge and
match alternate cycle edges covering every other vertex.
Again extend by stable matching, including the exposed site
in the remaining forest. In all other cases use stable
matching on the remaining forest. In particular the second
name of a double sees a forest. Here stability means each
unchosen edge meets a strictly preferred matched edge at
some end. Such a matching exists by proposals in preference
order from one shore, with receivers keeping their best
offer so far.

For each unreserved name on a surviving edge, some strictly
preferred neighbour now bears that name, with the possible
exception of a designated edge for a first name on an intact
cycle. Indeed an excluded tree edge has a preferred
prescribed neighbour by cleanliness. On the cycle the
surviving edges other than the designated edge have a
preferred match at the head. These statements concern
the fixed orders throughout this last stage.

\paragraph{Counting distinct payments.}
For a blank edge, all the preferred matches just counted
are distinct, as they have different colours. There can
be at most one exception on it because distinct cores are
edge-disjoint. We check that we can always count enough
distinct preferred neighbours to pay for every unreserved
name.

An exceptional edge of a single with strict excess cannot
remain blank. Each of the $n_u(e)$ visitors arriving at $u$
needs a preferred match there, since $e$ is first at the
other end for it and is outside its own core. There are
only $a_u-1$ lower slots at $u$.

Next suppose the single of case (b) actually incurs its
exception on a blank $e$. Its cycle was intact on its turn
and it matched alternate edges leaving $v$ exposed. In
particular its own name did not colour $f$, whose other
endpoint was covered by this matching. If $f$ was coloured
before $d$ was processed, that colour is absent from $e$
by the priority requirement and the exclusion of the
single's own name. Hence $f$ is an extra preferred neighbour
at $v$. Otherwise $d$ either colours $f$ or has a preferred
matched neighbour of $f$ at $v$, since $f$ is first at the
other end for $d$. This again supplies a neighbour preferred
to $e$ at $v$ with a name absent from $e$.

Finally suppose a double incurs an exception on a blank
$f$. Its second name must have coloured $e$. Indeed $f$
is first for it at the tail, and at $v$ only $e$ is
preferred to $f$ among edges of that name by cleanliness.
Thus $e$ survived until $d$ was processed. It lies outside
the core of $d$ and was first at the opposite end for $d$,
so a preferred neighbour below $e$ at $v$ was assigned $d$.
This pays once more for $f$ since $d$ is absent from $f$.

Delete the slots of all coloured incidences at each site,
reducing each remaining rank by the number of deleted
smaller ranks. The ranks stay positive and distinct. The
sum on every blank edge decreases by at least the number
of its unreserved names, by the distinct preferred
neighbours just proved. Erasing the unreserved names gives
the asserted inequality.
\end{proof}

The conclusion is a rank bound for the remaining lists.
An unrestricted family of reserved supports still needs a
completion argument. Section~\ref{AU:sec:stronger} gives additional tests for covered
cores without protected comparisons.

\section{Finding protected comparisons}\label{AU:sec:choices}

\begin{corollary}
For $k\ge4$ and a single covered core it suffices in
Corollary~\ref{AU:cor:covered}(1) that two protected comparisons
on it use different unordered pairs of ordinary classes.
\end{corollary}
\begin{proof}
Put the two classes in the second comparison together in
pair 2. At least one class of the first is outside pair 2.
Put it with any other remaining class in pair 1. If the
first comparison uses both classes of pair 1, it is decided
by their direction. If it uses just one, that incidence
has one of the two extreme ranks, so again its direction
decides the comparison. The direction of pair 2 at the
second comparison can be chosen independently. Thus (a)
of Theorem~\ref{AU:thm:turn} applies.
\end{proof}

\paragraph{Simultaneous choices.}
Fix any pairing and numbering of the ordinary classes.
Use one binary variable for the orientation of each path
or cycle component of each pair. Each comparison on a core
is determined by one variable, that of the component of
the least numbered pair meeting the comparison. Indeed this
pair either supplies both incidences, or supplies one which
is above or below every later pair and the possible middle
class. Reversing its component reverses the comparison.

Read each covered core in a fixed traversal. If some variable
already gives two opposite protected comparisons on that
core, set it aside as automatically satisfying (a).
For each remaining core $C$ write $X_C$ for the set of
variables occurring at its protected comparisons. Form a
graph on all variables, with a clique on each $X_C$.

\begin{corollary}
Suppose that for every nonempty family $\mathcal J$ of
remaining covered cores, the graph formed by just their
cliques has at least $|\mathcal J|$ more vertices than
connected components, counting isolated vertices. Then the
conclusion of Theorem~\ref{AU:thm:reserve} holds.
\end{corollary}
\begin{proof}
Represent a pair of variables by the difference of their
unit vectors. The dimension of the span of the edges of
a graph is the number of vertices minus the number of
components, by taking a spanning forest. The independent
selection argument of Section~\ref{AQ:local} now chooses one
edge from each clique with all choices independent. Thus
these edges form a forest. On each chosen edge require the
two comparisons on its core to disagree. This is one
prescribed parity of the two orientation variables, and
all such parities can be met by propagation from the roots
of the forest.
\end{proof}

A different sufficient condition is
\[
 \sum_C 2^{1-|X_C|}<1,
\]
where the sum runs only over those remaining cores. Indeed
under independent uniform orientations, the probability
that all protected comparisons agree in a traversal is at
most the corresponding summand.

\paragraph{An incidence matching.}
Here is a further option at a protected comparison $e,f$ at
$v$, with exactly one reserved name on each edge. Suppose
no unreserved name of a different odd core occurs on both.
For each original unreserved name $c$ of this core let
$\nu_v(c)$ be the size of a maximum matching from the
edges at $v$ other than $e,f$ to the common unreserved
names of $e,f$ other than $c$, using list membership
as adjacency. We may replace
\eqref{AU:eq:turn} at this comparison by
\[
             \nu_v(c)<\min\{r(v,e),r(v,f)\}-1
\]
for each such $c$, using initial ranks and lists.

Indeed suppose this core survives as a single of name $c$.
The proof of Lemma~\ref{AU:lem:stop} shows that each decrease
of the smaller rank by $j$ uses $j$ common unreserved names
on $j$ distinct matched edges at $v$ off the tested pair.
None can be $c$ since it retains the core. Each used edge
is deleted and each used name disappears locally, so all
these choices together form a matching counted by $\nu_v(c)$.
The final lower rank is therefore at least two. All remaining
unreserved names are intact on odd cores, so $c$ is the
only one common to $e,f$ by hypothesis. This gives exactly
the terminal inequality needed in case (b), with no priority
requirement.

For example, if a single covered core has a protected
comparison at a vertex of degree less than $k$ with no
common unreserved name from another odd core, and each of
the two edges has one reserved entry, the matching bound
holds by putting the edges in the two highest ranks as in
Corollary~\ref{AU:cor:covered}. This includes $k=3$.

\section{Comparisons on overlapping cores}\label{AU:sec:stronger}

We give three extensions that can be used together. For a
core $C$ call an edge $e$ of $C$ \emph{exposed to an overtake}
if some different unreserved core $A$ of original multiplicity
at least two has $E(A)\cap E(C)=\{e\}$. As in
Section~\ref{AU:sec:choices}, at a comparison of $e,f$ at $v$
let $\nu_v(c)$ be the largest size of a matching by original
list membership between edges at $v$ other than $e,f$ and
common unreserved names of $e,f$ other than $c$.

\begin{theorem}\label{AU:thm:extendedturn}
The conclusion of Theorem~\ref{AU:thm:reserve} holds if in one
system of initial paired ranks each covered core $C$ meets
one of the following conditions.
\begin{enumerate}
\item[(i)] Two comparisons on $C$ disagree in a fixed traversal.
At each comparison either the better incidence has rank one or
the worse edge is not exposed to an overtake.
\item[(ii)] At a protected comparison of $e,f$ at $v$ each
edge has one reserved name and for each original name $c$
of $C$ we have
\[
        \nu_v(c)<\min\{r(v,e),r(v,f)\}-1 .
\]
\item[(iii)] For $k=3$ with lists of size three, a comparison
of $e,f$ at $v$ has ranks two and three. The two edges each
have one reserved name, and just one unreserved name in common.
\end{enumerate}
Use (iii) for at most one core. There is no restriction on
visitors common to different comparisons or to the two
edges in (ii).
\end{theorem}

\begin{corollary}\label{AU:cor:oneoverlap}
With just one covered core $C$, each of the following suffices.
\begin{enumerate}
\item $k\ge4$ and some edge of $C$ is not exposed to an overtake.
\item $k=3$ with lists of size three and one reserved name,
and the lists on $C$ are not all identical.
\end{enumerate}
\end{corollary}
\begin{proof}
In the first case put the class of the indicated edge and
that of its next neighbour in pair 2. Orient the component
to make the indicated edge worse at their common site.
Some edge of $C$ has a class outside this pair by oddness.
Put its class with a fourth class in pair 1. It has rank
one at its tail, which we can choose at either end to give
the opposite comparison. This proves (i). In the second
case take two successive edges with different lists, and
choose ranks two and three as in the proof of
Corollary~\ref{AU:cor:covered}. They share the reserved name
and the name of $C$, so (iii) applies.
\end{proof}

\subsection{Consecutive turns in the final order}\label{AU:sec:consec}

First we strengthen the final matching argument for (ii).
This also covers (b) of Theorem~\ref{AU:thm:turn}, since $N$
common unreserved names give $\nu_v(c)\le N-1$.
Consider a remaining single $c$ without a strict excess.
At its tested pair, \eqref{AU:eq:visit} forces gap one and
$h-1$ visitors arriving at $v$ on each edge, with $h=a_v$.
Write $h_0$ for the smaller rank at the initial comparison.

If the two sets of arriving visitors differ, choose $d$
arriving on $f$ and absent from $e$, interchanging the two
edges if needed. Indeed any visitor on both arrives at $v$
on both. Orient $f$ to depart from $v$ and designate $e$ as
the possible exception. Require $d$ to be processed either
before $c$ or \emph{immediately after} $c$.

If the sets agree, orient $e$ to depart from $v$ and designate
$e$ itself, with no order requirement. If $e$ remains blank,
all its $h-1$ visitors arriving at $v$ must have distinct
preferred matches there, since $e$ is first for them at
the other end. Those matches are off the pair since $f$
is worse than $e$. Each of their names is common. As in
Section~\ref{AU:sec:choices}, the reductions already used
$h_0-h$ distinct common names other than $c$ on distinct
deleted edges at $v$ off the pair. Those names disappeared
locally, so both the edges and the names in the two counts
are disjoint. Together they give a matching of size $h_0-1$,
contradicting (ii).

On the groups draw one arrow from each requesting single and
each double to the group supplying its required visitor, using
the original request for doubles. On each directed cycle
containing a double choose an arrow into a double and put
the requested name first in that double. These choices are
consistent since the outdegree is at most one, so directed
cycles are disjoint. Choose the other first names arbitrarily.
Process all groups of size at least three and the first names
of all doubles. Delete arrows to suppliers already processed.
With one turn remaining per single or double, every directed
cycle left consists of singles. Process each such cycle
consecutively in arrow order. Each supplier is immediately
next or, at the last request, earlier. Process the remaining
acyclic part with suppliers first. In particular every double
still has its supplier before its second name.

For an actual exception on a blank $e$ of a requesting
single, the whole core was intact at the turn of $c$, and
$c$ did not colour $f$ since its other end was covered by
the alternating matching. Thus $f$ was uncoloured at the
turn of $d$ in either permitted order. Its colour $d$ or
a preferred neighbour bearing $d$ at $v$ gives the extra
payment for $e$ exactly as before. The other payments are
unchanged. The same argument applies to a single under (iii)
if its two tested edges reach this final stage with lower
rank two and just one common unreserved name. The sets of
arriving visitors then differ in the absence of strict excess.

\subsection{Removing nondirected cores first}\label{AU:sec:nondir}

In the graph used in the proof of Lemma~\ref{AU:lem:stop},
allow arrow labels from \emph{all} originally odd unreserved
names. The graph vertices are the same as in Section~\ref{H:ranks}.
The extra labels belong to originally single groups and are
always outside sources. Their contacts with other cores are
proper, as for the original labels.

We detail why these labels are allowed. The initial invariant
still follows from initial readiness. For unused labels the
persistence proofs in Sections~\ref{H:global}--\ref{H:two} use only their
contacts and pair comparisons. The planning graph omission
for an overtake in Section~\ref{H:plan} treats any unused label.
Thus property (I) there still holds, with the extra outside
sources always outside. Property (II) concerns moving labels
of active groups, which are unchanged. The graph argument of
Section~\ref{H:rigid} allows arbitrary outside sources, and
the swap check in Section~\ref{H:single} applies to all unused labels.
In Section~\ref{H:stop} a nonparity arrow in the absence of mutual,
shallow or bipartite steps has a clean intact label of a
different core. The same reversal forces a mutual edge.
After passage to parity only proper contacts and the parity
of the runs are needed. At termination the visitor for a
double may come from a single, as permitted in the final
order above.

While any core designated in (i) survives with an intact
name, retain both its comparisons as follows. Use any
successful initial trial of Section~\ref{H:plan} if there
is one. If no active group is ready, use a mutual step
on a name retaining a designated core. There is such an
edge by the first-choice argument since the two comparisons
make that core nondirected.

Suppose instead there are ready active groups but all initial
trials fail. By Section~\ref{H:rigid} every ready vertex is in
a free component, one with no outside input, and every
ready active group has a clean name, so is directed.
A surviving designated core is therefore a single.
Take a mutual edge on its intact name $c$. A witness to
failure would contain some formerly ready active group $B$.
Indeed a passive group cannot enter the witness by gap
persistence, and a witness consisting entirely of formerly
blocked groups would have an old entering arrow which
persists by Section~\ref{H:global}.

By the mutual step calculation there, $c$ gives a parity
arrow into $B$ before or after the step. This uses only
proper contact and mutuality. In detail, if all old and
remaining runs were even, each old run would lose an even
number of entries. A surviving contact edge cannot join
the two matched vertices since it would improve twice.
Two single erasures on one run must be at its ends and one
would decrease the departure alone in the new preferred
traversal, impossible under a global shift. Hence all
decreases would be paired at their sites and $B$ would
already have been blocked. A residual parity arrow from $c$
would enter the witness, while an old one would enter the
free component since all parity arrows are kept in the
planning graph. This proves that the mutual step is safe.

These preliminary choices use only global shifts and
two-name steps. No rank increases, so rank one stays first.
The sole possible comparison change is an overtake of
Section~\ref{H:two}. The previously worse edge would have
to be the only surviving edge of the moving repeated core.
For a surviving designated core this is exactly an overlap
excluded in (i) when the better rank is not one.
Thus the comparisons persist by induction. Each step
decreases the number of unreserved entries, so all cores
designated in (i) are broken before the other moves are
needed. The argument also removes any currently nondirected
core with no edges exposed to an overtake, starting at
any later state satisfying the invariant.

\subsection{One comparison on a cubic graph}\label{AU:sec:cubic}

Assume (iii) is used for $C$ and let $c$ be its unique
intact name originally. Indeed any second name of the core
would be common to the tested pair. No edge of $C$ belongs
to a different originally repeated core, since it already
lists $c$ and at least one reserved name. All ranks are
at most three, also during the reductions since the moves
only shift ranks down or permute slots.

During the preliminary steps just proved, and then until
passage to parity in Section~\ref{H:stop}, only active
cores can be moving cycles. None meets $C$ in edges.
The argument for (b) in Lemma~\ref{AU:lem:stop} therefore
applies at the tested pair. As long as $C$ survives,
either a tested edge has positive slack, or both remain
tight with ranks two and three at $v$. Indeed a decrease
of the smaller rank in the tight case would have to erase
a common unreserved name, and only $c$ is common. Positive
slack on a tested edge persists in these steps.

At passage to parity all active groups are blocked of gap
one, with the invariant ensured for all feasible ranks by
the parity arrows. If $C$ is ready, use its clean single
step first, breaking it. As usual we take available mutual,
shallow and bipartite steps before reaching this situation.
The single step needs only the current blocked active groups
and their entering parity arrows, by the witness proof in
Lemma~\ref{AU:lem:stop}. Thus we need not try other reversals
first.

Otherwise $C$ is blocked, with ranks two and three at $v$
and hence gap one. If no other intact core uses either
tested edge, both are now protected for the rest of the
proof since intact cores can only be lost. We may continue
normally, retaining the rank test of (b). If another intact
core $D$ uses one of them, call that edge $f$ and the other
$e$. The core $D$ is single and cannot use $e$. Reverse
$C$ if necessary to put $f$ at rank three and $e$ at two
at $v$. This keeps the active groups blocked. If a mutual,
shallow or bipartite step is now possible, use it and
restart the reductions. Otherwise $D$ is clean and at $v$
uses the third edge $t$ of rank one as departure and $f$
as arrival.

If $D$ is blocked its gap is two. Reverse $D$. At $v$ this
takes $f$ past $e$. As the gaps on $C,D$ were different
they shared no two consecutive edges. The common edges
form a matching, missing a vertex of the odd cycle $C$.
The cycle $D$ misses this vertex too, since two cycles
meeting there must share an incident edge by the degree
bound. Thus another comparison on $C$ is unchanged. This gives a
nondirected $C$, which the preliminary argument now breaks.
The parity condition allowed the reversal even if it made
an active group ready.

If $D$ is ready, take the modified clean single step on
$D$. We need only consider survival of $C$. The site $v$
cannot be exposed. That would require slack on its arrival
$f$ or a strict rise from gap two, both impossible.
At the covered site $v$, $t$ must be matched
and $f$ drops to rank one, passing $e$ which stays at two.
At the opposite end $x$ of $e$, before this step the edge
$e$ was the arrival of $C$, of rank at least two. Its rank
was at most two by~\eqref{AU:eq:rank}, since it had rank two
at $v$ and its list had at most three entries. Hence it
had rank two and the other $C$ edge rank one. This comparison cannot
change. The rank-one incidence stays first unless it takes
part in an exposed swap. Such a swap would be adjacent in
rank since a strict rise starts at gap one, and the rank-two
slot is occupied by $e$ outside $D$. Thus $C$ again becomes
nondirected.

Each return to the reductions costs an unreserved entry
or leads directly to the removal of $C$. If $C$ survives
to the final count its tested pair has the stated lower
rank and common name, so the consecutive order applies.
The protected comparisons in (ii) retain their matching
accounting throughout by Lemma~\ref{AU:lem:stop}. This
completes the proof of Theorem~\ref{AU:thm:extendedturn}.

\subsection{All repeated covered cores for three colours}\label{AU:sec:rep}

\begin{theorem}\label{AU:thm:triples}
Let $k=3$ and all lists have size three. In
Theorem~\ref{AU:thm:extendedturn} we may dispense with the
conditions on every covered core having two original
unreserved names of its own.
\end{theorem}

\begin{corollary}\label{AU:cor:constant}
Let $k=3$ with lists of size three and one unrestricted
reserved name. Suppose every other support component is
bipartite or unicyclic. If all but at most one of the
covered cores have identical lists along their edges,
the lists suffice.
\end{corollary}
\begin{proof}
On a constant covered core the two names other than the
reserved one have exactly that core by unicyclicity.
If there is one nonconstant covered core use (iii) as
in Corollary~\ref{AU:cor:oneoverlap}. Then apply
Theorem~\ref{AU:thm:triples} and Corollary~\ref{AU:cor:finish}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{AU:thm:triples}]
Call a covered core with two original unreserved names
of its own a repeated covered core. Each of its edges
lists precisely those names and a reserved name.
Thus no other core shares an edge with it, or even a
vertex since the degree is at most three. An edge at a
vertex of the core but outside its edge set is called
a spoke there. If one of the two own names occurs on
a spoke, that spoke leads outside the core. Spokes of
the same own name at different vertices have distinct
far ends, by unicyclicity.

\paragraph{Postponement.}
Include all initially nondirected repeated covered cores
under (i). Temporarily treat the two names of each
initially directed repeated covered core as private
placeholders on all edges, as in Lemma~\ref{AU:lem:stop}.
Keep track of the actual names on surviving edges.
First remove the cores in (i). While any postponed
core remains, use the ready active group reductions
of Sections~\ref{H:global}--\ref{H:single} whenever possible.
These are the ordinary reductions on the names now in
use. In particular the postponed cores are absent from
the graph, both as vertices and as sources of labels.

When all current active groups are blocked, choose a
postponed core $C$ with names $c,d$. If either name has
a mutual edge with both ends outside $C$, take this
mutual step with global shifts. Update the recorded
occurrences of that name, erasing it at the two matched
vertices. This is safe. The global shifts pay for all
erasures. On other targets blocked before and after the
step, the gap persists by the proper contact calculation
of Section~\ref{H:global}. There is no arrow of the moving
name to preserve and all other labels retain their
arrows into such targets by preservation of comparisons.
Thus no passive group can enter a witness and any old
entering arrow into a witness would persist. Restart
with the ready active group reductions whenever needed.

The cycle edges of a postponed core retain their three
entries. Only global shifts can affect their ranks, since
other moving cores avoid their vertices. This remains
true of the additional move below, which uses global
shifts away from its own core. Hence any decrease on a
postponed cycle creates slack. With no slack the cycle
still has its initial ranks, so in either case it is ready.

\paragraph{When to restore the names.}
For $C$ let $T$ consist of the vertices at which its
initial higher rank was three. Restore both names of
$C$ to the ordinary reductions in either of the following
cases.
\begin{itemize}
\item Some edge of $C$ has positive slack.
\item For each of $c,d$ there is a vertex of $T$ without
a surviving spoke still listing that name.
\end{itemize}
Restoration preserves the invariant. The new vertex $C$
is ready, and on the old vertex set the added labels
can only supply more arrows.

To see why these cases suffice, suppose $C$ reaches the
final count as a single $c$ without strict excess,
renaming if necessary. Its lists would consist of $c$
and one reserved name throughout. By~\eqref{AU:eq:visit}
the gap would be one and both slots one and two at
every vertex. All edges were tight throughout, since
global shifts cannot decrease slack, reversals preserve
it and a clean move on $C$ would break it.
At each vertex of $T$ the higher rank as a value must
therefore have fallen from three to two in a global
shift after restoration. A reversal of $C$ does not
change this value. The improving incidence had to lose
the matched name, necessarily $d$. Thus every vertex
of $T$ had a spoke listing $d$ at restoration,
contradicting the second case.

\paragraph{Breaking the cycle directly.}
It remains to treat a postponed $C$ with all initial
ranks and with one name, say $d$, still on a spoke
at every vertex of $T$. We are at a stage when all
current active groups are blocked and there is no
mutual edge of $d$ wholly outside $C$. Every surviving
$d$ spoke is first for $d$ at its far end. Indeed if
the first choice there went farther into the attached
tree, following first choices could not return towards
$C$ without a mutual edge outside $C$. Staying in the
finite tree would also force a mutual edge.

Read $C$ in its preferred direction. Write $M$ for
the ordinary middle class and $F$ for the other two
classes together. An $F$ edge on $C$ has rank one at
its tail and three at its head in this traversal.
Some edge of $C$ belongs to $M$ by oddness. Since
$M$ is a matching and $C$ is odd, some $M$ edge is
followed by at least two consecutive $F$ edges.
Let $uv$ be the first of these $F$ edges. The cycle
slots at $u$ are one and two, and at $v$ one and three.

Use $d$ on $uv$ and on all surviving $d$ spokes
except those at $u,v$. These edges form a matching.
Extend it by a stable matching of the remaining
$d$ forest after deleting the edges of $C$ and the
vertices already matched. Erase $d$ everywhere.
Outside $C$ use global shifts at matched vertices.
Every surviving edge of $d$ with both ends outside $C$ receives
a preferred match by stability or the first choice
of a selected spoke at its far end.

On each remaining cycle edge put rank two at its
departure and one at its arrival, fitting the list of
length two. A surviving spoke at $u$ had rank three
there and now gets two. A surviving spoke at $v$ had
rank two there and now gets one. In both cases the
unit decrease pays for any loss of $d$, and the slots
are distinct since $uv$ was removed. At all other sites
a surviving spoke is off $T$ and does not list $d$,
so keeps rank three. This proves~\eqref{AU:eq:rank}.

The witness check is the same as for the mutual step
above. Every other core misses $C$, and there the
changes are global shifts, with every loss paid.
On a surviving target blocked both times the $d$
contact was proper and the erased runs preserve the
gap by Section~\ref{H:global}. Other labels keep their
arrows, so a witness is impossible. The core $C$ is
broken and we restore all remaining occurrences of
$c$, now supported on a forest. This adds no active
group.

Each restoration reduces the number of postponed
cores. All actual matching steps reduce the total
number of entries. After postponement ends continue
as in Theorem~\ref{AU:thm:extendedturn}. During postponement
the comparison accounting for (ii) and (iii) is unchanged.
At all sites of those comparisons the new matching steps
use global shifts with erasures paid. They take place before
passage to parity. The argument at restoration rules out
the only additional difficulty at the final count.
\end{proof}

\section{One reserved colour and a directed graph of varying covered odd cycles}\label{AX:sec1}

\begin{itemize}
\item We allow two varying covered odd cycles instead of
one in Corollary~\ref{AU:cor:constant}, even when they overlap.
\item We extend the trial argument of Sections~\ref{H:sec1}--\ref{H:endgame} to an acyclic
family of single names. One more varying cycle may meet
members of this family arbitrarily.
\end{itemize}

Let $G$ be a finite loopless multigraph with a proper ordinary
three-edge colouring. Give each edge a fixed list of three
distinct colours. The lists suffice if we can choose one
entry on each edge so that incident edges receive different
colours. The support of a colour consists of its edges and
their endpoints. Reserve one colour $R$ of arbitrary support.
Assume every component of every other support is bipartite
or unicyclic. Give those components separate names. For a
fixed colour these components are vertex-disjoint, so their
names can be reunited at the end.

Call the odd cycle of each nonbipartite unreserved name its
\emph{core}, identifying cores with equal edge sets.
A core is \emph{covered} when all its edges list $R$.
A covered core is \emph{varying} when its lists are not
all the same. It then has exactly one own name, meaning
an unreserved name with that core. Indeed a second would
fill all three slots together with $R$. Conversely the two
unreserved names on a constant covered core both have that
core by unicyclicity.

Form a directed graph on the varying cores. Draw $A\to B$
for $A\ne B$ if the own name of $A$ occurs on any edge of $B$.

\begin{theorem}\label{AX:thm:one}
If removing at most one vertex of this graph leaves it
acyclic, the lists suffice.
\end{theorem}
\begin{corollary}
The lists suffice with at most two varying cores, irrespective
of their overlap or the number of constant covered cores.
\end{corollary}

We extend Corollary~\ref{AU:cor:constant}, which allows one varying
core. Assume at least one is present. Choose a varying core
$D$ whose omission leaves an acyclic family $\mathcal P$.
The members of $\mathcal P$ are pairwise vertex-disjoint.
Indeed two cycles meeting at a vertex share an edge by the
degree bound, which for two varying cores gives both arrows.
For the same reason every varying core misses the vertices
of every different core having at least two own names,
since their common edge would require four entries.
We allow $D$ to meet any members of $\mathcal P$.

\section{Additional vertices in the reduction}

We use the reductions of Sections~\ref{H:ranks}--\ref{H:stop} with
reserved entries as in Sections~\ref{AU:sec:red} and~\ref{AU:sec:stronger}. We
recall the relevant conventions. Give incidences distinct
positive ranks locally, smaller preferred, with
\[
          r(u,e)+r(v,e)\le |L(e)|+1\qquad(e=uv)
\]
for the current lists. Equality means tightness and the
difference is the slack. Initially take one ordinary class
as middle matching with rank two at both ends. Direct the
paths and even cycles of the other two classes consistently,
using rank one at the tail and three at the head. The choice
for $D$ is made below. All ranks stay at most three.

An intact name retains its whole core. A core is directed
if in one traversal each departure is preferred to its
arrival. It is blocked if directed, tight and of constant
gap, the arrival rank minus the departure rank. Otherwise it
is ready. Initially no core is blocked by Section~\ref{H:ranks}.
A reversal interchanges the two slots of a blocked core at
every site. A global shift at a matched vertex deletes the
matched incidence and lowers every worse rank by one.

The graph of trials of Sections~\ref{H:sec1}--\ref{H:endgame} has vertices for groups with
at least two intact names except passive groups, the blocked
doubles of gap at least two. Call these graph vertices ordinary.
Use the labels of all originally odd unreserved names as in
Section~\ref{AU:sec:nondir}, apart from temporarily postponed names.
The contact of a label with another core consists of the
edges there still listing it. An arrow enters that core
when its contact cannot be partitioned into consecutive
pairs having an earlier third edge of the label at their
common site. An odd run gives a parity arrow. The source
is the label's group if represented by a vertex with this
name intact, and an outside source otherwise. The invariant
requires every nonempty set with no entering arrow to
contain a ready vertex. A violation after a trial is called
a witness.

\paragraph{The modification.}
Give each member of $\mathcal P$ an additional vertex for
as long as its own name is intact. Give it no passive
exception. Its label comes from this vertex until the core
is lost, then from outside. Each additional vertex is disjoint
in $G$ from every other graph vertex. The name of $D$ always
comes from outside.

\begin{lemma}\label{AX:lem:trials}
Whenever a graph vertex is ready a reduction preserving the
invariant exists. At a ready additional vertex we may
directly break its core if both slots precede all incident
child edges of its name at every site.
\end{lemma}
\begin{proof}
Under the last condition a nondirected core has a mutual
cycle edge, first for its name at both ends. On a directed
ready core use the modified single step of Section~\ref{AU:sec:red}.
It needs only the stated condition at the roots to pay for
the erasures on direct children, since it matches only cycle
edges and erases only at matched sites. Both direct moves
leave ranks and lists on other graph cores unchanged.
A third edge at a pair there may lose the moving name,
which can only destroy a pair qualification. Thus all old
arrows into surviving targets persist, with the departing
vertex now an outside source.

Otherwise use the initial trials of Section~\ref{H:plan}.
Each ready additional vertex has a mutual or shallow trial
by the first-choice argument of Section~\ref{H:global}. Such a
trial leaves its vertex ready or removes it. The two
witness properties of Section~\ref{H:plan} hold for these trials too.
In the fixed planning graph, every old arrow entering a
witness came from the moving group on a used label into
a formerly ready target, and each formerly ready witness
member received such an arrow. Indeed the mutual and
shallow calculations use proper contact, with no need of
a companion to the moving name. The omission check for
a shallow trial is unchanged. An overtake on an ordinary
moving core cannot affect an additional target, since
their vertices are disjoint. No additional vertex can
enter a witness from passive status.

Suppose all initial trials fail. By the graph argument of
Section~\ref{H:rigid}, all ready vertices belong to free
components, source strong components with no outside input.
Within each, the ready vertices have a strongly connected
graph of successors with positive outdegrees. Every witness
of a trial at a ready vertex contains all its ready
successors, and every old arrow from that ready vertex
to such a successor uses a label used in every trial
at that vertex. Hence each
ordinary ready vertex has exactly two intact names with
at least one clean, as there.

The gap argument in that section applies to each ordinary
ready target of a ready predecessor. Its final gap in the
witness must be one, since a larger gap makes the double
passive. For a mutual predecessor the same two-end argument
applies. For a shallow predecessor in $\mathcal P$ there
is no shared core edge, so a lone decrease is on a tree
edge of the moving name with its far end unmatched.
The clean companion in the shallow argument was used only
to handle shared edges. Ordinary predecessors use the
original proof. Thus ordinary ready vertices have the
two-gap conclusion there, in our case gaps one and two
with no consecutive higher sites.

Now add the single clean trials at rises of ordinary ready
vertices as in Section~\ref{H:single}. The verification for
formerly ready ordinary targets is unchanged. A formerly
ready additional vertex cannot become blocked under such a
step, since its ranks and lists are unchanged. Into an
already blocked additional vertex the arrows persist
as for the direct moves above. Thus the same witness
properties hold for this enlarged set of trials. If all
fail, the same-successors argument excludes every ordinary
ready vertex, since each now has single trials on distinct
names. The remaining ready vertices would give a directed
cycle entirely within $\mathcal P$ by positive outdegrees.
Every such arrow requires the corresponding original
occurrence, a contradiction.
\end{proof}

\paragraph{Preliminary steps.}
As in Section~\ref{AU:sec:nondir}, a nondirected single outside
the graph can be removed before reversals if two disagreeing
comparisons on it persist. If no graph vertex is ready,
use a mutual step on its name. Otherwise take an available
direct step at a ready additional vertex or a successful
initial trial. If all initial trials fail, the free-component
conclusion in Lemma~\ref{AX:lem:trials} applies. A mutual step
on the outside name is safe. Indeed a witness would need a
formerly ready member, by persistence on targets blocked
both times. The mutual calculation of Section~\ref{H:global}
gives an old or residual parity arrow on the outside name
into that member. This would enter a free component or
the witness, respectively. This argument also applies to
an additional target by proper contact.

Use the same preliminary choices for initially nondirected
repeated covered cores as in Sections~\ref{AU:sec:nondir} and~\ref{AU:sec:rep}.
In that case the all-failure alternative with such a core
still present is impossible when it is an ordinary ready
vertex, by the clean-name conclusion. If only one name
remains intact the outside argument applies. The direct
steps of additional vertices miss those cores entirely.

\paragraph{Constant covered cores.}
Postpone initially directed constant covered cores as in
Section~\ref{AU:sec:rep}, with both own names temporarily
replaced by private placeholders throughout their supports.
Apply the exterior mutual steps and the step on the first
of two consecutive nonmiddle edges after a middle edge
only when all graph vertices are blocked. At each additional
vertex these steps act by global shifts whenever they
change ranks. The postponed names are absent as labels in the graph.
Thus the same proper contact calculation preserves the gap
and all old arrows on targets blocked both times.
Restoration of an intact postponed group adds a ready
vertex. Its new labels cannot remove an old arrow.
The argument excluding a surviving single without strict
excess at a restored group uses only the history of its own
cycle slots, unaffected by the additional direct steps.
This accounts for all constant covered cores.

\paragraph{Passage to parity.}
Every blocked additional vertex has gap one. To verify this
inductively, ranks are at most three and initially no core
is blocked. Global shifts preserve comparisons, never
increase directed gaps and never remove slack. A newly
blocked gap two is therefore impossible under these steps.
A step on the vertex's own name keeping it intact misses
its core. Other moving graph cores miss it as well.

With all graph vertices blocked, the global steps and the
ordinary large-gap step of Section~\ref{H:stop} are safe by
the same persistence proofs. An adjacent reversal used to
treat a nonparity arrow is now allowed also at an additional
vertex of gap one. It preserves its own pair tests, and no
other graph vertex meets it. The argument forcing a mutual
edge uses only that the label belongs to a different clean
core. Thus we reach the parity stage with all graph vertices
blocked of gap one and with an entering parity arrow for
every nonempty set of them. These arrows guarantee the
invariant under all feasible changes of ranks, as in
Section~\ref{H:stop}.

A modified single step at this stage preserves gaps on
targets blocked before and after, by the erased-run
calculation of Lemma~\ref{AU:lem:stop}. A reversal of a
different blocked core meeting an additional vertex
in an edge makes that vertex ready by the signed overlap
calculation of Section~\ref{H:stop}. Otherwise the reversal
preserves its comparisons and gap. Resume active reductions
whenever a graph vertex becomes ready, before any further
reversal. This completes the induction on the gap.
As in Sections~\ref{AU:sec1}--\ref{AU:sec:stronger}, use preparatory rank changes only to obtain
a reduction decreasing the total list size.

\section{The omitted core}

\begin{proof}[Proof of Theorem~\ref{AX:thm:one}]
At a vertex $v$ of $D$ where its lists change, at least
one of the two edges $e,f$ lies on no member of $\mathcal P$.
Indeed if both were on such cores it would have to be the
same core by disjointness. Both lists would consist of $R$
and the same two own names. Let $e$ lie on no member of
$\mathcal P$, and put its class in the middle. At its other
end $x$, orient the complementary component through the
other $D$ edge so that edge has rank one. Thus at $x$ the
two ranks of $D$ are one and two, with $e$ worse.

\paragraph{Before the parity stage.}
If $f$ has rank one at $v$, the edge $e$ is worse at both
ends on $D$. Use the preliminary removal above. Both
comparisons persist. Global shifts preserve them, and
ordinary moving cores miss $D$. A direct single step of
an additional vertex can raise a rank one only by an
exposed swap with rank two, which would require $e$ on
that core. Indeed a strict rise starts at gap one since
ranks are at most three. With rank one occupied, $e$
stays at rank two as well. This handles that choice of
direction.

Suppose instead that $f$ has rank three at $v$.
We follow the comparison of ranks two and three in
Section~\ref{AU:sec:cubic}. A global shift at $v$ lowering
either tested rank while $D$ survives must delete the
third edge, called the spoke, and lower both tested ranks.
Only the own name of $D$ is common and unreserved, and
using it at $v$ would cost the core. Thus at least one edge
gains slack. After deletion of the spoke no different
intact core can meet $v$, since it would have to use both
tested edges. Such slack persists by the protected
comparison calculation of Lemma~\ref{AU:lem:stop}.

While a member $A$ of $\mathcal P$ through $v$ and $D$
both survive, $A$ uses $f$ and the spoke at rank one.
The three edges are all needed, so global shifts there
are impossible. The gap on $A$ has magnitude two at $v$.
Thus $A$ cannot be blocked or reversed or still be present
at passage to parity with $D$ intact. At $x$ a member
of $\mathcal P$ meeting $D$ likewise misses $e$ and uses
slots one and three. It cannot reverse there. The rank-one
comparison at $x$ therefore persists until passage to
parity by the same adjacent swap argument as before.

If a direct single step on $A$ keeps $D$ intact it cannot
expose $v$. Its arrival $f$ is tight since it has rank three,
and no strict rise starts at gap two. Thus it matches the
spoke and brings $f$ to rank one, passing $e$ which stays
at two. The comparisons at $v,x$ now disagree on $D$.
At $v$ no other intact core can still meet the pair, and
at $x$ the rank-one comparison persists as above. Use the
preliminary removal of $D$. This exhausts the additional
moves through $v$.

\paragraph{At passage to parity.}
Give priority to the modified single step on $D$ if ready.
It is safe also for additional vertices by the parity
witness argument. Otherwise $D$ is blocked, so the tested
edges are tight with slots two and three at $v$ and the
gap on $D$ is one. No surviving member of $\mathcal P$
now meets $v$. If neither tested edge belongs to another
intact core, they remain protected and the usual comparison
test applies thereafter. Otherwise take a different intact
core $B$ through a tested edge. Rename the edges locally
so that $f$ is shared with $B$. The core $B$ is a single
outside the graph and cannot use $e$.

Reverse $D$ if necessary to put $f$ at rank three.
If any graph vertex becomes ready, resume active reductions.
Take available global steps likewise. Each such restart
costs a list entry. Neither tested edge now belongs to
a surviving graph vertex, so these steps preserve the
high comparison or give permanent slack as before.
Otherwise $B$ is clean with arrival $f$ and departure
along the spoke of rank one at $v$.

If $B$ is ready, use its modified single step. If $D$
survives, $v$ cannot be exposed for the same tightness
and gap reasons as above. Thus $f$ passes $e$. At the
other end of $e$, before this step $e$ was the arrival
on $D$ so had rank at least two. It had rank at most
two by the edge sum bound. Thus the other $D$ edge there
was first. It stays first since $e$ belongs neither to
$B$ nor to a remaining member of $\mathcal P$.
The disagreement therefore persists during preliminary
removal of $D$.

If $B$ is blocked, reverse it. It has gap two, so again
$f$ passes $e$. A gap-two cycle and a gap-one cycle
cannot share consecutive edges since the two slots at
the common vertex would have different gaps. Their shared
edges thus form a matching, missing a vertex of the odd
gap-one cycle. The other cycle misses this vertex as well
by the degree bound. In particular $D$ has an unchanged
comparison and is now nondirected.

We verify that its disagreement lasts through preliminary
removal. Every intact member of $\mathcal P$ was blocked
of gap one just before $B$ reversed. Each meeting $B$
has an unchanged comparison as just proved, and a flipped
one since exchanging slots one and three crosses the
remaining slot two at a shared edge. Thus it becomes
nondirected. It stays so until broken, since other
moving graph cores are disjoint from it and global shifts
preserve comparisons. Its own available preliminary moves
are global shifts. A member missed by $B$ still has all
gaps one. Global shifts cannot increase them, so any
direct clean step there uses no strict rise and moving an
arrival to the adjacent lower slot cannot pass another
surviving incidence. Thus the two comparisons on $D$ are
preserved. We remove $D$ before further reversals.

\paragraph{Final matchings.}
Every branch either removes $D$, leads to a reduction,
or leaves a permanently protected comparison on it.
We may therefore reach the terminal state of
Lemma~\ref{AU:lem:stop} with the additional vertices.
Indeed, as there, try any sequence of blocked-core
reversals leading to a reduction. If a graph vertex
becomes ready the reduction is already available.
In the absence of such reductions all remaining names
are clean with blocked cores after any such reversals,
and different cores are edge-disjoint.

Use the final matchings of Sections~\ref{AU:sec:final} and~\ref{AU:sec:consec}.
For each remaining additional vertex the parity arrow
into its singleton set supplies an isolated visitor.
Indeed the label belongs to a different remaining core,
and the odd run consists of one edge since three consecutive
visits are impossible. At the visitor's arrival end make
the visited edge depart, designating the other cycle edge
as the possible exception of this single. The visitor is
absent on that other edge. Require it before the single
or immediately afterwards. In case of an actual exception
the cycle was intact on the single's turn and the single
did not colour the visited edge. That edge was thus
available on the visitor's turn. Its own colour or a
preferred neighbour there bearing the visitor pays for
the exception. The consecutive order of Section~\ref{AU:sec:consec}
handles all these requests together with the requests for
doubles and the possible request on $D$. All other singles
are covered by the strict excess count or the constant
cycle argument. Compression leaves a matching listing $R$,
which finishes the colouring.
\end{proof}

\section{Reserving colours in $k$-edge-colourable multigraphs}\label{I:sec1}

Let $G$ be a finite loopless multigraph admitting a proper
$k$-edge colouring, where $k$ is a positive integer.
Edges meeting at a vertex must have different colours.
Parallel edges are distinct and two of them form a cycle of
length two. Longer cycles have no repeated vertices apart from
the return to the start. Identify cycles by their edge sets.
Give each edge $e$ a fixed finite set $L(e)$ of at least $k$
colours. To say that the lists \emph{suffice} means that $G$
has a proper edge colouring giving each $e$ a colour in $L(e)$.

The \emph{support} of a colour consists of the edges listing
it and their endpoints. Partition the colours into ordinary
and reserved colours. These designations are independent of
the given $k$-edge colouring. Throughout we assume that
\begin{itemize}
\item every ordinary colour has bipartite support, and
\item every edge lists at most two reserved colours.
\end{itemize}
There is no restriction on the number of reserved colours.
For each pair of them, take the graph of edges listing both and
having list size exactly $k$. Call the odd cycles in these graphs
\emph{candidates}. The whole set of candidates is taken over
all pairs.

\begin{theorem}\label{I:main}
Under the assumptions above the lists suffice in each of the
following cases.
\begin{enumerate}
\item There is at most one candidate.
\item There are two candidates and both are triangles.
\item There are two candidates and $k\ge4$.
\end{enumerate}
\end{theorem}

Combining Theorem~\ref{I:main} with the doubling corollary of Theorem~\ref{L:main} in Section~\ref{L:sec1} settles the two-candidate case for every $k\ge 1$ on $k$-edge-colourable loopless multigraphs: for $k\ge 4$ apply part~(3) above, for $k=3$ apply Section~\ref{L:sec1}, and for $k\le 2$ no odd cycle of exact-size lists can occur (since $k=1$ has no cycles and $k=2$ has only even cycles). In particular, for any $k\ge 1$, two reserved colours whose common support contains at most two odd cycles suffice whenever all other colour supports are bipartite.

In the second and third cases the cycles may share edges.
In particular we may reserve a single colour with arbitrary
support, or an arbitrary family with at most one reserved entry
per edge. Even when pairs occur together there is no bound on
the number of even cycles in their common supports.

For even $k\ge4$ the next result follows from the criterion
of Section~\ref{I:tours} for larger families. For $k=2$ there
are no candidates.

\begin{theorem}\label{I:connected}
Suppose $k$ is even, all candidates have length at least five
and they are pairwise edge-disjoint. If deleting their edges
leaves $G$ connected, the lists suffice.
\end{theorem}

Fleiner \cite[Theorem 2 in the EGRES version]{Fleiner} proved the
case of no reserved colours by extending Galvin's method.
We use his pairing of matching classes, stable matchings and
count of strictly preferred neighbours. We give the arguments
directly. After the ordinary colours have been used, the count
leaves paths and cycles. For a cycle still obstructing a colouring
we obtain simultaneous requirements on the local orders.
We choose the orders to rule out those requirements. Our results
concern fixed lists with the stated support hypotheses.
The list edge colouring conjecture asks for sufficiency without
these hypotheses.

\section{The uncoloured graph}\label{I:resid}

Use positive integral ranks $r(v,e)$, distinct at each vertex
$v$, with lower ranks preferred and
\begin{equation}\label{I:sum}
r(u,e)+r(v,e)=k+1\qquad(e=uv).
\end{equation}
We will use two constructions. For the first, pair the $k$
matching classes of the given colouring, leaving one over
when $k$ is odd. Each pair consists of paths and even cycles.
Orient each such component consistently and in pair $i$ assign
rank $i$ at tails and $k+1-i$ at heads,
$1\le i\le\lfloor k/2\rfloor$. Give the leftover matching,
if present, rank $(k+1)/2$ at both ends. This gives the
required ranks, also for parallel edges.

Use each ordinary colour once in any order. Assign it to a stable
matching on its still uncoloured support, using the original orders.
This means every edge of that support outside the matching has
an endpoint matched on a strictly preferred edge.
Such a matching exists by the Gale--Shapley proposal argument.
Free vertices on one side propose in order, once per edge.
Receivers retain their best proposal so far.
At termination a rejected edge lost to a better one and any unmade
proposal has a better edge retained at its proposer.
The assignments are on disjoint edge sets.

Call the surviving uncoloured edges blank. At each vertex subtract
from each blank rank the number of smaller ranks used on coloured
edges there. The resulting ranks $r'$ are still distinct and positive.
Write $Z(e)$ for the reserved entries of $L(e)$.
Each ordinary colour of a blank edge $e=uv$ has used a distinct
preferred neighbour of $e$, and hence a distinct incidence before
$e$ at $u$ or $v$. Thus
\begin{equation}\label{I:smaller}
 r'(u,e)+r'(v,e)\le k+1-(|L(e)|-|Z(e)|)\le |Z(e)|+1 .
\end{equation}
We use strict comparison throughout this count, excluding $e$
itself in the two sets in display (1) of the EGRES version of
\cite{Fleiner}. In fact a parallel edge preferred at one end must
follow $e$ at the other, by \eqref{I:sum}.

\paragraph{Paths and cycles.}
Each blank edge has a reserved entry and each compressed rank
is at most two. The nonempty components of blank edges are paths
or cycles. On a path of $n$ edges the sum of all incidence ranks
is at least $2+3(n-1)$ and at most $3n$ minus the number of
edges with a single reserved entry. There is at most one such
edge. Colour it first if present and extend greedily in both
directions. Without it start at either end.

On a cycle the lower and upper bounds are both $3n$, so every
edge has two reserved entries, list size exactly $k$ and compressed
sum three. If consecutive reserved sets differ, start one edge
with a colour absent from its neighbour and continue greedily
the long way round to that neighbour. Equal sets allow alternation
on an even cycle. Thus only a completely blank candidate can
obstruct this completion.

\paragraph{Necessary conditions.}
Call a cyclic traversal \emph{preferred} if the departing edge
is preferred to the arrival at every vertex.
On a blank candidate each vertex has compressed ranks one and two,
and each edge has one at one end and two at the other.
Directing each edge from one to two gives a preferred traversal,
also in the initial orders.

At any vertex $v$ of the candidate let its two edges $\ell,h$
have old ranks $a<b$, respectively. For every integer slot below
$b$ except $a$ there must have been a coloured edge at that slot,
since $h$ has compressed rank two. The colours used there are
distinct. Each belongs to $L(h)$, and those below $a$ also belong to
$L(\ell)$. Indeed for each blank cycle edge both inequalities in
\eqref{I:smaller} are equalities. Its $k-2$ ordinary colours
use exactly $k-2$ preferred slots at its ends, one per colour.
Consequently, writing $t_v$ for the number of ordinary colours
common to $\ell,h$, we need
\begin{equation}\label{I:turn}
                              a\le t_v+1 .
\end{equation}
More generally, for each of these slots take the ordinary colours
available on its original edge and on $h$, requiring also membership
on $\ell$ for slots below $a$. An empty slot gives an empty set.
The sets must have distinct representatives. A missing rank one
or two already makes this impossible.

\begin{proof}[Proof of Theorem~\ref{I:main}(1)]
The case of no candidate is settled. If there is one, $k\ge3$
since an odd cycle needs at least three colours. The ordinary
sets of size $k-2$ on the cycle cannot all agree. A common member
would have a nonbipartite support. At a vertex with differing
sets prescribe the two incident ranks to be $k-1,k$. This
contradicts \eqref{I:turn}, since $t_v\le k-3$.

In fact any injection of the incident edges at one vertex into
the $k$ ranks is possible. Give their matching classes the
prescribed values there and complete to a bijection of the $k$
classes with the ranks. Pair classes of complementary values.
At the specified vertex each pair can be oriented as required,
since two prescribed incidences of the same pair ask for opposite
directions there. This proves the assertion.
\end{proof}

For instance, several candidates can be excluded at one common
vertex of degree less than $k$ by leaving slot one empty there.
More generally, at a common vertex give each incident edge a
lower bound of two plus the largest $t_v$ in a candidate using
it there, or one if there is no such candidate. If the $i$th
smallest bound is at most $i$ for each $i$, prescribe ranks
$1,2,\ldots$ in this order to violate \eqref{I:turn} on every
candidate.

\paragraph{An additional test using runs.}
Use a proposed preferred traversal of a candidate $C$. For each
ordinary colour its contact on $C$ is a proper subset by
bipartiteness. Consider its maximal runs of consecutive edges.
A payment by that colour in a slot below both cycle ranks at a
vertex accounts for both incident edges. It therefore pairs
two consecutive edges of a run. A payment strictly between the
ranks accounts just for the arrival. On a blank candidate these
pairs and single edges partition each run by equality in
\eqref{I:smaller}. Each odd run needs a single edge in an odd
position counted from its beginning, since the first single
edge follows whole pairs. Thus the odd runs over all colours
need distinct intermediate slots at the heads of such edges,
each occupied by an edge listing its run's colour.

In particular if $a_v$ is the departing rank, counting the
pairs gives the necessary bound
\[
 \sum_{\text{runs }P}\left\lfloor |E(P)|/2\right\rfloor
 \ \ge\ \sum_{v\in V(C)}(a_v-1)
 \ \ge\ \sum_{e=uv\in E(C)}\bigl(\min\{r(u,e),r(v,e)\}-1\bigr).
\]
In the matching-class construction the last sum is independent
of component directions. It is positive, since an odd cycle
cannot lie entirely in the first pair.

\section{Orientations and ranks}\label{I:choices}

At a vertex of a candidate triangle call the vertex \emph{good}
for that triangle if $t_v\le\lfloor(k-2)/2\rfloor$, with
$t_v$ as in \eqref{I:turn}. Call other vertices bad.
All counts and designations refer to the particular triangle
under consideration, even at a vertex on several triangles.
Any two of the three counts sum to at most $k-2$. The two
sets counted are disjoint subsets of the ordinary colours on
the edge between these vertices. A member of both would
contain the triangle in its support. Thus at least two vertices
are good.

\paragraph{Two triangles using matching classes.}
For any fixed pairing of the $k$ classes, including a possible
singleton, the directions can exclude one specified triangle.
Some triangle edge belongs to a pair or singleton containing
neither of the other two edges. Choose a good endpoint of it.
Direct the pairs of the two incident edges into this vertex,
leaving a middle singleton fixed if present. Both ranks are
at least $\lfloor(k-2)/2\rfloor+2$, contradicting \eqref{I:turn}.

For odd $k$ we can exclude two triangles simultaneously.
In the first triangle make the class on the edge joining two
good vertices the singleton. Pair together the other two
classes of that triangle. In either orientation their path
ends at a good vertex, where the middle rank and the high
rank exclude survival. This leaves the directions free for
the other triangle.

This proves Theorem~\ref{I:main}(2) for odd $k$.
For even $k$ we shall prove the two-candidate assertion in
all lengths.

\paragraph{Balanced orientations.}
Complete $G$ to a $k$-regular properly $k$-edge-coloured
multigraph by taking a disjoint copy with the same
matching classes and joining each vertex to its copy by one edge
for each missing class, assigned to that class. Here and below
we test only the candidates of the original graph. The completion
is used just for ranks. In a regular graph decomposed into more
than two perfect matchings, every cut of size two uses edges of
the same matching. Indeed each matching meets the cut in the
parity of the number of vertices on a given shore.

Put $s=\lfloor k/2\rfloor$. For odd $k$ set aside one matching
class $M$ of the completion and give it rank $s+1$ at both ends.
For even $k$ put $M=\varnothing$. Let $J$ be the resulting
$2s$-regular graph after deleting $M$. Orient $J$ with equal
indegree and outdegree everywhere. Split each vertex into an
outgoing and an incoming copy, placing each edge between the
outgoing copy of its tail and the incoming copy of its head.
This regular bipartite multigraph decomposes into $s$ perfect
matchings. Indeed in each positive regular degree a set on one
side has at least its size in neighbours by counting edges,
so Hall's theorem gives a perfect matching, and we iterate.
Number these matchings from $1$ through $s$. Use ranks $i$
at tails and $k+1-i$ at heads in matching $i$.
These ranks together with the middle ranks meet \eqref{I:sum}
and are locally distinct. Restrict them to $G$.

\paragraph{Tests on the orientation.}
A preferred traversal must go along the assigned direction of
any edge next to an edge of $M$. It cannot traverse two consecutive
edges against their directions, since at the common vertex
it would arrive on a low rank and depart on a high one.
Suppose both arcs of a cycle in $J$ are oriented from one
source to a different sink.
For a triangle a good sink excludes survival by \eqref{I:turn}.
For a longer cycle, if source and sink are nonadjacent then
each arc has length at least two, excluding both traversals.

We can also exclude \emph{one odd cycle} with edges of $J$ pointing
in both senses around it by our choice of numbering.
If it meets $M$, a neighbour of a middle edge fixes the only
possible traversal. Otherwise odd length gives two consecutive
edges pointing in the same sense, again fixing the only possible
traversal. Put the matching of an edge pointing against this
traversal first. Its tail rank is one, so arriving there along
it cannot be preferred. This choice is made after the orientation.

\section{Chords and balanced orientations}\label{I:tours}

We use a parity lemma to choose many sources and sinks at once.
Two chords on a circle cross when their endpoints alternate.

\begin{lemma}\label{I:chords}
Take finitely many distinct marked points on a circle, partitioned
into sets. In each set prescribe a nonbipartite graph of allowed
pairs. There may also be two extra points forming one fixed chord.
One can choose one allowed chord in each set so every chord,
including the fixed one if present, crosses evenly many others.
In fact if each graph is restricted to the edges of any one
of its odd cycles, the number of such choices is odd.
\end{lemma}
\begin{proof}
Work modulo two. For set $i$ take the family $X_i$ of incidence
vectors of edges of the specified odd cycle. Its size is odd and
its vectors sum to zero. Cut the circle between points and put
\[
 B_{ij}(x,y)=\sum_{p,q} x_p y_q [p\text{ precedes }q]
\]
for vectors on different sets, also allowing index $0$ with
$x_0$ the fixed chord if present. On chords this is symmetric
under exchange of the two arguments and sets since each chord has
two endpoints. It detects crossings, since only endpoints of the
second chord strictly between those of the first contribute.

Impose the parity conditions on the variable chords. The parity
of the number of solutions is
\[
 \sum_{x_i\in X_i\ \text{for all variable }i}
 \prod_{i\ \text{variable}}
 \left(1+\sum_{j\ne i} B_{ij}(x_i,x_j)\right).
\]
In the expansion represent each chosen bilinear factor by
the arrow $i\to j$. Each variable vertex has outdegree at most
one. A vertex of variable type and total degree one makes its
term vanish after summation, by linearity and the zero vector
sum of $X_i$. Degrees count arrows with multiplicity.

A term with an arrow to the fixed chord therefore vanishes,
since the total degree on nonisolated variable vertices is
strictly less than twice their number. Otherwise all nonisolated
vertices of a surviving term must have degree two, with one
incoming and one outgoing arrow. They form directed cycles.
If a cycle of length at least three occurs, reverse the one
containing the least index on such a cycle. This pairs off terms
of equal value. A two-cycle contributes the square of a crossing
indicator, equal to that indicator, which sums to zero over
one endpoint's family. The empty term alone contributes one.
The fixed chord also has even crossing degree since the sum of
all crossing degrees is even.
\end{proof}

\begin{lemma}\label{I:orient}
Let $\mathcal C$ be a family of edge-disjoint cycles in an even
graph $J$, meaning a graph with all degrees even. Remove their
edges, keeping all vertices, and decompose the rest into closed
trails. Include a trivial tour for each isolated vertex.
For each cycle use one of these choices.
\begin{enumerate}
\item Select two distinct vertices on it and mark one visit to
each, on possibly different trails. Call these the fixed marks.
\item On one trail mark visits to distinct vertices of the cycle
and specify a nonbipartite graph of allowed pairs among them.
\end{enumerate}
Count marks at the same visit with multiplicity. Suppose each
trail has zero or two fixed marks. Then $J$ has a
balanced orientation in which each cycle consists of two paths
directed from one vertex to another. These vertices form the
fixed pair in case 1 and an allowed pair in case 2.
\end{lemma}
\begin{proof}
On each trail use the cyclic order of its marks. Separate marks
at the same visit into consecutive positions in any order.
When two fixed marks occur join them temporarily by a single chord,
even if they come from different cycles. Use Lemma~\ref{I:chords}
on this circle. In the order of all chosen endpoints, the endpoints
of each chord now have opposite parities. Indeed the parity of
the number of intervening endpoints equals that of the number of
crossings.

Orient the pieces of the trail between consecutive chosen
endpoints alternately along and against the trail, using the
trail direction throughout if none are chosen.
This produces alternating excesses $+2,-2$ of outdegree over
indegree at the chosen positions. These are formal contributions.
The excess at a vertex is their sum over its visits.
In particular the two formal ends of a zero-length piece make
opposite contributions at one vertex, for a net excess of zero.

Make an auxiliary multigraph on the trails. Each fixed pair
joins the trails of its two marks, allowing loops.
Every nonisolated vertex has degree two, counting a loop twice.
Orient its cycles consistently, including loops and digons.
On each trail choose between the orientation just obtained
and its reverse so its outgoing fixed mark has positive excess
and its incoming one has negative excess. For a loop either end
can be designated outgoing. This is possible since its two marks
were paired temporarily. Each actual fixed pair now has opposite
signs, as does each pair chosen in case 2.
On each deleted cycle direct both arcs from the negative position
to the positive position to balance the graph.
\end{proof}

\paragraph{Ordering the matchings.}
The following lemma will allow some bad sinks in triangles.

\begin{lemma}\label{I:order}
On $s$ objects let at most $\lfloor s/2\rfloor$ requests be given,
each forbidding
\[
                   \operatorname{pos}(i)\le r<\operatorname{pos}(j)
\]
for specified distinct objects $i,j$ and an integer $r$.
There is a linear order satisfying all requests.
\end{lemma}
\begin{proof}
Induct on $s$, discarding vacuous requests and finishing if
none remain. Draw an arrow $i\to j$ per request. Place a
nonisolated sink first or a nonisolated source last if possible.
All its incident requests are satisfied and at least one
disappears. Apply induction to the remainder, lowering the other
thresholds by one when placing an object first.

Otherwise every nonisolated vertex has an outgoing arrow, so
there are at most $m$ such vertices for $m$ requests.
Put $L=\lfloor s/2\rfloor$. We can place all these vertices
together with enough isolated vertices in either the first $L$
or the last $L$ positions. Only thresholds with $r$ and $r+1$
both in the chosen interval matter. The sets of such thresholds
for the two intervals are disjoint. One interval thus has at
most $\lfloor m/2\rfloor\le\lfloor L/2\rfloor$ relevant requests.
Induct within it, shifting thresholds by its starting offset,
and fill the other positions with the remaining isolated vertices.
\end{proof}

\begin{theorem}\label{I:many}
Let $k\ge3$ and suppose there is a choice of the data
of Section~\ref{I:choices} satisfying the following conditions
simultaneously. Each candidate meeting $M$ is a triangle
with both endpoints of its middle edge good.
The candidates avoiding $M$ are pairwise edge-disjoint
and meet the conditions of Lemma~\ref{I:orient} in $J$,
using only pairs of nonconsecutive vertices on each cycle of
length at least five and allowing any pair on a triangle.
In each component of $J$ at most $2\lfloor s/2\rfloor+1$
candidate triangles avoiding $M$ have a vertex with $t_v\ge k-s$.
Then the lists suffice.
\end{theorem}
\begin{proof}
Use Lemma~\ref{I:orient}. Reverse all directions in a component
if necessary so that at most $\lfloor s/2\rfloor$ of its
specified triangles have a sink with $t_v\ge k-s$.
This works since a triangle has at most one bad vertex and
reversal interchanges source and sink. The longer candidates
are excluded in either case by Section~\ref{I:choices}.

On a triangle avoiding $M$ let the edges be $AB,BC,AC$ in
these directions, with tail ranks $\alpha,\beta,\gamma$
respectively. Both ranks at $C$ are at least $k+1-s$,
so survival requires $t_C\ge k-s$. Set $r=k-1-t_C$,
so $1\le r\le s-1$. The disjointness of ordinary sets counted
at different vertices gives $t_A,t_B\le r-1$. At $B$ the lower
rank is $\beta$, so $\beta\le r$ by \eqref{I:turn}.
At $C$ the smaller rank is $k+1-\max(\beta,\gamma)$,
forcing $\gamma>r$. Thus at $A$ we need $\alpha\le r$ too.
Forbid $\alpha\le r<\gamma$ by a request on the two matchings
of $AB,AC$, which differ at the outgoing copy of $A$.
Number the matchings separately in each component of $J$
using Lemma~\ref{I:order}.

For a triangle meeting $M$, an edge entering either endpoint
of the middle edge gives two ranks at least $s+1$ there,
excluding this good vertex by \eqref{I:turn}.
Otherwise both other edges point into the third vertex $C$.
If the triangle survives, both tail ranks are at most
$k-1-t_C$ by \eqref{I:turn} at the middle endpoints and the
disjointness bound. Thus both head ranks at $C$ are at least
$t_C+2$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:connected}]
For $k\le2$ there are no candidates. Otherwise use one Euler
tour per component of the graph remaining in the completion
after deleting the candidates. The vertices of the original
graph all lie in one such component. For each candidate mark
one visit to each of its vertices on that tour. The pairs at
distance two around an odd cycle of length at least five form
an odd cycle of allowed pairs. Thus case 2 of Lemma~\ref{I:orient}
applies throughout and Theorem~\ref{I:many} proves the result.
\end{proof}

\section{Two candidates avoiding the middle matching}\label{I:two}

Suppose there are exactly two candidates $A,B$, that $s\ge2$,
and that neither meets $M$. This includes even $k\ge4$.
We show that the lists suffice without any further restrictions.
Recall that $J$ is decomposed into $2s$ perfect matching classes,
so the two-edge cut property of Section~\ref{I:choices} holds in $J$.

\subsection{Edge-disjoint candidates}

Use one Euler tour per component of $R=J-E(A)-E(B)$, including
isolated vertices. We seek the choices of Lemma~\ref{I:orient},
requiring nonadjacency only on the first cycle and only if
it has length at least five. We may choose which cycle is first.
If the first cycle is a triangle, reverse the entire balanced
orientation if necessary to make its sink good. This excludes
the first cycle regardless of numbering. The second has edges
in both directions around it, so we can use the numbering
of Section~\ref{I:choices} to exclude it.

A component of $R$ meeting both cycles is shared. One meeting
just one is private. Every private component contains at least
two vertices of its cycle, since otherwise its cut in $J$
would consist of two incident edges.

If two shared components offer a nonadjacent pair on a longer
cycle, take that cycle first. If there are two shared components
and a triangle, we may take the triangle first. In either case
choose the two fixed pairs across the same two components,
one mark of each cycle in each component. This covers in
particular three or more shared components, since any three
vertices of a cycle of length at least five include a
nonadjacent pair.

Suppose there are exactly two shared components and neither
choice applies. Both cycles are long. On each, every vertex
in one shared component is adjacent around the cycle to every
vertex in the other. There are at most three such vertices
in total on each cycle, since a longer cycle does not contain
a four-cycle as a subgraph. Thus both cycles have private
components. Some one component contains a nonadjacent pair on
$A$. Otherwise each private component of $A$ contains exactly
two adjacent vertices of $A$, and each shared component contains
only one vertex of $A$, since two neighbours of a vertex of
$A$ are nonadjacent. This would give even length.
Choose that nonadjacent pair on $A$ and any pair on $B$ in a
private component of $B$, as fixed choices on different tours.

Finally assume there is at most one shared component.
Every component meeting a cycle contains at least two vertices
of it. Indeed if the only shared component met $A$ just once,
the union of all private components of $A$ would have precisely
the two incident edges of $A$ there as its cut in $J$.
The same holds for $B$. Some component contains at least three
vertices of $A$ by oddness. Choose a fixed pair there, nonadjacent
if $A$ is long. If $B$ meets any other component, choose its
fixed pair there. Otherwise $B$ lies wholly on the same tour.
Make $B$ the first cycle and use case 2 of Lemma~\ref{I:orient}
for it, with all three pairs for a triangle or the distance-two
pairs for a longer cycle. The pair on $A$ stays fixed. This
finishes the edge-disjoint case.

\subsection{Overlapping candidates}

If the cycles share an edge, they have the same two reserved
colours. Take a path of $B$ off the edges of $A$ between
successive visits to vertices of $A$. Its endpoints are distinct
since $B$ shares an edge with $A$. Exactly one arc of $A$
completes this path to an odd cycle. That cycle is another
candidate and hence equals $B$. Thus there are three internally
disjoint paths $P,U,V$ from $x$ to $y$ with $A=P\cup U$ and
$B=P\cup V$. Their lengths $p,u,v$ satisfy
$u\equiv v\not\equiv p\pmod 2$.

Call the direction from $x$ to $y$ forward on each path.
An excess at a vertex is its outdegree minus its indegree.
We orient unused even components by Euler circuits.
Reversing a directed trail transfers two units of excess from
its start to its end.

\paragraph{A long common path.}
Suppose $p\ge3$ and first remove just $P$.
The odd vertices $x,y$ are in one component.
If this component contains an internal vertex $w$ of $P$,
split an Euler trail from $x$ to $y$ at a visit to $w$,
orient both pieces out of $w$ and both parts of $P$ into $w$.
Otherwise each component containing an internal vertex of $P$
contains at least two, by the cut property. Choose two in the
same component. Direct $P$ forward except between the two,
and compensate their opposite excesses by reversing one segment
of an Euler circuit in their component. Orient the endpoint
component by an Euler trail from $y$ to $x$.

Now $P$ has edges pointing in both senses in at most three
runs. A run of at least two forces the only possible direction
of traversal along $P$ in either candidate. Put the matching
of an oppositely directed edge first to exclude both.
This suffices for $p\ge4$, and also for $p=3$ in the first
construction. In the remaining $p=3$ case the two internal
vertices lie together behind a cut in $J$ consisting of the first
and last edges of $P$. Their component contains no vertex of
$U$ or $V$. Whenever $P$ is directed forward its first and last
edges get the same final split-graph matching number.
Indeed each perfect matching
of the split graph uses equally many edges entering and leaving
this component, since the numbers of incoming and outgoing
copies in it are equal.

\paragraph{Removing all three paths.}
We have $p=1,2$ or the remaining $p=3$ case.
Remove $P,U,V$ from $J$, leaving $R$ with its two odd vertices
$x,y$ in one component $K$. Any other component meeting the
paths contains at least two internal path vertices by the cut
property.

If $p=2$ and one of $U,V$ has length one, one candidate is a
triangle. Direct $P$ into its internal vertex $w$. For $w\in K$
direct $U,V$ uniformly in opposite senses and split an Euler
trail of $K$ at $w$ with both halves pointing out of $w$.
Otherwise $w$ shares a component with an internal vertex $h$
of the other arm. Direct that arm out of $h$ towards both ends
and use an Euler circuit segment reversal there to balance
$h,w$. Direct the one-edge arm forward and use a trail in $K$
from $y$ to $x$. In either case $P$ itself has edges pointing
both ways. Reverse the orientation if necessary to give the
triangle a good sink and exclude the other cycle by numbering.

We may now suppose $u,v\ge2$. Orient $P$ forward and take an
Euler trail in $K$ from $y$ to $x$. Together these balance.
The following constructions orient the arms $U,V$.

\paragraph{Two sites on one arm.}
Suppose a component other than $K$ contains two internal
vertices of $U$, required to be nonadjacent on $U$ if $p$ is
odd. Orient $V$ forward and $U$ backward except on the interval
between the two sites, which points forward. Balance the sites
by reversing a segment of their component's Euler circuit.

For $p=2$, both $P$ and $V$ have length at least two, excluding
$B$ in either sense. Exclude $A$ by numbering.
For $p$ odd the forward interval on $U$ has length at least two,
excluding traversal of $U$ backwards. Traversal forwards would
use the first edge of $U$ against its direction immediately
after using the first edge of $P$ against its direction.
This excludes $A$, and we exclude $B$ by numbering.
The same construction works with the arms exchanged.

\paragraph{One site on each arm.}
Choose internal vertices $h$ of $U$ and $j$ of $V$ in one
component of $R$. Make one a source on its arm and the other
a sink. Outside $K$ either choice works, by reversing an Euler
circuit segment. In $K$ take the earlier selected visit on
the trail from $y$ to $x$ as source and the later as sink,
reversing that segment for compensation. At each of $x,y$
one arm enters and one leaves.

If either arm has at least two successive forward edges, its
cycle is excluded independently of numbering. Traversing that
arm backwards violates the consecutive-edge test. Traversing
it forwards uses a backward-pointing edge at $x$ or $y$
next to an edge traversed backwards on $P$. Exclude the other
cycle by numbering.

If $p$ is odd and both forward portions have length one, put
the matching containing the first and last edges of $P$ last.
They are identical or have the same number as proved above.
Traversing either arm forwards remains impossible.
Traversing the arm with a one-edge forward prefix backwards
would arrive at $x$ with a smaller tail rank than the departing
edge of $P$, since both edges point out of $x$ and $P$ has
tail rank $s$. For the arm with a one-edge forward suffix the
backwards traversal would depart $y$ with a higher head rank
than the arriving edge of $P$. This excludes both candidates.

\paragraph{Existence of the sites.}
Suppose the construction with two sites on one arm is unavailable.
If some component outside $K$ meets both arms internally, use
one site on each there. For $p=2$ both arms have odd length at
least three, so we can choose the longer side at $h$ as forward
by choosing its role. For odd $p$ either choice works.

Otherwise no component outside $K$ meets both arms internally.
For odd $p$ the internal vertices of $P$, if any, are in the
separate component described earlier. Thus each component
outside $K$ meeting an arm internally has exactly two consecutive
internal vertices on that arm. Each arm has an odd number of
internal vertices, so both meet $K$ internally and we can
use the trail there.

For $p=2$ any component outside $K$ meeting an arm internally
contains just one internal arm vertex and must also contain the
unique internal vertex of $P$. Thus at most one internal arm
vertex in total is outside $K$. Each arm has at least two
internal vertices, so both meet $K$ internally and one has at
least two distinct internal vertices there. Fix a visit to one
internal vertex of the other arm. Among the two choices on the
first arm at most one can give two forward portions both of
length one. Indeed the fixed vertex can give a single forward
edge for at most one role, forcing the opposite role for the
variable vertex. Only one position on its arm can then give
a single forward edge. Use the other choice.
This finishes the proof for two candidates avoiding $M$.

\section{Two candidates and an odd number of classes}\label{I:odd}

It remains to consider $k$ odd. Two triangles were treated in
Section~\ref{I:choices}. We prove the assertion for any two
candidates $A,B$ when $k\ge5$. If one matching class of the
given colouring misses both candidates, take it as $M$ and
apply Section~\ref{I:two}. Thus assume every class meets their
union. We again work with the classes in the regular completion.

\paragraph{At least seven classes.}
Let $B$ use at least four different classes, interchanging $A,B$
if necessary. Choose on $A$ an edge whose two neighbours have
distinct classes $a,b$. Such an edge exists since a sequence
of period two on an odd cycle is constant if read cyclically.
Use its class for $M$. Orient $J$ by pairing its classes and
orienting each component of each pair consistently. We use
these pairs only to choose a balanced orientation. The matching
numbers giving the final ranks are chosen afterwards on the
split graph.

At least three different classes on $B$ are outside $M$.
Choose one of them $c$ different from $a,b$ and another $d\ne c$
among the three. Pair $c$ with a class of $J$ outside $a,b,c,d$,
and put $a,b$ in different pairs among the remaining classes.
There is room since $k-1\ge6$. Make the two neighbours of the
chosen middle edge on $A$ point in opposite senses around $A$,
excluding its preferred traversal.
After fixing the pair of $d$ as well, orient the pair of $c$
so a specified $c$ edge on $B$ points in the opposite sense
around $B$ from a specified $d$ edge there. Section~\ref{I:choices}
allows us to exclude $B$ by numbering. The argument permits
overlap because the pair of $c$ contains neither protected
class on $A$.

\paragraph{Five classes.}
Fix a reference traversal of each cycle. Write down the class
of each successive edge on each cycle, making two cyclic words.
A transition is an unordered pair of successive classes.
In each word the graph of transitions with odd multiplicity
has even degrees, as each occurrence contributes two incidences.
Its edge count is odd. By splitting into cycles it contains
a triangle or a pentagon.

We first give a useful case when $A,B$ are edge-disjoint.
Suppose a class incident to an odd transition on $A$ misses $B$.
Some occurrence of the class on $A$ has two different neighbouring
classes, since otherwise all its transitions would be even.
Take this class as $M$. Put the two neighbour classes in
different pairs and orient them in opposite senses on $A$,
excluding $A$ as above.

If $B$ already has edges in both senses we finish by numbering.
Otherwise temporarily delete the directed cycle $B$ from $J$.
The rest is balanced, and every component meeting $B$ contains
at least two of its vertices by the two-edge cut property.
One component contains at least three by oddness.
Mark visits to three distinct such vertices on a directed
Euler tour in that component. Some one of the three segments
between successive marks avoids both protected neighbours on
$A$. Reverse this segment and the directed return arc of $B$.
This reverses a directed closed trail, preserving balance and
both protected directions. Now $B$ has edges in both senses,
so numbering finishes the argument.

\paragraph{Comparisons of signs.}
For each of the ten unordered pairs of classes $P$, fix reference
cyclic orientations on the components of the union of its classes.
The sign of an occurrence in $P$ on a candidate is $+1$ or $-1$
according as the edge points along or against that candidate's
reference traversal. Its sign refers to $P$ alone.

Use two disjoint pairs $P,Q$, with the remaining class $m$ in
the middle. We may reverse the orientations of all components
of $P$ or of $Q$ independently. An occurrence in $P$ on $A$
\emph{forces} a traversal sense if a neighbour there belongs to
$P$ or to $m$. In the former case the two adjacent edges follow
the same orientation around $A$. In the latter we use the
middle-edge observation of Section~\ref{I:choices}. In either case
a preferred traversal must follow that occurrence, independently
of the final numbering.

Assume for a contradiction that none of these constructions
excludes both cycles. Whenever $P,Q$ each have a forcing
occurrence on $A$ and each meets $B$, we obtain the following.
\begin{enumerate}
\item All forcing occurrences of $P$ on $A$ have the same
reference sign, and likewise for $Q$. Otherwise $A$ is already
excluded under either reversal and we can put two edges of $B$
in opposite senses and exclude it by numbering.
\item All occurrences of $P$ on $B$ have the same reference
sign, and likewise for $Q$. Indeed make the two forcing signs
on $A$ disagree. All nonmiddle edges of $B$ must then point
in the same sense, or again numbering finishes.
\item Write $a_P(m)$ for the common reference sign of the
forcing occurrences on $A$, and $b_P$ for the common reference
sign on $B$. Then
\[
                       a_P(m)b_P=-a_Q(m)b_Q .
\]
Indeed reversing a pair preserves its product, and after the
chosen reversals the signs disagree on $A$ and agree on $B$.
The set of forcing occurrences can depend on $m$, whereas the
occurrences used to define $b_P$ depend only on $P$.
\end{enumerate}

\paragraph{Choice of the first word.}
If the cycles are edge-disjoint, take as $A$ one using at
least four classes, if possible. In the absence of the useful
case above in either order, each class incident to an odd
transition on either cycle occurs on the other. Thus both
cycles cannot use just three classes. Indeed on three classes
the odd transitions form a triangle, so their class sets
would agree, contrary to use of all five classes.

If they share edges, take the three-class cycle as $A$ if
there is one. If the cycles share edges and neither uses just
three classes, both use at least four.
If the odd transitions on $A$ contain a pentagon, every pair
of its consecutive classes meets $B$, by the preceding cases.
Use the five edges of this pentagon as pairs. Any two disjoint
ones can be compared, using their own internal transitions
on $A$ as fixed forcing witnesses. Each pair has a fixed
product sign. The disjointness graph of the five pairs is
a five-cycle, on which opposite signs across every link
are impossible.

\paragraph{A triangle of odd transitions.}
Relabel this triangle on $A$ as $T=\{1,2,3\}$, with outside
classes $4,5$. Write $ij$ for the pair of classes $i,j$.
For distinct $i,j$ in $T$ compare $i4$ and $j5$, putting the
third member of $T$ in the middle. Both pairs force by the
transitions to that middle class on $A$. Both meet $B$.
Indeed this is automatic if $B$ uses at least four classes.
In the edge-disjoint case each member of $T$ occurs on $B$.
When $A$ uses just $T$, both $4$ and $5$ occur on $B$.

We verify that each of the six pairs has one product sign
for these comparisons. Write $P=ix$ with $i\in T$ and
$x\in\{4,5\}$, and write $j,l$ for the other members of $T$.
Its sign on $B$ is fixed by assertion 2. We need agreement of
the forcing signs on $A$ for middle classes $j,l$.
If $P$ has an internal transition on $A$ use it for both.
Otherwise for each occurrence of $i$ on $A$ join its two
neighbour classes in an auxiliary multigraph on the three
classes outside $P$, allowing loops. The degrees at $j,l$ are
odd, so they lie in the same component. For each middle class
on a path between them, the complementary pair forces on $A$
by the transition $jl$, either internal or with this middle
class. It meets $B$ automatically when $B$ uses at least four classes.
In the edge-disjoint case it contains a member of $T$ and all
members of $T$ occur on $B$. In the remaining case $A$ uses
only $T$, so the linking path uses just $j,l$ and the
complementary pair contains the other outside class.
Thus assertion 1 applies at each step. Each auxiliary edge
comes from a single occurrence of $i$ forcing for either
endpoint as middle class. This proves the agreement.

The comparisons $i4,j5$ for $i\ne j$ in $T$ form a six-cycle.
Their alternating product signs make $c4$ and $c5$ opposite
for every $c\in T$.

If $A$ uses a class outside $T$, choose a maximal run of
$T$ letters of length at least two, which exists since $12$
is a transition. At its end read $j,c,4$, interchanging $4,5$
if necessary. Write $l$ for the third member of $T$.
The occurrence of $c$ forces for $c4$ by the internal transition
and for $c5$ with $j$ in the middle. The very same occurrence
forces for both pairs in comparisons against $jl$, using
the internal transition or the middle class $4$ respectively.
Here $jl$ meets $B$ by the choice of the first word, and
its internal transition gives the same product sign in both
comparisons. Thus $c4,c5$ have equal product signs, a
contradiction.

Finally, if $A$ uses only $T$ then $A,B$ share an edge.
Let $c$ be the class of such an edge. It has a neighbour on
$A$ in $T$ different from $c$. Put that neighbour class in
the middle in the six-cycle comparisons involving $c4$ and
$c5$. The shared edge itself then witnesses each product,
using the very same edge on both cycles. Its relative traversal
sense between $A$ and $B$ is independent of its pair orientation,
again giving equal products. This proves the five-class case.

Together Sections~\ref{I:resid}, \ref{I:choices}, \ref{I:two} and
\ref{I:odd} prove Theorem~\ref{I:main}.

\section{Restricted edge lists on bridgeless cubic multigraphs}\label{L:sec1}

All graphs are finite loopless multigraphs unless specified otherwise.
Parallel edges are distinct and a parallel pair forms a cycle
of length two. A cycle repeats no vertices except for the return
to its start. Let $G$ be a connected cubic graph.
A cut is the set of edges between a nonempty proper set of vertices
and its complement. Call it cyclic if both sides contain cycles.
The graph is cyclically $s$-edge-connected if every cyclic cut has
size at least $s$. We say simply $s$-edge-connected if every
cut has size at least $s$.

Give each edge $e$ of a subgraph $D$ of $G$ a finite set $L(e)$
of at least three colours. A proper list edge colouring assigns
one listed colour to each edge, distinct on incident edges.
Partition the colours into ordinary and reserved colours. Assume that
\begin{itemize}
\item for each ordinary colour the edges listing it form a bipartite graph,
\item each edge lists at most two reserved colours.
\end{itemize}
A \emph{candidate} is an odd cycle of $D$ whose edges all have lists of
size three containing the same pair of reserved colours. Count
cycles by edge set, globally over all pairs.

\begin{theorem}\label{L:main}
Suppose $G$ is bridgeless. If there are at
most two candidates, then $D$ admits a proper list edge colouring.
\end{theorem}

In particular the same conclusion holds for any $D$ admitting
a proper three-edge colouring, with the same list hypotheses.
Take a disjoint copy of $D$ and join each vertex to its copy
once in each missing colour of the three. Each edge of the
cubic completion lies in a cycle alternating its colour with
a second colour, so every component is bridgeless. Apply the
theorem componentwise with lists only on the original edges.

A \emph{change} on a candidate is a vertex where the two cycle edges
have different ordinary colours in their lists. At such a vertex
call the third edge in $G$ the \emph{spoke}. Write $N[v]$ for a
vertex $v$ together with its neighbours. A \emph{shore} is
one side of a cut, and an exit of a vertex set is an edge of its cut.
For bipartite colour supports Fleiner~\cite{Fleiner}, developing
Galvin's method, uses pairs of matching
classes in a given edge colouring to construct preferences and
assigns colours by stable matchings. Here a perfect matching of
the cubic graph supplies the preferences, even when its complementary
cycles are odd. In the two-candidate case we will also use an edge set
having degree three at one or two changes and degree one elsewhere.
At such a change we can use a cyclic preference because no
ordinary colour occurs on all three edges. The proof includes the stable assignment
and the count of preferred neighbours.

We split the graph at cuts of size two and three. The original
list assignments stay on the original graph. The pieces control
which local preferences we can prescribe simultaneously. If the
lists fail, all changes on both candidates must lie in one
nonbipartite piece. There we compare five-edge cuts obtained
from Tutte's theorem. A final matching would require incompatible
arrivals at two changes on the same candidate.

\section{Perfect matchings and cuts}\label{L:cuts}

In the first two assertions of Lemma~\ref{L:match} we allow any
connected bridgeless cubic graph. Odd shores have odd cut size,
hence at least three. For all other matching and cut results
in this section use a simple cyclically four-edge-connected
connected cubic graph. Write $\delta(Q)$ for the cut of a vertex set $Q$.
A forest shore on $n$ vertices with $c$ components has cut
size $n+2c$, by summing degrees. Thus in the cyclically four-edge-connected
case a cut of size three has a singleton shore.
In that case an even shore has cut size at least four.

For matching existence we may suppress parallel copies,
retaining multiplicities in cut counts.
By Tutte's theorem~\cite[Theorem IV]{Tutte}, if a graph of even order
has no perfect matching, deleting some vertex set $X$ leaves at
least $|X|+2$ odd components. Here an odd component has odd order,
and the extra unit in the bound follows by parity.
We sum the cut sizes of these components in $G$.

\begin{lemma}\label{L:match}
Every edge of $G$ lies in a perfect matching and any two edges can
be simultaneously avoided by a perfect matching. Suppose $x,y$
are distinct edges and every perfect matching containing $x$ also
contains $y$. In this last assertion assume also cyclic
four-edge-connectivity. Then the vertices can be partitioned into two parts
so that $x,y$ are the only edges internal to the parts, one in each.
\end{lemma}
\begin{proof}
Delete either the endpoints of one edge or just two edges.
If the resulting graph had no perfect matching, the cut sum above
would be at most $3|X|+4$. In the first case the two deleted
vertices have at most four incident edges going elsewhere. In the
second case count each deleted edge at most twice. Both bounds
contradict the lower bound $3|X|+6$.

For the last assertion $x,y$ are disjoint by existence. Delete the
ends of $x$, obtaining a graph with a perfect matching. Then delete
$y$, destroying all perfect matchings. For the resulting witness $X$,
restoring $y$ must merge two of the odd components, since otherwise
there are still too many. The cut sum is now at most $3|X|+6$,
allowing two incidences of $y$. Equality holds and each odd
component has cut size three. Its complement contains the ends of
$x$, so the component is a singleton. All the incidences counted
from $X$ and from the ends of $x$ apart from $x$ itself go to
these singletons. Hence there is no even component by connectivity.
Take one part to be $X$ together with the ends of $x$ and the other
to be the singletons.
\end{proof}

Call an edge set with degree three at $v$ and one elsewhere a
\emph{factor centred at $v$}. It consists of the three incident
edges and a perfect matching of $J=G-N[v]$.

A graph is factor-critical if removing any vertex leaves a perfect
matching.
\begin{lemma}\label{L:centre}
Suppose $G$ is nonbipartite and cyclically
four-edge-connected. A factor centred at $v$ exists for
each $v$. If $h$ is an edge of $J$ used by every such factor,
then at least one of the following holds.
\begin{enumerate}
\item There is a partition with only $h$ and one other edge
internal, one in each part.
\item There is a set $U$ disjoint from $N[v]$ inducing a connected
factor-critical graph of order greater than one, with a cyclic cut
of size five. Outside $U$ there are two parts $W,Y$, with $v$ in
$W$ and its neighbours in $Y$. All edges there go between the parts
and all exits from $U$ end in $Y$, with just one exception in total. The edge
$h$ joins two vertices of $W$ or goes from $U$ to $W$.
Every factor centred at $v$ uses exactly one exit of $U$.
Also $|Y|=|W|+1$ and $G[U]$ has no bridge.
\end{enumerate}
\end{lemma}
\begin{proof}
If $J$ had no perfect matching, its witness $X$ would give a cut
sum at most $3|X|+6$, since the three neighbours of $v$ each
contribute at most two. Equality again forces all odd components
to be singletons and exhausts the available incidences. There
is no even component. The vertices in $X$ and the neighbours of
$v$ form one part of a bipartition of $G$, a contradiction.

Under the forced edge hypothesis take $X$ inclusion-maximal
among the witnesses for $J-h$ and apply the count.
Again $h$ joins distinct odd components after deleting $X$.
The upper bound $3|X|+8$ leaves two units beyond the lower
bound. There are exactly $|X|+2$ odd components. No even component
is possible, since its cut would need at least four more incidences.
All odd components are singletons except possibly one with cut
size five. Put $Y=X\cup N(v)$, where $N(v)$ is the open neighbourhood,
and put $v$ with the singletons in a set $W$.

If all components are singletons, the unused two incidences in
$Y$ give one internal edge there, with only $h$ internal in $W$.
Otherwise let $U$ be the exceptional component. All incidences
are accounted for. In particular $Y$ is independent, $W$ is
independent after deleting $h$, and the edges out of $U$ other
than $h$ go to $Y$. There are $|X|+1$ singleton components, giving
$|Y|=|W|+1$.

The graph $G[U]$ is factor-critical by maximality. Indeed if
removing $u$ from it left no perfect matching, take a Tutte witness
$Z$ in $G[U]-u$. Adding $u$ and $Z$ to $X$ replaces one odd
component by at least $|Z|+2$, a contradiction. In particular
$G[U]$ is nonbipartite since deleting a vertex in either part
of a nontrivial connected bipartite graph cannot always leave
equal part sizes. It has no bridge, since removing the endpoint
on the even side of a bridge would strand the odd side. The
complement of $U$ contains $N[v]$ and so cannot be a forest with
cut size five.

Each perfect matching of $J$ uses $h$. The $|X|$ odd components
missed by $h$ must each match at least once to $X$. This exhausts
$X$, giving exactly one matching exit at each odd component.
\end{proof}

We will often apply Hall's theorem to a balanced bipartite graph.
Recall the short proof. From an unmatched vertex of the first part
in a maximum matching, follow unmatched edges to the second part
and matched edges back. All reached vertices of the second part are
matched, by maximality of the size and reversal of an augmenting
path. The reached first part thus has fewer neighbours than vertices.
This proves the criterion. Strict surplus for every nonempty proper
subset of the first part allows prescribing any one edge by deleting
its ends and applying the criterion.

For a bipartite induced region with parts $S,Y$, take nonempty
$X\subseteq S$ and let $N$ be its neighbours in $Y$, possibly
omitting some edges. If $t$ incidences from $X$ go outside $N$,
then
\begin{equation}\label{L:count}
 |\delta(X\cup N)|=3(|N|-|X|)+2t
\end{equation}
when the shore is proper.
Here we assume cyclic four-edge-connectivity. In particular if every edge of $X$
goes to $N$ and the complement has at least two vertices, then
$|N|\ge |X|+2$.

\section{Ordinary assignments}

We return to the original bridgeless $G$. In matching existence
tests we may ignore parallel copies, retaining them for all
cut counts. In preference comparisons and colour assignments
we keep them distinct throughout.
Call a change qualified if its spoke is missing from $D$ or lists
at least two ordinary colours. Let $M$ be an edge set with
degree one everywhere except at up to two qualified changes,
called centres, where its degree is three. We use at most one
centre per candidate, each off the other candidate. We first
use perfect matchings, with no centres. Orient each cycle of $G-M$ independently. At each
noncentral vertex prefer the outgoing edge, then the edge in $M$,
then the incoming edge, with ranks $1,2,3$ in that order.
At a centre use either cyclic preference on the three edges,
so each beats one and loses to one. Restrict the comparisons
to $D$. Each edge has at most two better competitors in total
at its ends. For edges in $M$ each endpoint contributes at most
one, including a possible centre.

Use each ordinary colour once in any order. On the still uncoloured
edges listing it, use the restricted comparisons. These are strict
linear orders even at the centre, since its two candidate edges
list different ordinary colours. Give this colour to a stable
matching, meaning that each remaining edge in this support
has an endpoint matched along a preferred edge. For the Gale--Shapley argument,
in the bipartite support let free vertices on one side propose
in order, at most once along each edge. Receivers keep their
best offer so far. When no free vertex can propose, rejected
edges have better matches at the receivers, and unproposed edges
have better matches at the proposers.

Call the remaining uncoloured edges blank. Let $b(e)$ count
the better blank incidences at the two ends of a blank edge
$e$ together and let $z(e)$ count its reserved colours.
Each of its ordinary colours has been used on a distinct better
competitor. Thus
\[
 b(e)\le 2-(|L(e)|-z(e))\le z(e)-1\le1.
\]
The count uses strict comparisons, excluding the edge itself
from both sets in display (1) of the EGRES version of~\cite{Fleiner}. Every blank edge has a reserved colour. At each
noncentral vertex at most two edges are blank by the linear order.
Three blank edges at a centre would each have a better blank
competitor, forcing lists of size three with just one ordinary
colour each, contrary to the spoke condition.

Each nonempty blank component is a path or a cycle. On a path
with $n$ edges the sum of $b(e)$ is $n-1$, one for each internal
vertex. Thus at most one edge has a single reserved entry. Colour
that edge first if present, and extend greedily in both directions.
On a cycle the sum is $n$, so all inequalities are equalities.
If consecutive reserved pairs differ, start one of those edges with
a colour absent from the next one and proceed greedily the long way
around to that next edge. Equal pairs alternate on an even cycle, including a parallel pair.
Thus failure requires a wholly blank candidate.

On such a candidate a traversal must prefer the departure to the
arrival at every site. Indeed each edge has one better blank
competitor at just one end, and directing it towards that end
gives this traversal. In particular it follows every edge outside
$M$ in its assigned direction. Each candidate has such an edge
since it has a noncentral vertex. Each blank candidate edge
has exactly one better coloured competitor, bearing its unique
ordinary colour by equality.

At a noncentral change on a blank candidate the departure
must have rank 1. Otherwise the two ranks are 2 and 3, and the
first edge at that vertex would have to supply both different
ordinary colours. If the spoke is in $M$, it must supply the
name of the arrival, since then the two ranks are 1 and 3.

\subsection{Where changes can occur}

Assume henceforth there is no list colouring. Every candidate
has at least two changes, since a common ordinary colour would
have nonbipartite support. With a perfect matching we may prescribe
any order at a single vertex by using Lemma~\ref{L:match} to put
the second edge in $M$ and orienting the complementary cycle there.
Thus a single candidate is impossible, by prescribing ranks 2 and 3
at a change. There must be two candidates $A,B$.

Changes of either lie off the other. Indeed edge-disjoint cycles
are vertex-disjoint by the degree bound. Cycles sharing an edge
have the same reserved pair. Take a segment of $B$ outside the
edges of $A$ between successive visits to $A$. The endpoints are
distinct, and exactly one arc of $A$ completes the segment to
an odd cycle. That candidate must be $B$. Thus $A,B$ consist of
a common path $P$ and two private paths, all internally disjoint
with the same ends. A change internal to $P$ would exclude both
cycles by the same rank prescription. At either endpoint of $P$
give the common edge rank 3 and an edge with a different ordinary
colour rank 2 if there is one. This excludes the cycle containing
both by the change condition. On the other cycle the rank-2 edge
would have to pay the colour on the common edge, impossible.
This proves the assertion.

\section{Passing comparisons through three-edge cuts}

We describe an auxiliary construction for a simple cubic graph
of cut minimum three, denoted temporarily by $G$. It will also
be used after removing two-edge cuts. Call a cut of size three nontrivial if neither shore is a singleton.
Its edges have distinct ends on each side, since moving a vertex
meeting two cut edges to the other side would decrease the cut.
Split at such a cut by contracting each side in turn to a new
vertex, called a marker, discarding loops. Both graphs are simple,
cubic and smaller, and have cut minimum three by lifting cuts.
Repeat until there are no nontrivial cuts of size three. This gives
a tree of cyclically four-edge-connected pieces. Each split replaces
a node by two adjacent nodes, keeping old markers on their respective
sides with their incident tree edges. Ordinary vertices of the
original graph will be called real.

At each join record the correspondence of the three edges, or ports,
at the two markers. An edge in a piece represents a particular
original edge. It can run through several joins, including along
an edge joining two markers. The projection of an original cycle
is obtained by splitting it at each cut it crosses. It uses two
edges of such a cut, giving a cycle through each new marker.
Otherwise it stays on one side. Thus its nonempty projections are
simple cycles on a connected subtree of pieces. A piece with no
real vertices on the cycle can still have a projection. Changes
always refer to the original lists at real vertices. When a previous reduction
has replaced a spoke by an auxiliary edge, we use the actual
list at the original incidence of the change.

\paragraph{Selecting edges.}
Take local perfect matchings, or allow degree three at specified
real centres or markers and degree one elsewhere. At paired
markers require the same selections. Where just one port is
selected, orient the complementary cycles so the other two
ports have opposite directions at corresponding ends across
the join. The comparisons then glue, as one sees by undoing
the splits in reverse order. The resulting edge set in $G$
has degree three just at the real centres. In particular a
choice at one piece using a single selected port at each
marker extends through all branches, by Lemma~\ref{L:match} for
the incoming edges and by choosing directions of the cycles
at the incoming markers. Simultaneous reversal reverses both
unselected ports. Every blank traversal follows all unselected
edges of every projection in their assigned directions.

Here are three ways of excluding a candidate while retaining
the option of simultaneous reversal.
\begin{enumerate}
\item Give two unselected edges opposite senses along a projection.
\item Use a real qualified centre on the cycle. A single unselected
edge fixes its possible traversal. After the directions are set,
prefer the arrival to the departure there by the cyclic comparison.
\item At a join crossed by the cycle between two nonbipartite pieces
use factors centred at the two facing markers by Lemma~\ref{L:centre}.
All three edges of the cut are selected. With single ports on the
other joins and no real centres this gives a perfect matching of $G$.
The cycle has unselected edges on both sides, since each end of a
crossing edge is already matched. Orient them inconsistently on the
two sides, which have no common complementary cycle.
\end{enumerate}
If one candidate is so excluded, the other has to be blank for
both choices of direction and every ordinary order. In particular
at each of its changes the spoke must be selected and must list
both ordinary colours, since the traversal reverses, and a selected
cycle edge at a change would have to arrive. Hence all these
changes qualify. Equally, if we can select a cycle edge at a
change of the other candidate we can finish by making that edge
depart.

\paragraph{Two choices at a site.}
In a piece consider two different sites, meaning vertices that
may be markers. Record which choices at them can occur together
in a perfect matching. Every choice at one site is possible.
If selecting $x$ at the first forces $y$ at the second, then
either $x=y$ or Lemma~\ref{L:match} gives a partition with only
$x,y$ internal, one in each part. In the latter case the parts
have equal sizes by cubic degrees. Counting incidences in a
perfect matching shows that selecting either edge forces the other.
In particular two choices cannot reduce to one as we pass through
a piece. Thus two possible matching ports propagate as at least
two choices at any specified real vertex in the branch, using one
selected port per join. At each step all off-path branches accept
the prescribed choices. We need this observation only for the
extensions using one selected port per join along the path.

We will also use two facts about a distinct pair $x,y$ related
in this way. The piece is nonbipartite, since comparing the
partition with a bipartition would give a cut of size two.
Indeed the symmetric difference of the internal edge sets of
any two partitions is a cut if nonempty, by taking the vertices
whose part changed. This also shows that for fixed $x$ there
is at most one such distinct $y$. Finally a factor centred
at an endpoint of $x$ misses $y$, by the two excess selected
degrees on the side of $x$.

\section{Bipartite pieces}

\paragraph{A square switch.}
Suppose four consecutive vertices forming a square in a piece
are matched on alternate square edges. Keeping all other
matching choices fixed, we can choose between the two alternating
pairs and orient complementary cycles to disagree along the
square. To see this, remove the two unselected square edges
from the complementary cycles. The remaining paths pair the four
vertices, independently of the choice of alternating pair.
If a path joins positions of the same parity around the square,
the two unselected square edges cannot point coherently along it.
Otherwise the pairing is itself one alternating pair. Leave that
pair unselected. Its edges lie on distinct complementary cycles,
so we can orient them in opposite senses.

\begin{lemma}\label{L:bip}
Suppose a candidate projects to a cycle $C$ in a bipartite piece
$H$. At any specified vertex of $H$, at least two matching choices
permit exclusion by opposite senses along $C$, except possibly
when $H=K_{3,3}$, $C$ is a square and the vertex is outside $C$.
Even then choosing the edge between the two outside vertices
permits this exclusion.
\end{lemma}
\begin{proof}
Two disjoint edges of $H$ extend to a perfect matching.
Indeed after deleting their endpoints any nonempty subset
of the remaining first part had two extra neighbours originally
by \eqref{L:count}, since the complement of the set together
with its neighbours contains the two removed first-side vertices.
Hall applies.

For length at least six put the first and fourth edges of $C$
in a perfect matching. Split the remaining even cycles into
two other perfect matchings. Either of these last two may serve
as the selected set. Direct the first matching from left to right
and the remaining unselected matching from right to left.
The two specified edges point in opposite traversal senses
by their opposite position parities.

For a square $abcd$ we first show that selecting $bc,da$ can work.
Delete the square to form a balanced exterior with two exits
at each part. Take a red matching consisting of the two exits
at $a,b$ and a perfect matching on the remaining exterior vertices.
Indeed the deleted exterior ends are on opposite sides. For a
nonempty subset of the remaining first side at most one original
incidence goes to the square. By \eqref{L:count} it had at least
one extra neighbour in the exterior before losing the second-side
vertex. This proves Hall's condition.

Remove the red edges in the exterior, keeping the two exits at
$c,d$ as pendant edges. The exterior vertices now have degree
two. The path with ends $c,d$ has odd length. Alternate blue
and green on it and the remaining even cycles, with both end
edges blue. Complete red by $cd$, blue by $ab$, and green by
$bc,da$. Select green and direct red and blue in opposite
bipartition directions. This gives disagreement on the square.
Rotation gives the other choice, proving the assertion for
vertices on the square.

Any perfect matching of the exterior gives an exclusion by
the square switch. If an exterior edge is forced in every such
matching, remove it and take a deficient Hall set $X$ with
neighbourhood $N$. At most three incidences from $X$ miss
$N$, counting the two exits and the removed edge. Thus
$|N|=|X|-1$, all three incidences are used and $N$ is
saturated by edges from $X$. The shore $X\cup N$ has cut
size three and must be a singleton since the other side
contains the square. Adding this vertex to the square gives
another cut of size three. The other side must be a singleton,
giving $K_{3,3}$. Here selecting the exterior edge pairs square
vertices of like parity by the exterior paths. Otherwise no
edge is forced and at least two exterior matching choices occur
at each outside vertex.
\end{proof}

\section{Cuts of size two}\label{L:caps}

In a bridgeless cubic graph the shores of a two-edge cut are
connected, and its endpoints on either side are distinct.
A disconnected shore or a common endpoint would give a bridge.
On each side add one edge, called a cap, between the endpoints
on that side. The capped graphs are again cubic and bridgeless.
A cycle witnessing that a retained edge is not a bridge can
be shortened through the cap, and the cap itself is on a cycle
by connectivity.

Matchings or factors on the two sides glue if both caps are
selected or both omitted. If selected, use both cut edges and
keep the complementary orientations independent. If omitted,
join the two complementary cycles through the caps, reversing
one side if needed. Each choice on one side extends by a
perfect matching on the other with the required cap status,
by Lemma~\ref{L:match}. Local comparisons at retained vertices
pass to their original incidences.

\paragraph{Excluding a whole candidate.}
Suppose one capped shore contains an entire original candidate
$B$. We can exclude it there while retaining the option of
simultaneous reversal, choosing any necessary central comparison
after the directions have been settled. We use a perfect matching
or a factor centred at a qualified change of $B$.

Indeed if $B$ crosses a further two-edge cut, put one cut edge
in a perfect matching. Both are selected by parity, since either
side has even order. There is an unselected edge of $B$ on
each side and the directions can disagree independently.
If $B$ lies wholly on one side, cap again on that side and
repeat. All choices lift back. The cycle retains all its own
edges and vertices. A spoke represented by a cap still uses
the original list at the change.

Eventually if needed we reach a cubic graph of cut minimum
three. This graph is simple, since a parallel pair would
give a cut of size at most two around its endpoints, unless
there are only two vertices, impossible for a graph containing
$B$. Use the preceding decomposition along three-edge cuts.
A visited bipartite piece suffices by Lemma~\ref{L:bip}.
If several pieces are visited, all nonbipartite, we may select
all three edges at one visited join. Otherwise $B$ is a whole
odd cycle in one nonbipartite piece. Use a qualified change as
centre if possible. If none qualifies, the following marking
argument works.
Suppose in this case no perfect matching of the piece
excludes both traversal senses by the change tests. For each
change put its spoke in a perfect matching in the piece.
The unique ordinary name on its original spoke must agree
with one of the cycle names. Mark the other cycle edge.
In a permitted traversal for any matching, a marked edge arrives
at its change exactly when matched. Two marks at distinct
changes cannot be the same edge, since matching it would
require arrival at both ends. A matching avoiding both by
Lemma~\ref{L:match} shows they depart together in one traversal
and hence arrive together in its reverse. They must occur
together in all perfect matchings of the piece. The partition
from Lemma~\ref{L:match} would have exactly these two edges
internal, contradicting oddness of the cycle containing them.

The marked edges here are real cycle edges. The contradiction
gives an exclusion by the local tests regardless of reversal.

\paragraph{Where the changes lie.}
In the original graph every two-edge cut has all changes of
both candidates on one side. If both cycles cross, both cut
edges are on the common path. The segment between them
contains no change, so all changes lie on the opposite side.

If only $A$ crosses, say $B$ lies on the left. Exclude $B$
on the capped left side. If its cap is selected, match the
right cap too. The ends of the cut edges on $A$ are off any
centre at a $B$ change, so $A$ has an unselected edge on each
side. Make their directions disagree by reversing on the
right if necessary. Thus the cap must be omitted. If $A$
has a change on the right, take a perfect matching there
avoiding the cap and the local representative of that change
spoke. Glue, reversing globally if needed to make the selected
cycle edge depart at the change. This also excludes both.
If neither crosses and they lie on different sides, get a
reversible exclusion on each. An exclusion omitting its cap
suffices by the same avoidance on the other side, even when
the spoke is represented by the cap itself. If both select
the cap, glue the two exclusions independently.

\paragraph{Reduction to a simple graph.}
Keep the side with all changes, cap it, and repeat until
no two-edge cut remains. At each step the retained vertices
are original. Each cap represents a connected removed region
with just two cut edges to the retained graph, and these
regions are mutually disjoint and contain no changes.
Indeed a cut of the current graph lifts by putting a removed
region with its endpoints when they are on one side and on
either side when they are separated. This preserves cut
size and determines the side with all changes. For the next
capping put regions of crossing caps on the discarded side
so that they form part of the new removed region.
The final graph $H$ has cut minimum three and at least four
vertices, since changes lie off the other candidate. Hence
it is simple.

Project both candidates to $H$, replacing visits to removed
regions by the corresponding caps. These are simple cycles
since each has at least two retained changes and $H$ has
neither loops nor parallel edges. They need not be odd.
At an unselected cap the orientations at its two ends lift to
consistent directions through the two boundary incidences.
If a candidate uses a cap, any perfect matching of $H$ selecting
that cap permits its exclusion in both directions. Indeed the
lift selects both edges of the corresponding original cut.
The complementary cycles on either side can then be oriented
to disagree along the candidate, as above.

Use the three-edge-cut decomposition of $H$. Every piece edge
now represents a particular edge of $H$, itself real or a cap.
The matched incidence and assigned direction tests continue
to hold at the original changes. If a candidate uses no cap
it is still an original odd cycle, so the whole-candidate
argument above applies to it in $H$ as well.

Each candidate can therefore be excluded with reversal available.
Applying the two exclusions separately shows that all changes
qualify. Two changes of the same candidate cannot share even a
cap as spoke in $H$. Otherwise take a perfect matching of $H$
avoiding it and the spoke of an opposite change, and lift.
Each candidate must be blank in one of an orientation and its
reversal since each has a change with a selected cycle edge.
But the common unselected spoke would have to point into both
its changes in the same direction choice, impossible.

\section{Eliminating bipartite projections}

\paragraph{Eliminating the exception.}
Suppose $A$ visits a bipartite piece $H_0$. For each change of $B$
specify either that vertex if in $H_0$, or the marker towards it.
Two choices in Lemma~\ref{L:bip} would let us select a cycle edge
at the change by propagation and then exclude both candidates
by a choice of direction. Thus $H_0=K_{3,3}$, the projection is
a square and all these specified sites are off the square.
By excluding $A$ via the outside edge we learn that every
$B$ change qualifies.

Any branch containing a qualified change affords an exclusion
of its candidate with a single chosen matching port towards
$H_0$ and both directions available. Indeed in the piece of the
change use Lemma~\ref{L:bip} if bipartite, and a factor centred
at the change otherwise. Extend through the branch using one
selected port per join, choosing the cyclic comparison last.

If $B$ visits $H_0$ too, the statements are symmetric. If the two
squares coincide there is nowhere for a change. If their outside
edges are disjoint, choose a perfect matching containing both.
On each square the exterior paths pair vertices of like parity,
so both candidates are excluded. Otherwise the squares share
three vertices and have private vertices $u,v$ in the same
part. Every $A$ change is at $u$ or in its branch, and likewise
for $B$ at $v$. Both must be markers since each candidate has
at least two changes. Exclude $A$ in the branch of $u$. The
selected port at $u$ still leaves two choices at $v$ in the
remaining $K_{2,2}$. Propagate them to a $B$ change and finish
by reversal.

If $B$ misses $H_0$ it lies in one branch at a marker $m$ off the
square. Exclude $B$ there as above. Say the selected port at $m$
requires $mn$. The remaining $K_{2,2}$ leaves two choices at
each vertex other than $m,n$, so the only site on the square
that can lead to $A$ changes is $n$. It must be a marker, and
all $A$ changes qualify by the exclusion of $B$. Independently
exclude $A$ in the branch of $n$. If the chosen port at $n$
differs from $nm$, there are two choices at $m$. Discard the
earlier construction in the branch of $m$ and propagate these
choices to a $B$ change. Otherwise the two branch constructions
agree on $mn$. Take a matching through it in $H_0$, orient its
complement and reverse in each branch as needed to fit. Choose
any central comparisons last. The two centres, if used, are
off the opposite candidates.

We conclude that every visited piece is nonbipartite.

\section{Locating the changes}\label{L:loc}

\paragraph{Forcing.}
By applying the exclusions to both candidates in turn, we know
that all changes qualify. In any factor of the original graph
centred at a real $A$ change, every $B$ change spoke is selected
and lists both ordinary names, and conversely. Such factors
exist since each change is in a nonbipartite piece. No change
spoke is a chord of its original candidate. Indeed for a chord
of $B$ exclude $A$ at a centre and process the name of the
required arrival on $B$ last. The other ordinary name on the
chord would have needed an earlier preferred match, impossible
since all competing edges at its two endpoints stay blank.
The orientation and central comparison exclude $A$ independently
of the processing order.
Nor can a factor have precisely two centres at opposite changes
(one of each candidate), since the two cyclic comparisons can
exclude the candidates independently.

\paragraph{A path of pieces.}
Suppose opposite changes $a,b$ belong to different pieces
$P_0,\ldots,P_k$ at the ends of their tree path, $k>0$.
Fix a factor centred at $a$ in $P_0$ and consider extensions
by perfect matchings using one selected port at every join.
In each $P_i$, $1\le i\le k$, the input site is its marker
towards $P_{i-1}$ and the output site its marker towards
$P_{i+1}$, replaced by $b$ at the last step. The final output
is forced to be the spoke at $b$. Thus at every step the input
edge forces the output edge, since two choices would propagate
as two. Each step either uses the same edge at both sites or
uses distinct edges paired by Lemma~\ref{L:match}. We call the
first type an identical step. In the second type the piece
must be nonbipartite and a factor centred at the input marker
misses the required output edge by the partition count.

Run the same construction from $b$ towards $a$. Its choices
on the joins differ from those of the first construction at
every join. Otherwise glue the two prefixes at a common choice,
giving the forbidden two centres. Consequently in each
intermediate piece we have two distinct forced correspondences,
since forcing works both ways. A bipartite piece would allow
only identical steps and there is at most one edge joining
its two markers. Thus all pieces on this path are nonbipartite.

The last forward step cannot be identical. A factor centred at
$b$ would then use the required input, again giving two centres.
If an identical step remains, take the last such step $i<k$.
In $P_i$ centre a factor at the outgoing marker, thereby selecting
the required input edge joining the markers. In $P_{i+1}$ centre
a factor at the incoming marker. This selects all three ports
at that join. The latter factor misses the required output since
step $i+1$ was not identical. Keep the earlier choices including
the centre at $a$. Extend later by perfect matchings, necessarily
missing the spoke at $b$ since every remaining forced correspondence
also works backwards. This is impossible.

Thus all steps use distinct paired edges. No join on this path
can be visited by $A$. Otherwise select all three ports there
by centring at the two facing markers. On the $b$ side the
centred factor misses the required output. Completing by perfect
matchings again misses the spoke at $b$. But $A$ can be excluded
by opposite directions on the two sides of this join, a contradiction.
Likewise $B$ cannot visit any join of the path.

Every $A$ change must now be in $P_0$. Indeed a path from $P_0$
to another piece with an $A$ change consists of joins visited
by $A$ and lies in the union of the two paths to $P_k$, on which
none are allowed. This includes the case of a change in $P_k$
itself. Fix an extension from a centre at $b$ up to the input
at $P_0$. That edge forces all $A$ change spokes in $P_0$, each
distinct from the input by the last-step argument. At most one
such edge is possible. But there are at least two real changes
and a common local spoke between them would be a shared
spoke in $H$, already excluded even for caps. This contradiction proves that all changes belong to
one nonbipartite piece.

\paragraph{Eliminating used caps.}
Write $P_*$ for the common piece. There are at least two
distinct spokes of changes of each candidate represented in
$P_*$. For a marker on the projection of $A$, every factor
centred there selects all $B$ change spokes. Indeed take a
factor centred at the facing marker in the adjacent nonbipartite
piece. Selecting the three ports at that join permits exclusion
of $A$ by opposite directions.

Suppose $A$ uses a cap $e$ in $H$. Every perfect matching
of $H$ through $e$ selects all $B$ change spokes, by the
reversible exclusion across the original two-edge cut.
If $e$ is represented in $P_*$, every perfect matching there
through that representation extends to one through $e$.
But the representation is not a $B$ change spoke, since
$A$ uses it and all $B$ changes lie off $A$. It cannot force
two distinct other edges by Lemma~\ref{L:match} and the
two-edge cut obstruction to two partitions with a common edge.

Otherwise the representations of $e$ lie in one branch of
$P_*$, since they form a connected path. The marker $m$
towards that branch is visited by $A$. Take a matching
through a representation of $e$ and extend by single selected
ports back to $m$. For the resulting input $x$ at $m$, every
perfect matching of $P_*$ through $x$ selects both indicated
$B$ spokes. Indeed it extends with the fixed branch choices
and arbitrary compatible single-port choices elsewhere.
One spoke must then be $x$, the other a distinct edge $y$
paired with $x$ by a partition. A factor centred at $m$
must miss $y$ by degree balance. This contradicts the forcing
at that marker. Thus neither candidate uses a cap. Both
original cycles are wholly in $H$, though their spokes may
still be represented by caps.

\paragraph{Conventions in this piece.}
For the rest of the proof work in this common piece, now denoted
by $G$, writing $A,B$ for the projections unless explicitly
returning to the original list assignment. The projections
can be even. We use no lists at markers. Matching choices
and orientations here lift as before. If a marker lies on a
projection, a factor centred at that marker forces all real
change spokes of the other candidate. Indeed the adjacent
visited piece is nonbipartite, so we may select all three
ports at the join and use the exclusion by opposite directions.
We use this for real changes of the other candidate in the
common piece.

Every real change is off the opposite projection, and its
local spoke lies on neither projection, as the corresponding
edge of $H$ is used by neither projected cycle there. This also
holds for a cap representing a spoke incidence. A local spoke may
end at a marker. We will only need to exclude a chord between
two real changes.
For a change $a$ on $A$ and one $b$ on $B$ with distinct spokes
$h,g$, the spokes are disjoint. Indeed they cannot meet at $a$
or $b$ since changes are off the other cycle, and a common far
end would receive both in a factor centred at $b$.
Two distinct spokes of the same candidate are disjoint too.
If they had a common far end, centre a factor at any change on
the other candidate different from that end. We can always do
so as each candidate has at least two changes.

For any two distinct opposite spokes $h,g$ at real changes
$v,w$, respectively, $h$ is forced in every factor centred
at $w$. It misses $N[w]$, since all neighbours of $w$ are
already covered. Call the second outcome of Lemma~\ref{L:centre}
an exceptional shore for $h$ at $w$.

\section{Four exits and a short repair}\label{L:four}
\paragraph{Avoiding spokes.}
Any three distinct change spokes can be avoided simultaneously
by a perfect matching. Otherwise the cut sum after deleting
the three edges and a Tutte witness $X$ is at most $3|X|+6$.
Equality forces each deleted edge to join distinct odd components,
each with cut size three. No such component can have singleton
complement, since all three disjoint spokes would have to meet
that vertex. Thus all are singletons, and by equality and
connectivity the graph after deletion is bipartite. Thus $X$ is independent
and the other part has $|X|+2$ vertices and just the three
spokes internal. Any centred factor uses at most two of them,
since the difference of selected degree sums is at most four.
But such a factor can take all three. Attribute each spoke to
one of the candidates at whose change it occurs. If all three
are on one candidate, centre at an opposite change. Otherwise
centre at the change of the lone spoke of one candidate, forcing
the other two. This contradiction proves the assertion. For fewer edges use
Lemma~\ref{L:match}.

For any perfect matching missing a change spoke of each candidate,
both candidates must be compatible for every orientation, meaning
that each follows all its unselected edges in one traversal.
Indeed each can be blank in at most one of an orientation and
its reversal, since at the indicated change the matching edge
must arrive. Thus each is blank in one of the two choices.
In the direction permitting a given candidate, every missed
spoke of that candidate points into its change.

\paragraph{A two-edge run.}
We show that a run of an ordinary name $d$ consisting of two
consecutive original edges $wy,yw'$ of $B$, with changes at
$w,w'$ and no other occurrence of $d$ on $B$, is impossible.
Here we work in the original graph. The three vertices are off
$A$, since $w,w'$ are, and a cycle through $y$ would use at
least one of the two edges.

Use a factor centred at a real change of $A$. Choose directions
and the central comparison to exclude $A$. Both spokes at
$w,w'$ are selected in the factor. Thus both edges of the run
are outside the factor. Reverse if necessary with a new central
comparison so that the traversal of the necessarily blank $B$
runs from $w$ through $y$ to $w'$.

Process $d$ last. Call the third edge at any vertex of $B$ a spoke.
All such spokes are present
in the original list instance and have ordinary assignments.
Indeed a rank-2 spoke must supply the arrival, and at a vertex
incident to a factor edge on the cycle the direction making that
edge depart requires the rank-1 spoke. This proves presence
independently of direction, and three blanks are impossible.

Keep the assignments before $d$. At $w$ the spoke was assigned
earlier, while at $y,w'$ the spokes took $d$. Any other spoke
of $B$ taking $d$ has rank 3 there. A rank-2 spoke supplies
the arrival, and a rank-1 spoke supplies the departing factor
edge. Neither can supply $d$ elsewhere. A rank-3 spoke taking
$d$ is first at its other end, which must be off $B$ since a
rank-1 spoke taking $d$ there is impossible. The spoke at $w'$
is no chord by Section~\ref{L:loc}. Nor is the spoke at $y$,
since its other end on $B$ would have to be another rank-2
site taking $d$, necessarily $w'$. This would also make the
spoke at $w'$ a chord, including if it were parallel to $yw'$.
Indeed the cycle lies wholly in the simple reduced graph $H$,
which retained all edges between its vertices.

Give $d$ to $wy$ and compute a new stable matching for $d$ on
the edges listing it outside the edge set of $B$, omitting edges
incident to $w,y$ or assigned earlier. The comparisons at the
centre still restrict to a linear order. Each former rank-3
spoke match is retained, being the sole option at its cycle
end and first at its far end. The same holds at $w'$, since
its spoke lists the other ordinary name at the change and that
name required an earlier preferred payment at the far end.
This used its sole better position even if that end is the
centre. Thus only the spoke at $y$ is released among the spokes.

On the remaining path of $B$ prefer the old arrival to the old
departure at internal vertices, and at $y$ prefer the released
spoke to $yw'$. Keep the original comparisons off $B$.
Each remaining cycle edge now has at most one better blank
competitor. For the released spoke $e$ at $y$ the original
far end had just one better position. All ordinary entries of
$e$ except $d$ had earlier preferred payments there since both
cycle edges stayed blank throughout the old assignment. Thus
\[
             b(e)\le 1-(|L(e)|-z(e)-1)\le z(e)-1 .
\]
Blank edges disjoint from $B$ have the original bound by the
earlier assignments and the new stability. A blank triple remains
impossible, including at the centre. The path and cycle argument
applies, with equality on a blank cycle still requiring original
lists of size three. The cycle $B$ is broken. If $A$ meets $B$,
its private edge at a common path endpoint stays assigned since
$y$ is off $A$. Otherwise $A$ retains its excluding comparisons.
This proves the assertion.

\begin{lemma}\label{L:paircut}
An induced balanced bipartite region with parts $S,Y$ cannot
have four exits with the two exits at $S$ being a spoke $g$
at a $B$ change $w$ inside and a distinct spoke $h$ at an $A$
change $v$, inside or outside.
\end{lemma}
\begin{proof}
Here and below balanced means the two parts have equal size.
First suppose the projection $B$ stays inside the region.
Every change and every marker along $B$ is in $S$. Indeed
centring at any one of them forces $h$. A centre in $Y$ would
require two more selected exits at $Y$ than at $S$, forbidding $h$.

A perfect matching missing $g,h$ misses the whole cut by balance,
so every perfect matching of the region extends with both missed.
Each candidate must then be blank in one of two opposite
orientations. In particular all matched edges at changes of $B$
must arrive in the same traversal.

Take any other $B$ change $w'$. If both arcs of $B$ between
$w,w'$ have length at least three, the first and last edges
of either arc cannot occur together in a perfect matching of
the region. For each arc delete the endpoints of these two
edges and take a deficient Hall set $X$ in $S$ minus $w,w'$.
Its original neighbourhood $N$ in the region has size at most
$|X|+1$. At most one incidence from $X$ goes outside the region,
at the $S$ end of $h$. Since the complement contains $w,w'$,
\eqref{L:count} forces exactly that one incidence and surplus one,
with both deleted $Y$ vertices in $N$.

The two sets $X$ intersect at the $S$ end of $h$. Their union
and intersection also have surplus at least one by the same
count. By submodularity of neighbourhood size both have surplus
one, as the neighbourhood of an intersection lies in the
intersection of the neighbourhoods. Hence the union together
with its neighbours has cut five. All four cycle edges to $w,w'$
belong to this cut. Adding $w,w'$ lowers the cut to at most
three, impossible as the exterior of the region contains at least
two vertices.

Every other change is therefore two steps from $w$ in one
direction, since the sites are in the same part. There are two
or three changes in all. The midpoint of such a two-edge arc
is in $Y$ and is not a marker, so the edges are real consecutive
edges in the original cycle. They form a two-edge run, whose
ordinary name occurs nowhere else on that cycle since two or
three cyclically successive runs have pairwise different names.
The short repair above gives a contradiction.

Now suppose $B$ crosses. It must use the two exits at $Y$.
In a perfect matching avoiding $h,g$ the whole cut is avoided.
In the direction permitting $A$, the spoke $h$ points into $v$
and $g$ points away from $w$. If $v$ is outside, both point
out of the region, while $B$ traverses the other exits oppositely.
This contradicts balance of the complementary cycles.

Suppose $v$ is inside. If $A$ stays inside, exchange the candidates
and apply the contained case. If both cross, all real changes
are inside. Indeed the two exits used by the projections represent
original shared edges. The segment between them on the original
common path projects to a common arc without changes, by replacing
excursions between the two edges by marker visits. It must be
the outside arc since the inside arc of $B$ contains $w$.

Let $a,b$ be the two neighbours of $w$ inside the region.
A factor centred at $w$ uses $h,g$ and hence neither other exit
by degree balance. It also uses $wa,wb$. Choose another change
of $A$ with spoke $f$. This spoke is internal, since no other
exit is available for a change spoke. The region with $v,w,a,b$
deleted has a perfect matching, and every such matching uses
$f$, by substituting it into the factor at $w$ in which $f$
is forced. In particular $f$ misses the four removed vertices.

Delete $f$ too. By Hall there is a deficient nonempty set
$X\subseteq S\setminus\{v,w\}$. In the original region its
neighbourhood has size at least $|X|+2$ by \eqref{L:count}, since
the complement includes $v,w$. Thus after deleting $f$ but
counting $a,b$ again, the neighbourhood $N$ has size $|X|+1$,
includes $a,b$ and misses the $Y$ endpoint of $f$. The shore
$X\cup N$ has five exits, $f$ and four from $N$, two to $w$.
Add $w$ to get a balanced bipartite region with four exits
including $f,g$ on its first side. It contains $w$ and omits $v$.
If the change of $A$ on $f$ is outside, apply the case already
proved with the opposite change outside. Otherwise use the
contained case if either cycle stays inside. If both cross, the
common arc argument forces all real changes inside, contrary to
$v$ being outside.
\end{proof}

\section{Locating the change}\label{L:inside}

Let $v,w$ be changes of $A,B$ with distinct spokes $h,g$,
respectively. Suppose $U$ is an exceptional shore for $h$
at $w$. Use $S,Y$ for the exterior parts called $W,Y$ in
Lemma~\ref{L:centre}, so $w\in S$. We have $|Y|=|S|+1$. Write $g=wz$ with $z\in Y$.

\begin{lemma}\label{L:exit}
The vertex $v$ belongs to $U$ and $h$ goes from $v$ to $S$.
\end{lemma}
\begin{proof}
Suppose $v$ is outside. Then $v\in S$ and its neighbours
$a,b$ other than its mate on $h$ belong to $Y$. In a factor
centred at $v$, if $h$ leads to $U$ it is the only exit used,
by counting selected degrees on $S,Y$. If $h=vx$ with
$x\in S$, exactly one edge from $Y$ to $U$ is used.

In the first case remove $v,a,b$ from the exterior. In the
second remove $v,x,a,b$ and adjoin a dummy on the $S$ side
adjacent to the surviving $Y$ endpoints of the five exits.
In both cases the resulting balanced bipartite graph has a
perfect matching by existence of a factor centred at $v$.
Conversely every such matching extends to a factor centred at
$v$, since just one vertex of $U$ is used externally and $U$
is factor-critical. In particular $g$ must survive the removals
and be in every such matching.

Delete $g$ too and take a deficient Hall set on the first
side. Write $X$ for its members other than the dummy, including
any markers, and $N$ for its new
neighbourhood with $a,b$ adjoined. If the set omits the dummy,
$|N|\le |X|+1$. All edges of $X$ originally went to $Y$.
Thus \eqref{L:count} applied to its full neighbourhood forces
$|N|=|X|+1$, both $a,b$ are neighbours, and deleting $g$
costs a neighbour. In particular $w\in X$, $z\notin N$.
The cut of $X\cup N$ consists of $g$ and four edges from $N$,
two to $v$. Adding $v$ contradicts Lemma~\ref{L:paircut}.
Here even if $h$ is internal to $S$, the vertex $x$ is outside
the new region.

If the set includes the dummy, $|N|\le |X|+2$ and $N$ contains
all five exterior endpoints of exits, counted with possible
repetitions. The only possible edge out of $X\cup N$ from
$X$ is $g$. At most $3(|N|-|X|)+1\le7$ edges leave from $N$.
The five exits to $U$ and two edges to $v$ require all seven.
Hence $g$ does leave, and the remaining part of the exterior
has cut size three. It contains $v,x$ and the opposite side
contains $U$, impossible.
\end{proof}

\section{Prescribing matching edges}

Continue with the notation of Section~\ref{L:inside}.
Write $h=vs$ with $s\in S$. Call the four other exits of $U$
links. An edge can be prescribed if some perfect matching of $G$
uses it while avoiding $h,g$.

\begin{lemma}\label{L:any}
Every edge other than $h,g$ can be prescribed.
\end{lemma}
\begin{proof}
In the bipartite exterior of $U$ with $g$ removed,
every nonempty $X\subseteq S$ has at least $|X|+1$ neighbours.
Indeed before removing $g$ the cut in \eqref{L:count} has
$t\le1$, and the surplus is at least two when $s\notin X$.
Failure thus requires $s,w\in X$ and a neighbourhood $Z$
after removal of size $|X|$, missing $z$. Then $X\cup Z$
is balanced with four exits, $h,g$ from $X$ and two from $Z$,
contradicting Lemma~\ref{L:paircut}.

Adjoin a dummy on the $S$ side of this exterior without $g$,
joining it to the $Y$ endpoint of each link. Distinguish links
even if endpoints coincide. This balanced graph has strict Hall
surplus on each nonempty proper subset of its enlarged first side.
For subsets omitting the dummy this was just proved. For a
subset containing the dummy consider the vertices of $Y$ missed
by it. They have no links, so for their neighbourhood in the
exterior without $g$ we have $t\le1$ in \eqref{L:count}, with
the sides exchanged. If nonempty they have at least one more
neighbour than their number. All such neighbours lie outside the
subset, proving strict surplus by subtraction. If none are missed
the assertion is immediate.

Thus we can prescribe any one edge of this augmented graph.
The link chosen at the dummy leaves just one vertex to remove
from $U$, so factor-criticality gives the extension. This covers
the exterior and all links.

To prescribe an edge $e$ inside $U$, augment $G[U]$ with a
vertex $d$ representing the exterior, adding the four links
to $d$ and omitting $h$. One can suppress parallel copies
for matching existence, retaining multiplicities in cut counts.
Delete both ends of $e$ in this augmented graph. If no perfect
matching remains, take a Tutte witness $X$. If $d\in X$, first
remove one end of $e$ in $U$ and match perfectly. Removing the
other end and $X\setminus\{d\}$ now leaves a matching missing
at most $|X|$ vertices, impossible.

Otherwise expand $d$ back to the exterior for the cut count
of the resulting components. Its component retains its parity
since the exterior has odd order. Count all odd components and
also the component of $d$ if even. The upper bound is
$3|X|+6$, allowing four incidences from the ends of $e$
and two from restoring $h$. Both shores of the cut of the
expanded component have at least two vertices. Its cut size
is therefore at least five if odd and at least four if even.
The lower bound is at least $3(|X|+2)+2$, a contradiction.
The resulting matching through $e$ uses a single link at $d$.
It extends on the outside since we can prescribe that link there.
\end{proof}

\paragraph{Eliminating partitions.}
Suppose a change spoke $h$ at $v$ on $A$ has a partition
as in Lemma~\ref{L:centre}, with just $h,e$ internal, one in
each part. Label the part of $h$ by $S$ and the other by $Y$.
For any change $w$ on $B$ with spoke $g$ distinct from $h$,
every factor centred at $w$ uses $h$, so $w$ is also in $S$
by the selected degree sums. In particular $e\ne g$.
In a perfect matching $h$ and $e$ occur together or neither.
An exceptional shore for $g$ at $v$ would allow prescribing
$e$ while missing $h,g$, by Lemma~\ref{L:any} with roles exchanged.
Thus $g$ has a partition with partner $j$ instead. Again label
its part $S$, so $v$ too is in this part and $j\ne h$.
The edges $e,j$ are distinct since otherwise the two partitions
give a cut of size two by symmetric difference.

Take the vertices on which the labels agree, including $v,w$.
Their cut consists of $h,g,e,j$, precisely the edges internal
to one partition but not the other. The first two exit at $S$
and the others at $Y$. No internal edge of this region joins
two vertices with the same label. Its two parts are balanced
by cubic degrees, contradicting Lemma~\ref{L:paircut}.
Consequently every pair of opposite changes with distinct spokes
has exceptional shores in both directions and admits the
prescriptions of Lemma~\ref{L:any}.

\begin{lemma}\label{L:two}
Suppose an induced bipartite region $L$ with parts $S_0,Y_0$
contains a change $u$ of a candidate $C$ in $S_0$. Let the
complement have at least two vertices. Suppose $|Y_0|=|S_0|+1$
and the only exit at $S_0$ is the spoke $f$ at $u$.
Let $f'$ be a change spoke of the other candidate, either
equal to $f$ or wholly outside $L$. Suppose each exit at $Y_0$
can occur in a perfect matching avoiding $f,f'$.
Then $u$ is the only change of $C$ inside $L$.
\end{lemma}
\begin{proof}
Any such matching uses exactly one exit at $Y_0$. Add a dummy
on the $S_0$ side with one edge for each exit at $Y_0$.
Every perfect matching in the augmented graph extends across
the selected exit, since an exterior matching with just that
choice is available.

Fix an edge of $C$ at $u$. It is internal. Delete its endpoints
from the augmented graph. The remainder has strict Hall surplus
for every nonempty proper subset of the enlarged first side.
Indeed each nonempty subset of remaining first-side vertices other than the dummy
had all its edges into $Y_0$, hence at least two extra neighbours
by \eqref{L:count}. It lost at most one. For a subset containing
the dummy, each missed second-side vertex had all edges into
$S_0$, as it had no exit. A nonempty set of missed vertices
therefore also had two extra neighbours and lost at most one.
Taking complements finishes as before. Thus together with the
fixed edge we may prescribe any disjoint second edge in the
augmented graph, including a dummy edge.

If a second change of $C$ inside $L$ is adjacent along $C$ to
$u$, prescribe their common edge. Otherwise, if an arc between the changes has length at least
three, choose its first and last edges. The two edges are disjoint and
the second can be represented at the dummy if it leaves $L$.
Since both $f,f'$ are avoided, $C$ must be blank for one
orientation in an opposite pair. Its matched edges at both
changes would have to arrive there, impossible in either
traversal. The only remaining case is a square with opposite
changes. Both neighbours of $u$ on the square are inside $L$,
so all four vertices lie in $L$. Prescribe an alternating pair
and use the square switch, with the exterior fixed. Neither
avoided spoke belongs to the square, so the resulting disagreement
also contradicts the required traversal.
\end{proof}

A change spoke cannot be shared. Indeed if $h=vs$ joins
changes of $A,B$ respectively, take a different change $w$
on $B$ with spoke $g$. In the exterior of the exceptional shore
for $h$ at $w$, both $s,w$ are in $S$ and only $h$ exits at $S$.
All four links can be prescribed by Lemma~\ref{L:any}, since $g$
is internal to the exterior. Lemma~\ref{L:two} with $C=B$,
$u=s$ and $f=f'=h$ is a contradiction.

\section{Two spoke exits with changes outside}

\begin{lemma}\label{L:outside}
There is no balanced induced bipartite region $D_0$ with four
exits, two of which leave at its first part $S$ and are spokes
$h_1,h_2$ of changes of $A$ outside, if $D_0$ contains a change
of $B$.
\end{lemma}
\begin{proof}
Let $Y$ be the second part. If $B$ crosses, take a perfect
matching avoiding both indicated spokes and the spoke at the
inside change. It misses the entire cut. In the direction
permitting $A$, both $h_1,h_2$ point outwards, while the other
two exits are traversed oppositely by $B$, impossible.

Suppose $B$ stays inside. Every $B$ change lies in $S$ since
centring at it forces $h_1,h_2$ and a centre in $Y$ could not
use them. Write $x_1,x_2$ for their endpoints in $S$ and
$q_1,q_2$ for the other exit sites in $Y$. A change of $B$ at
either $x_i$ would have that exit as its spoke, already ruled
out by the shared-spoke test. Every $B$ change spoke is internal.

Take a factor centred at the outside change on $h_1$.
It uses $h_1$ and forces every $B$ change spoke. If it misses
$h_2$, it uses exactly one exit at $Y$, say at $q$.
The region minus $x_1,q$ has a perfect matching, and all such
matchings must use the spoke $f$ at a fixed $B$ change $w$ by
substitution. Delete $f$ too and take a deficient Hall set
$X\subseteq S\setminus\{x_1\}$. It originally had surplus
at least one by \eqref{L:count}, since only $h_2$ could leave
the region there. Without $x_2$ the surplus was at least two.
Hence $X$ contains $x_2,w$ and its neighbourhood after deleting
only $f$ has size $|X|$, includes $q$ and misses the other
endpoint of $f$. The resulting balanced region has four exits
with $h_2,f$ on the first side, contradicting Lemma~\ref{L:paircut}.

Thus the factor uses all four exits. Their endpoints in $D_0$
are distinct. Removing those four vertices leaves a graph
with a perfect matching, every such matching containing all
$B$ change spokes. For each such spoke $f$ at $w$ delete it
as well and take a deficient Hall set $X_f$ on the remaining
first side. The full original surplus is at least two by
\eqref{L:count}. Thus $w\in X_f$ and the neighbourhood $N_f$
in $D_0-f$ has size $|X_f|+1$, contains $q_1,q_2$ and misses
the other endpoint of $f$.

The region $X_f\cup N_f$ has just the exit $f$ on its first
side and four on its second. The edge $h_1$ lies wholly outside.
Each second-side exit can be prescribed avoiding $f,h_1$ by
Lemma~\ref{L:any}. Hence Lemma~\ref{L:two} forbids another $B$
change in this region.

Take two different $B$ change spokes $f,f'$ and set
$X=X_f\cup X_{f'}$, $N=N_f\cup N_{f'}$.
The intersection of the neighbourhoods has size at least
$|X_f\cap X_{f'}|+2$. If the latter intersection of Hall sets
is empty, use $q_1,q_2$. Otherwise all neighbours of that
intersection belong to both neighbourhoods, since neither
change lies in the other Hall set. Apply the full surplus bound.
Consequently $|N|\le |X|$. As the original neighbourhood of $X$
has size at least $|X|+2$ and loses at most two vertices,
equality holds and both $f,f'$ leave $X\cup N$. Its other
two exits are the exits at $q_1,q_2$ to the exterior of $D_0$.
Thus $B$ stays in $X\cup N$.

Take a perfect matching of $G$ avoiding $f,f',h_1$. It misses
the whole cut of $X\cup N$. Keep its exterior part. The two
changes in $X$ lie in the same part, so both arcs between them
have even length. Prescribe the end edges of an arc of length
at least three if there is one. The remaining first-side vertices
originally had all neighbours in $N$ since the only first-side
exits were at the two changes. Their full surplus of two by
\eqref{L:count} allows the two prescribed edges by Hall.
They cannot both arrive. For a square prescribe an alternating
pair by the same count and use the square switch. Either way
$B$ can be excluded up to reversal while $A$ requires one
direction, a contradiction.
\end{proof}

\section{Comparing the shores}

Every change now has an exceptional shore at every opposite
change. Each such shore $U$ is factor-critical in the sense
that $G[U]$ is, and its exterior is bipartite. Label the
exterior parts $S_U,Y_U$ as in Section~\ref{L:inside}. The unique
exit ending in $S_U$ is the spoke of the change in $U$ used
to define the shore. For two shores $U,V$ put
\[
 I=U\cap V,\qquad L=U\setminus V,\qquad R=V\setminus U,
 \qquad Q=V(G)\setminus(U\cup V).
\]
The intersection is nonempty since $G[U]$ is nonbipartite
and the exterior of $V$ is bipartite. Each shore and its
complement are connected, since two components would need
at least six exits.

\subsection{The same spoke}

Fix a change and its spoke $h$. We show its shore is unique,
even with different opposite changes. Let $U,V$ be two choices.
Then $h$ runs from $I$ to $Q$. Suppose first that $L,R$ are
both nonempty. Each has at least two edges to $I$ since neither
$G[U]$ nor $G[V]$ has a bridge. Thus $|\delta(I)|\ge5$ and
\[
 |\delta(Q)|\le |\delta(U)|+|\delta(V)|-|\delta(I)|\le 5.
\]
Hence $G[Q]$ is connected. Its two labelled bipartitions agree,
since the exterior end of $h$ has label $S$ in both.
If only one difference is nonempty, say $L$, the same agreement
holds since $Q$ is the connected exterior of $U$.

In either case with $L$ nonempty, use the labels from outside $V$
on $L$. Every edge from $L$ to $V$ starts at $Y_V$, since $h$
skips $L$. Every edge from $L$ to $Q$ starts at $S_V$, since its
other end has label $Y$ in both partitions. There is an edge
to $I$ by connectivity of $G[U]$. Removing a vertex of $Y_V$
in $L$ leaves a perfect matching of the rest of $U$, in which
all of $S_V\cap L$ must be matched within $L$. Hence $L$ has
more $Y_V$ than $S_V$ vertices. By cubic degrees it sends at
least three more edges to $V$ than to $Q$. But moving $L$
from the exterior of $V$ into $V$ now gives
$|\delta(Q)|\le 5-3=2$, impossible. Interchanging $U,V$
proves uniqueness.

\subsection{Two changes of the same candidate}

Take two changes of $A$, with spokes $h_U,h_V$ and corresponding
shores $U,V$, using the same opposite change $w$ on $B$.
The shores cannot be equal. The connected exterior would
have the same labelled bipartition, by agreement at $w$, hence
the same distinguished exit. We show they are nested.

Suppose both differences are nonempty. Fix a factor centred
at $w$. The edges $h_U,h_V$ are its unique respective exits
at the two shores. Thus neither crosses the other cut, and each
goes from its own difference to $Q$ or from $I$ to the opposite
difference. For instance $h_V$ goes from $R$ to $Q$ or from
$I$ to $L$.

Use the labels $S_V,Y_V$ on $L$. At least two edges run from
$L$ to $I$ by bridgelessness of $G[U]$, so at least one comes
from $Y_V$. The only possible edge in $G[U]$ from $S_V\cap L$
to $I$ is $h_V$. If it is absent, deleting a vertex of
$Y_V\cap L$ and matching the rest of $U$ shows that $L$
has more $Y_V$ than $S_V$ vertices. Thus $L$ cannot be
matched internally in our factor. If $h_V$ ends in $L$, the
factor already uses an exit of $L$. Likewise $R$ needs an exit.
As there are only the two selected edges across the two cuts
and neither crosses both, exactly one is used at each difference.

Now $h_V$ cannot go into $L$. Otherwise the one selected exit
of $L$ would be at $S_V$, giving one more $S_V$ than $Y_V$
vertex in $L$. After deleting a $Y_V$ vertex there, even one
edge to $I$ from $S_V$ cannot suffice to match the remainder of
$U$. Hence $h_V$ goes from $R$ to $Q$, and likewise $h_U$
from $L$ to $Q$. It follows that $L$ has exactly one more
$Y_V$ than $S_V$ vertex and $h_U$ starts in $Y_V$.
The symmetric statement holds for $R$.

Let $E$ be the vertices of $Q$ whose two labels agree, including
$w$. No edge within $Q$ joins agreement to disagreement. On $L$
the number of exits starting in $S_V$ is
$(|\delta(L)|-3)/2$ by cubic degrees. All these exits end in
$E$ at label $Y$, since they go to $Q$ and are different from
$h_U$. Among exits from $Y_V\cap L$ to $Q$ only $h_U$ goes to
$E$, ending at label $S$. Apply the symmetric count on $R$.
The $r$ edges from $I$ to $Q$ all end at label $Y$ in $E$.
Since $|\delta(L)|+|\delta(R)|=10-2r$, this gives two exits
of $E$ at $Y$ and just $h_U,h_V$ at $S$. The parts of $E$ have
equal size by degree counting. Lemma~\ref{L:outside} gives
a contradiction, proving nesting.

\subsection{Opposite candidates}

Choose two changes on $A$ and take the larger of their two
shores, say $U$ for the change $v$ with spoke $h$. Let $V$
be the shore of a change $w$ on $B$ with spoke $g$.
By uniqueness, $V$ misses the closed neighbourhoods of
\emph{both} chosen changes on $A$, and $U$ misses $N[w]$.
Thus $L$ contains both changes on $A$ and $R$ contains $w$.
The spokes $h,g$ go from $L,R$ respectively to $Q$.

On $L$ use the bipartition outside $V$. We have $v\in S_V$.
All edges from $L$ to $I$ start at $Y_V$, and at least one
exists by connectivity. Removing one such $Y_V$ vertex and
matching the rest of $U$ as before shows there are more
$Y_V$ than $S_V$ vertices in $L$. As $h$ is an exit at $S_V$,
there are at least five exits altogether. The symmetric argument
gives at least five for $R$. Their cut sizes sum to at most ten,
so $L$ has exactly one more $Y_V$ than $S_V$ vertex, with $h$
its only exit at $S_V$.

All other exits of $L$ can be prescribed avoiding $h,g$ by
Lemma~\ref{L:any} at $U$ with centre $w$. The edge $g$ lies wholly
outside $L$. Lemma~\ref{L:two} now forbids the second change of
$A$ in $L$. This contradiction proves Theorem~\ref{L:main}.

\section{Subcubic multigraphs with local degree-two colour supports}\label{M:sec1}

All graphs in the statement are finite loopless multigraphs.
Parallel edges are distinct. A pair of parallel edges forms a
cycle of length two. Cycles repeat no vertex except for the return
to the starting vertex.

Let $G$ have maximum degree at most three (writing $\Delta(\cdot)$ for maximum degree), and give each edge $e$
a finite set $L(e)$ of at least three colours. For a colour $c$,
its \emph{support} is the graph formed by the edges listing $c$
and their endpoints. For $c\in L(e)$ write $H_c(e)$ for the
component of this graph containing $e$.

\begin{theorem}\label{M:main}
Suppose that for every edge $e$ there exists $c\in L(e)$ with
$\Delta(H_c(e))\le 2$. Then the edges of $G$ can be coloured from
their lists so that edges meeting at a vertex have different colours.
\end{theorem}

In particular, two colours may have arbitrary supports if all
other supports have maximum degree at most two. There is no bound
on the number of odd cycles in the intersection of the two
supports. More generally the unrestricted colours may vary from
list to list.

Galvin~\cite{Galvin} proved the list edge colouring conjecture
for bipartite multigraphs. Fleiner~\cite{Fleiner} used stable
matchings in the individual colour supports to prove sufficiency
of lists of size at least the chromatic index when each support is
bipartite. We use a related count of preferred incidences. Here
the preferences at a vertex of degree three will be cyclic.
They become linear when restricted to any two incident edges,
which suffices on the components where we use stable matchings.
The proof below includes the matching and selection arguments.

A different degree bound occurs in work of Juvan, Mohar and
\v{S}krekovski~\cite[Theorem 3.4]{JMS}. In particular, for a
simple subcubic graph they allow arbitrary lists of size three on
the edges of a subgraph of maximum degree two and lists of size
four elsewhere. Theorem~\ref{M:main} allows three entries everywhere
and tests the supports of individual colours.

Split each colour into separate names on the different components
of its support. This preserves the problem since components for
the same colour are vertex-disjoint. Call names from components
of maximum degree at most two \emph{ordinary}, and call all other
names \emph{reserved}. Trim each list to three names, retaining
at least one ordinary name. Keep these designations after trimming.
Henceforth every edge has at most two reserved names, and every
ordinary support is a union of paths and cycles.

Call an edge \emph{tight} if it has just one ordinary name,
denoted by $d(e)$. Let $T$ be the spanning subgraph of tight
edges. A vertex has \emph{type $i$} if its degree in $T$ is $i$.

We can dispose of any component $K_4$ directly. If two opposite
edges have a common listed colour, use it on both, leaving a
four-cycle with at least two colours available per edge. An even
cycle with two choices per edge can always be coloured. Equal
pairs alternate. For two consecutive different pairs, give one
edge a colour absent from the other and colour greedily around
the long way to that other edge. This works also on a parallel
pair. If every two opposite edges in $K_4$ have disjoint lists,
the six lists have distinct representatives by Hall's
theorem~\cite{Hall}. Indeed any four or more include an opposite
pair and thus have union of size at least six. Up to three lists
already have enough colours. Hall's criterion also follows by
taking all options to be edges from a common root in
Lemma~\ref{M:forest} below. Assume henceforth that $G$ has no
component $K_4$.

\section{Choosing colours given the comparisons}\label{M:sec2}

At each vertex of degree three choose a cyclic comparison of
the three incident edges, so that each beats one and loses to
one. At degree two choose either order. At lower degrees there
is no comparison to choose. Say that a cycle is \emph{coherent}
if in some traversal the departure beats the arrival at every
vertex. We describe the requirements on the comparisons first
and prove in Sections~\ref{M:choice} and~\ref{M:loads} that they can
be met together.

\subsection{Ordinary supports}

For each odd cycle that is a component of an ordinary support,
require incoherence if at least one of the following holds.
\begin{enumerate}
\item Each edge of the cycle lists at most two ordinary names.
\item The same cycle is a component for at least two ordinary names.
\end{enumerate}
We call these the \emph{ordinary cycle requirements}. Make one
per distinct edge set, even if both conditions hold. A tight edge
occurs in at most one such requirement. An edge listing two ordinary
names occurs in at most two. An edge listing three can occur only
by the second condition and thus in at most one, since two
different such cycles would need disjoint pairs of its names.

Process the components of the ordinary supports one at a time.
On processing a component, assign its name to a stable matching
of its still uncoloured edges. Stability means that each edge of
this remainder outside the matching has a strictly preferred
matched edge at some endpoint. Every ordinary support sees a
linear order on its at most two incident edges at each vertex.

For a bipartite remainder use the proposal algorithm of Gale
and Shapley~\cite{GS}. Free vertices on one side propose in
preference order along untried edges. Each receiver keeps its
best offer so far and releases any displaced proposer. At most
one proposal is made along each edge, treating parallel edges
separately. When no free proposer has an untried edge, every
rejected edge has a better match at the receiver and every
untried edge has a better match at the proposer.
For an intact incoherent odd cycle, some edge is preferred to
its cycle neighbour at both ends, by a change of comparison
sense around the cycle. Take that edge and remove its endpoints.
A stable matching of the remaining path completes the matching,
since both removed neighbours lose to the chosen edge.

Postpone intact coherent odd cycles. Process any other unprocessed
component, including one with no uncoloured edges. The assignments
are proper since we use matchings and different components of
the same name do not meet.

\begin{lemma}\label{M:progress}
If the ordinary cycle requirements hold, this procedure processes
every component.
\end{lemma}
\begin{proof}
Otherwise at a stop all unprocessed components are intact coherent
odd cycles. Take one of them. By the first requirement it contains
an edge $e$ listing three ordinary names. At one end of $e$ a better
incidence is already on this cycle and hence uncoloured. Each
previously processed name on $e$ required a distinct better
coloured incidence at one of its ends, since $e$ is still uncoloured.
There is room for at most one such name. Thus a second unprocessed
component uses $e$.

The two cycles are distinct by the second requirement. They
traverse $e$ oppositely in their coherent senses. Indeed a directed
arrival determines at most one departure that beats it, so coherent
cycles traversing an edge the same way agree all the way round.
It follows that at both ends of $e$ the better incidence is on
an intact uncoloured cycle. The third name on $e$ therefore also
has its component there unprocessed. Among the three cycles two
traverse $e$ the same way, giving a repeated coherent cycle in
violation of the second requirement.
\end{proof}

\subsection{Blank edges}

Call each edge left uncoloured \emph{blank}. For a blank edge $e$
write $z(e)$ for its number of reserved names and $b(e)$ for the
total number of better blank incidences at its two ends. Count
the ends separately, even for parallel edges. There was at most
one better incidence at each end. By Lemma~\ref{M:progress} each
of the $3-z(e)$ ordinary names has been assigned to a different
better competitor. Thus
\begin{equation}\label{M:bound}
 b(e)\le 2-(3-z(e))=z(e)-1\le 1 .
\end{equation}

If three blank edges meet at a vertex $v$, each has a better
blank incidence there. Hence all three are tight by
\eqref{M:bound}. Each edge $e=vu$ of the three must have had its
ordinary name $d(e)$ assigned to a better edge at $u$.
We make the following \emph{triple requirement} at each type 3
vertex $v$ where for each incident $e=vu$ there exists a second
edge at $u$ listing $d(e)$. This second edge is unique by the
degree bound. For at least one $e=vu$ require that $u$ prefer
$e$ to that second edge. This prevents every blank triple.

Now each blank component with edges is a path or a cycle.
On a path of $n$ edges the sum of $b(e)$ is $n-1$, one for
each internal vertex. Thus at most one edge has a single
reserved name, and all have at least one. Start with that
edge if present and colour greedily in both directions from
the reserved names. On a cycle of $n$ edges the sum is $n$,
so each edge is tight and has $b(e)=1$. An even cycle can be
coloured as in Section~\ref{M:sec1}. We will exclude all odd blank cycles.

Direct each edge of a blank cycle towards the end where it has a
better blank competitor. At each vertex the better of the two
cycle edges points away. This gives a coherent traversal. On
each departure $e$, its ordinary name $d(e)$ must have been
assigned to the third edge at its tail, since the only better
incidence at its head is blank. In particular that third edge
exists and lists $d(e)$. At a type 3 vertex the departing and
third edges therefore have the same ordinary name and the
arrival has a different name. We call these the repeated name
and the singleton name at that vertex.

Make two further kinds of requirements.
\begin{enumerate}
\item On each odd cycle component of $T$ with all vertices of
type 2 require incoherence. Call this a \emph{component requirement}.
\item Consider the directed simple odd cycles of $T$ visiting at
least one vertex of type 3, such that at every vertex the third
edge exists and lists the ordinary name of the departure.
For each such cycle require that at some vertex the arrival
beat the departure. Call this a \emph{direction requirement}.
\end{enumerate}
They exclude all odd blank cycles by the preceding paragraph,
so satisfying all requirements suffices for Theorem~\ref{M:main}.

\begin{lemma}\label{M:disjoint}
The cycles with direction requirements are vertex-disjoint.
\end{lemma}
\begin{proof}
At any type 3 vertex on such a cycle the entering edge is forced,
being the one with the singleton name. Tracing the cycle backwards,
there is also just one continuation through a vertex of type 2.
If two cycles share a type 2 vertex, they share the chain through
it up to a type 3 vertex. Sharing a type 3 vertex forces agreement
all the way backwards. This includes the direction of traversal.
\end{proof}

\section{A forest of comparisons}\label{M:choice}

Each vertex with a comparison has a bit choosing between its
two possible orders or cyclic comparisons. Reversing that bit
reverses every comparison there. An ordinary cycle or component
requirement can be met by choosing two distinct vertices on the
cycle and requiring opposite comparison senses relative to a
fixed traversal. This prescribes the sum modulo two of the two
bits. Call these \emph{pair requirements}. For a triple or direction
requirement it suffices to prescribe one bit at one allowed vertex.
Introduce a root with fixed bit zero and write such a prescription
as a sum with the root bit.

The options for each requirement thus form a graph on the bit
vertices and the root. For a pair requirement it is a clique
on the cycle vertices. For the others it is a star from the root
to the possible choices, allowing parallel edges for different
options at the same vertex. Each edge carries its prescribed sum.
If we can choose one edge per requirement forming a forest,
we can assign all bits by propagation from the root or from an
arbitrary vertex of each other tree.

We give the graphic case of Rado's independent representatives
theorem~\cite{Rado}, which extends Hall's theorem~\cite{Hall}.
The rank of an edge set on a fixed vertex set is the number of
vertices minus the number of connected components, counting
isolated vertices. It is the maximum size of a forest in the set.

\begin{lemma}\label{M:forest}
Given a finite family of sets of edge options, there is a choice
of one representative per set forming a forest if and only if
the union for every subfamily has rank at least the size of
the subfamily. Treat options for different sets as distinct
edges, allowing parallel edges.
\end{lemma}
\begin{proof}
Necessity follows by restricting the forest. For sufficiency
induct on the number of sets. Loops created by contraction have
rank zero. The empty and one-set cases are immediate.
If a nonempty proper subfamily attains equality, choose a forest
for it by induction. This forest connects each component of its
union. Contract the forest. For any subfamily of remaining sets
the new rank equals the old rank for its union with the first
subfamily minus the size of the first, by counting components.
Induction now supplies the remaining choices and the two forests
combine. If no such equality holds, choose any nonloop option
for one set and contract it. Every nonempty subfamily of remaining
sets had at least one unit of rank to spare and loses at most
one, so induction again applies.
\end{proof}

To verify the criterion, distribute one unit per requirement
among its allowed nonroot vertices. We keep the total at each
vertex, called its load, at most one. For any subfamily, each
requirement has all its options in one component of the union
because its options form a star or a clique. The component of
the root therefore has at most as many requirements as vertices
other than the root. A component without the root contains only
pair requirements. We must show that their number is strictly
less than the number of vertices there. It suffices to exclude
equality, which would require every vertex of that component to
receive a full unit from its own pair requirements.

\section{Distributing the units}\label{M:loads}

Start each pair requirement with equal shares at its vertices,
each at most $1/3$. The number of ordinary cycle requirements at
a vertex of type $i$ is at most
\[
              \left\lfloor\frac{i+2(3-i)}{2}\right\rfloor .
\]
Indeed each uses two incidences there, with each tight edge used
at most once and each other edge at most twice. The bounds for
types $0,1,2,3$ are respectively $3,2,2,1$. In particular a
type 2 vertex with two ordinary cycle requirements uses its two
tight edges on different requested cycles, each together with
the third edge there.

A triple requirement at $v$ offers three incidences, one at
the other end of each edge at $v$. At a type 3 vertex such
offers can arrive only along the two edges of a repeated name,
if present, by the condition for making the requirement.
At any vertex only tight edges can bring offers.

\subsection{A triangle with a single type 3 vertex}

Suppose a cycle with a direction requirement is
$x\to y\to z\to x$, with just $x$ of type 3, and there is a
triple requirement at $x$. We merge these two requirements.
At $z$ the third edge lists $d(zx)$ by the definition of the
direction requirement. Require $z$ to prefer $zx$ to that third
edge. This meets the triple requirement at $x$. It also forces
$yz$ to beat $zx$ by the cyclic comparison at $z$, defeating the
directed traversal. Use only this one option, a root edge to $z$.

Put this unit at $z$. No ordinary cycle uses $zx$ because its
name is a singleton at $x$. Thus any ordinary cycle requirement
at $z$ uses $yz$, and there is at most one. Transfer its share
at $z$, if present, to $y$ on that same cycle. At $y$ there
are at most two original shares and this one additional share.
No other triple offers reach $y$ or $z$ since their only tight
neighbour of type 3 is $x$. These triangles are vertex-disjoint
by Lemma~\ref{M:disjoint}.

\subsection{Triple requirements}

For each remaining triple requirement put $1/3$ at each offered
incidence, counting multiplicity. At a type 2 vertex receiving
two such thirds and having two ordinary cycle requirements,
transfer to the type 3 neighbour along each tight edge the
excess, if any, of the corresponding ordinary cycle share over
$1/6$. This is still on the same ordinary cycle. The two
remaining shares sum to at most $1/3$.

The load so far is at most one everywhere.
\begin{itemize}
\item Types 0 and 1 have respectively at most three and two
ordinary shares and at most zero and one offers.
\item At type 2 outside the special triangles, two ordinary
shares with at most one offer fit, as do one share and two
offers. The case of two of each was handled by the transfer.
On an odd cycle component of $T$ the component requirement
contributes at most $1/3$ and there are no offers.
\item At type 3 a transfer can come only along a repeated
edge from a type 2 neighbour. An offer comes from a type 3
neighbour. Thus each of the two repeated edges can bring at
most $1/3$ in all, in addition to at most one ordinary share
at the vertex.
\end{itemize}

\subsection{Remaining direction requirements}

On a cycle still needing a direction requirement each edge entering
a type 3 vertex has a singleton name there. Hence it cannot carry
an ordinary cycle. A type 2 predecessor of a type 3 vertex therefore
has at most one ordinary share. No type 2 vertex on this directed
cycle sends a transfer, since two offers would require both cycle
neighbours to have type 3, leaving at most one share.

Each of the following vertices has at least $1/3$ of capacity left.
\begin{itemize}
\item Every type 3 vertex on the directed cycle.
If its successor has type 3, the departing edge, one of the two
repeated edges, lies on no ordinary cycle. Thus there is no
ordinary share or transfer at this vertex. If the successor has
type 2 the departing edge brings neither an offer nor a transfer,
leaving only the off-cycle edge to bring one, in addition to the
possible ordinary share.
\item Every type 2 vertex immediately after another type 2 vertex.
If its successor has type 2 it has no offers. If its successor
has type 3 it has at most one offer and one ordinary share.
\end{itemize}

With $a$ vertices of type 3 and $b$ of type 2, there are at
least $a+b-\min(a,b)$ such vertices. This is at least three
for length at least five. For a triangle with three type 3
vertices we are also done. With two type 3 vertices the type 2
vertex has at most one ordinary share and at most one offer.
Indeed its successor is a type 3 vertex followed by another
type 3 vertex, so that successor makes no triple request since
its departure ends with a singleton name. With just one type 3
vertex there is no triple request there, since otherwise we
already merged the requirements. Both type 2 vertices then
have no offers. Thus in every case there are three vertices
to receive a third each. The directed cycles do not compete
for this capacity by Lemma~\ref{M:disjoint}.

\subsection{Components without the root}

Suppose a component without the root in the union for some
subfamily attains equality between its numbers of requirements
and vertices. Each of its vertices receives a full unit from pair
requirements in that component. A type 1 vertex has at most two
ordinary shares. A type 3 vertex has at most one ordinary share
and two transfers of at most $1/6$ each. Neither can occur here.

At a type 0 vertex equality needs three distinct ordinary triangles.
Each of the three incident edges must occur twice, so each pair
of them occurs once. Thus the three neighbours are distinct and
pairwise adjacent, giving an excluded $K_4$ component.

A vertex $y$ receiving a transfer in the special triangle cannot
give equality either. To reach one it would need the transferring
pair requirement. That requirement also contains $z$ in its clique,
and $z$ receives no pair load. Every remaining type 2 vertex can
reach one from pairs only on a type 2 triangle component of $T$
and with two ordinary triangles at the vertex. Since the component
requirement includes the entire tight triangle, this must hold at
all three vertices. Each tight edge is then used in an ordinary
triangle with the third edge at each of its ends. The two third
edges must lead to a common neighbour. Applying this on all three
sides gives one common fourth vertex, again a $K_4$ component.

This proves strictness in every component without the root.
Lemma~\ref{M:forest} gives the desired forest, hence simultaneous
comparisons. The ordinary assignments and blank component
colourings of Section~\ref{M:sec2} prove Theorem~\ref{M:main}.

\section{Stable partitions of colour supports}\label{AJ:sec1}

\begin{itemize}
\item We allow a colour of unrestricted support alongside
an ordered family of colours whose supports may each have
many odd cycles (Theorem~\ref{AJ:thm:ordered}).
\item A local condition on paths outside each directed
odd cycle suffices for a rank reduction on a single
support. Its proof uses only the parties in one sink
strongly connected component (Lemma~\ref{AJ:lem:rank}).
\item Further tests allow an edge to improve at either end
and allow previous colours on edges of odd cycles
(Sections~\ref{AJ:sec:twoends} and~\ref{AJ:sec:ordertests}).
\item With fixed ranks, a skipped edge can sometimes be
charged to a neighbour that is still uncoloured.
This also allows us to reserve two list entries per edge
under a condition on common supports
(Section~\ref{AJ:sec:last}).
\end{itemize}

All graphs are finite loopless multigraphs. Parallel edges
are distinguished, and two of them form a cycle. A path has
distinct vertices, and a cycle repeats only its first vertex
at the end. A proper edge colouring separates distinct edges
having a common endpoint. Fix a positive integer $k$, an
ordinary proper $k$-edge colouring of $G$, and a finite list
$L_0(e)$ of at least $k$ colours at each edge. The list edge
colouring conjecture asks for a proper colouring from these
lists in full generality. We give sufficient conditions.

The support of a colour has the edges listing it and their
endpoints. We may rename a colour separately in the
connected components of its support, since their vertex
sets are disjoint. We use the usual blocks, so that each
cycle lies in a block and any path outside a cycle between
two of its vertices lies in that same block. Indeed such a
path together with the cycle remains connected after any
one vertex is deleted. We will only need blocks containing
an odd cycle.

For an odd cycle $C$ of a graph $H$, an \emph{outside path}
has distinct ends on $C$, no internal vertex on $C$ and
no edge of $C$. A single edge is allowed. Say that its
interior is \emph{coverable} if some collection of mutually
vertex-disjoint single edges and odd cycles of $H-V(C)$
covers all its internal vertices. Other vertices may also
be covered. The empty interior is coverable.

\begin{theorem}\label{AJ:thm:ordered}
Besides colours with bipartite support, allow at most one
colour with unrestricted support and an ordered sequence of
other colours. Suppose the following hold for each colour
in the sequence.
\begin{enumerate}
\item No edge of any odd cycle of its support lists an
earlier colour in the sequence.
\item In its support no odd cycle has an outside path
with coverable interior.
\end{enumerate}
Then $G$ admits a proper colouring from the lists.
\end{theorem}

The first condition is vacuous for a sequence of length one.
There is no disjointness requirement involving the colour
with unrestricted support.

\begin{corollary}\label{AJ:cor:blocks}
In Theorem~\ref{AJ:thm:ordered} the second condition holds
if every nonbipartite block of each support in the sequence
has one of the following forms.
\begin{enumerate}
\item An odd cycle.
\item A bipartite graph with sides $S,T$ and one extra
edge joining two vertices of $S$, where every vertex
of $T$ has degree two in the whole support.
\end{enumerate}
It also holds if, within every such support, no two
distinct odd cycles share an edge.
\end{corollary}
\begin{proof}
In the first type there is no outside path. In the second
type every odd cycle uses the extra edge, so any outside
path lies in the bipartite remainder. Both ends belong
to $S$, since at a vertex in $T$ the cycle already uses
both edges. On a path of length $2m$ the $m$ vertices in
$T$ have only the $m-1$ internal vertices of $S$ available
as neighbours off the cycle. A covering collection would
give them distinct neighbours, by orienting cycles and
using both directions of the single edges. This is
impossible. Finally, any outside path together with one
of the two arcs of the given odd cycle gives a different
odd cycle sharing at least one edge with it.
\end{proof}

For example take one odd path and arbitrarily many even paths
between two vertices, all internally disjoint, with degree two
at each internal vertex. Deleting the first edge of the odd
path leaves a bipartite graph with the junctions and both
ends of the deleted edge in the same part. Thus this example
allows arbitrarily many odd cycles sharing an arbitrarily
long path. More generally the second type permits adding
an edge between original vertices after replacing each
edge of a multigraph by an even path with new internal
vertices.

For the covering test it suffices to assign each internal
vertex a distinct neighbour off $C$. Indeed direct arcs
to the assigned neighbours. Indegrees and outdegrees are
at most one, with outdegree one required at every internal
vertex of the outside path. Retain odd cycles, split even
cycles into pairs (using the underlying edge for a directed
two-cycle), and pair along each directed path from its
start, since its last vertex is optional. This proves the
converse of the necessity used above.

\paragraph{Relation to earlier results.}
Fleiner's extension of Galvin's method
\cite[Theorem 2 in the EGRES version]{Fleiner} treats bipartite
supports. We use his ranks from paired ordinary matching
classes. Our earlier ordered cactus result
Theorem~\ref{F:cactus_thm} used changes of ranks within
one support. The exchange on one cycle already appears
in Lemma~\ref{F:exchange}. Here arbitrary bipartite blocks are allowed
alongside the odd blocks of Corollary~\ref{AJ:cor:blocks}.
We retain the option of a last unrestricted colour from
Section~\ref{I:resid}. We give the arguments below.
The change is to use Tan's stable partition \cite{Tan}
in place of a stable matching when there are odd cycles.
The partition gives a local obstruction involving only
outside paths with coverable interior.

\section{A reduction on one support}\label{AJ:sec2}

Use distinct positive integral incidence ranks at each
vertex, preferring smaller ranks. The rank at $u$ on $e$
is $r(u,e)$. A slot at $u$ is a rank in use there.
In a graph $H$ carrying these ranks give the edges arbitrary
nonnegative integral slacks. An edge of zero slack is tight.
Call a cycle directed if in some traversal the departure is
preferred to the arrival at every vertex. In that traversal
write $a(u)<b(u)$ for their ranks at $u$ and
$g(u)=b(u)-a(u)$ for the gap.

\subsection{The stable partition}

A stable partition consists of singleton vertices, pairs
joined by one chosen edge and directed odd cycles, partitioning
the vertices. Call each part a party. Throughout this paper
an odd party means a nonsingleton odd cycle party.
The chosen edges of a party are
the pair edge or all the edges of the cycle, with none at a
singleton. The threshold at a vertex is the largest rank
of its chosen incidences, or infinity for a singleton.
Every edge outside the chosen edges must have rank greater
than threshold at some end.

This is the stable partition of the roommates problem with
even cycles split into pairs. See \cite[Section 2, Proposition 3.2
and Theorem 6.6]{Tan} for the original setting. We include a direct proof
of existence to handle parallel edges with separate ranks.
Let $x_u$ vary in $[0,\deg_H(u)]$. At an incidence of
position $i$ in the local order of $H$, starting at one,
offer
\[
                 \min(1,\max(0,x_u-i+1)).
\]
Give edge $e$ weight $w_e$ equal to the smaller of its two
offers. Simultaneously replace $x_u$ by
$x_u+1-\sum_{e\ni u}w_e$ clipped to its interval.
This continuous self-map of a compact box has a fixed
point by Brouwer's theorem.

At the fixed point each vertex has total incident weight
at most one. Indeed total greater than one would force
$x_u=0$, giving total zero. Total less than one requires
$x_u=\deg_H(u)$, so that all offers there are one.
Every edge of weight strictly between zero and one needs
at least one fractional offer. Each vertex makes at most
one such offer and then has total weight one. Thus there
are at most as many fractional edges as vertices of total
one incident to them. Each such vertex has at least two
fractional edges. Counting incidences gives equality,
with no other ends of fractional edges. Hence the
fractional edges are disjoint cycles, with just one
fractional offer per edge and one per vertex on them.
Direct each towards its fractional offer. The departure
has offer one, so precedes the arrival.

Weight-one edges give disjoint pairs. At an edge of weight
zero some end has offer zero, so the vertex there has total
one and all its positive incidences precede this edge.
The remaining vertices are singletons. Split each even
cycle into alternate pairs. Each discarded cycle edge
has a preferred chosen edge at its head, and splitting
only lowers thresholds or keeps them fixed. This proves
existence.

\subsection{Choosing where to leave a vertex exposed}

Call an outside path from $w$ to $v$ on a directed cycle
$C$ a \emph{directed return} to $v$ if the first edge ranks
below $b(w)$ in numerical value at $w$, the last ranks
above $b(v)$ at $v$, and at each internal vertex the
departure is preferred to the arrival along the path.
For a vertex $v$ of $C$ consider the set $L_v$ of tight
edges that occur last on some directed return to $v$
with coverable interior. Write
\[
  m(v)=\max\bigl(\{b(v)\}\cup\{r(v,e):e\in L_v\}\bigr).
\]
Set $\tau(e)=1$ on tight edges and $0$ otherwise.

\begin{lemma}\label{AJ:lem:rank}
Suppose on each directed odd cycle of $H$ there is a
vertex $v$ with successor $s$ satisfying at least one
of the following conditions, where $f$ is the cycle
edge from $v$ to $s$.
\begin{enumerate}
\item The arrival at $v$ has positive slack and $L_v$
is empty.
\item $m(v)-a(v)\le g(s)-\tau(f)$.
\end{enumerate}
There is a matching in $H$ after whose removal we can
reassign slots to the surviving incidences, using distinct
old slots at each vertex, so that every surviving tight
edge decreases its rank sum and no surviving edge increases
its rank sum.
\end{lemma}

In particular when there are no outside paths with coverable
interior it suffices that each directed odd cycle have an
edge of positive slack or a strict rise in the gaps.
For a strict rise expose the vertex just before the larger
gap. We prove the lemma with the full path test.

\begin{proof}
If $H$ has no edges we are done. Take a stable partition.
There is at least one nonsingleton party, since an edge
between singletons would have neither end after threshold.
Use each pair and in each odd party leave one vertex $v$
as in the hypothesis exposed, taking the alternate edges
covering the rest of the cycle. Call the vertices of this
provisional matching covered.

On the nonsingleton parties make a directed multigraph,
allowing loops. For each tight edge outside the partition
which ranks before threshold at a covered vertex, draw
an arrow from the party of this vertex to the party of
the opposite end. By stability the opposite end ranks
after threshold and belongs to a nonsingleton party.
Choose a sink strongly connected component of this
multigraph. Implement just the provisional matches in it.

\paragraph{Why the path test applies.}
Suppose an arrow from the sink arrives at an exposed vertex
$v$ on an odd party $C$. Its source party is in the sink,
so there is a shortest directed path of parties from $C$
to the source. Append the given arrow. If the arrow is a
loop it already goes from a covered vertex $w$ of $C$ to $v$.
Otherwise the first arrow starts at such a $w$, and the
intermediate parties are distinct and different from $C$.

Within each intermediate party join its entry site to its
exit site by its pair edge or along the original directed
cycle of the partition, using a path of length zero when
they coincide. In particular these connections can use
cycle edges outside the provisional matching.
This gives a simple outside path. At an entry the incoming
arrow ranks after threshold and at an exit the outgoing
arrow ranks before threshold. If the two sites differ, the
first edge of the internal connection is preferred to the
incoming arrow and its last edge is the threshold edge at
the exit. All other internal comparisons follow the cycle.
At coincident sites the two arrow comparisons suffice.
Thus this path is a directed return, and its interior is
covered by those intermediate parties. The last edge
therefore belongs to $L_v$.

\paragraph{Reassignment.}
Only use slots of $H$. At each implemented pair shift all
incidences after the matching edge down by one place in
the local order, using the old matched slot first.
At each covered cycle vertex in the sink give the surviving
cycle incidence the lower slot $a$. Shift all incidences
after the upper slot $b$ down by one place, starting at $b$.
Keep all intermediate slots fixed. This works whichever
cycle incidence was matched.

At an exposed $v$ of the sink use only the actual arrows
into $v$ from within the sink. In increasing order their
ranks are $c_1,\ldots,c_j$, all greater than $b(v)$.
Under the first condition there are none and we change
nothing there. Otherwise give the arrival slot $a(v)$,
shift those $j$ incidences successively into the preceding
slots starting with $b(v)$, and place the departure in
the last vacated slot, namely $c_j$ or $b(v)$ for $j=0$.
No other incidence at $v$ changes.

A surviving cycle edge away from the exposure gains the
gap at its head. At an exposure the arrival gains $g(v)$
or stays fixed with positive slack. The departure gains
$g(s)$ at its head, and its rank at $v$ increases by at
most $m(v)-a(v)$ under the second condition or remains
fixed under the first. Thus its rank sum drops by at
least $\tau(f)$. Every tight edge outside the partition
meeting an implemented match improves at a covered site
after threshold, or sends an arrow from a covered site.
In the latter case its other end is in the sink, after
threshold. It improves there by the covered-site shift
or by the shift of actual incoming arrows at an exposure.
No nonpartition incidence increases.

Set aside all surviving edges meeting the implemented
matching. Every changed incidence at an exposed site
belongs to such an edge, because the two cycle neighbours
are covered and the shifted arrows start at covered sites.
All remaining edges therefore keep both original slots.
Their directed cycles inherit the tests since paths and
coverings can only disappear. Apply induction on the
number of edges to these remaining edges, with unchanged
slacks. Their slots are disjoint from the slots now in use
on the edges set aside. The matchings combine since no
vertex covered by the implemented matching is used again.
\end{proof}

\subsection{Application to lists}

\begin{proof}[Proof of Theorem~\ref{AJ:thm:ordered}]
Maintain positive ranks, distinct at each vertex, with
\[
                 r(u,e)+r(v,e)\le |L(e)|+1\qquad(e=uv)
\]
for the current lists $L$. The difference between the right
and left sides is the slack. Initially pair the $k$ ordinary
matching classes, leaving one aside for odd $k$.
Direct each path and even cycle in the union of the two
classes of pair $i$ in order, for $1\le i\le\lfloor k/2\rfloor$.
Assign rank $i$ at tails and $k+1-i$ at heads. Give the
remaining matching rank $(k+1)/2$ at both ends when present.
These are the paired ranks of \cite{Fleiner}, up to reversal.

Process the ordered colours first. On reaching one of
these colours take its current support $H$ of uncoloured
edges and use Lemma~\ref{AJ:lem:rank}. Indeed, any surviving
odd cycle still has its original ranks since no earlier
step used any of its edges or slots. On a directed such
cycle a constant gap $g$ would give
$a(u)+a(v)=k+1-g$ at every consecutive pair of vertices.
Odd length would force all departure ranks equal and
hence the same unordered rank pair on every edge. This
puts the cycle in a union of at most two ordinary matchings,
which is impossible. Thus some gap rises strictly and
the path condition persists under deletion.

Give the colour to the matching obtained, delete these
edges and discard this colour from all remaining lists.
Use the reassignment on $H$ and change nothing elsewhere.
An edge losing the colour either had positive integral
slack or its rank sum dropped by at least one. This proves
the maintained inequality. Process all bipartite colours
next, for which the lemma has no cycle hypothesis.
Every remaining edge now has list size at most one,
so its two ranks must both be one and it must list the
final colour. These edges form a matching. If there is
no final colour then no edge can remain.
\end{proof}

\paragraph{An example for the bound involving the successor.}
For $k=4$ take a triangle and double the edge $01$.
Use the following ranks in the indicated endpoint order.
\[
\begin{array}{c|cccc}
  \text{edge}&01&12&20&\text{extra }01\\\hline
  \text{ranks}&1,4&1,4&3,2&3,2
\end{array}
\]
These are paired ranks from the directed paths $012$ and
$102$, using the extra edge on the second path.
Take all edges tight. On $0120$ with the original $01$
the gaps are $1,3,1$. At the only rise, vertex $0$, the
extra edge gives a directed return from $1$ with empty
interior. Its rank $3$ at $0$ is still less than
$a(0)+g(1)=4$. The other triangle is not directed.
Matching $12$ and using the reassignment above gives
rank sum four on each of the three surviving edges.

\section{Improving an edge at either end}\label{AJ:sec:twoends}

At an exposed vertex a late edge may require more rank
than the next cycle gap supplies. If it is a chord, we
can sometimes improve it at its other end instead.

Use the stable partition reduction, with smaller ranks
preferred. Write $r(u,e)$ for a rank and $\tau(e)$ for
the indicator that $e$ is tight. For a directed odd cycle
$C$ write $a(u)<b(u)$ for the departure and arrival ranks
at $u$, and $g(u)=b(u)-a(u)$. Choose a vertex $v$ to
expose, matching alternate cycle edges on the remaining
vertices. Call the other vertices of $C$ covered.

Consider the tight edges $e$ outside $C$ at $v$ which are
the final edge of a directed return from some $w\ne v$
on $C$ to $v$, with coverable interior. In particular the
first rank on that path at $w$ is less than $b(w)$, the
last at $v$ exceeds $b(v)$, and each internal departure
is preferred to the arrival. A single edge counts.
Call an edge outside $C$ with both ends on $C$ a chord,
including a parallel copy of a cycle edge.

Assign each edge under consideration to $v$,
or, for a chord $e=vu$, to $u$ if
\[
                      a(u)<r(u,e)<b(u).
\]
For each surviving cycle incidence define a cost $c$ as follows.
\begin{itemize}
\item At a covered $u$ the sole surviving incidence has cost
\[
  \max\bigl(\{a(u)\}\cup\{r(u,e):e\text{ assigned to }u\}\bigr)
  -a(u).
\]
\item At $v$ give the arrival cost zero and the departure cost
\[
  \max\bigl(\{b(v)\}\cup\{r(v,e):e\text{ assigned to }v\}\bigr)
  -a(v).
\]
If nothing is assigned to $v$, we may instead give the
arrival cost $g(v)$ and the departure cost zero.
\end{itemize}

\begin{lemma}\label{AJ:lem:twoends}
Suppose on every directed odd cycle some exposure and
assignments satisfy, for each surviving cycle edge $e$
from $u$ to $w$,
\[
                c(u,e)+c(w,e)\leq g(w)-\tau(e).
\]
Then a matching can be removed and the remaining incidences
of the support reassigned among its old local slots so that
every surviving tight edge decreases its rank sum and no
other surviving edge increases it.
\end{lemma}
\begin{proof}
Use the provisional matching on each odd party with its
chosen exposure, and the matched edge of each pair party.
Use the sink strongly connected component on nonsingleton
parties with the arrows of tight edges as before. Implement
the matching on this sink. A tight nonpartition edge better
than threshold at a covered vertex there points to a site
in the sink where it is worse than threshold. If this site
is exposed, the arrow is the last edge of a directed return
with coverable interior, as in the stable partition argument.
Indeed, along a shortest return on parties join the entering
site to the departing site within each other party by its
matched edge or by following its original directed cycle,
using a path of length zero if the sites coincide. The
entering arrow is worse than threshold and the departing
arrow better, so the internal comparisons are strict.

Keep the assignments only for these actual arrows into
exposed sites from covered vertices in the sink. All costs
can only decrease. At a covered vertex any assignment kept
there comes from a chord to the unique exposure of its own
party. In particular the cost bound there includes all
such assignments. At an exposure keep the chosen rule,
even if deleting assignments made the alternative available.

At a pair party shift incidences after the matched slot
down one place in the local order of this support. At a
covered cycle vertex $u$, move the surviving cycle incidence
to $a(u)$ and shift incidences after $b(u)$ down one place,
starting at $b(u)$. Now take the assigned incidences in
increasing order of their old ranks between $a(u)$ and
$b(u)$. Put the first into $a(u)$, each next into the
preceding assigned slot and the surviving cycle incidence
into the final assigned slot. With no assignment leave it
at $a(u)$. This decreases all the assigned ranks and
leaves the other intermediate slots alone.

At an exposed $v$ under the first rule put the arrival in
$a(v)$. Shift the assigned incidences, in order, into the
vacated slot $b(v)$ and the successive vacated assigned
slots. Put the departure into the last vacancy, which is
$b(v)$ if there are no assignments. Under the alternative
rule leave both ranks unchanged.

Each surviving cycle incidence now has rank equal to its
local $a$ plus its cost after restricting the assignments.
The old sum on $e$ from $u$ to $w$ was
$a(u)+a(w)+g(w)$, proving the required bound.
Every tight nonpartition survivor meeting the matching
improves at a covered end after threshold, or gives an
arrow into an exposed site and improves at its assigned
end. No other nonpartition incidences increase.

Set aside all survivors meeting the matching. Every changed
incidence at an exposed site belongs to such an edge, since
only its two cycle incidences and actual incoming arrows
were moved. Residual edges therefore retain their old slots,
disjoint from those now occupied by the edges set aside.
The test persists under deletion. The surviving directed
cycles and their ranks are unchanged, and the paths and
their covering collections can only disappear. Restrict
the assignments accordingly. Repeating gives the assertion,
since no covered vertex remains for later matchings.
\end{proof}

For a fixed exposure and its first rule one may simply
try each possible maximum rank assigned there, including
$b(v)$ for no assignments. Assign to $v$ every considered
edge up to that cutoff and assign all the others away
from $v$ if allowed. Moving an assignment under the cutoff
back to $v$ cannot increase any cost. Try the alternative
rule separately. Assigning everything to $v$ recovers
the test using just the successor gap.

In the ordered application with no earlier ordered name
on an edge of a later odd cycle one may test the initial
paired ranks, taking all slacks as zero. Indeed every
edge of an outside path lies on an odd cycle obtained by
closing that path along one of the two arcs of $C$.
Thus all ranks used by the test are untouched by earlier
steps. Only edges of the cycle and of the paths need
this observation, since a surviving covering collection
was also available initially.

\paragraph{An example with $k=5$.}
Here are the ranks in the indicated endpoint order.
\[
\begin{array}{c|rrrrrrr}
\text{edge}&01&12&23&34&40&20&\text{extra }34\\\hline
\text{ranks}&1,5&2,4&1,5&2,4&3,3&2,4&1,5
\end{array}
\]
Use the paths $01$ and $234$ with the extra $34$ for the
first class pair and the paths $120$ and $34$ with the
original $34$ for the second. Alternate two classes in
each family and use the fifth class on $40$.

Take all edges tight. On the five-cycle with the original
$34$ the gaps in order from $0$ are $2,3,3,3,1$. The only
rises are at $0$ and $4$. The chord $20$ at $0$ and the
extra $34$ at $4$ have respective ranks $4$ and $5$,
exactly the departure rank plus the successor gap in
each case. Both are one-edge paths, so the test using
only the exposed vertex fails.

Expose $0$ and assign $20$ to $2$, where its rank $2$
is between $1$ and $4$. Match $12$ and the original $34$.
The costs summed along $23,01,40$ are respectively
$1,2,0$ against head gaps $3,3,2$. The five-cycle using
the extra $34$ has a rise at $2$ with no late edge there.
The only other odd cycle is $0120$ and it has the same
property. Thus Lemma~\ref{AJ:lem:twoends} applies.

\paragraph{The internal comparisons matter.}
For a separate example again take $k=5$ and all edges
tight. Use
\[
\begin{array}{c|rrrrrr}
 \text{edge}&01&12&20&13&34&40\\\hline
 \text{ranks}&1,5&1,5&2,4&3,3&4,2&1,5
\end{array}
\]
The paired paths are $4012$ and the two paths $20,43$,
with $13$ in the remaining class. On $0120$ the gaps are
$3,4,3$, with the only rise at $0$. The outside path
$1340$ has its interior covered by $34$ and reaches $0$
at rank $5$, exactly the cutoff. It starts at rank $3$
at $1$, better than the arrival of rank $5$. But at $3$
the departure of rank $4$ is worse than the arrival of
rank $3$. Thus there is no directed return at the rise,
and the edge $40$ need not be assigned. Without the
internal test the cost would be $4$ against a head gap
of $4$, and $40$ is not a chord of $0120$.
The only other odd cycle uses $1340$ and the two edges
$02,21$. Its comparisons at $3$ and $4$ disagree, so it
is not directed in either orientation.

\paragraph{A joint test on a fixed sink.}
For an individual step, after fixing the provisional
exposures and the sink, we may even assign an actual
incoming arrow to its covered source in a different odd
party of the sink, subject to the same strict intermediate
rank condition there. Include all assigned arrows at a
site when computing its cost. The slot argument is unchanged.
One must still justify subsequent steps on the remainder,
for instance by the hereditary condition of
Lemma~\ref{AJ:lem:twoends}.

Only arrows internal to the implemented sink enter this test.
These joint choices reduce to a Boolean formula with
clauses of at most two literals. Use one bit for the
assignment of each arrow into an exposed site and one
bit per exposure for its rule. Force assignment to the
target if the source is ineligible. Assignment to the target
implies the first rule there. Each cost is a maximum of
zero and weights activated by single literals. Assignment
at a site activates its rank minus the local $a$ on the
surviving incidence there, using the departure at an
exposure. At an exposure the first rule also activates
the gap on the departure and the alternative activates
the gap on the arrival. For each surviving cycle edge forbid
simultaneous activation of any two weights, one at each
end, whose sum exceeds its bound, taking zero as always
active. These clauses are sufficient since the sum of the
two maxima is the maximum of all the pairwise sums.

\section{Tests for the order of the colours}\label{AJ:sec:ordertests}

We give two ways to allow earlier colours on the edges of
odd cycles. They address the rank condition, leaving the
outside path test in force. In particular both apply when
no outside path on any such cycle has a coverable interior,
including when distinct odd cycles within a support are
edge-disjoint.

Use one initial assignment of positive integral ranks
and one order fixed in advance for all the tests. In each ordered support, call an
edge \emph{fresh} if its list contains no earlier colour
in this order. When we reach the support, any surviving
fresh edge retains both its original ranks, since each step
uses only slots within the current support. Call an odd
cycle \emph{blocked} if it has a cyclic direction in which
every departure is preferred to the arrival, every cycle
edge is tight and all the gaps are equal. A directed odd
cycle that is not blocked has either an arrival of positive
slack or a strict rise of the gap at some step.

\paragraph{Three consecutive fresh edges.}
Use the initial ranks from the paired ordinary matching
classes. Treat a leftover class as a group by itself.
It suffices for excluding blockage that a cycle have three
consecutive fresh edges with the first and third in different
groups of classes. All its other edges may list earlier
colours.

Indeed, suppose the cycle survives and is blocked. Number
these edges $1,2,3$ in the direction of preference and write
$a_i$ for the departing rank of edge $i$. With common gap
$g$ we have
\[
               a_1+a_2+g=k+1,\qquad a_2+a_3+g=k+1.
\]
Thus $a_1=a_3$. Since both outer edges still have rank sum
$k+1$, their unordered rank pairs coincide. These pairs
identify the group of ordinary classes, a contradiction.
The argument works in either direction. It uses only the
common original sum on the three edges and the difference of
the two outer unordered pairs. As before, a wholly fresh odd
cycle is also allowed. The same recurrence around it would
put the entire cycle in one group, which consists of at most
two matchings.

\paragraph{An example with three overlapping supports.}
Take four internally disjoint paths between $u$ and $v$.
The middle column gives a proper ordinary $4$-edge colouring
in order from $u$ to $v$. Give each edge on a path the
names in the last column, filling its list to size four
with names private to that edge.
\[
\begin{array}{c|c|c}
\text{path}&\text{ordinary classes}&\text{shared list names}\\ \hline
R&2,3&a,b,c\\
S&1&a\\
T&3,1,4&b\\
U&4,1,2&c
\end{array}
\]
The supports of $a,b,c$ are the three odd cycles made
from $R$ and one of $S,T,U$, respectively. Each support
has just one cycle. Even if one of these three names is
left until last, the other two supports share $R$, so
neither order keeps their two cycles wholly fresh.
Pair classes $1,4$ and $2,3$. Process $a$ first on its
fresh triangle. For $b$ and $c$ use the three fresh edges
of $T$ and $U$, respectively. In each case the outer
classes are in different groups. This separates the two
order conditions.

\paragraph{A test using arbitrary initial ranks.}
This second sufficient test needs no fresh edge. Use distinct
positive ranks at each vertex satisfying the initial rank
inequality. Choose either cyclic order on an odd cycle of
length $n$ and put $e_i=v_i v_{i+1}$ with indices modulo $n$.
Define
\[
 m_i=1+|L_0(e_i)|-
       |\{\text{earlier colours in }L_0(e_i)\}|,\qquad
 c_i=\sum_{j=0}^{n-1}(-1)^j m_{i+j},
\]
where $L_0$ denotes the original lists. If the cycle
survives, $m_i$ is exactly one plus the remaining list size
on $e_i$. If it is blocked in this direction with gap $g$,
tightness gives
\[
           a_i+a_{i+1}+g=m_i,\qquad 2a_i+g=c_i.
\]
The second equality follows by alternating summation, using
oddness. In particular one fresh edge fixes $g$ in this
direction from its original departing rank.

For each positive integer $g$ test whether the two prescribed
ranks at every $v_i$, in departure and arrival order,
\[
                \left(\frac{c_i-g}{2},\frac{c_i+g}{2}\right),
\]
are possible under the following local operations. One need
try only positive differences between two original slots at
any one fixed vertex of the cycle. Discard a trial immediately
if a prescribed rank is absent from the original slots of its
vertex.

At each vertex keep all original incidences for the test,
including those which may eventually be coloured. Start with
the original ranks. At each earlier colour freely permute
the slots on the edges incident there whose original lists
contain that colour, fixing all others. It suffices to track
the ordered positions of the two prescribed slots. Either
one alone inside the permutation set can move to any member
of the set. When both are inside, they can move to any two
distinct members in order. In each case the untracked slots
can complete the permutation. Require that the two slots
can finish on the prescribed edges at that vertex.

Every actual rank history on surviving incidences is included.
At one step the surviving incidences of the current support
use distinct slots previously on that support. Complete the
assignment to a permutation by assigning the unused slots
to the edges just coloured. Keep all other slots fixed,
including those on previously coloured edges. This gives an
allowed permutation on the possibly larger set in the test.
Induction proves the inclusion.

If for each orientation every trial gap fails at some vertex,
blockage is impossible. The tests may ignore correlations
between different vertices. One may choose a different
sufficient test for each odd cycle of each ordered support,
since every surviving cycle was already present there.

\section{The last common colour of two edges}\label{AJ:sec:last}

Here the ranks and lists stay fixed from the start.
We retain strict preferences and adapt the count of
preferred neighbours in \cite[Theorem 2]{Fleiner}.
We write $L(e)$ for the original list. A blank edge is one not yet
coloured. For each edge $e$ let $N(e)$ consist of the
other edges $f$ which share a colour on their lists with
$e$ and are preferred to $e$ at some common endpoint.
Count each such edge once, even for parallel edges. We use
only the bound
\[
                        |N(e)|\le |L(e)|-1.
\]
Indeed, for positive integer ranks distinct at each vertex,
the rank inequality implies this bound since for $e=uv$
we have $|N(e)|\le r(u,e)+r(v,e)-2$.

Choose an order on all names, reserving the last name,
or more generally a final set of names, for a separate
completion. Write $Z(e)$ for the reserved names in $L(e)$.
Test each nonreserved name $c$ on every directed odd cycle
of its support. Require a vertex $v$ with the following
properties, writing $e,f$ for the arrival and departure
edges there.
\begin{enumerate}
\item The last common name in $L(e)$ and $L(f)$ is $c$.
The comparison includes the reserved names.
\item There is no directed return to $v$ with coverable
interior, using the ranks of this support.
\end{enumerate}
In particular the test is automatic on bipartite supports.
There is no freshness condition on the edges of the cycle.

\begin{theorem}\label{AJ:thm:last}
Under the bound and tests above, one can colour with
nonreserved names so that every remaining blank edge $e$
has $Z(e)\ne\varnothing$ and at most $|Z(e)|-1$ blank
neighbours in $N(e)$ sharing a reserved name with $e$.
In particular, if each edge lists at most one reserved
name, the lists suffice.
\end{theorem}
\begin{proof}
Process the nonreserved names in order. For each $c$
take the blank edges listing $c$. We choose a matching
to receive $c$. Every skipped edge of this support will
either have a preferred neighbour in the matching or
be recorded as an exception with a witness.

Apply the stable partition construction of Section~\ref{AJ:sec2} to
the current support. On every odd party use the provisional
matching exposing a vertex $v$ from the test. The test
persists under deletion since the lists and ranks used
for it are fixed, and any directed return and covering
collection after deletion were already present before.
Use the chosen edge of each pair party. Draw the arrows
from covered sites on \emph{all} nonpartition edges better
than threshold there, regardless of slack. If any edges
remain take a sink strongly connected component on the
nonsingleton parties.

No arrow from this sink can enter an exposed site $v$.
Indeed it enters after the arrival rank there by stability.
A shortest return on parties, followed by that arrow,
gives a directed return from a different, covered site
on the same odd cycle. Inside each intermediate odd party
walk in its directed order, and in a pair use the matched
edge if the sites differ. The entering arrow is worse than
threshold and the leaving arrow is better, giving the
required comparisons also for coincident sites. The
intermediate parties cover the interior. A loop itself
gives a one-edge return.

Implement the provisional matching on the sink.
Set aside all other edges meeting this matching. Each
nonpartition edge set aside has a preferred matched
neighbour. At a covered end after threshold this follows
directly, and a better incidence sends an arrow to such
a covered end. On an odd party each surviving cycle edge
other than the arrival $e$ at $v$ has its head matched
along the preferred departure. Record $e$ as an exception
with witness $f$, the departure at $v$. This $f$ is
preferred to $e$ and remains blank, since the successor
of $v$ is already matched on the cycle. Repeat on the
edges outside the matching and the set-aside edges.
The matchings combine as each subsequent step avoids
the covered vertices. In particular each witness $f$
is still blank after the entire step for $c$.

Now let $e$ be blank after all nonreserved names. For
each such name in $L(e)$ count one edge of $N(e)$.
For an exception count its witness, and otherwise count
a preferred neighbour matched in that name. These edges
are distinct. Matched neighbours receive only one colour.
A witness was still blank just after its step and cannot
receive a later colour in $L(e)$ by the last common name
condition. Nor can the same witness serve twice at $e$,
since the pair has a unique last common name.

We have counted $|L(e)|-|Z(e)|$ distinct edges. None is a
blank neighbour sharing a reserved name with $e$, since
matched neighbours have already been coloured and witnesses
share no reserved name with $e$. Subtracting from the bound
on $|N(e)|$ gives the asserted bound and forces
$|Z(e)|\ge1$. If $|Z(e)|\le1$ throughout, two meeting blank
edges cannot share their remaining name, since one is
preferred to the other at their common endpoint. Give
each its remaining name.
\end{proof}

\paragraph{An example without a fresh triple.}
Take a path of length two from $u$ to $v$ and three
additional edges directly from $u$ to $v$. The five edges
pairwise meet, so use five ordinary classes. Give both path
edges the names $a,b,c$, and give the three direct edges
one each of $a,b,c$ respectively. Fill each list to size
five with names private to its edge. Each of $a,b,c$ has
a triangle as support. At either endpoint of its direct
edge this is the only common name on the two triangle
edges there. There is no outside path in the support.
Thus the test works in every order with one name reserved.
In contrast, at least two of $a,b,c$ must precede the
reserved name, and the later of these two has at most one
fresh edge on its triangle. The direct edge is fresh if
its private names follow the three shared names.

\begin{corollary}\label{AJ:cor:two}
Under the bound and tests of Theorem~\ref{AJ:thm:last},
suppose $|Z(e)|\le 2$ on every edge and the intersection
of the supports of each two distinct reserved names has
no directed odd cycle in the given ranks. Then the lists suffice.
\end{corollary}
\begin{proof}
Use the partial colouring of that theorem. Make a simple
graph on its blank edges, joining two when they meet
and share at least one reserved name. For each adjacency
choose a common endpoint and direct the adjacency from
the preferred edge there to the other. By the theorem the
indegree at $e$ is at most $|Z(e)|-1$, so at most one.
Consequently each connected component is a tree with at
most one singleton list, or is unicyclic with all lists
of size two. Here lists refer to $Z$.

Colour a tree from its singleton if present, or from any
root otherwise, always avoiding the parent colour.
In a unicyclic component colour the cycle first and then
work outwards. If two successive lists on the cycle differ,
start at one with a colour missing at its neighbour and
proceed the long way around to that neighbour. Otherwise
alternate the two names if the cycle is even.

Suppose an odd cycle remains with the same two reserved
names throughout. No three of its corresponding edges
can meet at a vertex of $G$, since the worst would have
two different preferred blank neighbours sharing a
reserved name, regardless of how adjacencies were directed.
The corresponding subgraph of $G$ is connected with
maximum degree two. Each edge meets two distinct others,
so this subgraph must be a cycle of the same odd length.
On the conflict cycle every edge points into one
vertex and each vertex has indegree at most one. Hence
every vertex has indegree one along the cycle, and its
directions are consistent. Traverse the original cycle
in the reverse order of these arrows. At each vertex its
departure is preferred to its arrival. This gives a directed
odd cycle in the intersection of the two supports, a
contradiction.
\end{proof}

The completion uses the path and cycle principle of
Section~\ref{I:resid} on the graph of conflicts. Meeting edges with disjoint remaining
lists impose no constraint on one another.

\section{Successive pairs of ordinary matching classes}\label{AK:sec1}

\begin{itemize}
\item A condition on two ordinary classes at a time
allows many nonbipartite supports alongside one
unrestricted support (Theorem~\ref{AK:thm:main}).
\item We can instead use layers of chords inside individual
odd cycles of a stable partition (Theorem~\ref{AK:thm:local}).
\item The bounds on the number of edges and on path length
are sharp for the reduction with prescribed incidence ranks.
Even choosing those ranks separately for each candidate
first colour has limitations (Theorem~\ref{AK:thm:limit}).
\end{itemize}

All graphs are finite loopless multigraphs. Parallel edges
are distinguished and two form a cycle. Paths have distinct
vertices, and cycles repeat only the first vertex at the end.
Fix a proper edge colouring of $G$ with $k\ge1$ ordinary
colours, allowing unused colours. Each edge $e$ has a finite
list $L(e)$ of at least $k$ names. The list edge colouring
conjecture asks for a proper edge colouring choosing one
listed name on each edge, in full generality. We give
sufficient conditions. The support of a name consists of
all edges listing it and their endpoints. We may distinguish
the connected components of a support by naming them
separately since they do not meet.

Allow any names with bipartite supports and at most one
further name of arbitrary support. Suppose the remaining
names have pairwise edge-disjoint supports. Write
$\mathcal H$ for the connected components of these latter
supports. Members of $\mathcal H$ can share vertices, and
the unrestricted and bipartite supports may overlap them
arbitrarily. Group the $k$ ordinary matching classes into
pairs, leaving one singleton if $k$ is odd.

\begin{theorem}\label{AK:thm:main}
The lists suffice if each $H\in\mathcal H$ satisfies at
least one of the following conditions.
\begin{enumerate}
\item $H$ has at most seven edges.
\item For each of the chosen pairs of classes, the edges of $H$ in those
two classes form paths of length at most three and even
cycles of length at most four.
\end{enumerate}
When $k$ is even we may exempt one common pair entirely.
There is no restriction on the singleton when $k$ is odd.
\end{theorem}

For example there is no length restriction on the
alternating paths in the whole graph $G$. A pair need
only be tested on each indicated support separately.
Section~\ref{AK:sec:global} also gives a test counting the
pairs with two branching vertices on an alternating path.

\paragraph{Rank reductions.}
Put $K=k+1$. Use Fleiner's paired ranks, up to reversal of
component orientations \cite[Theorem 2 in the EGRES version]{Fleiner}.
Index the pairs by $1\le i\le\lfloor k/2\rfloor$.
Direct each path or even cycle in the union of the two
classes of pair $i$ consistently, giving its edges rank
$i$ at their tails and $K-i$ at their heads. Give the
singleton rank $K/2$ at both ends. The ranks at a vertex
are distinct positive integers. A \emph{reduction} of a
support takes a matching in it and reassigns the incidences
of all surviving support edges to distinct original support
slots at their own vertices, making each surviving sum
at most $k$. A slot is a rank available at that vertex.
Slots of edges outside the support are left alone.

Reductions for all $H\in\mathcal H$ suffice. Give each
matching its name and erase that name on the remaining
edges. The reductions use disjoint slots at every vertex,
so every uncoloured $e=uv$ has distinct local ranks with
\[
                       r(u,e)+r(v,e)\le |L(e)|+1
\]
for its remaining list. Indeed each such edge lost at
most one name, and if so its rank sum dropped by at least
one. For each bipartite support in turn take a stable
matching with smaller ranks preferred. Such a matching
exists by the bipartite case of the stable partition
argument in Section~\ref{AJ:sec2}, including with
separate ranks at parallel incidences. Give the matching
its name and discard the name. At each covered vertex
shift the worse incidences of this support one place
towards the matched slot in the local support order.
Every skipped support edge improves at least at one end
by stability. This preserves the inequality. At the end
any surviving edge has at most one name left, so both
ranks must be one and that name must be present. These
edges form a matching and can take the unrestricted name.

This last argument follows Section~\ref{AJ:sec2}.
The new issue is how to reduce the earlier supports
without stability in a bipartite graph. We start with a
matching on just the first classes admitted, then change
the matching each time a new pair is admitted. Only
the current matching and the new pair need be considered
together. Later we compare this construction with the
local method of Section~\ref{AJ:sec1} based on Tan's stable
partitions \cite{Tan}.

\section{Adding a pair of ranks}\label{AK:sec:layers}

Put $K=k+1$. We work first in one colour support.
A slot at a vertex is an incidence rank available there.
Admit edges in stages, keeping a matching $M$ of the admitted
edges. Every other admitted edge already has distinct local
slots assigned to its incidences, with sum at most $k$.
Of the admitted slots, one is vacant at each vertex covered
by $M$, and none elsewhere. We can change the matching
without touching the assignments already made.

\subsection{The layer lemma}

For $1\le i\le\lfloor k/2\rfloor$ add a layer $F$ of edges
with ranks $i,K-i$, directed from $i$ to $K-i$.
Local distinctness gives paths and cycles, including possible
two-cycles. A vertex with a departure in $F$ is a tail, one
with an arrival a head. It can be both.
The low slot $i$ is available precisely at the tails.

\begin{lemma}\label{AK:lem:layer}
Suppose the old vacancies have ranks in $[i+1,K-i-1]$.
Let $N$ be a matching in $F\cup M$ covering every head,
such that each nonempty path component of
$J=(F\cup M)-N$ has a tail of $F$ at one or both ends.
Then we can use $N$ as the new matching, assigning each
edge of $J$ at least one low slot and using only the low
slots and old vacancies. All assigned sums are at most $k$,
and $|N|\ge |M|$. Among the admitted slots there is then
one vacancy at each site covered by $N$ and none elsewhere.
Each new vacancy has rank in $[i,K-i]$.
The assignments depend only on which slots are available,
independently of the values of the old vacancies in the
specified interval.
\end{lemma}
\begin{proof}
At each vertex the degree in $J$ is the number of
available slots of these two kinds plus the indicator of
being a head minus the indicator of being covered by $N$.
It is at most the number of available slots since $N$
covers every head. Thus an internal vertex of a path, or a vertex
of a cycle, has both slots. Direct each path from the
promised end and each cycle consistently. Put $i$ on each
departure in $J$. At each arrival use the old vacancy
if present and $i$ otherwise. The sums are at most $k$
since $2i\le k$ and $i+(K-i-1)=k$.
Counting all admitted slots at a vertex now gives one
vacancy precisely when $N$ covers it. It is either an old
vacancy or a slot of the added pair. Finally the
$|F|+|M|-|N|$ edges of $J$ need at least that many low
slots, and there are only $|F|$.
\end{proof}

Conversely, if restricted to these slots with a low required
on every edge of $J$, head coverage is necessary by the
local count. A path with neither end a tail would have
fewer low slots than edges. In particular, for $k=3$ with
initial matching of ranks $2,2$ and one layer of ranks
$1,3$, this characterizes the possible matchings for the
reduction in the original slots. Rank $3$ is unusable
and every surviving edge needs a $1$.

\subsection{A sufficient test for the matching}

Contract each component of $F$, including each isolated
vertex, and keep the edges of $M$, retaining loops and
parallel edges. Call the nonbridges of this multigraph
\emph{links} and their original endpoints \emph{ports}.
A loop gives two ports. Write $E(v)$ for the unique
link at a port $v$. Form a directed graph on links.
Draw $e\to f$ for distinct links if some port of $e$
precedes a port of $f$ on a directed path component of
$F$, or if both have ports on one cycle component.

\begin{theorem}\label{AK:thm:ports}
Suppose the cycles of $F$ are even. A matching $N$ as in
Lemma~\ref{AK:lem:layer} exists if there are no four distinct
ports $x,y,z,w$ in this order along a directed path or
within one turn of a directed cycle of $F$ satisfying all
of the following.
\begin{enumerate}
\item The successive distances in edges are one,
a positive even number, and an odd number.
\item Among the four ports only $y,z$ and $x,w$ may
be opposite ends of the same link.
\item Delete from the directed graph all links with a port
on the directed segment $(x,z]$, excluding $x$ and including
$z$. Both $E(w)$ and $E(x)$ remain, and there is a
directed path from $E(w)$ to $E(x)$ in the remaining graph,
possibly of length zero.
\end{enumerate}
\end{theorem}

In particular, paths of at most three edges and even cycles
of at most four edges always work. The four links, with
possible repetitions, would have to lie in a single strongly
connected component before deletion, by the forward arrows
and the return in the last condition. Thus even on a long
path or cycle it suffices that at most three ports there
belong to any one strongly connected component.

\begin{proof}
Use three states at vertices. A retained edge of $M$
has state $\mathrm R$ at both ends and belongs to $N$.
A released edge has state $\mathrm L$ at one end, where it
takes the low slot, and $\mathrm O$ at the other, where it
takes the old vacancy. Vertices originally missed by $M$
also have state $\mathrm O$.

\paragraph{How to finish.}
Call a maximal string of sites outside $\mathrm R$ a run,
counting vertices and using cyclic order on a cycle.
We arrange that every run has even size, except possibly
one starting at the first site of a path. Within each run
add consecutive pairs to $N$ working backwards from its end.
An odd run leaves just its first site unmatched. On a cycle
entirely outside $\mathrm R$ we specify the pairing below.
We also arrange that every $\mathrm L$ has a successor
outside $\mathrm R$ and that consecutive $\mathrm L$ sites
are paired together.

Then every head is covered. At each $\mathrm R$ give the low
slot to its departing $F$ edge and the old vacancy to its
arriving one when present. Elsewhere at most one $F$ edge
survives at a site. Give it the old vacancy at $\mathrm L$
and the low slot at $\mathrm O$. An $\mathrm O$ without a
departure has no surviving $F$ edge, since a terminal
arrival there is matched. If the tail of a surviving $F$
edge is $\mathrm L$, its head is $\mathrm O$ by the pairing
requirement. Thus every survivor has a low slot, proving
the path requirement by the converse above.

\paragraph{Bridges.}
Deleting the bridges gives pieces joined as a forest.
Root each tree of pieces. We show inductively that the
lower end of each parent bridge can accept $\mathrm O$,
and can also accept at least one of $\mathrm R,\mathrm L$.
For the first trial fix it in $\mathrm O$. For the second
start it in $\mathrm R$ with permission to change to
$\mathrm L$. At a bridge to a child which can accept
$\mathrm R$, allow the same flexible choice here, since
the child can also accept $\mathrm O$. Otherwise fix
$\mathrm O$ here with $\mathrm L$ at the child.
Each trial gives a complete assignment in the descendant
subtree. Choices in distinct child subtrees are independent.
At the root omit the parent trial. It remains to solve
each piece with these fixed and flexible choices.

\paragraph{Links.}
Keep flexible sites in $\mathrm R$ for now.
Start each link undecided in $\mathrm R$ at both ports.
In the directed graph induced on undecided links take a
sink strongly connected component. If a port of a link
there immediately precedes a run of odd size, release
that link, changing this port to $\mathrm L$ and then
its mate to $\mathrm O$, in that order even for a loop.
Otherwise retain the entire sink permanently.
Remove the decided links from the directed graph and repeat.
A port retained permanently cannot become eligible during
these decisions. At retention no undecided link outside
the sink has a port later on its path or anywhere on its
cycle, since that would give an outgoing arrow.
Hence when the decisions end only flexible sites can
precede odd runs in state $\mathrm R$.

\paragraph{Two changes of parity.}
Every $\mathrm L$ has a successor already outside
$\mathrm R$. For a site outside $\mathrm R$ count the
consecutive sites outside $\mathrm R$ from it forwards,
including itself, stopping at the next $\mathrm R$ or
the end of the path. On a cycle use this count only
while an $\mathrm R$ remains. A change of the stopping
site to $\mathrm L$ adds an even number to the count
when still defined, since that site precedes an odd run.
Thus a change of parity requires the stopping site to
become $\mathrm O$.

Suppose consecutive sites $x,y$ are both changed to
$\mathrm L$ in the link decisions. Site $y$ changed first.
Just after that individual change, before changing its mate,
the count from $y$ was even. Just before changing $x$
it was odd. At the first change of parity the stopping
site $z$ became $\mathrm O$, at positive even distance
from $y$. All sites from $y$ through $z$ are therefore
outside $\mathrm R$ when we decide to change $x$.

The count from $x$ starts even if defined. If it ever
becomes odd, the first change of parity likewise gives
a port $w$ becoming $\mathrm O$ at even distance from $x$,
strictly beyond $z$. The order of individual changes is
$y,z,x,w$. Each $\mathrm L$ change is immediately followed
by its mate becoming $\mathrm O$, giving precisely the
mate restrictions in the statement. When we chose the link
at $x$, the link at $w$ was still undecided and in the
same sink, by the forward arrow or coincidence. Hence it
could reach $E(x)$ using only then undecided links.
Every link touching the segment from $y$ through $z$ had
already been released. This gives the forbidden return.
Consequently the count from $x$ stays even while defined.

\paragraph{Final pairings.}
Change simultaneously to $\mathrm L$ every flexible site
immediately preceding an odd run. Each such run with its
new predecessor is an even segment, and old even runs
are even segments as well. Pairing backwards respects these
segments when they merge, also after an initial odd run
on a path. It pairs every new $\mathrm L$ with its successor
and respects the old consecutive $\mathrm L$ pairs by
the even counts just proved. If these segments fill a cycle
use the phase respecting their boundaries.

If a cycle instead lost its last $\mathrm R$ at $t$ during
the individual link changes, pair $t$ with its successor
and continue alternately. Just before that change each
old consecutive $\mathrm L$ pair started at even distance
from $t$, since its forward count equals the distance to
$t$ and the cycle length is even. A new such
pair can start only at $t$ since no $\mathrm L$ preceded
an $\mathrm R$. A cycle starting entirely in $\mathrm O$
allows either phase. This completes the construction.
\end{proof}

For example use two directed paths $x,y,u,z,w$ and
$z',x',w',y'$ with $M$ joining corresponding letters.
All four links are in one strongly connected component.
The only possible quadruple is $x,y,z,w$, but after
deleting the links at $y,z$ only the direction from
$E(x)$ to $E(w)$ remains. Thus the deletion matters.

\begin{corollary}\label{AK:cor:layers}
For a support with paired initial ranks, start $M$ with
the middle class for odd $k$, and empty for even $k$.
Add the other pairs $(i,K-i)$ in decreasing order of $i$,
replacing $M$ by $N$ each time. If each step admits
the matching of Lemma~\ref{AK:lem:layer}, in particular if
Theorem~\ref{AK:thm:ports} applies each time, the final
matching can be removed and all surviving sums made at
most $k$ in the original local slots of the support.
\end{corollary}
\begin{proof}
All earlier slots lie in $[i+1,K-i-1]$ when adding the
pair indexed by $i$. The initial matching has one vacancy
at each covered site. Apply the lemma successively.
\end{proof}

\subsection{A limitation at fixed ranks}

\begin{proposition}\label{AK:prop:seven}
For each $k\ge3$ there is a seven-vertex, eight-edge support with
paired initial ranks for which no matching permits the
conclusion of Corollary~\ref{AK:cor:layers}.
\end{proposition}
\begin{proof}
Take paths $0\to1$ and $2\to3\to4\to5\to6$ with ranks
$1,k$ at tails and heads, and the disjoint edges
$5\to0$, $1\to3$, $2\to6$ with ranks $2,k-1$.
Alternate two ordinary classes on the paths and use a third
class on the three disjoint edges. This third class is
the middle one for $k=3$ and is paired with an unused
class otherwise.

No surviving incidence can use rank $k$, so the matching
must cover $1,3,4,5,6$. It misses just $0$ or $2$.
If it misses $0$, the edges $13,45,26$ are forced in order,
leaving the path $1,0,5,6$. If it misses $2$, the edges
$56,34,01$ are forced, leaving the path $6,2,3,1$.
On the first path the slots from the third class are
$2,k-1,2,k-1$ respectively, and on the second the reverse.
Each path edge therefore needs a $1$, but only the two
internal vertices have one.
\end{proof}

The longer original path has four edges. Its ports
$2,3,5,6$ give the distances $1,2,1$, and $2,6$ are
mates. Thus already at $k=3$ the bound of three edges
for unrestricted paths in a layer is sharp. This is an
obstruction to the specified use of ranks only.

\section{Applying the layer lemma}\label{AK:sec:global}

\begin{lemma}\label{AK:lem:sevenbound}
If every cycle of $F$ is even and $|F|+|M|\le7$,
the matching required in Lemma~\ref{AK:lem:layer} exists.
Here and below we count edges in edge sets.
\end{lemma}
\begin{proof}
Suppose Theorem~\ref{AK:thm:ports} finds a quadruple.
It lies on a path with at least four edges, since a cycle
would have at least six edges and the ports require at
least two matching edges. If $|M|=2$, both edges have
both ends on the path. Take alternate edges backwards
from the end of each path of $F$ and alternate on every
cycle. In the component with the two matching edges all
but one vertex are tails. Thus every nonempty residual
path has a tail endpoint. The same holds in every other
nontrivial component, since these are just paths and
cycles of $F$. All heads are covered.

The only remaining possibility is $|M|=3$, $|F|=4$.
The four ports belong to a path on five vertices.
An edge to any other vertex is a bridge after contracting
this path, since the other vertices have only matching
edges. Thus the two links pair the four ports on the path.
If the fifth vertex is missed by $M$, retain the disjoint
third edge and use the preceding construction on the path.
Otherwise $M$ covers the entire path and we take $N=M$.
The residual graph in the latter case is $F$ itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{AK:thm:main}]
Use Corollary~\ref{AK:cor:layers} on each $H$. In the first
case every step is covered by Lemma~\ref{AK:lem:sevenbound}
since the incoming matching consists of earlier edges of
$H$. In the second use Theorem~\ref{AK:thm:ports}.
For even $k$ admit the exempt pair first, with $M$ empty,
so there are no ports. This gives the reductions required
in Section~\ref{AK:sec1}.
\end{proof}

More generally one may use any successful sequence of
the individual layer tests in each $H$, with common
initial paired ranks. There is no requirement to use
the same test in different components or steps. For
fixed proposed matchings at all steps the direction
choices in $G$ reduce to clauses on at most two Boolean
variables. Give each component with edges of each ordinary
pair one bit choosing its direction. On a restricted
layer the head and tail indicators at any site are
constants or literals on this bit. A site missed by
the proposed matching must not be a head. Each nonempty
residual path needs at least one of two tail indicators
to hold. These are exactly the clauses needed for
Lemma~\ref{AK:lem:layer}. The choices must be consistent
across supports, even when a path in $G$ has several
separate pieces in them.

\begin{corollary}\label{AK:cor:count}
Before choosing a pairing, count the unordered pairs of
ordinary classes for which some $H\in\mathcal H$ with
at least eight edges contains a simple path of even
length at least four alternating in those classes,
whose second and penultimate vertices both have degree
at least three in $H$. Write $b$ for this count, counting
each pair only once. The lists suffice if
\[
     b<2(k-1)\quad\text{for even }k,\qquad
     b<k\quad\text{for odd }k.
\]
\end{corollary}
\begin{proof}
For a quadruple in Theorem~\ref{AK:thm:ports}, use the path
from $x$ to the immediate successor of $z$. This is a
simple path even in the cyclic case, since it ends no
later than $w$. Its length is even and at least four.
The sites $y,z$ are internal sites of $F$ with additional
edges of $M$. Thus the pair is counted if $|E(H)|\ge8$.
In a uniform random pairing, including a uniform choice
of singleton for odd $k$, the probability of any specified
pair is $1/(k-1)$ for even $k$ and $1/k$ for odd $k$.
Hence some pairing uses at most one counted pair in the
even case and none in the odd case. Admit that one pair
first if present. The two preceding arguments prove the
claim.
\end{proof}

For example, fix $k\ge4$ and make a separate component for
each unordered pair of classes. Use an eight-edge path
alternating in the pair and join its ends by two further
parallel edges in two distinct classes outside the pair. Take all
these components for one support. Here $b=0$. The only
vertices of degree at least three in each component are
the two ends of its original path. A simple even path
between them uses that entire path and cannot be extended
at either end without repeating a vertex. Yet for every
pairing each pair has a long path in some component.
One can realize the support by putting its name on all
the edges and adding private names.

\paragraph{When directions are free.}
For a single step assume that each path of $F$ may be
directed independently. This applies for example if
different nontrivial paths in the layer lie in different
components of the original pair in $G$, with no other
direction requirements on them.

\begin{proposition}\label{AK:prop:free}
Suppose every cycle of $F$ is even, as holds for a pair
of ordinary classes. If every component of $F\cup M$ has a matching missing
at most one vertex, then with free directions the step
succeeds.
\end{proposition}
\begin{proof}
In one component take such a matching $P$. If it misses
a vertex of $F$-degree two, take an alternating matching
$Q$ on $F$ covering all vertices of $F$-degree two.
The path of the symmetric difference starting at the
missed vertex ends at a vertex missed by $Q$, since
$P$ has no second miss. Exchange on this path. Thus
we obtain a matching $N$ missing at most one vertex
and covering all vertices of $F$-degree two.

On the endpoints of the nonempty paths of $F$ put a
blue link between the ends of each such path. Put a
red link between the ends of each nonempty residual
path of $J$ when both have $F$-degree one. A residual
endpoint of $F$-degree two is automatically a tail.
A residual endpoint of $F$-degree zero must be missed
by $N$, since its only edge is in $M$ and survives.
In that case require the opposite endpoint to be a
tail, which prescribes at most one direction.
If instead $N$ misses an endpoint of an $F$ path,
require this site to be a tail. These two sources of
requirements together prescribe at most one site.
The red and blue links are two matchings. Alternate
two values on their paths and even cycles respecting
the prescription, if any, and direct each $F$ path
from the endpoint given the tail value. This covers
every head by $N$ and puts a tail at an end of each
nonempty residual path. The cycles of $F$ may be
directed either way.
\end{proof}

\section{Using the layers inside an odd cycle party}\label{AK:sec:cyclelayers}

A long path in a rank pair need not be treated as a whole.
We can apply the layer test just to certain chords of a
directed odd cycle. Moreover, in the pair of the smallest
departure rank we can sometimes dispense with the layer test.

Work in a support with the paired ranks, writing $K=k+1$.
Let $C$ be a directed odd cycle of length $n$, with edges
$e_j$ from $j$ to $j+1$ in the preferred traversal,
using indices modulo $n$. Denote the departure and arrival
ranks at $j$ by $a_j<b_j$. Put
\[
 b_j=K-a_{j-1},\qquad m=\min_j a_j .
\]
Thus $m\le a_j<b_j\le K-m$, in particular $2m<K$. A chord is an edge outside $C$
with both ends on $C$, including a parallel copy.
Let $D$ consist of $C$ and the chords with smaller rank
at most $m$. We assume that every incidence at a vertex of
$C$ of rank at least $K-m$ belongs to $D$.
When $b_j<K-m$, let $U_j$ be the largest rank present
at $j$ strictly below $K-m$. Otherwise put $U_j=b_j$.

Call $e_j$ high if $a_j>m$. Both ranks on each such edge
are strictly between $m$ and $K-m$. The high edges form paths,
since some departure attains $m$. At least one high edge
exists, since an odd cycle cannot have all its edges in one
pair of ordinary matching classes.

\begin{lemma}\label{AK:lem:cyclelayers}
Start on $D$ with the high edges and the pair $m,K-m$,
using one of the following options.
\begin{enumerate}
\item There is at most one chord of this pair.
\item On every three consecutive high edges
$e_{j-1},e_j,e_{j+1}$ we have $U_j+a_{j+1}<K$.
One may first mark disjoint edges strictly inside high paths
with neither end incident to a chord of ranks $m,K-m$.
Omit the inequality whenever $e_{j-1}$ or $e_j$ is marked.
\item Take alternate edges backwards from the end of
each high path as the incoming matching. Apply
Lemma~\ref{AK:lem:layer} successfully with the entire pair
$m,K-m$ in $D$ as $F$.
\end{enumerate}
After this start suppose the successive steps of
Lemma~\ref{AK:lem:layer} succeed with the remaining chord
pairs, in order $i=m-1,\ldots,1$, using the matching
from the preceding step. For each application one can
in particular use Theorem~\ref{AK:thm:ports}.

Then there is a nonempty matching in $D$ after whose removal
all surviving edges of $D$ can be given sums at most $k$.
After choosing this matching we may also specify, at each
$j$, any subset of the incidences outside $D$ of rank
greater than $b_j$. Each specified incidence can be
improved strictly, leaving all other incidences outside
$D$ unchanged. The new slots are distinct at each site
and use only the original slots there.
\end{lemma}

The starting matchings for the first two options are
specified below. It suffices that one choice gives the
required later steps. Option 2 has no restriction on
the number of chords of the pair $m,K-m$ if all high
paths have length at most two.

\begin{proof}
Replace the slot $b_j$ for now by any available rank $B_j$ with
$b_j\le B_j\le U_j$. No rank strictly between $b_j$
and $K-m$ belongs to a chord of $D$. The matching choices will be independent
of these replacements. For each start we give a nonempty
matching and place all other starting edges in the starting
slots, with sum below $K$ on each. This leaves one vacant slot
at each matched site and none elsewhere, by counting.

\paragraph{Option 1.}
Choose the origin with $a_{n-1}>m$ and $a_1=m$.
If there are consecutive high departures, take $0$ at
the last departure of a high run of length at least two.
Otherwise the high departures are isolated. Some maximal
run of departures equal to $m$ has even length, since
otherwise each high departure together with the following
run would give an even number of sites. Take $0$ at the
start of such an even run. In both cases $B_0<K-m$.

Match alternate cycle edges leaving $0$ exposed.
At $0$ give the arrival $a_0$ and the departure $B_0$.
At every covered site give the surviving cycle incidence
its $a$ slot. This works since $B_0+a_1<K$ and
$a_j+a_{j+1}<K$ for all $j$. If the possible chord has
its rank $K-m$ at a site other than $0$, use $m$ at
its tail and $B$ at its head. Indeed its head has
$b<K-m$ by distinctness, and its tail slot $m$ is
distinct from the original cycle slots. This settles
also the case without a chord in this pair.

Suppose instead that the chord goes from $j$ to $0$
with tail rank $m$. Then $a_j>m$. Match this chord
in place of the match at $j$. Keep the assignments at
$0$ and use the $a$ slots at ordinary covered sites.

For odd $j$, the new exposure is $j+1$. At $j$ give
the arrival $a_j$ and the departure $m$. At $j+1$
give the arrival $B_{j+1}$ and the departure $a_{j+1}$.
This works since $b_{j+1}=K-a_j<K-m$.

For even $j$ let $t-2$ be the last even index below $j$
with $a_{t-2}>m$. Such an index exists if $a_0>m$.
Otherwise the initial run of departures equal to $m$
ends just before an even index at most $j$. That index
cannot be $j$, since then the path from $0$ through $j$
and the chord back to $0$ would form an odd cycle wholly
in one class pair. This proves existence in both cases.

On the vertices from $t-1$ through $j-1$ use the matches
$e_t,e_{t+2},\ldots,e_{j-2}$, none if $t=j$, exposing
$t-1$. At $j$ give the arrival $m$ and the departure $a_j$.
At $t-1$ give the arrival $a_{t-1}$ and the departure
$B_{t-1}<K-m$. The latter meets rank $m$, either $a_t$
when $t<j$ or the new arrival at $j$ when $t=j$.
When $t<j$ the arrival at $j$ itself meets
$a_{j-1}<K-m$. In all cases $e_0$ still gets $m$ at
its head, including $t=2$. All other surviving
cycle edges use the two $a$ slots as before.

\paragraph{Option 2.}
Match the marked high edges, if any. The pair $m,K-m$
avoids their endpoints and consists of
directed paths and even cycles, oriented from $m$ to
$K-m$. Match alternately backwards from the end of each
path and alternately on each cycle. Every head is covered.

Consider runs of consecutive unmatched high edges.
Give each such arrival its local $a$ slot. Give each such
departure its $a$ slot at the start of a run and
its $B$ slot otherwise. The first edge of each run has
sum $a_j+a_{j+1}<K$. A later edge with a high successor
has sum $B_j+a_{j+1}\le U_j+a_{j+1}<K$ by hypothesis.
A later edge with a non-high successor has sum $B_j+m<K$.

Each site has at most one surviving incidence in the
pair $m,K-m$. At the head of the last edge of a
maximal high path, $m$ was
used on the arriving high edge, so give this surviving
incidence $B<K-m$. Everywhere else use $m$.
Indeed a site with no departure in the pair has no
surviving incidence in it, and only a high arrival
could have used its $m$ slot. No edge in this pair joins
two such final heads. At each of them
the departure in the pair is the cycle departure, which
is not high. Thus every surviving edge of the pair gets
at least one $m$ and has sum below $K$.

\paragraph{Option 3 and subsequent steps.}
Before adding the pair $m,K-m$, put each skipped high
edge $e_j$ into $a_j,a_{j+1}$. These slots are available
since $e_{j+1}$ is a matched high edge. The skipped edges
are disjoint. All high slots, including the replacement
slots on their arrivals, lie in $[m+1,K-m-1]$.
Thus the indicated layer step applies.

After any start the slots used or vacant are in $[m,K-m]$.
Each further step at pair $i,K-i$ therefore has its old
slots in $[i+1,K-i-1]$, as required. Matching sizes cannot
decrease by Lemma~\ref{AK:lem:layer}. All matching choices depend only on the slot identities
and the graph data.

Finally, at $j$ put the specified incidences in increasing
order into the preceding slots, starting at $b_j$.
Take $B_j$ to be the last vacated slot, or $b_j$ if there
are no such incidences. Every specified rank is strictly
below $K-m$ by the assumption on $D$, so this is an
allowed replacement and all specified incidences improve.
\end{proof}

\paragraph{Several exposed sites.}
In the stable partition argument use the lemma on an
odd party with its original thresholds $b_j$. Use the
resulting matching provisionally, calling just its
endpoints covered. Omit all edges of $D$ when drawing
arrows. In an implemented party specify all incidences
after threshold outside $D$ at covered sites. At each
exposed site specify only those on arrows from covered
sites of the chosen sink. Stability still gives a strict
improvement on every edge outside the partition and
outside the treated sets meeting an implemented match.
Indeed at a covered end it either follows the threshold
or sends an arrow to a site of the sink where it follows
the threshold.

Set aside \emph{all} surviving edges of the implemented
sets $D$, even those with both endpoints exposed, since
their sums already dropped. Also set aside the other
survivors meeting implemented matches. Every changed
incidence on a survivor belongs to one of these sets.
The remaining edges retain both their original slots
and avoid all sites covered by the implemented matching.
Thus the recursion applies
whenever the tests hold on the remaining graph. The
original parties still connect entry and exit sites for
the directed return argument at any other party.
For a hereditary version of the layer hypotheses, test
each retained subset of chords with the cycle fixed.
The bounds $U_j$ can only decrease under deletion when
$b_j<K-m$, and the paths, cycles and matching tests are
then applied to the retained edges.

\paragraph{Two different chord layers.}
Take $k=7$ and use the following ranks in endpoint order.
\[
\begin{array}{c|ccccc}
\text{edge}&01&12&20&\text{extra }10&\text{extra }02\\\hline
\text{ranks}&3,5&3,5&4,4&2,6&1,7
\end{array}
\]
Use the path $012$, two single-edge paths in the other
pairs and the middle class on $20$. On the original
triangle the gaps are $1,2,1$. The extra $10$ reaches
the only rise at rank $6$. Matching it instead of $12$
exposes $2$, where the extra $02$ arrives at rank $7$.
Starting by matching $12$, each successive chord can
replace the previous match by Lemma~\ref{AK:lem:layer}.
In fact every directed triangle here meets
Lemma~\ref{AK:lem:cyclelayers} under all chord deletions.
Option 2 is automatic, and on three vertices each lower
pair has paths of at most two edges or a two-cycle.

\begin{theorem}\label{AK:thm:local}
In Theorem~\ref{AK:thm:main} we may instead treat any member
$H$ of $\mathcal H$ by the following condition, using
the common paired ranks. If we exempt a common pair in
Theorem~\ref{AK:thm:main} for even $k$, it is indexed by
$k/2$ and admitted first in that theorem.
In every subgraph of $H$, each
directed odd cycle satisfies the hypotheses of
Lemma~\ref{AK:lem:cyclelayers}, including the incidence
condition on $D$, or satisfies the exposed-vertex test
of Lemma~\ref{AJ:lem:rank} with zero slack.
\end{theorem}
\begin{proof}
Here a cycle is directed if in some traversal every
departure has smaller rank than the arrival. We give the
details connecting the lemma to Section~\ref{AJ:sec2}.
Take a stable partition of the current graph as in that
section. Its parties are singletons, pairs with a chosen
edge, and directed odd cycles. At a vertex use as threshold
the rank of the pair edge, the cycle arrival rank, or
infinity at a singleton. Every edge outside the chosen
pair and cycle edges has rank greater than threshold
at some end. While there is an edge, some party is not a singleton.

Use the pair edges provisionally, and on each nonsingleton
odd party use either the matching in the lemma or the alternating
matching exposing the site of the cited test. In that
test, at the exposed vertex $v$ the maximum of its arrival
rank and the final ranks there of directed returns with
coverable interior must be strictly below its departure
rank plus the successor's gap. The gap is arrival minus
departure. A return is a path outside the cycle between
distinct sites of the cycle, otherwise disjoint from it,
starting before threshold and ending after threshold,
with departures preferred to arrivals internally.
Its interior is coverable if disjoint edges and odd cycles
off the given cycle cover all the internal vertices.

On the nonsingleton parties draw arrows for each edge
outside the chosen edges and outside the treated sets
$D$ that ranks before threshold at a provisionally covered
site. Direct the arrow from that party to the opposite
party, which is nonsingleton by stability. Implement
the matches of one sink strongly connected component.
For the parties using the lemma, make exactly the shifts
specified above. For pairs use the shift of Section~\ref{AK:sec1}.
For the other odd parties apply the reassignment in
Lemma~\ref{AJ:lem:rank}. Its only path requirement is
that each arrow of the sink entering an exposed site
gives a directed return with coverable interior. Indeed
take a shortest path of parties from the target party
back to the source, followed by the given arrow.
Connect the entry and exit sites of each intermediate
party by its pair edge or along its original directed
cycle, even if its provisional matching uses chords.
At coincident sites use no edge. The threshold comparisons
give the directed return, and the intermediate parties
cover its interior. This includes a one-edge return.

The set-aside argument above now applies to the entire
sink. Every such party has implemented a nonempty
matching. Each remaining edge still has its two original
slots, and no remaining edge meets a vertex covered
by the implemented matching.
Recurse on this smaller subgraph until no edges remain.
The matchings and the assignments combine, giving the
required reduction.
\end{proof}

\section{An obstruction for all choices of pairs}

Proposition~\ref{AK:prop:seven} uses eight edges, so
Lemma~\ref{AK:lem:sevenbound} is sharp at fixed ranks.
Here we let the pairs, their order and the directions
be chosen after the name to process has been selected.

\begin{theorem}\label{AK:thm:limit}
For every $k\ge3$ there is a connected simple graph of
maximum degree $k$, with a specified ordinary proper
$k$-edge colouring and lists of size $k$ from $k+1$
names, with the following property. For each name we
can designate a connected component of its support
that admits no reduction for any paired ranks obtained
from the specified colouring. There is a proper colouring
from the lists.
\end{theorem}

\begin{proof}
Fix a name $c$ and a proposed pair of ordinary classes
for ranks $1,k$. For $k\ge4$ fix also a disjoint pair
for ranks $2,k-1$. Start with the seven vertices and
eight edges
\[
            01,\ 23,\ 34,\ 45,\ 56,\ 50,\ 13,\ 26
\]
of Proposition~\ref{AK:prop:seven}. All eight edges list
$c$. Add the edge $12$ omitting $c$ and alternate the
first pair of classes on the path $0123456$. For $k=3$
use the third class on $50,13,26$. For $k\ge4$ use the
second pair alternately on the path
\[
             5,0,*,*,1,3,*,*,2,6
\]
where all four stars are distinct new vertices.
The six new edges on this path omit $c$. Thus the ranks
on $50,13,26$ in the indicated orders will all agree,
up to a simultaneous reversal.

Use two copies of this construction. Join their vertices
$0,0'$ by a new path $0,x,y,0'$ with all edges listing
$c$. Use the first pair on this path to extend the two
paths of that pair to a single alternating path from
$6$ to $6'$. This is possible with the same class on
both copies of $01$. Only $x$ will receive a further
edge, in a class outside the first pair.

In either direction of the long path there is a copy
where the joining edge enters $0$ and the path continues
along $0123456$. In the support of $c$ this gives one
extra slot $k$ at $0$, compared with
Proposition~\ref{AK:prop:seven}. No surviving edge can use
rank $k$, so the matching of a reduction must cover
$0,1,3,4,5,6$. Only $0$ has a support edge leaving the
seven vertices. If it uses that edge in the matching,
the other six must be matched internally, since only
$2$ could be missed. This forces $13,45,26$.
Otherwise just $2$ is missed and $56,34,01$ are forced.
The surviving paths $1,0,5,6$ and $6,2,3,1$ in these
respective cases give the same contradiction as before.
Indeed the extra slot is unusable and the alternating
slots $2,k-1,2,k-1$ or their reverse still require a
slot $1$ on every path edge.

For each of the $k+1$ names use such a double copy for
each possible choice of the indicated pair or pairs.
Take a separate path for each name $c$, with one vertex
per double copy for $c$, and alternate any two ordinary
classes along it. Join each of these vertices to its
corresponding $x$ by a path of length three. At $x$
choose a class outside the first pair, at the other end
a class still free there, and in the middle a class
different from both. All edges of the path for $c$ and
these attachments list $c$. This puts the eight-edge
configurations for all choices for $c$ in a single
support component. Connect the paths for consecutive
names in a chain, using paths of length three between
their ends. Each path for one name has at least three
vertices, so the two ends are available separately.
Extend the ordinary colouring as before. If needed,
extend the unused end of the first path by an edge to
a new vertex with $k-1$ further leaf neighbours, extending
the colouring. All added paths use fresh interiors.
Vertices in the copies have degree at most four and
at most three for $k=3$. The graph is simple and has
the required maximum degree. For any chosen paired ranks
the double copy with the corresponding class labels now
gives the obstruction in the designated component.

Finally, within each double copy, including $0,x,y,0'$,
map the ordinary classes bijectively to the $k$ names
other than its designated $c$. This gives a proper
colouring there. Use exactly these $k$ names on edges
required to omit $c$, and lists containing both $c$ and
the chosen colour on the other edges. Colour the separate
paths alternately and extend over all connecting paths
as for ordinary colours, using the $k+1$ names.
Complete the final star greedily if present. At each
remaining edge use a $k$-element list containing its
chosen colour and any required name. This realizes the
claimed lists and colouring.
\end{proof}

The theorem concerns processing one whole name first,
using only its support slots and keeping the ordinary
colouring fixed. It does not preclude processing other
components first or changing the initial colouring.

\section{Choosing ranks across colour supports}\label{AL:sec1}

\begin{itemize}
\item We allow many exceptional colours whose support components
are small or have small matching numbers, alongside one unrestricted colour
and all colours with bipartite support.
\item We give a condition for choosing ranks across supports.
The matching choices inside one component need not respect
the original directions of its two-colour paths.
\item We prove sharp bounds for the existence of a local pairing
of the path ends, and give a recursive alternative that applies
also to an infinite family of longer examples.
\end{itemize}

All graphs are finite multigraphs. Only auxiliary
contractions may have loops. Count edges
with multiplicity. Paths have distinct vertices, and cycles
repeat only the starting vertex at the end. A parallel pair
is a cycle. Let $G$ have an ordinary proper edge colouring
with $k\ge1$ colours, allowing unused colours. Give each
edge $e$ a finite list $L(e)$ of at least $k$ names. We seek
a proper edge colouring giving each edge one of its listed
names. The list edge colouring conjecture asks for such
a colouring in general.

The support of a name has the edges listing it and their
endpoints. Components of a support can be named separately
since they are vertex-disjoint. Allow any names with
bipartite supports and at most one other name of unrestricted
support. Assume the remaining names have pairwise
edge-disjoint supports and write $\mathcal H$ for their
connected components. Members of $\mathcal H$ may share
vertices. Both the bipartite supports and the unrestricted
support may overlap any of them. Write $\nu(H)$ for the
maximum number of edges in a matching of $H$.

\begin{theorem}\label{AL:thm:main}
The lists suffice if each $H\in\mathcal H$ satisfies
\[
              |E(H)|\le 11 \qquad\text{or}\qquad \nu(H)\le 4.
\]
With $9$ and $3$ respectively in these two bounds,
the proof needs no computation.
\end{theorem}

The second alternative has no explicit bound on the number
of vertices. For instance one can
use graphs on four vertices with arbitrarily many further
vertices adjacent to any subset of the four and with
arbitrary multiplicities, subject to the ordinary colouring
hypothesis. The alternatives are componentwise. In
Section~\ref{AL:sec:conclude} we give further conditions
that need only be satisfied at individual steps.

\paragraph{Relation to earlier work.}
Fleiner \cite[Theorem 2 in the EGRES version]{Fleiner} used
paired ordinary matching classes to assign ranks for
bipartite supports. The stable partition argument of
Section~\ref{AJ:sec2} allows completion with a final
unrestricted name and includes the bipartite step with
distinct ranks at parallel incidences.
The layer method of Section~\ref{AK:sec1} gives a bound of seven
edges by keeping prescribed ranks outside each support.
Proposition~\ref{AK:prop:seven} gives failure of that reduction on
eight edges, and Theorem~\ref{AK:thm:limit} shows that the problem
can persist for all pairings and directions from a specified
ordinary colouring.

Here we assign the ranks in the exceptional supports
and on the exterior paths together. We need complementary
ranks on the exterior edges, but on the exceptional edges
we proceed directly to a matching and the reduced sums.
Thus an obstruction to the earlier prescription need
not obstruct this construction. We use the layer lemma
of Section~\ref{AK:sec:layers} in a form allowing the two ends of one
path both to take low ranks or neither to take a low rank.

\section{The exterior paths}\label{AL:sec2}

Put $K=k+1$. A rank is a positive integer assigned to
an incidence, with the ranks distinct at each vertex.
Group the ordinary classes into pairs of indices
$1\le i\le\lfloor k/2\rfloor$, with a singleton if
$k$ is odd. The two ranks of pair $i$ are the low $i$
and the high $K-i$. The singleton uses $K/2$. An edge
is exterior if it belongs to no member of $\mathcal H$.

For each $H$ we keep a matching $M$ among the edges
of $H$ admitted so far. All other admitted edges in $H$ have rank sums
at most $k$. Among the slots admitted at any site there
is one vacancy if the site is covered by $M$ and none
otherwise. Here a site means a vertex in a particular
$H$ and its slots are ranks reserved for its incidences.
Treat sites in distinct members of $\mathcal H$ as
separate even at the same vertex. We shall ensure that
their slots are disjoint and respect the exterior ranks.

Admit the singleton first if present. At both ends of
each singleton edge give the middle rank to the exterior
incidence or reserve it as a vacancy in its member of
$\mathcal H$. Start $M$ in each $H$ with all its singleton
edges, or empty for even $k$. Admit the pairs in decreasing
order of $i$, simultaneously over all $H$.

\subsection{One step}

In $H$ let $F$ be its edges in the new ordinary pair.
These form paths and even cycles, and we include isolated
sites. Call the sites of $F$-degree one \emph{ends}.
At each site of $F$-degree two take both the low and
the high. At each end take one or the other. At a site
isolated in $F$ take neither. For a set of ends taking
the low, the required matching $N$ in $F\cup M$ must
satisfy
\begin{enumerate}
\item every site taking a high is covered,
\item each nontrivial path component of $J=(F\cup M)-N$
has an endpoint taking a low.
\end{enumerate}
Call the connected components of $F\cup M$ parts,
discarding isolated sites of the union. In a part with
$2d$ ends a \emph{low set} consists of $d$ of them,
and it is feasible if the two requirements can be met
on this part. Feasibility includes the case $d=0$,
when the only possible low set is empty.

\begin{lemma}\label{AL:lem:step}
With these choices we can keep $N$ as the new matching,
assigning all edges of $J$ low slots at one or both ends
and using only lows and old vacancies. The two matching
requirements are also necessary for such an assignment.
\end{lemma}
\begin{proof}
At a site the degree in $J$ is
\[
 \mathbf 1_{\rm low}+\mathbf 1_{\rm high}
 +\mathbf 1_{V(M)}
 -\mathbf 1_{V(N)},
\]
where the last two indicators mean coverage by the
respective matchings. Head coverage, meaning coverage
of all high sites, bounds this by the number of available
low slots and old vacancies. Thus $J$ has maximum degree
two, and every site of degree two in $J$ has both resources.
Orient each nontrivial path from a low endpoint and each
cycle consistently. Use a low on each departure. Use
the old vacancy on each arrival where available, and the
low otherwise. Each old vacancy has rank between $i+1$
and $K-i-1$, so all sums are at most $k$, including when
both slots are low. Local counting gives one new vacancy
exactly at sites covered by $N$. Any such vacancy is an
old one or a slot in the new pair, hence lies in $[i,K-i]$.

Conversely at a missed high the residual degree would
exceed the number of available slots by one. A path with neither endpoint low would have fewer
lows than edges. This proves the converse, as in
Lemma~\ref{AK:lem:layer}.
\end{proof}

\subsection{A pairing and a recursive rule}

A \emph{local pairing} is a perfect pairing of the ends
of a part such that every transversal is a feasible low
set. A transversal takes exactly one end of each pair.
The matching $N$ may depend on the transversal.
The ordinary pairing joins the ends of each nontrivial
path of $F$. Choosing a transversal of it is equivalent
to directing each such path from its low end.

We also use a more general condition. Let a family of
subsets of half the size of a finite even set be given.
Say it has a \emph{recursive strategy} if either the
ground set is empty and the family contains the empty
set, or the ground set is nonempty and the following holds.
For every choice of an
element $x$ as low there is a different $y$ to take
as high such that
\[
      \{S-\{x\}: x\in S,\ y\notin S,\ S\text{ in the family}\}
\]
has a recursive strategy on the remaining ground set
after removing $x,y$. We apply this to feasible low
sets. A strategy for a subfamily suffices. Strategies
on disjoint sets give one for the product family by
answering inside the same factor. In particular a local
pairing suffices, by always answering with the partner.

\begin{lemma}\label{AL:lem:outside}
Suppose the feasible low sets in each part have a
recursive strategy. Then we can make the choices in all
parts at this step with disjoint slots at each original
vertex, and assign complementary ranks on all exterior
edges of this ordinary pair.
\end{lemma}
\begin{proof}
Temporarily remove all edges in the pair belonging to the
family $\mathcal H$. Two ends at the same original vertex
are paired directly. Otherwise follow the exterior paths
of this pair between ends and pair the two ends so linked.
This is a partial pairing. Indeed the union of the two
ordinary classes has maximum degree two. An end with only
one incidence in the original pair or with an exterior
path leading to a vertex with no end is still unpaired.
Complete arbitrarily to a perfect pairing $Q$, called
an exterior pairing, since the
total number of ends is even.

Start at any end $x$, take it low, and answer with a
high $y$ by its part's strategy. Take the partner of $y$
in $Q$ low next, continuing until that partner is $x$.
Each time it must be fresh or $x$, since all earlier
sites of this chain except $x$ and the latest high are
already paired up by $Q$. Each response removes two
previously unassigned ends from the local problem, so
the chain must close. Repeat on the remaining ends.
At each visit to a part use the family restricted by
all choices already made there, also in earlier chains.
We obtain one low from each pair of $Q$ and a feasible
low set in each part, even if a chain revisits a part.

Direct each exterior path consistently so it enters a
low end and leaves a high end wherever prescribed. The
pairing ensures consistency at both ends. Direct
remaining paths and cycles arbitrarily in order. Give
each exterior edge the low rank at its tail and the high
rank at its head. The two ranks of this pair do not
collide at any vertex. In particular a site internal to
$F$ has both slots to itself, while two separate ends
at the same vertex have different slots. Ranks belonging
to other ordinary pairs are disjoint.
\end{proof}

The choices at later steps may use the matchings actually
obtained at earlier steps. When all steps succeed, give
each final matching its support name. This is proper
since components of the same support are disjoint.
Discard those names on the surviving edges. Each
surviving edge has lost at most one name, and the edges
losing one have rank sum at most $k$. The others have sum
$K$. Thus the sum at an uncoloured edge $e$ is at most
one plus its remaining list size.

For completeness, process the bipartite names next.
Give each name to a stable matching of its current
support, preferring smaller ranks, as in
Section~\ref{AJ:sec2}. At covered vertices shift worse
incidences down one position in the local support order,
beginning with the matched slot. Stability gives at least
one improvement on every skipped edge, so discarding this
name preserves the inequality. Finally any surviving
edge has at most one name left. Thus it must have a name
and both ranks must be one. The surviving edges form a
matching and may take the unrestricted name.

\section{At most three incoming matching edges}\label{AL:sec3}

In one part call a site marked if it meets $M$, and write
$m$ for the number of edges of $M$ in this part. The
following is independent of the lengths of the paths
and cycles of $F$.

\begin{theorem}\label{AL:thm:three}
Every part with $m\le3$ has a local pairing.
\end{theorem}

We recall the part of Theorem~\ref{AK:thm:ports} that
we need. Direct each nontrivial path of $F$ from the
end taking a low, using the ordinary pairing. Direct
each cycle in order. Contract the components of $F$
including isolated sites, retaining the edges of $M$
with loops and multiplicities. A port is an original site
incident with a nonbridge of this multigraph. A loop
has two ports. If a choice of directions gives no
feasible matching, there are four distinct ports
$x,y,z,w$ in that order on one path or within one
turn of a cycle, with successive distances
\[
                  1,\qquad\text{positive even},\qquad
                  \text{odd}.
\]
The only possible pairs among the four joined by edges
of $M$ are $x,w$ and $y,z$. These are necessary
conditions only. The cited theorem gives a further
reachability condition.

\begin{proof}[Proof of Theorem~\ref{AL:thm:three}]
Suppose the ordinary pairing fails, and fix directions
witnessing failure. Call the last site of each directed
path, including a one-site path, a terminal. These are
exactly the sites without a low. Let $N_0$ take alternate
edges backwards from each path end and alternate on
each cycle. It covers every high and the remaining $F$
edges form a matching. If there were at most one terminal
this would suffice.

Let $P$ be the component with the four ports. At least
one edge of $M$ joins two of the four, since they require
four incidences and $m\le3$. If two matching edges leave
$P$, both must be nonbridges supplying ports. Consequently
both go to the same other component, and the third matching
edge pairs the two remaining ports. If only one edge
leaves $P$, it is a bridge. Both other edges must pair
the ports within $P$. With no edge leaving there is
at most one terminal by connectivity. Hence there are
exactly two components of $F$ here, both paths, say
$P$ from $a$ to $b$ and $R$ from $s$ to $r$.
We allow $s=r$ in the bridge case. Failure of $N_0$
requires a residual path joining $b$ to $r$.
Neither has a surviving $F$ edge, so each must have
an incident $M$ edge.

\paragraph{One bridge.}
The edges of $M$ are $xw,yz$ and a bridge from a
different site $v$ of $P$ to $r$. If $v=b$, match the
bridge and alternate backwards in the two remaining
prefixes. No residual edge then joins the two paths.
Consequently $b=w$. Under $N_0$ the residual path from
$w$ starts
\[
                       w,x,y,z,z-1,
\]
where $z-1$ is the immediate predecessor of $z$.
Indeed the distances to $w$ from $x$ and $z$ are even
and odd respectively, so $xy$ and $(z-1)z$ survive.
The site $z-1$ is distinct from the four ports and has
no further surviving $F$ edge. Hence $v=z-1$.
Now keep all of $M$. Pair the sites strictly between
$y$ and $v$ and those strictly between $z$ and $w$
along their respective intervals. Both counts are even.
Alternate backwards on the prefixes before $x$ and
before $r$. Only original starts can be missed, and
the residual graph is contained in $F$. This settles
the bridge case.

\paragraph{Two edges between paths.}
Here $b=w$ and the joining edges use $r$ and some
earlier site $\ell$ of $R$. If the internal edge is
$yz$, then $w$ cannot be joined to $\ell$. Indeed the
$N_0$ residual path from $w$ would then enter $R$ at
$\ell$ and stop without reaching $r$, since no further
joining edge leaves $R$ except at $r$, and $r$ has no
surviving $F$ edge. If $w$ is joined to $r$, match
$wr$ and alternate backwards on both remaining prefixes.
The residual path from $w$ goes to its predecessor and
stops unless that site is $z$. In this case it continues
through $y$ to its successor $y+1$ and stops there.
Indeed the shortened prefix ends at $z$, its distance
from $y$ is positive even, and $y+1$ is unmarked.
Thus $r$ is not reached. Both prefixes leave at most
their first sites unmatched.

It remains that $xw$ is the internal edge. The $N_0$
residual path from $w$ begins $w,x,y$. As before it
cannot reach $r$ if $y$ is joined to $\ell$. Thus
the two joining edges are $yr,z\ell$. Consider $N_1$
consisting of $xw,yr$, alternate pairs backwards on
the prefixes before $x$ and before $r$, and a perfect
matching along the interval strictly between $y$ and
$w$. Its size in vertices is even since the distance
from $y$ to $w$ is odd. Only $a,s$ can be missed.
The only surviving connection between paths is $z\ell$.
From $w$ and $r$ the residual paths take one step to
their respective predecessors, where no further $F$
edge survives. For these sites to be connected the
predecessors must be $z$ and $\ell$ respectively.

\paragraph{Changing the pairing.}
We have reached the following necessary form, with
$a=x$ and $s=\ell$ allowed:
\[
 P:\ a\cdots x,y\cdots z,w,\qquad
 R:\ s\cdots\ell,r,\qquad M=\{xw,yr,z\ell\}.
\]
Pair $a$ with $s$, and $w$ with $r$. Whatever the new
low choices, the residual component containing $w$ under
$N_0$ is the path $w,x,y,r$, and under $N_1$ it is
$w,z,\ell,r$. Thus either choice gives that path a low
endpoint, and at most one site outside the path lacks a low.
In both matchings only $a,s$ can be missed.

Exactly one of $N_0,N_1$ covers $a$, since the order of
$P$ differs from the order of the prefix before $x$ by
the odd number of sites from $x$ through $w$. Exactly one
covers $s$, since $R$ and its prefix before $r$ differ
by one site. Use the matching covering the high site
among $a,s$. This proves both requirements.
\end{proof}

\begin{lemma}\label{AL:lem:perfect}
A part having a perfect matching has a local pairing.
\end{lemma}
\begin{proof}
Use that matching as $N$. The pairing below adapts the
residual endpoint links of Proposition~\ref{AK:prop:free}.
A site isolated in $F$ cannot
be the endpoint of a nontrivial residual path since its
only incident edge is matched. Pair any two ends which
are endpoints of a common residual path and complete the
pairing arbitrarily. All other nontrivial residual paths
have an endpoint of $F$-degree two, hence a low.
\end{proof}

\section{Choosing a reply after seeing the low end}

\begin{proposition}\label{AL:prop:ten}
On sites $0$ through $8$ take the paths $01$, $23$,
$45678$ for $F$ and the matching $\{16,25,37,48\}$
for $M$. This part with four incoming matching edges
and ten edges in total admits a recursive strategy but
no local pairing.
\end{proposition}
\begin{proof}
Alternate two ordinary classes on $F$ and use a third
on $M$. The six ends are $0,1,2,3,4,8$.
In addition to the low triple there are three lows at
$5,6,7$. Since every residual edge needs a low,
$N$ has at least four edges, hence exactly four.
The missed site must be a low end.

If $01$ is omitted, site $0$ is missed. This forces
$16$ and a perfect matching of the remaining six-cycle.
Otherwise site $6$ is matched to $5$ or $7$.
For $56$ the remaining sites form the path $23784$,
on which $7$ must be covered. Its two disjoint matches
can miss just $2$ or $4$. Reflecting interchanges
$5,7$ and $2,3$ and $4,8$. These cases give the table.
A string denotes a residual path in traversal order.
\[
\begin{array}{c|c|l}
 N&\text{missed}&\text{nontrivial paths of }J\\\hline
16,25,37,48&0&01,\ 23,\ 45678\\
16,23,45,78&0&01,\ 25673,\ 48\\
01,56,37,48&2&1678,\ 3254\\
01,56,23,78&4&1673,\ 2548\\
01,67,25,48&3&1654,\ 2378\\
01,67,23,45&8&1652,\ 3784
\end{array}
\]
Each row needs its missed site low and a low at one end
of each displayed path. Thus the feasible triples are
\begin{enumerate}
\item $0$ with a transversal of $23,48$,
\item $1$ with a transversal of $28,34$,
\item any three of $2,3,4,8$.
\end{enumerate}
Indeed in each of the last four rows the missed site
and the two endpoint pairs are disjoint and exclude
$0$. When $1$ is chosen, the last four rows respectively
give the pairs $23,24$ or $42,48$ or $32,38$ or $83,84$
alongside it. When neither $0$ nor $1$ is chosen,
the third and fourth rows together give all four triples
on the other sites.

Any local pairing would have to pair $0$ with $1$ since
they cannot both be low. It would then have to pair $2$
with $3$ and $4$ with $8$, since otherwise $0,2,3$
could all be low. But $1,2,8$ would be a transversal
and is infeasible.

For a recursive strategy, answer $0$ or $1$ by the other
and use the indicated pairing. Answer any other first low
$x$ by $0$. Among the four remaining ends all pairs
avoiding $1$ work, and $1$ may accompany either site
from the pair of $28,34$ not containing $x$. Pair $1$
with the former partner of $x$ and pair the other two
sites together. Every transversal now works.
\end{proof}

\subsection{An alternating extension}

Distinguish two ends $a,b$ in that order. Suppose the
family used by the recursive strategy never takes both low.
Write its types as
\[
                 a+A,\qquad b+B,\qquad C,
\]
where $A,B,C$ are families on the other ends and the plus
sign adjoins the indicated site or sites to each member.
Require the following additional property of the strategy
as long as $a,b$ are still available. Either one chosen
low is answered by the other. Any other end chosen low is
answered by $a$ or another end outside $\{a,b\}$. In the
latter case keep this property in the smaller family.
In particular $A$ and $B$ have recursive strategies.
Proposition~\ref{AL:prop:ten} gives this property with
$a=0,b=1$, as does any local pairing containing $ab$.

\begin{proposition}\label{AL:prop:extend}
Suppose $ab$ forms a path component of $F$ of length one
and $a$ is missed by $M$. With the additional property
just stated, one may attach arbitrarily many successive
two-edge extensions, each adding a matching edge at the
current leaf, initially $a$, and then a new edge of $F$. The resulting part
admits a recursive strategy.
\end{proposition}
\begin{proof}
Rename $a,b$ as $t,v$ respectively. Add new sites $p,q$
with $pq$ in $F$ and $qt$ in $M$. Use the following family,
where a two-letter word means that both its sites are low:
\[
 \begin{array}{llll}
 pt+A,&pv+A,&qt+A,&tv+A,\\
 qv+B,&tv+B,&t+C,&q+C .
 \end{array}
\]
This family has the additional property with $p,q$
distinguished. Indeed answer $p$ by $q$ and use one of
$t,v$ together with $A$. Answer $q$ by $p$ and use the
old family with $t,v$ in place of $a,b$. Answer $t$ by
$p$ and use the old family with $q,v$ in place of $a,b$.
Answer $v$ by $p$ and take one of $t,q$ together with $B$.

For an old outside end $x$, if its old reply was $a$,
answer $p$ and use the independent pair $t,q$ together
with the old continuation, with $v$ in place of $b$.
Indeed both $tv$ and $qv$ permit $B$, and both $t$ and
$q$ permit $C$. If the old reply was another outside end
$y$, use $y$ again. Restricting to sets containing $x$
and omitting $y$, then removing $x$, commutes with the
displayed extension. This gives induction on the number
of outside ends. Only this last case needs induction.

We verify feasibility by the slot description of
Lemma~\ref{AL:lem:step}, using low and old slots as formal
resources in the abstract matching problem. Unless explicitly changed, keep
all matches and surviving assignments. The added edge
$qt$ of the incoming matching $M$ gives old slots at $q,t$ for the purpose
of this step. If $t$ was high then $tv$ was matched
since $t$ was a leaf. Keep it and add $pq$ to $N$.
For each output from $B$ or $C$ the new survivor $qt$
has a low at $q$ or $t$. Use it and the old slot at
the other end.

In the $A$ case $t$ was low and $v$ high. If $tv$ was
matched, keep it and add $pq$ for choices $pt,qt,tv$,
paying for $qt$ with the low at $t$ and old at $q$.
For choice $pv$, replace the match $tv$ by $qt$.
Use the low at $p$ and old at $q$ on $pq$, the old
at $t$ and new low at $v$ on $tv$. Any former use of
the old slot at $v$ is undisturbed.

If $tv$ was unmatched, it used the low at $t$ and old
at $v$, and $v$ was covered by another match.
For $pt,pv$ add $qt$ to $N$, giving $pq$ the low at
$p$ and old at $q$, and $tv$ the low at its selected
end and old at the other. For $qt,tv$ add $pq$ to $N$.
For choice $qt$ give the edge $qt$ the low at $q$ and
old at $t$, leaving the payment of $tv$ unchanged.
For choice $tv$ give $qt$ the old at $q$ and low at
$t$, and $tv$ the old at $t$ and low at $v$.
All high sites remain covered and the assignments are
distinct locally. This proves the extension, which we
can now repeat at $p,q$.
\end{proof}

\section{Reducing the size of a part}

\begin{lemma}\label{AL:lem:bound}
To test for failure of a local pairing, or of a recursive
strategy, with $m\ge1$ incoming matching edges in one
part, it suffices to test parts with the same $m$ and
the following properties.
The number $r$ of components of $F$, including isolated sites,
is at most $m-1$. Each component contains a marked site.
There is at most one unmarked site in each gap between
marked sites, including the end gaps on a path.
In particular there are at most $4m+r\le5m-1$ sites.
\end{lemma}
\begin{proof}
Suppress two consecutive unmarked sites whenever possible.
First, on a path or cycle containing four distinct
consecutive sites $x,a,b,y$ with $a,b$ unmarked, replace
the three edges by a new edge $xy$. Even cycles stay
even, including the case of a four-cycle reduced to
a parallel pair. Lift any solution on the smaller graph
using the same low ends. If the new edge is in $N$,
replace it in $N$ by $xa,by$. The new residual path
$ab$ has two low endpoints. Otherwise add $ab$ to $N$.
The surviving edge $xy$ is replaced by the two edges
$xa,by$. A residual path splits into two paths, or
a residual cycle opens into a path. The new residual path
endpoints $a,b$ have low slots.

At the start of a path $p,a,v,\ldots$ with $p,a$
unmarked delete $p,a$. If a nontrivial path remains,
let $p$ inherit the low or high of the new endpoint $v$.
If $v$ was covered in the smaller solution add $pa$ to
$N$. The additional residual edge $av$ forms a path by
itself or extends a residual path ending at $v$, giving
a low endpoint $a$. If $v$ was missed it was low, so
$p$ now has a low. Add $av$ to $N$, leaving the extra
residual path $pa$.

If $v$ is isolated in the shortened $F$, pair $p,v$
separately and allow either to take the low. When $v$
was covered add $pa$ as before. When $v$ was missed
and $p$ is low add $av$. If $v$ was missed and $p$
is high add $pa$. Now $v$ is low and the additional
edge $va$ extends the residual path ending at $v$ to
a low endpoint $a$. The reversed path cases are identical.
A two-vertex component of $F$ with neither site marked
would already be a separate part without an incoming
edge, and cannot arise here.

Each lift preserves both kinds of success, since the ends
are simply renamed or an independent pair is adjoined.
Connectivity, $m$ and the number $r$ of components of
$F$ are unchanged. After suppression a component with
$h$ marked sites has at most $h+1$ unmarked sites, and
$\sum h=2m$.

Finally, a failure of either kind requires failure of the
ordinary pairing. Contract the $F$ components as in
Section~\ref{AL:sec3}. Some node has at least four nonbridge
incidences. After deleting the bridges, in the piece
of that node each vertex has degree at least two,
since each remaining edge belongs to a cycle.
The sum of degrees there is at least twice the number
of vertices plus two. This piece has cycle rank at least
two, so the connected contracted graph has
$m-r+1\ge2$. This proves the bounds.
\end{proof}

\paragraph{A further insertion.}
One may also extend any successful part along at most
two distinct edges of $F$. Replace each selected edge by
a path with a positive even number of new interior sites,
all distinct. One may include additional disjoint even
cycles of $F$ on new sites. Extend $M$ by an arbitrary
perfect matching of all the new sites, with parallel
edges distinguished. The old ends are unchanged, and
every old feasible low set still works in the resulting
component containing the original sites. Any additional
components have no ends and admit the empty choice.

Indeed if none of the replaced edges belonged to $N$,
add the new edges of $M$ to $N$. This just subdivides
surviving edges and adds cycles. Otherwise keep the
unaffected edges of $N$. On paths replacing matched
edges match alternately including both end edges. On
a path replacing a surviving edge match just the new
interior sites in consecutive pairs. Match alternately
on any added cycle. This covers each new site and
preserves coverage at all old sites. All new sites have
residual degree two. At most one surviving edge was
replaced. If there is one, the only two residual
incidences from the new sites to old sites must be joined
by a path through the new sites. All other new residual
components are cycles. This proves the assertion.

\section{Four edges of the incoming matching}\label{AL:sec:finite}

\begin{theorem}\label{AL:thm:four}
Every part with $m=4$ admits a recursive strategy.
In fact, after the suppressions of Lemma~\ref{AL:lem:bound},
the only possible exception to a local pairing is the
part of Proposition~\ref{AL:prop:ten}, up to relabelling.
\end{theorem}

\begin{proof}[Computer-assisted proof]
By Lemma~\ref{AL:lem:bound}, to test for a failure of a local
pairing it suffices to use $r=1,2,3$ components of $F$,
including isolated vertices, with at most one unmarked
site in each gap. The marked sites are the eight ends of
edges of $M$. In particular, there are at most $16+r$
sites and at most six ends of nontrivial paths of $F$.
We give the enumeration and decision procedures in full
so that the counts can be checked by an independent
implementation. The tests use integers only.

\paragraph{Enumeration.}
Write $8=h_1+\cdots+h_r$ with
$1\le h_1\le\cdots\le h_r$. For a component with $h$
marked sites take a path or an even cycle with these
sites in order. On a path choose one bit before each
marked site and one after the last. On a cycle choose
one bit before each marked site, including its cyclic
predecessor gap. A one inserts an unmarked site.
Keep only even cycle lengths, allowing two parallel edges.
The path of one site is allowed. This gives
$2^{h+1}+2^{h-1}=5\cdot2^{h-1}$ choices. The procedure
\texttt{shapes} generates these lists of components,
using \texttt{component} to number the sites consecutively.
We do not identify symmetries. In particular, a cycle
can be read from a gap just before any marked site.

The procedure \texttt{pair} matches the first unpaired
marked site to each other unpaired marked site in turn.
It visits all $7\cdot5\cdot3\cdot1=105$ matchings for
each list. It appends their edges to the edges of $F$,
so that parallel edges are distinct. We retain the
connected unions by closing a set initially containing
one site under adjacency. This enumeration covers every
required instance up to relabelling.

\paragraph{Feasibility.}
For given low ends use a matching token at every site,
an old token precisely at marked sites, and a low token
precisely at the chosen ends and the sites of $F$-degree
two. Denote the three kinds by $X,O,L$ respectively.
The possible pairs of tokens on an edge are
\[
              (X,X),\quad (O,L),\quad (L,O),\quad (L,L).
\]
Use each token at most once. The edges using $X$ form
the matching $N$. A site with a high has one more
incidence than its number of old and low tokens, so is
covered. Every path in $J$ with an edge needs a low at
an end, since otherwise there are fewer low tokens than
edges on the path. Conversely, given such an $N$, direct
each nontrivial residual path from a low end and each
residual cycle consistently. Use a low on each departure
and an old token if present on each arrival, a low
otherwise. Internal sites have both tokens by the degree
count. This proves equivalence.

The procedure \texttt{works} sets the end tokens for each
trial. The procedure \texttt{solve} chooses a remaining
edge with the fewest available pairs. It tries each such
pair, removes the two tokens, solves on the remaining
edges and restores the tokens, also upon success.
An edge with no choice gives failure and no remaining
edges gives success. This tests feasibility by induction
on the number of remaining edges. There are at most $23$
edges, so one 32-bit mask suffices.

\paragraph{Testing the choices.}
Let $2d$ be the number of ends. We first test the $2^d$
low sets choosing one end from each nontrivial path of $F$.
This includes the empty choice when $d=0$. If the test
fails, we form the family of all feasible $d$-sets.
The procedure \texttt{robust} tries every pairing of
ends, retaining just those sets choosing one end of each
pair already made. A branch with fewer than $2^d$ sets
can be discarded, since the completed pairing will
require that many distinct sets. At completion this count
suffices, since only transversals remain. When there is
no local pairing, \texttt{strategy} tests the recursion
directly. For each first low $x$ try every other end $y$
as high, keep the sets containing $x$ and omitting $y$,
remove $x$ from them, and recurse on the remaining ends.
Every $x$ must have a successful reply. An empty family
fails, and a nonempty family on no ends succeeds.

\paragraph{Counts.}
The rows count presentations. The last three columns
count nested failures among the connected presentations,
first for the original path pairs, then for every local
pairing, and finally for the recursive strategy.
\[
\begin{array}{c|r|r|r|r|r|r}
r & \text{lists} & \text{matchings} & \text{connected}
 & \text{original} & \text{local} & \text{recursive}\\\hline
1&640&67\,200&67\,200&0&0&0\\
2&6\,400&672\,000&633\,600&576&0&0\\
3&20\,000&2\,100\,000&1\,752\,000&984&4&0
\end{array}
\]
For a count check, each size partition gives
$5^r2^{8-r}$ lists. With two components the partitions
$(1,7),(2,6),(3,5),(4,4)$ lose $0,15,0,9$ disconnected
matchings respectively per list. With three components,
in the order
\[
 (1,1,6),\ (1,2,5),\ (1,3,4),\ (2,2,4),\ (2,3,3),
\]
the connected counts per list are $90,90,96,72,90$.
Indeed subtract matchings separating each single component
from the other two, then add twice the number separating
all three. An even group of $2s$ marked sites can be
matched internally in $(2s-1)(2s-3)\cdots1$ ways.

The four failures of a local pairing are accounted for
by Proposition~\ref{AL:prop:ten}. Its three paths have
$1,2,5$ marked sites respectively. Reading each of its
two single edges in either order gives four distinct
presentations, since the first reversal moves the
unmarked site and the second interchanges two distinct
mates on the long path. All four fail the local pairing
test and admit the recursive strategy. This proves the
claim on reduced instances. Lifting gives the theorem.
\end{proof}

As a check on the implementation we compared the exact
family of twelve low triples of Proposition~\ref{AL:prop:ten}
with the feasible sets returned by the decision procedure.
The maximum site counts in the three rows were $17,18,19$,
respectively. The counts of presentations and connected
unions also follow from the direct counts above.
Verification of the last three columns by the reader
requires implementing the stated enumeration and tests.

\section{Consequences for the lists}\label{AL:sec:conclude}

\begin{corollary}\label{AL:cor:part}
A part with at most nine edges has a local pairing.
A part with at most eleven edges admits a recursive
strategy.
\end{corollary}
\begin{proof}
If $m=0$ the ordinary pairing works by alternation.
Suppose the part admits no local pairing. The cycle
rank bound from the proof of
Lemma~\ref{AL:lem:bound} holds before suppression as well.
Indeed contraction of each $F$ component cannot increase
cycle rank. Thus if the original part has $e$ edges
and $n$ sites, then $e-n+1\ge2$. Also $2m\le n$,
with equality implying a perfect matching and hence
a local pairing by Lemma~\ref{AL:lem:perfect}. We have
\[
                         2m+1\le n\le e-1.
\]
For $e\le9$ this gives $m\le3$, contradicting
Theorem~\ref{AL:thm:three}. For $e\le11$ we get $m\le4$,
so Theorems~\ref{AL:thm:three} and \ref{AL:thm:four} give
the recursive strategy.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{AL:thm:main}]
At every step within $H$, a part has at most $|E(H)|$
edges and its incoming matching has at most $\nu(H)$
edges. Hence in all cases each part admits a recursive
strategy. The bounds of nine and three use only
Theorem~\ref{AL:thm:three} and the hand argument of
Corollary~\ref{AL:cor:part}. Use Lemmas~\ref{AL:lem:outside}
and \ref{AL:lem:step} at each step and complete the
colouring as in Section~\ref{AL:sec2}.
\end{proof}

More generally the tests may be mixed across parts,
including those of Proposition~\ref{AL:prop:extend} and
the insertion following Lemma~\ref{AL:lem:bound}. A
component may be large even if at every step the
matching admitted so far has at most four edges in
each current part. For example one can also allow
any part in which the paths and cycles of $F$ have
at most four vertices, since the four ports are then
impossible and the ordinary pairing works. The tests
on a later part must apply to the incoming matching
actually produced.

The ten-edge example shows sharpness of nine and of
the limit of three incoming edges for the local pairing
guarantee. It admits a recursive strategy, and does not
show sharpness of either bound in Theorem~\ref{AL:thm:main}.
The general question of choosing low ends for an arbitrary
exterior pairing remains open in this argument. Even
an affirmative answer would still leave the problem of
overlapping exceptional supports.

\section{Sharp group sizes for compatible regular factors and breaking odd cycles}\label{AM:sec1}
All graphs are finite loopless multigraphs unless simplicity is
specified. Edges of a parallel family are distinct. An $h$-factor
is a spanning subgraph of degree $h$ at every vertex.
At each vertex partition its incident edges into groups, independently
at the different vertices. We regard each group as labelled by its
vertex. An $h$-factor is \emph{compatible} if it uses at most one
edge of each group.

\begin{itemize}
\item We give sharp thresholds for prescribing equal edge probabilities
in compatible factors. Two obstructions in simple graphs concern
edges concentrated within few groups and a cut spread over $h+1$ groups.
\item We describe the full set of possible probabilities by projecting
Edmonds' perfect matching polytope. For even $h$ when each group
has weight at most $2/3$, one need only check a single group against
each cut, in addition to local conditions.
\item With fixed lists we select a factor on which certain colours have
bipartite supports. Positions for inserting the remaining edges allow
us to discard these colours even on edges outside the factor.
\end{itemize}

For even integers $2\le h<k$ write $w=k/h$, $r=\lfloor w\rfloor$ and put
\[
 S=\left\lfloor\frac{k+1}{h+1}\right\rfloor,\qquad
 T=\begin{cases}
 r &\text{if $r$ is odd and } w\ge r+(r-1)/(r+1),\\
 r-1&\text{otherwise}.
 \end{cases}
\]
\begin{theorem}\label{AM:thm:main}
Let $h,k$ be even integers with $2\le h<k$. Over $k$-regular
$k$-edge-connected graphs, the largest integer $s$ such that every
partition into groups of size at most $s$ admits a distribution
on compatible $h$-factors with each edge present with probability
$h/k$ is
\[
 \begin{cases}
 \min(S,T)&\text{for simple graphs},\\
 \lfloor(2r+1)/3\rfloor&\text{for multigraphs}.
 \end{cases}
\]
Both values are unchanged if we further require an ordinary
proper $k$-edge colouring.
\end{theorem}
For $k\ge 2(h+1)^2$ the simple answer is $S$, since then
$S\le r-1$. The upper examples exclude the prescribed probabilities.
Some explicitly admit compatible factors.

For a vector $x$ of edge weights write $x(F)=\sum_{e\in F}x(e)$.
Use $\dd(U)$ for the cut of a vertex set $U$, and $\dd(v)$
at a single vertex. Let $D(R)$ consist of edges having exactly one
of their two groups in a set $R$ of groups. Write $\triangle$
for symmetric difference.

\begin{theorem}\label{AM:thm:poly}
For any positive integer $h$, a vector $x$ consists of the
edge probabilities of a distribution on compatible $h$-factors
if and only if
\begin{equation}\label{AM:local}
 x\ge0,\qquad x(\dd(v))=h\quad\text{at each vertex},\qquad
 x(g)\le1\quad\text{for each group}
\end{equation}
and, for every vertex set $U$ and every set $R$ of groups with $h|U|+|R|$ odd,
\begin{equation}\label{AM:odd}
 \sum_{g\in R}(1-x(g))+x(\dd(U)\triangle D(R))\ge1.
\end{equation}
\end{theorem}

For an edge list assignment $L$, the support of a colour consists
of the edges listing it and their endpoints. The list edge colouring
conjecture asks whether a graph admitting a proper $k$-edge colouring
can always be properly coloured from fixed lists of size at least
$k$. Fleiner \cite[Theorem 2]{Fleiner} proved this when every support is
bipartite. The next condition allows many nonbipartite supports.
It applies without an ordinary colouring assumption.

\begin{theorem}\label{AM:thm:list}
Let $h,k$ be even with $2\le h<k$ and $G$ be $k$-regular with
finite lists of size at least $k$. Fix a set $X$ of colours,
and put $t(e)=|L(e)\cap X|$. Suppose that
\begin{enumerate}
\item outside $X$ every support is bipartite with at most one exception,
\item on every odd cycle in each support of a colour in $X$,
two consecutive cycle edges are in a common group at their meeting vertex,
\item there is a vector $x$ as in Theorem~\ref{AM:thm:poly}
and nonnegative real numbers $p_v$ such that on each edge $e=uv$
\[
 \begin{aligned}
 p_u+p_v&\ge h-t(e)&&\text{if }x(e)>0,\\
 p_u+p_v&\le h-t(e)&&\text{if }x(e)<1 .
 \end{aligned}
\]
\end{enumerate}
Then $G$ has a proper colouring from its lists.
\end{theorem}
In particular, on a $k$-edge-connected graph with group sizes
as in Theorem~\ref{AM:thm:main}, the last condition follows from
$p_u+p_v=h-t(e)$ with nonnegative positions. Constant $t\le h$
is one example. The sharpness in Theorem~\ref{AM:thm:main} is only
for the distribution.

\section{The distribution criterion}
\begin{proof}[Proof of Theorem~\ref{AM:thm:poly}]
The local conditions are necessary. In one compatible factor the
number of unused groups of $R$ has the parity of $|R|$ plus the
number of selected edges of $D(R)$. The number of selected edges
in $\dd(U)$ has the parity of $h|U|$. Thus when $h|U|+|R|$ is odd
the number of unused groups in $R$ plus the number of selected
edges in $\dd(U)\triangle D(R)$ is odd and at least one.
Taking expectations gives \eqref{AM:odd}.

For sufficiency use the auxiliary graph of \v{C}ada et al.\
\cite[pp.~3--4]{Cada}, allowing different local group names at
the two ends of an edge. Their construction tests for the
existence of a properly coloured factor in an edge-coloured graph.
We use the odd cuts of this graph to prescribe probabilities.

Let $d_v$ be the number of groups at $v$, so $d_v\ge h$ by
\eqref{AM:local}. Give each group one vertex. Represent each original
edge by an edge between its two group vertices.
Add $d_v-h$ auxiliary vertices at $v$, called slots, each adjacent
to all group vertices there. A perfect matching projects to a
compatible factor, since exactly $d_v-h$ groups at $v$ must be used
by slots. Give original edges their weights $x(e)$ and each edge
from a group $g$ at $v$ to a slot weight $(1-x(g))/(d_v-h)$
when $d_v>h$. When $d_v=h$, all groups there have weight one
by \eqref{AM:local} and there are no slots at $v$.

All weighted degrees are one. If a vertex set splits the slots
at $v$ into two nonempty parts of sizes $i,j$, the edges to
those slots contribute at least
\[
 \min(i,j)\sum_{g\text{ at }v}(1-x(g))/(d_v-h)\ge 1
\]
to its cut. Otherwise let $U$ consist of the sites with slots
inside, leaving sites without slots outside. Let $R$ be the
groups whose vertices are on the opposite side from their site.
The size of the set has the parity of $h|U|+|R|$: taking
all slots and groups of a site contributes $2d_v-h$, and each
group in $R$ changes parity once. The original edges crossing
are precisely $\dd(U)\triangle D(R)$. The slot edges contribute
$\sum_{g\in R}(1-x(g))$, including zero from sites without slots.
Thus every odd set has cut weight at least one by \eqref{AM:odd}.

Edmonds' matching polytope theorem \cite[Theorem (P)]{Edmonds} therefore
writes these weights as a convex combination of perfect matchings.
Indeed with degrees one, the odd-set upper bound on internal edge
weight is equivalent to the odd-cut lower bound, and every matching
of positive probability must meet every vertex. Parallel edges can
be combined and then restored by conditional sampling in proportion
to their weights. Projection gives the result.
\end{proof}

\begin{corollary}
If $h$ is even and $x(g)\le 2/3$ for all groups, then under
\eqref{AM:local} the remaining condition is exactly
\[
 2x(g\cap\dd(U))\le x(\dd(U))\qquad\text{for every }g,U .
\]
\end{corollary}
\begin{proof}
Only odd $|R|$ matter. For at least three groups the unused
weight already suffices. For a singleton expand the symmetric
difference in \eqref{AM:odd}.
\end{proof}

\section{Uniform probabilities}\label{AM:sec3}

\subsection{Lower bounds in Theorem~\ref{AM:thm:main}}
Set $p=h/k=1/w$ and $x(e)=p$. Use $s$ from the corresponding
line of the theorem. Since $s\le r$, the local conditions hold.
Write $j=|R|$, which we need only consider odd, and
$A=\sum_{g\in R}|g|$. We need
\begin{equation}\label{AM:need}
 j-pA+p|\dd(U)\triangle D(R)|\ge1.
\end{equation}
All cuts have even size and $|D(R)|$ has the parity of $A$.
If $r=1$, both thresholds are one. With singleton groups an
empty cut gives at least $j(1-p)+p$ by parity. For a cut of size
$m\ge k$, the left side is at least
$j(1-p)+p\max(0,m-j)\ge m\min(p,1-p)\ge1$.
Now let $r\ge2$.

\paragraph{Multigraphs.}
Here $s=\lfloor(2r+1)/3\rfloor$. For $j=1$ the single-group
inequality of the corollary holds since $2s\le k$ and every
nontrivial cut has size at least $k$. For $j=3$, $A\le 2r+1$.
By parity $A-|\dd(U)\triangle D(R)|\le 2r$, giving at least
$3-2pr\ge1$ in \eqref{AM:need}. For $j\ge5$, use
$j(1-ps)\ge1$ since $s\le 4r/5$ (directly for $r=2$).

\paragraph{Simple graphs, empty cut.}
The left side is $j-2p e_R$, where $e_R$ counts the edges with
both groups in $R$. There is at most one such edge per pair of
groups. For $j\le r$ this gives the bound
$j-pj(j-1)\ge1$. For $j>r$, if $s\le r-1$ then
$j(1-ps)\ge j/r\ge1$. Otherwise $s=r$, $r$ is odd and $j\ge r+2$.
By parity $2e_R\le jr-1$, and
\[
 \frac{jr-1}{j-1}=r+\frac{r-1}{j-1}
 \le r+\frac{r-1}{r+1}\le w .
\]
This proves \eqref{AM:need}.

\paragraph{Simple graphs, nontrivial cut.}
For $j\le h-1$ the left side is at least $j+h-2pA\ge h-j\ge1$
by connectivity and $|D(R)|\le A$. For $j=h+1$ we have
$A\le k+1$ by $s\le S$, so parity gives
$A-|\dd(U)\triangle D(R)|\le k$, as needed.

Let $j\ge h+3$. If $2k\ge h(h+3)$ then
\[
 j(1-ps)\ge (h+3)\frac{k-h}{k(h+1)}\ge1 .
\]
Otherwise $w<(h+3)/2$, so $r\le h$. If $s\le r-1$ use
$j(1-ps)\ge j/r\ge1$. In the remaining case $s=r$, $r\ge3$
is odd and $j\ge r+4$ since $h$ is even. The condition on $w$
in the first line defining $T$ gives
\[
 j(1-ps)\ge\frac{(r+4)(r-1)}{r^2+2r-1}\ge1 .
\]
This completes the lower bounds.

\subsection{Obstructions in small sets of vertices}
All groups not specified in the examples are singletons.

\paragraph{Multigraphs.}
On four vertices repeat the three perfect matchings of the
complete graph with multiplicities summing to $k$ and differing
by at most one. This gives a $k$-regular $k$-edge-colourable graph.
Each two-vertex cut has size at least $k$ since no multiplicity
exceeds $k/2$. In a triangle designate $r+1$ edges, distributed
as equally as possible across its three sides, putting larger
numbers on the sides with larger multiplicities. This is possible
since $r+1\le k$. At each triangle vertex put its designated
incidences together in one group. The maximum size is
\[
 \lceil 2(r+1)/3\rceil=\lfloor(2r+1)/3\rfloor+1 .
\]
A compatible factor takes at most one designated edge, but
$p(r+1)>1$. A compatible factor does exist. Take $h$ ordinary
classes with at most one containing a designation, possible
since $k-r\ge h$ by $(k-h)(h-1)\ge h$.

\paragraph{Simple graphs.}
Use the complete graph on $k+2$ vertices less a perfect matching.
It has an ordinary $k$-edge colouring: delete one class of the
factorization pairing an extra symbol with $i$ and pairing
$i+t$ with $i-t$ modulo $k+1$ for $1\le t\le k/2$ in class $i$.
A cut with $l$ vertices on the smaller side, $1\le l\le(k+2)/2$,
has size at least $l(k+1-l)\ge k$. There is a clique of size
$(k+2)/2$ by taking one end of each deleted edge.

If $T=r$, a group of size $r+1$ violates the probability condition
at a single site. For even $r$, take a clique of size $r+1$ and
group all its internal incidences together at each vertex.
The selected internal edges must be a matching of size at most
$r/2$, contradicted by $pr(r+1)/2>r/2$.

For odd $r\ge3$ with $T=r-1$ and $h\ge4$, take a clique of size
$j=r+2$, which fits since $h\ge4$. Designate all its edges except
a two-edge path and a perfect matching on the other $j-3$ vertices.
The designated degrees are $r$ except for one $r-1$, giving
$(jr-1)/2$ designated edges. Group them at each vertex.
Compatibility allows at most $(j-1)/2$, contradicted by
$w<(jr-1)/(j-1)$. For $h=2$ and odd $r\ge3$, $S\le r-1$
and the next construction suffices.

\subsection{An obstruction at a cut}\label{AM:shore}
For $k<2h$ the answer one is already sharp by the single group,
and for $k=2h$ we have $S=T=1$ with the triangle obstruction.
Suppose $k\ge2(h+1)$. We give a simple example with maximum group
size $S+1$.

\paragraph{A regular multigraph.}
Write $q=h+1$ and $k=qL+u$ with $0\le u<q$, so $L\ge2$.
Use two shores. On each put $q$ vertices $v_i$ indexed modulo $q$
and $q-1$ further vertices $w_j$ indexed by the nonzero residues.
A perfect matching $M_i$ joins the two copies of $v_i$ across
the shores and within each shore matches $w_j$ to $v_{i+j}$
for every nonzero $j$. A full layer of all $q$ matchings thus
has a complete bipartite graph on each shore and one matching
across the shores.

Use $L$ full layers and $u$ extra matchings with distinct indices,
keeping repeated edges as separate copies. Modify one occurrence
of $M_m$, choosing it among the extras if $u>0$.
For two distinct indices $a,b$ different from $m$, delete
the two matching edges at $v_a,v_b$ within each shore.
Within each shore join the two freed vertices $w_{a-m},w_{b-m}$.
Across the shores join the two copies of $v_a$ and likewise those
of $v_b$. This is again a perfect matching.

For $1\le u\le q-2$ choose $a,b$ outside the extra indices.
For $u=q-1$ or $u=0$ any distinct $a,b$ different from $m$ work.
The shore cut now has $k+2$ edges, with at most $S+1$ at
any left $v_i$. Indeed for $u\le q-2$ we have $S=L$ and the
two increased counts started at $L$. For $u=q-1$, $S=L+1$.

\paragraph{Connectivity.}
Consider a nontrivial cut other than the shore cut or a cut
isolating one vertex. Every unchanged full layer contributes
at least $2q-2$. If both shores split, each internal complete
bipartite graph contributes at least $q-1$. To see this, if
the $w$ vertices are split, each $v_i$ sees both sides, and if
they stay together an opposite $v_i$ contributes $q-1$ edges.
If just one shore splits, consider the side of the cut contained
in it. The layer contribution is the cut size for that subset in
$K_{q,q}$, using one additional $w$ vertex outside the subset to
represent the cross edges. The smaller side of this latter cut
has size $2\le l\le q$ by the exceptions. At most $l^2/4$ edges
lie inside the smaller side, giving at least
$ql-l^2/2\ge 2q-2$ crossing edges.

For $u>0$ the contribution of the $L$ full layers is at least
$L(2q-2)\ge k$, since $L(q-2)\ge q-1\ge u$.
For $u=0$ the modified layer is connected: each shore lost two
independent edges from $K_{q,q-1}$, leaving an untouched $v_i$
seeing every $w_j$, and every other $v$ still has a neighbour there.
There are cross edges as well. Hence the cut has size at least
\[
 (L-1)(2q-2)+1\ge qL-1=k-1 .
\]
It has even size by regularity, so at least $k$. The two types
of excluded cuts have size $k+2$ and $k$, respectively.

\paragraph{A simple graph.}
Keep the $q$ left $v_i$ intact. Replace every other vertex by
a complete bipartite graph with $k$ terminals on one side and
$k-1$ vertices on the other. Attach the $k$ old incident edges
bijectively to the terminals. The retained vertices are independent,
so the result is simple. It is $k$-regular. Each ordinary
$k$-edge colouring extends: take a factorization of $K_{k,k}$
by cyclic differences and remove one vertex opposite the terminals.
Identify terminals so that the missing colours agree with the
incident external edges, possible since these colours are distinct.

The replacements preserve $k$-edge-connectivity one at a time.
A cut keeping the replacement together inherits the old bound.
Within the replacement the only nontrivial cuts of size below $k$
isolate a single terminal and have size $k-1$. Indeed if the
$k-1$ nonterminals are split, each terminal sees both sides.
If they are together the claim follows by counting opposite
terminals. The rest of the graph outside the replacement is
connected, since deleting a vertex of a $k$-regular
$k$-edge-connected graph leaves each component requiring at least
$k$ edges to the deleted vertex. For a cut isolating a terminal
inside the replacement, either the rest splits and contributes
another edge, or at least one external terminal edge crosses.

Keep each replacement on the shore of its old vertex. At each
retained $v_i$ group all its cross edges together. A compatible
$h$-factor takes at most $q$ cross edges, and takes an even number
since $h$ is even. Thus it takes at most $h$, whereas the prescribed
expected number is $(k+2)h/k>h$. There is a compatible factor
by taking any $h$ classes of one unchanged full layer in the
extended colouring. This completes the proof of
Theorem~\ref{AM:thm:main}.

\section{Application to lists}\label{AM:sec:lists}

\begin{proof}[Proof of Theorem~\ref{AM:thm:list}]
Choose a compatible $h$-factor $I$ of positive probability in a
distribution as in Theorem~\ref{AM:thm:poly}. Set $B=E(G)\setminus E(I)$
and $b=k-h$. The position inequalities hold in the lower direction
on $I$ and the upper direction on $B$. Each support in $X$ is
bipartite on $I$, for otherwise an odd cycle would use two
edges from one group.

\paragraph{Orders on the first factor.}
Give incidences positive integer ranks, distinct at each vertex,
preferring smaller ranks. In a graph regular of even degree $d$
one can assign labels from $1$ through $d$ summing to $d+1$ on
each edge. Orient Euler tours, split vertices into outgoing and
incoming copies, and decompose the resulting regular bipartite
graph into $d/2$ perfect matchings by Hall's theorem.
On matching $i$ use $i$ at tails and $d+1-i$ at heads.
Apply this with $d=h$ to initialize ranks on $I$.

We use Fleiner's stable matching argument \cite{Fleiner}. For each
colour of $X$ in turn, take a stable matching of its support
on the still blank edges of $I$, using the current ranks.
Such a matching exists in a bipartite multigraph: vertices of one
side propose along their incident edges in order when free, each
receiver holding only its best proposal so far. When no further
proposal is possible, every unheld edge has either a proposer
matched earlier in its order or a receiver holding a better edge.
Colour the matching, remove its edges and discard this colour
from the other lists. Compress all remaining ranks locally in order.
Each blank edge losing a colour lowers its rank sum by at least
one because it lost an earlier neighbour at some end. Other sums
cannot increase. At the end the ranks on blank edges of $I$ satisfy
\[
 r(u,e)+r(v,e)\le h+1-t(e)\qquad(e=uv).
\]

\paragraph{Inserting the complement.}
Remove $X$ from all lists on $B$. We may take the positions
$p_v$ half-integral. Round fractional parts below one half down
and those above one half up, leaving halves unchanged.
For the upper inequalities an increase at a single rounded-up end
cannot violate an integer upper bound: with an unchanged half the
original fractional parts sum to more than one, and with the other
end rounded down or integral the new sum is integral and at most
the former ceiling. Two rounded-up ends also had fractional sum
greater than one. The lower inequalities follow by negation.

Give $B$ complementary labels from $1$ through $b$ as above.
At an integral position $p_v$ insert the labels just after it,
increasing all higher old ranks by $b$. At $p_v=l+1/2$,
use the next $b+1$ places after $l$ for the first $b/2$ labels,
the old rank $l+1$, then the last $b/2$ labels, in that order.
Leave ranks through $l$ fixed and raise old ranks above $l+1$
by $b$. Leave a hole for any absent old rank.

On a new edge one label is in each half. The sum of new ranks
is at most $b+1+\lceil p_u+p_v\rceil$, since only the upper label
can incur an extra unit above the label plus the floor of its
position, and then only at a half-integral noninteger position.
Thus it is at most $k+1-t(e)$. On a blank old edge the two ranks
sum to at most $1+p_u+p_v$. Unless both ranks exceed their
positions the increase is at most $b$. If both exceed them,
each excess must be exactly one half, so both old ranks occupy
the middle places and each increases by $b/2$.
Consequently on every blank edge the new sum is at most one more
than its remaining list size.

\paragraph{Finishing.}
Apply the same stable matching procedure to all remaining colours
with bipartite supports, reserving the possible exceptional colour
for last. The rank bound persists. Every blank edge now has a
nonempty list since its rank sum is at least two. Hence every
such edge lists the reserved colour alone and has both ranks one.
These edges form a matching, completing the proof.
\end{proof}

\paragraph{Large overlapping supports.}
For example take the complete graph on $k+2$ vertices minus a
perfect matching, with $k$ even and at least $16$, and use $h=4$.
It is $k$-edge-connected by the cut count in Section~\ref{AM:sec3}. It contains
a clique of size $k/2+1$. Within this clique take two nonempty
sets $A,B$ and a vertex $z$ partitioning the clique, with $|A|$ and
$|B|$ differing by at most one. Give two colours the same
support consisting of all edges between $A$ and $B$ and the two
edges from $z$ to one chosen vertex in each set. Put these last
two incidences together at $z$ and use singleton groups elsewhere.
Both supports have unbounded matching number as $k$ grows.
Their odd cycles all use that pair.

Include these two colours in $X$. To arrange variable counts,
choose any nonempty set $Y$ outside the clique and prescribe
$t(uv)=2-\mathbf{1}_{u\in Y}-\mathbf{1}_{v\in Y}$.
Fill out the required counts using further colours of $X$.
Include a common colour outside $X$ on all edges and fill to
size $k$ with other colours outside $X$. Both kinds of filler
can use separate names for each ordinary matching class and
each filler position, so all their supports are bipartite.
Then $p_v=1+\mathbf{1}_{v\in Y}$ gives equality everywhere.
Theorem~\ref{AM:thm:main} permits the groups of size two,
so Theorem~\ref{AM:thm:list} applies.

\section{Sharp local partition bounds for the existence of regular factors}\label{AN:sec1}

Graphs are finite and loopless. We distinguish parallel edges.
Partition the incident edges at each vertex independently,
calling the parts \emph{groups} and remembering the vertex
of each group. An $h$-factor is a spanning subgraph of degree
$h$ everywhere. It is \emph{compatible} if it takes at most one
edge per group. Write $\dd(U)$ for the cut of a vertex set $U$.

For integers $2\le h<k$ set $w=k/h$, $r=\lfloor w\rfloor$, $q=h+1$
and define
\[
 M=\left\lfloor\frac{2r+1}{3}\right\rfloor,\quad
 S=\begin{cases}
 \lfloor k/q\rfloor & k\text{ odd and }h\text{ even},\\
 \lfloor (k+1)/q\rfloor&\text{otherwise},
 \end{cases}
 \quad
 T=\begin{cases}
 r & r\text{ odd and } w\ge r+\frac{r-1}{r+1},\\
 r-1&\text{otherwise}.
 \end{cases}
\]

\begin{theorem}\label{AN:main}
In each class of $k$-regular graphs below, the largest integer $s$
such that every partition into groups of size at most $s$ admits
a compatible $h$-factor is as follows.
\begin{enumerate}
\item For $k$-edge-connected graphs of order $n$ with $hn$ even,
the answer is $\min(S,T)$ for simple graphs and $M$ for multigraphs.
\item If every odd set of vertices, including the whole vertex set
if odd, has at least $k$ edges leaving it, the answer is $M$
even for simple graphs.
\end{enumerate}
In each class this same size guarantees a distribution on compatible
$h$-factors in which every edge has probability $h/k$.
Each answer remains sharp when a proper $k$-edge colouring
is required.
\end{theorem}

\begin{itemize}
\item In particular the answers for existence alone coincide
with the uniform probability bounds of Theorem~\ref{AM:thm:main}
for the even parameters and full connectivity considered there.
Individual graphs can admit one compatible factor while excluding
the specified distribution.
\item The parity correction in $S$ can change the answer. For
$h=2$, $k=11$ we have $S=3$, $T=4$, and
$\lfloor(k+1)/q\rfloor=4$.
\item Part 2 applies to all $k$-regular graphs with a proper
$k$-edge colouring, since each ordinary class is a perfect
matching. We apply it to lists in Section~\ref{AN:lists}.
\end{itemize}

\section{Lower bounds}

We use the probability criterion of Theorem~\ref{AM:thm:poly}.
For a set $R$ of groups let $D(R)$ consist of edges with exactly
one endpoint group in $R$. Set $p=h/k$. For the constant weight
$p$ the vertex totals are $h$ and the group totals are at most
one whenever the group sizes are at most $r$. The remaining
condition is that for every $U,R$ with $h|U|+|R|$ odd,
\begin{equation}\label{AN:ineq}
 j-pA+p|\dd(U)\triangle D(R)|\ge1,\qquad
 j=|R|,\qquad A=\sum_{g\in R}|g|.
\end{equation}
Here $\triangle$ denotes symmetric difference. The criterion
uses Edmonds' matching polytope with an auxiliary construction
from \v{C}ada et al., with separate local labels as in Section~\ref{AM:sec1}.
In both parts of Theorem~\ref{AN:main}, if $m=|\dd(U)|=0$
then $j$ is odd. For the odd cut hypothesis this follows from
$|U|$ even. For the connected case use $hn$ even. We use
\[
 A-|\dd(U)\triangle D(R)|\equiv m\pmod 2
\]
since each edge contributes to $A$ once for each selected group
containing it.

\subsection{Multigraph bound and odd cuts}
Let all groups have size at most $M$. If $r=1$ they are singletons.
When $|U|$ is even, $j$ is odd, $m$ even and the symmetric
difference has odd size. Thus the left side of \eqref{AN:ineq}
is at least $j(1-p)+p\ge1$. For $m\ge k$ the lower bound
$j(1-p)+p\max(0,m-j)\ge m\min(p,1-p)\ge1$ works.
These cases suffice: for an odd shore with $m=0$ use the first
parity argument with $j$ odd.

Now $r\ge2$. Since $M\le3r/4$ (check $r=2,3$ and then use
$(2r+1)/3\le3r/4$), all $j\ge4$ work by $j-pA$ alone.
If $m\ge k$, the left side is at least $h-j$, since
$|D(R)|\le A$ and $pA\le j$. This covers $j\le h-1$.

For an odd shore with $m\ge k$ and $j\le3$, the only remaining
case of the required parity is $h=2$, $j=3$.
Here $A\le2r+1$. If $k$ is odd then $2r+1=k$.
If $k$ is even the parity identity gives
$A-|\dd(U)\triangle D(R)|\le2r=k$. Both give \eqref{AN:ineq}.

For even shores, and also for $m=0$, $m$ is even and $j$ odd.
For $j=3$ the parity bound is $2r$, giving
$3-2pr\ge1$. For $j=1$ with sole group $g$ we need
$2|g\cap\dd(U)|\le m$. This is automatic if $m=0$ or $m\ge k$.
Otherwise the shore is even and changing the side of the vertex
$v$ of $g$ gives an odd set with cut size
\[
 m+k-2|\dd(\{v\})\cap\dd(U)|\ge k ,
\]
as required.

\subsection{The simple graph with full connectivity}

Take $s=\min(S,T)$. We may assume $r\ge2$ by the singleton case.
When $m=0$, $j$ is odd and the left side of \eqref{AN:ineq}
equals $j-2pe_R$, with $e_R$ the number of edges having both groups
in $R$. For $j\le r$ simplicity gives $2e_R\le j(j-1)$,
which suffices. If $j>r$ and $s<r$ use $j(1-ps)\ge j/r$.
In the remaining case $j>r$ and $s=r$ we have $r$ odd and $2e_R\le jr-1$.
Since $j\ge r+2$,
\[
 (jr-1)/(j-1)\le r+(r-1)/(r+1)\le w .
\]

Let $m\ge k$. Again $h-j$ suffices for $j<h$.
If $j=h$, parity requires $h$ odd, so $h\ge3$.
Here the left side is at least $2h-2phs$. We have
$k-hs\ge(k-h)/(h+1)\ge w/2$ for $w\ge3$,
since $(h-1)w\ge2h$. For $2\le w<3$ use $s\le T=1$, also
giving $k-hs\ge w/2$. This proves the bound for $j=h$.

If $j\ge q$ and $qs\le k$ then $j(1-ps)\ge1$.
So take $qs=k+1$. For $j=q$, $m$ has the parity of $k$:
if $k$ is odd then $h$ is odd by the definition of $S$ and
$j$ even requires an odd shore. Therefore the parity identity
reduces $A\le k+1$ to $A-|\dd(U)\triangle D(R)|\le k$.

Finally suppose $j>q$. For $s\ge h+1$ we have $k\ge h(h+2)$,
so $(h+2)(1-ps)\ge1$. If $s\le h$ then
$w=s+(s-1)/h$, whence $r=s$. Thus $s$ is odd, at least three,
and $T$ forces $s\ge h-1$. For $s=h-1$ the degree $h$ is even
and at least four, so $j\ge h+3$ by parity. In both cases
$s=h-1,h$ we have $2k\ge h(h+3)$, giving $(h+3)(1-ps)\ge1$.
The only case left is $s=h$, $j=h+2$. Now $h$ is odd and the
shore is even. As $jh$ is odd the parity identity gives
\[
 A-|\dd(U)\triangle D(R)|\le jh-1\le (j-1)w,
\]
where $(j-1)w=h(h+2)-1/h$. This proves \eqref{AN:ineq}.

\section{Forcing a boundary demand}

\begin{lemma}\label{AN:join}
Let $H$ be connected and properly edge-coloured with $k$ colours.
At each vertex add one free incidence, called a terminal,
for each missing colour there. Suppose there are $m>0$ terminals
and for every nonempty $A\subseteq V(H)$
\begin{equation}\label{AN:test}
 |\dd_H(A)|+\#\{\text{terminals in } A\}\ge k .
\end{equation}
Group the edges and terminals locally. If all compatible selections
of degree $h$ throughout $H$ use strictly more than $mh/k$ terminals,
or all use strictly fewer, there exists a $k$-regular $k$-edge-connected
$k$-edge-colourable graph with no compatible $h$-factor. The
maximum group size does not increase, and simplicity is preserved.
\end{lemma}
\begin{proof}
Take $k$ copies of $H$. For each terminal of $H$ add one vertex
and join it to that terminal in every copy, using singleton groups
at the new vertex. Different missing colours at the same site
lead to different new vertices. The graph is $k$-regular.
In copy $i$ shift all colours, including those on the terminal
edges, by $i$ modulo $k$. This gives a proper colouring, since
each new vertex sees all $k$ shifts.

A cut splitting the new vertices meets a path through each copy
joining two separated new vertices. These $k$ paths are edge-disjoint,
including when the two terminals are at one site. Otherwise
the opposite side of a nontrivial cut meets a copy, contributing
at least $k$ by \eqref{AN:test}. In an $h$-factor the new vertices
require $mh$ edges altogether, so the average terminal count
per copy must be $mh/k$.
\end{proof}

\subsection{Internal examples}

Take a connected graph $H$ of order $n$ with $e$ edges, of
matching number at most $d$ with $e/w>d$. At each vertex
put all internal incidences together and make the terminals
singletons. A compatible selection uses at least
$nh-2d>nh-2e/w=mh/k$ terminals. If the maximum degree is
at most $k/2$, an ordinary $k$-edge colouring exists greedily.
Condition \eqref{AN:test} follows since its left side is
$k|A|-2|E(H[A])|$, equal to $k$ for a singleton and at least
$k|A|/2$ otherwise. The same conclusions hold for a star
with at most $k$ edges, using $|E(H[A])|\le |A|-1$ and
distinct colours.

\begin{itemize}
\item For $M$ take a triangle with $r+1$ edges distributed as
equally as possible among the three pairs. Its matching number
is one, its maximum degree $\lceil 2(r+1)/3\rceil=M+1$.
When $r=1$ this is a two-edge star. Otherwise its maximum
degree is at most $r\le k/2$.
\item For $T=r$ take the star with $r+1$ edges. For even $r$
take the clique of order $r+1$ with $d=r/2$.
Both have $e/d=r+1>w$ with $d=1$ for the star.
\item For odd $r\ge3$ with $T=r-1$, take a clique on $j=r+2$
vertices minus the edges of a two-edge path and of a perfect
matching on the remaining $j-3$ vertices. Its degrees are $r$
except for one $r-1$, so it is connected as two components
would require $2r>j$ vertices. With $d=(j-1)/2$ we have
$e/d=(jr-1)/(j-1)>w$ by the strict side of the test for $T$.
\end{itemize}
The last two bullets give simple examples with maximum group size
$T+1$. For the upper bound in part 2 of Theorem~\ref{AN:main}
we also make the first example simple, allowing small even cuts.
Replace every edge $uv$ of the graph constructed by Lemma~\ref{AN:join}
by a separate copy of $K_{k,k}$ minus an edge $ab$, with two
connectors $ua,bv$. Keep the original groups at the old vertices
and use singletons internally. Use a factorization by cyclic
differences, giving the missing edge the original colour of $uv$
and using that colour on both connectors. This gives an ordinary
$k$-edge colouring, so every odd set has cut size at least $k$.
In any $h$-factor the incidence totals on the two sides of any
copy are equal, both $kh$. The internal edges contribute equally,
so the connectors have identical selection status. A compatible
factor would project to one before replacement.

\subsection{A cut for the bound S}

For $r=1,2$ the simple bound one is already sharp by the internal
examples. Assume $r\ge3$, so $k\ge2q$. Our pieces will have
$q$ sites with all terminals at those sites. Put all terminals
at a given site in one group and use singletons elsewhere.
The number of selected terminals has parity $h|V(H)|$.
We arrange that this has the parity of $h$. Hence at most
$q-1=h$ terminals can be used, whereas $m>k$.

\paragraph{An odd piece.}
Suppose $S=\lfloor(k+1)/q\rfloor$. Use one shore of the construction
of Section~\ref{AM:shore}, with the following checks for all parities.
Take sites $v_i$ indexed modulo $q$ and vertices $w_j$ for nonzero
residues. In class $M_i$ join each $w_j$ to $v_{i+j}$ and leave
a terminal at $v_i$. Write $k=qL+u$, $0\le u<q$. Take $L$ full
layers of all $q$ classes and $u$ distinct extra classes, keeping
every occurrence a separate colour.

Modify one class $M_c$, choosing an extra if $u>0$.
At two distinct sites $v_a,v_b$ with $a,b$ different from $c$,
replace their class edges by two terminals of this class and an
edge joining the freed $w$ vertices. When $1\le u\le q-2$ choose
$a,b$ outside the extra indices. For $u=0,q-1$ any available
pair works. There are $m=k+2$ terminals, at most $S+1$ at each site
since $S=L+1$ for $u=q-1$ and otherwise the increased counts
started at $L$.

The left side of \eqref{AN:test} for a proper subset of size at
least two gets at least $2q-2$ from each unchanged full layer.
Indeed its contribution is the corresponding cut of $K_{q,q}$,
using an extra vertex outside the subset to represent the terminals.
The smaller side has size $2\le l\le q$, giving at least
$ql-l^2/2\ge 2q-2$. For $u>0$, $L(2q-2)\ge k$ since
$L(q-2)\ge q-1$. For $u=0$ the modified layer is connected:
an untouched site sees all $w$ vertices and every other site
still has a neighbour. A proper nonempty subset containing a site
therefore contributes at least one internal cut edge and a terminal
in this layer. A nonempty subset of $w$ vertices alone has at
least $q-1$ edges to sites. Thus we have at least
$(L-1)(2q-2)+2\ge qL$. Singleton and whole-set tests are immediate.

\paragraph{An even piece.}
It remains to treat odd $k$, even $h$, $k+1=qg$ with $g$ even.
Here $q$ is odd and $S=g-1$. Take $q$ vertices each of types
$v$ and $w$, both indexed modulo $q$. Class $M_i$ pairs $w_j$
with $v_{i+j}$ for all $j$. Start with $g$ full layers, delete
one entire class from one layer and modify $g/2$ of the other
layers. In each modified layer and each class $M_i$ replace the
edges from $w_i,w_{i+1}$ to $v_{2i},v_{2i+1}$ by an edge
between these two $w$ vertices and two terminals at the indicated
sites. Since doubling permutes the indices, each site gets two
terminals per modified layer. Thus $m=qg=k+1$, with $g$ at each
site. The colour classes remain matchings on the internal edges
and free incidences. The layer less one class is connected.

For \eqref{AN:test}, singletons and the whole set are immediate.
If the complement is a singleton, there are at least $k-g$
internal cut edges and $(q-1)g$ terminals in the set.
Otherwise let $l$ be the smaller side size, $2\le l\le q$,
and write $x,y$ for its counts of $v,w$ vertices.
Among these vertices there are at most $gxy$ edges between
types and $gy/2$ among the $w$ vertices, since the $w$ graph
has degree $g$. Thus the internal cut has size at least
\[
 kl-gx-2gxy-gy=kl-g(l+2xy).
\]
For $q\ge5$ this is at least $k$, since
$(qg-1)(l-1)-g(l+l^2/2)$ is concave in $l$ and nonnegative
at $2$ and $q$. For $q=3$ the displayed bound suffices if $xy=0$.
Otherwise both sides have at least $g$ terminals. For $l=2$
there is only one $w$ and we have at least $2k-g-2g=k-1$
internal cut edges. For $l=3$, the two possible mixed sides
give at least $3k-6g=k-2$: with $x=2$ there are no internal
$w,w$ edges on that side, and with $x=1$ the two $w$ vertices
have just $g/2$ edges between them, one in each modified layer.
The terminals cover either shortfall.

\paragraph{Making the pieces simple.}
In both pieces every internal edge has at least one $w$ vertex.
Temporarily attach all terminals to a single new vertex.
By \eqref{AN:test} every nontrivial cut has size at least $k$.
Replace each $w$ by a fresh $K_{k,k-1}$, attaching its external
edges bijectively on the side of size $k$. The ordinary colouring
extends by deleting a vertex opposite this side in a factorization
of $K_{k,k}$ and aligning the missing colours. No colouring
constraint is used at the temporary vertex.

A cut splitting the replacement already costs $k$ internally
unless it isolates one attachment vertex within the replacement:
if both sides contain vertices from the class of size $k-1$,
each attachment vertex sees both sides. The exceptional cut costs
$k-1$ internally. The rest is connected, since deleting a degree
$k$ vertex of a graph with minimum cut at least $k$ leaves each
component requiring at least $k$ edges to that vertex.
Thus the rest either splits or at least one attachment crosses,
giving one more edge. This proves preservation at each replacement.
Remove the temporary vertex. The simple connected piece still
satisfies \eqref{AN:test}, and its order has changed by an even number.
Its terminal counts are unchanged. Lemma~\ref{AN:join} now proves
the obstruction at $S+1$, completing Theorem~\ref{AN:main}.

\section{Application to fixed lists on irregular graphs}\label{AN:lists}
The support of a colour consists of the edges listing it and
their endpoints. A proper list edge colouring gives each edge a
listed colour, distinguishing incident edges.

\begin{theorem}\label{AN:list}
Let $G$ have an ordinary proper $k$-edge colouring, with fixed
finite lists $L(e)$ of size at least $k$. Let $k'$ be the largest
even integer at most $k$, and fix an even $2\le h<k'$.
Partition the incidences locally into groups of size at most
$\lfloor(2\lfloor k'/h\rfloor+1)/3\rfloor$. Suppose there is a
set $X$ of colours such that
\begin{enumerate}
\item for each colour in $X$, on every odd cycle of its support
two consecutive edges lie in a common group,
\item outside $X$ all supports are bipartite except possibly one,
\item there are nonnegative reals $p_v$ such that
$p_u+p_v=h-|L(e)\cap X|$ at every edge $e=uv$.
\end{enumerate}
Then $G$ has a proper list edge colouring.
\end{theorem}

\begin{proof}
Complete to a $k$-regular graph by taking a disjoint copy, and
for each missing ordinary colour at each vertex adding an edge
of that colour to its twin. Copy the groups and make the new
incidences singletons. If $k$ is odd set aside one ordinary class.
Apply Theorem~\ref{AN:main}(2) at $k'$ with the restricted groups.
Let $I$ be the portion of a compatible $h$-factor on the original
edges and $B$ the remaining original edges, putting back any
class set aside. No colour of $X$ has an odd cycle on $I$.
With $b=k-h$, $B$ has maximum degree at most $b$, and for
odd $b$ it has a matching covering every vertex of degree $b$,
namely the part of the set-aside class in $G$.

Use the incidence ranks of Section~\ref{AM:sec:lists}, preferring
smaller positive ranks. Initially restrict complementary ranks
of sum $h+1$ from the whole $h$-factor to $I$. Process $X$ by
stable matchings on its bipartite supports there, discarding
each processed colour from the lists of all remaining edges.
Compressing the orders decreases the sum at every skipped edge
of that colour by at least one, since it has a better match at
some end. At each blank old edge the ranks now sum to at most
$1+p_u+p_v$. By taking integer parts for fractions below $1/2$,
rounding up above $1/2$ and retaining halves we preserve all
position equations, since their right sides are integers.

Label the incidences of $B$ locally distinctly from $1$ through $b$
with complementary labels on each edge. For odd $b$ first put the
middle label on the specified matching. The remaining maximum degree
is at most $2a$ with $a=\lfloor b/2\rfloor$. Orient with at most
$a$ entrances and exits per vertex by pairing odd degrees, directing
Euler tours and discarding added edges. Split tail and head copies
and edge-colour with $a$ colours by completing to a regular
bipartite graph and taking successive perfect matchings. Label
each edge of colour $i$ by $i$ at its tail and $b+1-i$ at its head.

At integral $p_v$ insert the block of $b$ labels after $p_v$.
At $p_v=l+1/2$ keep a place for the old rank $l+1$ within this
block just after $l$, placing $a$ labels before the reserved place
for even $b$ and either $a$ or $a+1$ for odd $b$.
Here the labels are in increasing order. A missing rank or label
leaves a hole. All old ranks higher than the reserved one increase
by $b$, and lower ones stay fixed.

For odd $b$ choose the two options alternately along the union of
two matchings on nonintegral sites: new edges carrying the middle
label with both ends there, and old blank edges using the two
reserved ranks. This is possible since the latter edges form
a matching by local distinctness and the union has only paths
and even cycles. On the other sites needing a choice take either.

On a new edge the two positions are both integral or both
nonintegral. In the latter case only one end pays an extra unit
over the label plus the floor of its position, by complementarity
or the alternating choices for the middle label. Thus the rank
sum is at most $b+1+p_u+p_v$. Old sums increase by at most $b$:
if both old ranks exceed the positions, each excess must be
$1/2$, so the two shifts together are $b$ by the chosen placement.
We have the bound of one plus the remaining list size throughout.
Finish by stable matching as in Section~\ref{AM:sec:lists}. At the end
any blank edge has both ranks one and the reserved final colour
as its only entry. Such edges form a matching.
\end{proof}

The sharp thresholds above concern regular factors.
Theorem~\ref{AN:list} gives a sufficient condition on the fixed lists.

\section{Exchange-path stable matchings, matching insertion, and conflict-owner criteria}\label{D:sec1}

All graphs $G$ are finite loopless multigraphs. Write $uv$ for an individual edge with endpoints $u,v$. Parallel edges are distinct
and two of them form a cycle. A proper edge colouring gives distinct
colours to edges meeting at a vertex. The list edge colouring conjecture
asks whether, given an ordinary proper $k$-edge colouring, we can always
colour each edge $e$ from an arbitrary fixed list $L(e)$ of size at least
$k$. Throughout, $k$ is positive and the lists are finite. The support
of a colour consists of the edges listing it and their endpoints.

Except in the general rank lemma and the results of Section~\ref{D:secinsert},
fix a proper ordinary $k$-edge colouring of $G$ and lists
$|L(e)|\ge k$ for every edge. Section~\ref{D:secinsert} specifies the
matching assumptions it needs in place of the ordinary colouring.

Here are the three results in special cases. For the first and third
we specify which ordinary colours we try to keep. For the second we
may choose a matching independently of those colour names.
\begin{itemize}
\item Name the $k$ ordinary matchings by an ordered palette $T$ of
$k$ colours. Suppose each $t\in T$ occurs exactly on the edges
avoiding an independent set $X_t$. Keep an edge of ordinary colour
$i$ fixed if neither endpoint belongs to an $X_t$ with $t\le i$.
It suffices that the nonfixed edges meeting an $X_t$ with $t$ earlier
than the last colour form a bipartite graph (Theorem~\ref{D:sweep}).
\item For $k\ge2$, let a specified colour $c$ have induced support
and all other supports be bipartite. Let $X$ be the vertices
outside the support of $c$. It suffices
that one ordinary matching restrict to a maximum fractional matching
of $G[X]$ (Theorem~\ref{D:insert}).
\item Name the ordinary matchings by $T$ as above, now with arbitrary
lists. An edge missing its ordinary colour is a conflict. Assign each
conflict to an endpoint. Let $a(v)$ count the conflicts assigned to $v$.
On each edge $uv$ meeting a vertex with positive count require
at least $a(u)+a(v)$ colours outside $T$. If the graph of these
edges has at most one cycle per component, the lists suffice
(Theorem~\ref{D:pseudo}).
\end{itemize}
The first and third assertions impose no support condition outside $T$.
None of these tests settles the unrestricted conjecture.

\subsection*{Ranks}
We give the details of the argument of Fleiner \cite[Theorem 2]{Fleiner}
because we will also use the matching step on paths.
At each vertex strictly order the incident edges. A matching is
stable if each edge outside it has an endpoint matched to a
strictly preferred edge. A bipartite graph admits a stable matching.
Free vertices of one side propose along their edges in order,
without repeating a proposal. Each receiver keeps only its best
proposal so far. This terminates. For every edge not retained,
either its proposer ends with a better edge without making that
proposal, or its receiver has rejected it in favour of a better edge.
This proof treats parallel edges as separate proposals.

\begin{lemma}\label{D:ranks}
Suppose each colour has bipartite support. Give each incidence
a positive integer rank, with distinct ranks at each vertex.
If $r(u,e)+r(v,e)\le |L(e)|+1$ for each $e=uv$, the lists suffice.
\end{lemma}
\begin{proof}
Prefer smaller ranks. For each colour in turn give that colour
to a stable matching of the still uncoloured edges listing it.
An edge left over has lost a distinct preferred neighbour for each
colour in its list. At most $r(u,e)+r(v,e)-2$ are possible.
\end{proof}

Two observations will be useful. Edges of rank one at both ends
can be coloured first from any nonempty lists, since they form a
matching. At either endpoint delete the chosen colour from the
remaining lists there and decrease the other ranks by one.
Even on parallel edges the loss in list size is at most the drop in
rank sum. Thus the bipartite support test is needed only after this step.

On the union of $p$ ordinary matchings one can give ranks from
$1$ to $p$ with sum $p+1$ on each edge. Pair the matchings and
orient each resulting path or cycle consistently. In pair $i$
give rank $i$ at the tail and $p+1-i$ at the head. For odd $p$
use rank $(p+1)/2$ at both ends of the last matching.
For $p=0$ there are no ranks to assign.

\subsection*{Notation}
Choose $h$ of the ordinary matchings, $1\le h\le k$, with union $D$.
Name them by a set $T$ of $h$ colours, independently of the lists.
Write $i(e)$ for the resulting ordinary name on $e\in D$.
Call names in $T$ real and all other names extra. Write
$p=k-h$ and $m(e)=|L(e)\setminus T|$. We first assign listed
real names to some edges in $D$, leaving the others blank.
Remove the coloured edges and erase $T$ from all remaining lists.
Given nonnegative integer allowances $a(v)$, add $a(v)$ at $v$ to
the complementary ranks on the $p$ unused matchings. This works
there if $m(uv)\ge p+a(u)+a(v)$ and the required supports are bipartite.

On a blank directed from $u$ to $v$ with label $1\le j\le a(u)$
use ranks
\begin{equation}\label{D:blank}
  a(u)+1-j,\qquad p+a(v)+j.
\end{equation}
We also allow a blank $e=uv$ with two tails and no head, using
$a(w)+1-j$ at each end $w$, for $1\le j\le\min(a(u),a(v))$.
A vertex must have distinct outgoing labels and distinct incoming
labels. The two sets of labels may intersect. The low ranks on
tails, shifted middle ranks and high ranks on heads are disjoint.

\section{Meeting on an edge}\label{D:paths}

Order $T$. Choose $F(v)\subseteq T$ for each vertex, let
$a(v)=|F(v)|$, and let $f(v)$ be its first member, taking $f(v)=\infty$
for the empty set. Call $e=uv\in D$ fixed if $i(e)<\min(f(u),f(v))$.
Let $H$ consist of the other edges of $D$. From $H$ remove the edges
with $F(u)=F(v)=\{i(e)\}$ to obtain $H'$. Let $K$ consist of the
edges of $H'$ with at least one endpoint whose first member is
strictly earlier than the last member of $T$.

\begin{theorem}\label{D:sweep}
Suppose $K$ is bipartite and the following list conditions hold.
\begin{enumerate}
\item Each fixed edge lists its ordinary name. On $e=uv\in H$,
every $t\in T$ with $t\ge i(e)$ and $t\notin F(u)\cup F(v)$ is listed.
\item On $H$ and outside $D$, $m(uv)\ge p+a(u)+a(v)$.
On an edge of $H$ with $f(u)=f(v)=i(e)$ it suffices instead
that $m(uv)\ge a(u)+a(v)-1$.
\item If $p>0$, each extra colour has bipartite support on
$H'\cup (E(G)\setminus D)$.
\end{enumerate}
Then the lists suffice.
\end{theorem}

For the first special case of Section~\ref{D:sec1}, take
$F(v)=\{t:v\in X_t\}$. We have $F(u)\cap F(v)=\varnothing$ on every edge, giving
the extra count by the list size. For an example of the smaller
graph tested here, take a triangle $x,y,z$ with ordinary colours
$1,2,3$ on $xy,xz,yz$ respectively. Let $x$ omit $1$, $y$ omit $3$
and $z$ omit nothing. All edges meet an omitting vertex and all
are nonfixed, but $K$ consists only of $xy,xz$.

\begin{proof}
Use the order of omissions from the independent-set exchanges of
Wu and Peng \cite[Theorem 4.1]{WP}. We work simultaneously with
both sides and choose how far each exchange proceeds.

Start with the ordinary names on $D$, disregarding the lists.
Process pairs $(c,j)$ first by increasing $c\in T$ and within
each colour by increasing positive index $j\le h$.
An edge at any stage has a real name or is a labelled blank
as in \eqref{D:blank}, possibly with two tails.
A blank with two tails is permanent. We keep the real names proper.

At this step let $M$ be the current matching of colour $c$, and
$U$ the directed blanks with label $j$. Let $P$ consist of vertices
whose $j$th member of $F$ exists and precedes $c$. All tails already
using $j$ belong to $P$, since a vertex will first use an outgoing
label only at its own step for that index.
The starts are all vertices seeing $c$ with $j$th member equal to $c$.
They have no tail of label $j$. First replace each edge of $M$
joining two starts by a blank with two tails of label $j$.
Remove these edges from $M$ and their endpoints from the starts.
Such endpoints may have incoming blanks. Neither can be reached
below, since it is no longer covered by $M$ and was not a tail of $U$.

\paragraph{Paths.}
From each remaining start $t_0$ form the walk
\[
 t_0,h_1,t_1,h_2,t_2,\ldots
\]
taking the edge of $M$ from a $t$ to the next $h$, then following
the incoming edge of $U$ at that $h$ backwards to the next $t$.
Stop when the required edge is missing.
The partial map from one $t$ to the next is injective and no start
is in its image. Hence the walks terminate and all $t$ positions
over all walks are distinct. By the matching property all $h$
positions are distinct too. Every noninitial $t$ belongs to $P$.

For clarity, a fixed edge never changes. An edge of original name
$i$ cannot change before the steps for $i$. Its first change would
be to a blank with a tail whose omission at that label is at most $i$,
as is also clear from the walk rule and the changes specified below.
If it survives these steps with name $i$ it is never touched later.
An edge with $f(u)=f(v)=i(e)$ becomes a permanent blank with two
tails at index one in its original colour.

Consequently every step after the first edge of a walk lies in $K$.
Indeed it touches a member of $P$ and is nonfixed, either by an
earlier change or because it carries its original name $c$.
It cannot be one of the edges removed from $H$ to form $H'$, which are permanent
from the first step for their original name and previously have
no endpoint in $P$.
Fix a bipartition of $K$, including isolated vertices.
On each walk all $h$ positions are on the same side, opposite to
all noninitial $t$ positions. Nor can an $h$ equal its own start,
since reversing the first matching edge would then put the first
$h$ at a noninitial $t$. Thus the walks are paths.

\paragraph{Choosing the meetings.}
Any common vertex is a $t$ on one path and an $h$ on another.
Both paths use its $M$-edge in opposite directions, since a terminal
$t$ lacking an $M$-edge cannot be an $h$.
This common edge meets $P$ by preprocessing, so it belongs to $K$.
Thus the two paths have their $h$ positions on opposite sides.
Form a bipartite multigraph on the paths, joining two by a separate
edge for each common $M$-edge. Each path prefers earlier meetings
to later ones. Take a stable matching on this multigraph.

Stop each paired path just after its chosen meeting edge.
Keep each unpaired path in full. The retained portions can intersect
only on a chosen common final edge. Indeed any other common edge
still retained by both would be preferred by both to their assignments,
where being unmatched is worst. This also rules out unwanted
intersections at individual vertices by the common-edge property.

\paragraph{Simultaneous changes.}
Give every retained $U$-edge colour $c$. Make the retained $M$-edges
directed blanks labelled $j$ from $t$ to $h$, except that each
meeting edge is made a single blank with two tails of label $j$.
The removed $U$-edges form a matching. Every endpoint either
loses its old $c$-edge or was a terminal $t$ lacking one.
At a meeting both endpoints are final $t$ positions on their
respective sides, each possibly gaining $c$ on its preceding
$U$-edge. Every new tail either starts its path or has released
its old outgoing label by the backward step. A new head either
releases the old incoming label or had none. A meeting uses no
head slot. This verifies all the asserted invariants.

Every start loses $c$. A vertex newly gaining $c$ is a noninitial
$t$ whose $j$th omission precedes $c$. If it omits $c$, its
index for $c$ is larger and its turn is still to come.
Later colours cannot change the final $c$-matching. This proves
avoidance of the sets $F(v)$. No edge finishes with a real name
earlier than its original one because new real assignments go only
to blanks. Thus the retained real edges are legal.

\paragraph{Finishing.}
Use the ranks above. The weaker extra bound when both first names
equal $i(e)$ suffices because that edge has ranks $a(u),a(v)$.
An edge removed from $H$ to form $H'$ has ranks $1,1$.
For $p=0$, every blank outside $K$ also has ranks $1,1$.
Indeed the only remaining possibility is an original last edge
with a tail omitting only that name, and with its other end
omitting nothing or only that name. Two omissions of the last
name trigger preprocessing. Colour all these mutual first choices
as after Lemma~\ref{D:ranks}. The remaining extra supports are
bipartite, by the hypothesis if $p>0$ and by containment in $K$
otherwise. Lemma~\ref{D:ranks} completes the proof.
\end{proof}

\begin{corollary}\label{A:main_cor}
Let $k\ge 1$, let $G$ have a proper $k$-edge colouring, and let $|L(e)|\ge k$ for all $e$. Fix a set $T$ of $0\le h\le k$ colours. For each $c\in T$ let $X_c$ be an independent set in $G$ such that $c\in L(e)\iff u,v\notin X_c$ for each edge $e=uv$. Write $X=\bigcup_{c\in T} X_c$, and let $D$ be the union of $h$ classes in the given ordinary colouring. Suppose the subgraph $D[X,*]$ formed by all edges of $D$ having at least one endpoint in $X$ is bipartite. If $h<k$, assume also that every colour outside $T$ has bipartite support. Then $G$ has a proper colouring from $L$.
\end{corollary}
\begin{proof}
For $h=0$ this is Fleiner's theorem~\cite[Theorem 2]{Fleiner} (Lemma~\ref{D:ranks}). For $h\ge 1$, every nonfixed edge of $D$ meets $X$, so the graph of nonfixed edges meeting $X_t$ for $t$ earlier than the last colour is a subgraph of the bipartite graph $D[X,*]$, and Theorem~\ref{D:sweep} applies. Note that for $h=1,2$ the bipartiteness condition on $D[X,*]$ holds automatically for any choice of classes because a union of two matchings has only paths and even cycles.
\end{proof}

\begin{remark}[Relation to the sequential sweeps of Wu and Peng]\label{D:wp_remark}
Theorem~\ref{D:sweep} builds on the omission ordering, auxiliary indexing, later-index argument, and partial colouring with oriented blanks of Wu and Peng~\cite[Theorem 4.1]{WP} (who credit Chetwynd and H\"aggkvist as antecedent). The simultaneous exchange-path stable matching above is an alternative construction; the colouring conclusion of Theorem~\ref{D:sweep} can also be deduced by adapting the successive sweeps of Wu and Peng together with the reductions and rank completion of this section. Specifically, one may first set aside edges whose endpoints both omit the original name first (using double-tail label one); on the remaining last-colour edges outside $K$, replacing each endpoint omitting only the last colour by a private leaf with that omission makes the graph for the successive sweeps bipartite. Restoring those leaves as outgoing blanks at their original vertices preserves safety because detached vertices have no earlier omission and, upon restoration, only the restored last-colour outgoing blanks (leaving all fixed edges unchanged) enter the last-index stage at those vertices.
\end{remark}

\section{Inserting one matching}\label{D:secinsert}

A fractional matching assigns nonnegative weights to the edges
with sum at most one at each vertex. Its size is the total weight.
We identify a matching with its zero-one incidence vector.
When $G$ admits a full ordinary $k$-edge colouring, Theorem~\ref{I:main}(1) already allows a single completely unrestricted colour. The next result requires no full ordinary colouring (only one or two matchings) and uses the positions of new incidences within the
preference orders. It allows vertices omitting the exceptional
colour to be adjacent.

\begin{theorem}\label{D:insert}
Let $k\ge2$ and $|L(e)|\ge k$. Take a matching $A$ with maximum degree $\Delta(G-A)\le k-1$. If $k$ is even take also a matching $B$
in $G-A$ with $\Delta(G-A-B)\le k-2$. No other ordinary
colouring hypothesis is needed.

Fix a colour $c$. Write $M$ for the edges in $A$ listing $c$ and
$R=A\setminus M$. Let $X$ consist of the endpoints of $R$ at
which no edge lists $c$. Put $Q=A[X]$. Suppose
\begin{enumerate}
\item every edge of $R$ meets $X$,
\item $Q$ is a maximum fractional matching of $G[X]$, and
\item after deletion of $M$ each colour other than $c$ has bipartite support.
\end{enumerate}
Then the lists suffice.
\end{theorem}

For an ordinary proper $k$-edge colouring we may take $A,B$ from
the given decomposition. If the support of $c$ is induced, the
first condition is automatic. The second special case in Section~\ref{D:sec1} uses the set of \emph{all} vertices outside the support. Restricting
to $X$ preserves optimality there, since the omitted vertices
outside $X$ are uncovered by $A$.
For instance the fractional matching condition holds if $A$ pairs
all vertices of $X$ internally. It fails if $G[X]$ is a triangle,
since half on each edge gives size $3/2$.

\begin{proof}
There are values $z_v\in\{0,1/2,1\}$ on $X$ with sum at least one
across every edge of $G[X]$, exactly one across $Q$, and zero at
each vertex uncovered by $Q$. Indeed take the bipartite double
cover with both copies of each edge and of $Q$. A larger matching
there would project with weights divided by two to a larger fractional
matching. A minimum vertex cover therefore has size $2|Q|$.
For completeness, from unmatched left vertices in a bipartite graph
follow alternating paths along nonmatching edges to the right and
matching edges to the left. With a maximum matching, no unmatched
right vertex is reached. Unreached left vertices and reached right
vertices cover the edges, using exactly one end of every matched
edge and no other vertices. Averaging the cover indicators of the
two copies of each vertex gives the asserted values.

Give the incidences of $G-A$ base ranks from $1$ through $k-1$
summing to $k$ on every edge. For odd $k$ decompose $G-A$ into
$(k-1)/2$ subgraphs of maximum degree two. For even $k$ do this
with $G-A-B$ and $(k-2)/2$ subgraphs and give $B$ rank $k/2$
at both ends. Such a decomposition for maximum degree at most $2m$
follows by completing to degree $2m$ with a disjoint copy and edges
to corresponding vertices, orienting Euler tours, and splitting
the resulting $m$-regular bipartite graph of tails and heads into
matchings. For $m>0$ each perfect matching exists by Hall's theorem
and removal preserves regularity. In subgraph $i$ orient the paths
and cycles consistently and give ranks $i,k-i$ in that order.

Give $M$ colour $c$. At each endpoint $v$ of $R$ insert its
$R$-edge in position $s(v)$, raising every base rank at least
$s(v)$ by one. Outside $X$ use $s(v)=k$. On $X$ start with
\[
                  s(v)=1+(k-1)z_v.
\]
For even $k$ this is half-integral at vertices with value $1/2$.
On these vertices the edges of $Q$ and $B$ together form a
bipartite graph. Round to $k/2$ on one side and $k/2+1$ on the other,
including isolated vertices. On each $R$-edge the slots sum to
$k+1$. Indeed an edge leaving $X$ meets a vertex uncovered by $Q$,
and across $Q$ the values are complementary.

Erase $c$ from the remaining lists. An edge losing $c$ has no
endpoint in $X$ and neither rank increases. On every other edge
of $G-A$ at most one rank increases. To see this we need consider
only two endpoints in $X$ of value less than one. Both must have
value $1/2$. For odd $k$ their slots sum to $k+1$ while the base
ranks sum to $k$. For even $k$ simultaneous increases would require
both slots and both ranks to be $k/2$. The ranks require an edge
of $B$, whose two slots were rounded oppositely.
Thus rank sums are at most $k$ on edges losing $c$ and at most
$k+1$ elsewhere. Apply Lemma~\ref{D:ranks}.
\end{proof}

\begin{proposition}\label{D:oriented}
For odd $k\ge3$ retain the assumptions of Theorem~\ref{D:insert}
except for condition 2. Instead suppose $Q$ is a maximal
matching in $G[X]$ and $G-A$ admits an orientation with both
indegrees and outdegrees at most $(k-1)/2$ in which every edge
of $G[X]-Q$ between a covered vertex and an uncovered vertex of
$Q$ points towards the uncovered vertex. Then the lists suffice.
\end{proposition}
\begin{proof}
Split the oriented graph into tails and heads as above, decomposing
its edges into $(k-1)/2$ matchings of the split graph. For a
nonregular bipartite graph on two equal shores, add edges between
vertices with degree deficits to make both shores regular first.
Assign ranks $i,k-i$ to tail and head in matching $i$.
Use slots $1$ on the uncovered vertices of $X$, $(k+1)/2$ on
the covered ones, and $k$ outside $X$ at endpoints of $R$.
They again sum to $k+1$ on $R$. No edge joins two uncovered
vertices in $X$. On an edge between covered and uncovered vertices
the covered end has rank below its slot by the prescribed direction.
On an edge between covered vertices the slots sum to $k+1$.
Thus the same proof applies.
\end{proof}

For example in $K_6$ with $k=5$ let $X=\{1,2,3\}$,
$A=\{12,34,56\}$, and let $c$ occur exactly on the triangle
outside $X$. Take all other supports bipartite, for instance
by using private colours. Orient the complete tripartite graph
$G-A$ cyclically from $\{1,2\}$ to $\{3,4\}$ to $\{5,6\}$
and back. This handles the omitted triangle excluded by
the fractional matching test.

\section{Local choices around conflicts}\label{D:local}

Return to $D,T,p,m$ of Section~\ref{D:sec1}, without an order on $T$.
A conflict is an edge $e$ of $D$ with $i(e)\notin L(e)$.
Assign each conflict to one endpoint, its owner. Only conflicts
have owners. Choose integer upper bounds $0\le a(v)\le h$ on the
numbers owned there. Let $H$ now consist of all edges of $D$
meeting a vertex that owns at least one conflict. Edges of $D$
outside $H$ are frozen, meaning that they keep their ordinary names.

\begin{theorem}\label{D:pseudo}
Suppose each component of $H$ has at most one cycle and
\begin{equation}\label{D:counts}
 m(uv)\ge p+a(u)+a(v)
 \quad\text{on } H\cup (E(G)\setminus D).
\end{equation}
If $p>0$, suppose also that each $uv\in H$ lists at least
$h-a(u)-a(v)$ real colours and each extra has bipartite support
on $H\cup(E(G)\setminus D)$. Then the lists suffice.
\end{theorem}

For $p=0$ the extra count is the only additional list condition.
The supports need not be induced. Ownership is used for counting
and need not agree with the final direction of a blank.

\subsection{Choices from a tree}

Use the ownership and allowance conventions above and
\eqref{D:counts} on the edges under consideration. Assume the
real lower bound of Theorem~\ref{D:pseudo} for flexible offers
when $p>0$. In the forest variant below use $J$ in place of $H$
throughout the local definitions. A slot at $v$ is a real colour or a numerical rank, with these
two kinds kept distinct. An action on an edge assigns a slot
at each end. Take as actions on $e=uv\in H$ its listed real
colours and the directed blanks of \eqref{D:blank} in either direction.
If $p=0$, allow every pair of positive ranks with sum at most
$m(e)+1$. In particular all the directed pairs are available.
Whenever $p=0$ or the real lower bound holds on $e$, these actions
include at least $h$ choices with pairwise distinct slots at each end. For $p>0$ use the real lower bound and the
$a(u)+a(v)$ directed pairs. For $p=0$ use the real colours and
the $m(e)$ complementary pairs of sum $m(e)+1$.

For a child $x$ with parent $v$ define the following offer on $xv$.
If $x$ owns $xv$ the offer is flexible and consists of all actions.
Otherwise it is restricted to the listed ordinary name, if available,
and the blanks sent from $v$ to $x$ by \eqref{D:blank}, even at $p=0$.
An offer specifies both ends. A low slot at $v$ is a numerical
rank from $1$ through $a(v)$. A restricted original is the
ordinary name on an edge with a restricted child offer.

\begin{lemma}\label{D:locallemma}
At a vertex with child offers one can realize any one prescribed
action in its offer to a parent and serve all the children without
repeating any slot, including the frozen ones. With no parent all children can be served.
\end{lemma}
\begin{proof}
Reserve the parent action and the frozen ordinary edges.
Keep the listed ordinary names of restricted children unless
displaced. Other restricted children need outgoing low ranks.
With no parent or a restricted parent offer, no ordinary name
is displaced and at most $a(v)$ children need these ranks,
as their edges are owned by $v$. If $v$ owns the parent edge
there is no frozen incidence. At most $a(v)-1$ other edges are
owned by $v$. The prescription may displace one additional
restricted original or consume a low rank, but cannot do both.
Each remaining low rank sends a blank to any restricted child.
Finally assign flexible children greedily, since each offers
at least $h$ slots at $v$ and at most $h-1$ are taken.
\end{proof}

Induction justifies the offers in any attached tree. Another
useful consequence concerns two prescribed actions at $v$
on two edges separate from the children still to be served,
using distinct slots and avoiding the frozen slots.
The same extension works when no listed restricted child original
is displaced and the number of prescribed low slots is at most
the number of the two prescribed edges owned by $v$.

\subsection{Closing a cycle}

Root a tree component arbitrarily and use Lemma~\ref{D:locallemma}.
For a component with a cycle, take the offers from all attached trees.

Suppose some cycle vertex $v$ owns exactly one incident cycle edge.
Traverse the cycle so that this edge enters $v$. Prescribe on it
the blank sent by $v$ with label one. This action is in the restricted
offer of the preceding vertex. On the next edge $v$ itself has
a restricted offer, so any action there is compatible with the
prescription and extends to the children at $v$. Indeed the low
slot is paid for by the owned edge. Going around the cycle, the
local lemma propagates the full offers, treating the preceding
vertex as a child and the next as a parent. At the last vertex
use the prescribed closing action and recover the choices backwards.

Otherwise each cycle vertex owns two or no cycle edges.
Those owning two cannot be consecutive. Each sends both blanks,
with label one clockwise and label two counterclockwise.
A vertex receiving two blanks gets distinct high ranks, also on
a two-cycle. Keep unowned cycle edges in their ordinary names.
The same count extends to the children.

This proves Theorem~\ref{D:pseudo} for $p>0$ by Lemma~\ref{D:ranks}.
For $p=0$ it also suffices if some cycle edge is real, since the
remaining blanks then form a forest. On an entirely blank cycle
with an edge listing its ordinary colour, restore that colour
on the edge. At each end redo the attached children. No legal
restricted original is displaced by the restored ordinary name.
There are at least as many low ranks available as before, and
flexible children fit last. Only a cycle of conflicts remains.

\subsection{A cycle of conflicts when all matchings participate}

We finish this component with actual colours. Orient the cycle edges
from their owners. In the attached trees a flexible child $x$
can offer the entire list of $xv$. A restricted child offers
its listed ordinary name if available and at least $a(v)$ extras.
To prove these assertions by induction, retain the legal restricted
child originals at $x$. If $x$ owns $xv$, a prescription on it
can displace one original or take one extra. At most $a(x)-1$
other edges are owned by $x$, and every pending restricted
child offers at least $a(x)$ extras. If $x$ does not own $xv$,
first serve at most $a(x)$ pending restricted children with
distinct extras. This leaves at least $m(xv)-a(x)\ge a(v)$ extras
for $xv$ and does not prevent a listed original. A vertex owning
its parent edge has no frozen incidence. In both cases the
flexible children fit last, using the list size $k$.

Write $t(v)$ for the outdegree on the cycle. At $v$ retain
the legal restricted child originals. There are $b(v)\le a(v)-t(v)$
remaining restricted children with menus of at least $a(v)$
extras each. Defer flexible children.
At $t=2$ any two distinct cycle extras extend. At $t=0$
assign the pending child extras now. At $t=1$ a fixed cycle
extra forbids at most $a(v)$ choices for the other cycle extra.
Indeed apart from equality the only impediment arises if
$b(v)=a(v)-1>0$ and all pending menus are the same set $W_v$
of size $a(v)$. Then both cycle extras cannot belong to $W_v$.
After deleting two distinct choices, Hall's condition can fail
only on all $a(v)-1$ menus with union of size $a(v)-2$.
This forces the original menus to be that union plus the two choices.

If the orientation is inconsistent, decompose it into directed paths
from sources to sinks. First colour the direct source-to-sink
edges with extras. Each has at least two choices after the sink
deletions, and they form a bipartite graph of maximum degree two.
Paths are greedy and even cycles are colourable from lists of
size two. For the latter, alternate when all lists agree, and
otherwise start at an edge with a choice absent from a neighbouring
list and finish at that neighbour.

Now choose the final edge $uv$ of each longer path at its sink $v$,
avoiding any colour already chosen on the other incident cycle edge.
A failure in extras requires
\[
 a(u)=1,\qquad b(v)=a(v),\qquad m(uv)=1+a(v),
\]
and the other edge must already use an extra. At least $2+b(v)$
real colours are free at $v$ since neither cycle edge nor the
$b(v)$ children use a real colour. At most $m(uv)$ real colours
are absent from $L(uv)$ since $h=k$. Use an available real colour.
At $u$ there is no frozen edge and $b(u)=0$. If this displaces
a restricted child original, give that child an offered extra.
This forbids at most one extra on the preceding edge.
Fill each path backwards. On $xy$ directed towards the treated
end $y$, at most $a(y)$ extras are forbidden there. At least
$a(x)$ remain, and at a source there are at least two, enough
to avoid the other choice.

On a consistently directed cycle all $t=1$. If some $a(v)\ge2$,
start at $v$ with an outgoing extra outside $W_v$ if that set
exists. This is possible by \eqref{D:counts} since the next allowance
is positive. Proceed around the cycle. At least the next allowance
survives each step. On the final edge there are at least two
choices before the comparison at $v$, which forbids only equality.

Otherwise all $a=1$ on the cycle and all $b=0$. Every edge
has at least two extras. The even cycle case follows as above,
and an edge with at least three extras can be left to the end.
On the remaining odd cycle all have just two extras. Somewhere
three consecutive ordinary colours $d,c,e$ are pairwise different,
since otherwise the sequence would have period two. The middle
edge lacks $c$ and hence lists $d$ or $e$. Give it that name.
At their common endpoint the corresponding neighbour uses no real
colour. At the other endpoint at most one restricted child needs
to move to an offered extra, since each vertex owns one cycle
edge and thus has no frozen incidence. Colour the remaining path
with extras, starting at the end that may have lost one choice.
Complete pending children and then flexible children. This proves
Theorem~\ref{D:pseudo}.

\section{Allowing several cycles}

The local method also gives a criterion without a restriction
on the number of cycles. The following form makes the role
of the frozen edges explicit.

\begin{proposition}\label{D:forest}
Let $J\subseteq D$ be a rooted forest containing every conflict.
Whenever a vertex owns its parent edge require that all its incident
edges of $D$ belong to $J$. Require \eqref{D:counts} on $J$ and outside
$D$. When $p>0$, test the extra supports there as in
Theorem~\ref{D:pseudo} and require its real lower bound only on edges
owned by their child. Then the lists suffice.
\end{proposition}
\begin{proof}
Freeze $D\setminus J$ in the ordinary colours. Only a flexible
parent action can displace a frozen original, and the vertex
then has no frozen edge. The real lower bound is used only for
flexible offers. Apply the tree argument and Lemma~\ref{D:ranks}.
For $p=0$ the blank graph lies in the forest.
\end{proof}

A cactus is a graph in which each edge belongs to at most one cycle.
Root the incidence tree of vertices and blocks of each component
at a vertex. Blocks are bridges or cycles. On a cycle let $r$
be its vertex nearest the root. A cycle can transmit two offers
to $r$ even when no edge on it is frozen. In the first alternative
below, interpret the offer at $x$ using the path obtained by
deleting $v$ from the cycle and rooting it at $r$.

\begin{theorem}\label{D:cactus}
Use the hypotheses of Theorem~\ref{D:pseudo}, replacing the component
condition by the following. The graph $H$ is a cactus, with a choice of one root per component
for which every cycle
has one of the following properties.
\begin{enumerate}
\item There is a vertex $v\ne r$ owning neither incident cycle
edge $e=vx,f=vy$. Either $a(x)a(y)=0$, or, after interchanging
$e,f$ if necessary, $x\ne r$ and $i(f)\in L(e)$.
In the latter alternative, if $i(e)\notin L(e)$, require also
that the offer of $x$ on its other cycle edge towards $r$
does not include the real name $i(f)$.
\item Each vertex of this cycle owns one of its edges and all cycle edges are
conflicts. When $p=0$ and the cycle is odd, require also that
$a=1$ on its vertices and $m=2$ on its edges.
\end{enumerate}
Then the lists suffice.
\end{theorem}

\begin{proof}
Induct from the terminal blocks. A bridge transmits its ordinary
child offer. A cycle transmits at $r$ the two offers from its two
neighbours, considered separately. We promise to realize the
\emph{set} of any two distinct slots chosen at $r$ from these
offers. For $p=0$ we also ensure that no odd cycle is entirely
blank. This promise suffices in the local lemma because the
other blocks use neither slot. When a provisional choice matters
on a particular incident edge, make all choices at the vertex
before realizing its child blocks.

\paragraph{First property.}
Split $v$ into two temporary leaves, one for each incident cycle
edge. Both have restricted offers. Set aside the child blocks
at $v$. The two paths from $r$ are now independent. Make the
requested choices at $r$ and use Lemma~\ref{D:locallemma} down both
paths, keeping listed restricted originals unless displaced.
If $e$ or $f$ is real, it bears its ordinary name. At $v$ the two
actions are then compatible, use no low slot and displace no
child original. The children fit by the local count. This includes
the case of a neighbour with zero allowance.

If both are blank, put $i(f)$ on $e$ and keep $f$ blank. At $v$
the new name is free since it belongs originally to $f$.
At $x$ the parent prescription is unchanged. If $i(e)$ was listed
it must have been taken by that prescription, so $i(f)$ was not.
Otherwise the extra offer condition gives the same conclusion.
Moreover $x$ owns $e$ in the absent case, and owns its parent
edge in the displaced case. Thus no incidence at $x$ is frozen.
Rebuild the other children at $x$. The new name can displace
at most one further restricted original, and $e$ freed one low
slot. All restricted children therefore fit, then the flexible
ones. Since $x\ne r$ and $x$ is the last vertex before the
temporary leaf, this changes neither the other path nor the
prescriptions at $r$. There is a real edge on the cycle.

\paragraph{Second property.}
Direct the cycle consistently from its owners. Let $x$ follow
$r$ and let $y$ precede it. On $rx$ the restricted offer forces
a blank sent from $r$. On $yr$ keep the prescribed flexible action.
For length at least three use blanks of label one along the path
from $x$ to $y$ avoiding $r$. If the incoming high rank at $y$
coincides with a high rank prescribed on $yr$, decrease the
incoming rank to one. This only decreases the sum and uses the
low slot available for the owned cycle edge. This final adjustment
is on an internal edge, after the offers at $r$ were chosen.

For a two-cycle $x=y$. If $p>0$, two high ranks at $y$ come
from two distinct labels sent by $r$ and cannot coincide.
If $p=0$ and they coincide, decrease the rank at $y$ on $yr$
to one, keeping its slot at $r$.
At each vertex other than $r$ at most one low rank has been
used. At $y$ a prescribed real name may displace one restricted
child original, but in that case the other edge has a high rank
at $y$, leaving the necessary low rank. All other children fit
by the local count.

Suppose $p=0$ and this is an entirely blank odd cycle.
The extra hypotheses force ranks one and two on $yr$ at $y,r$
respectively, since $rx$ takes rank one at $r$. Every blank is
therefore directed with ranks one and two.
There are at least three positions with three consecutive distinct
ordinary names. Indeed reading in steps of two visits all positions
and sees at least three names, so there are at least three changes.
Choose such a middle edge away from $r$. As in the odd case of
Theorem~\ref{D:pseudo}, give it a listed neighbouring name.
Direct the remaining path from the common endpoint with that
neighbour towards the other endpoint, with label one.
At the common endpoint the name is free. At the other endpoint
the high rank leaves the low rank free for a possibly displaced
restricted child. Rechoose child actions where needed. At $r$
the set of slots remains $\{1,2\}$ even if the two edges exchange
ranks. Realizing descendants after this repair preserves all
earlier choices outside the block.

This proves the induction. At the root choose by the local lemma.
Every odd cycle belongs to one block and hence for $p=0$ the
blank graph is bipartite. The ranks finish in all cases.
\end{proof}

\begin{remark}[Conflict-owner cactus versus whole-graph cactus]\label{D:wp_cactus_remark}
Wu and Peng~\cite[Lemma 3.2 and p.~16]{WP} treat pseudoforests for a single absence with a common reserve palette and give a block argument when the entire graph is a cactus of maximum degree at least three. In contrast, Theorems~\ref{D:pseudo} and~\ref{D:cactus} apply to arbitrarily large host graphs with edge-specific lists: the pseudoforest or cactus hypothesis constrains only the subgraph $H$ of selected edges meeting conflict owners, while all remaining edges interact through fixed names or shifted ranks. This also differs from Theorem~\ref{F:cactus_thm}, where the cactus hypothesis applies to individual colour supports.
\end{remark}

\section{Why several matchings must be considered together}

Could we give each exceptional colour its own fixed matching in a
factorization and keep only edges listing that colour? We test this
suggestion against the rank condition of Lemma~\ref{D:ranks}. The test
even allows the ranks themselves to be chosen freely afterwards.

\begin{proposition}\label{A:barrier}
For each $h=2,3$ there is a simple cubic graph with an ordinary
$3$-edge colouring and lists of size three satisfying the hypotheses
of Corollary~\ref{A:main_cor} with $h$ exceptions and $X$ independent, having
the following property. Choose any decomposition of $E(G)$ into three perfect matchings,
called factors, and reserve $h$ of these factors. Partition the $h$ exceptional colours and the reserved
factors into corresponding groups of the same sizes, at most two
per group, with at least two groups. Partially colour within each
group using its exceptional colours in any proper permitted way.
Leave all edges outside the reserved factors uncoloured.
After deleting those coloured edges and erasing all exceptional
colours from the remaining lists, no incidence ranks as in
Lemma~\ref{D:ranks} exist.
\end{proposition}

\begin{proof}
We use one omission at each marked vertex, writing $a(v)=\mathbf{1}_{v\in X}$ for the number of exceptional colours omitted at $v$. Put $p=3-h$ and
$b(v)$ for the number of exceptional colours available at $v$ but
unused there. The residual degree and the residual list size are
\[
 d(v)=p+a(v)+b(v),\qquad \ell(uv)=p+a(u)+a(v).
\]
At $v$ the sum of distinct positive ranks is at least
$d(v)(d(v)+1)/2$. Summing the edge inequalities of
Lemma~\ref{D:ranks} and multiplying by two gives
\[
 0\ge\sum_v d(v)(d(v)-p-2a(v))
 =\sum_v (b(v)^2-a(v)^2)+p\sum_v(b(v)-a(v)).
\]
Every marked vertex retains at least one edge among the reserved
factors, and these edges are distinct since $X$ is independent.
Counting residual edges outside the $p$ unused factors thus gives
$\sum_v b(v)\ge\sum_v a(v)$. As $a(v)$ is zero or one, the inequality
forces $b(v)\le1$ everywhere.

Here is a common underlying graph. Starting with $K_4$, replace all
vertices by triangles four times, attaching the three old edges at
different corners. Each replacement preserves uniqueness of the
ordinary factorization up to permutation. Indeed a properly
three-coloured triangle has three distinct exiting colours, each
equal to the colour of the opposite internal edge, and conversely.
The resulting graph has $324$ vertices. Select nine centres pairwise
at distance at least four. Greedy choice works since a radius-three
ball has at most $1+3+6+12=22$ vertices. Replace each noncentre by
a triangle once more. The neighbours of all the centres are now
distinct and together form an independent set. In particular the
neighbours of each centre lie in different triangles, and their one
external edge goes to that centre.

Name the three ordinary factors $1,2,3$, and call the neighbour
reached from a centre by factor $i$ its $i$-neighbour.
In each construction let each exceptional colour be listed exactly
on edges avoiding its marked set. Complete the lists to three using
fresh colours private to each edge.

For $h=2$ use six centres, indexed by ordered pairs $(i,j)$ of different
factors. At that centre have the $i$-neighbour omit the first colour
and the $j$-neighbour omit the second. No other vertices are marked.
If the two colours are allocated factors $i,j$, the corresponding
centre has $b=2$.

For $h=3$ fix a cyclic order of the exceptional colours and index
the nine centres by $(i,c)$ for a factor and an exceptional colour.
At this centre have the $i$-neighbour omit $c$ and both other
neighbours omit its cyclic successor. No other vertices are marked.
Any permitted grouping has a singleton, say colour $c$ on factor $i$.
The corresponding centre cannot receive $c$, and its other two
edges both exclude the successor of $c$. At most one can be coloured,
so again $b\ge2$. This proves the proposition.
\end{proof}

The examples exclude this method of choosing a partial colouring
followed by ranks. Corollary~\ref{A:main_cor} gives a list colouring in each
example. In particular, for $h=3$ the exchanges across all three
factors achieve something that a separate pair and singleton cannot
achieve with the stated rank condition.

\section{A reduction to induced supports at large girth}\label{A:reduction}

The next result concerns arbitrary input lists. The reduction uses
regular completion as in \cite[Proposition 2.1]{Ulam} and the two-terminal
parity argument used in the cubic setting in \cite[Lemmas 4.1--4.2]{Galie} (compare also \cite[Lemma 2.4]{Galie} for component renaming).
We include all details.

\begin{theorem}\label{A:girth}
Fix $k\ge2$ and $g\ge3$. If any $k$-edge-colourable loopless multigraph
has an uncolourable assignment of lists of size $k$, then one exists
with all the following properties simultaneously.
\begin{enumerate}
\item It is simple, connected, $k$-regular, $k$-edge-colourable and of
girth at least $g$.
\item The vertices where not all incident lists agree have pairwise
distance at least $g$.
\item Every colour support is induced. We may also require the support of each colour appearing in the lists
to be connected, at the cost of allowing more colour names.
\end{enumerate}
\end{theorem}

\begin{proof}
First make the graph $k$-regular. Use a disjoint copy with the same
ordinary colouring. For each vertex join it to its copy with one
edge for each missing ordinary colour and use those colours on
the new edges. Assign arbitrary $k$-lists to the new edges, retaining
the original bad assignment. Some connected component remains bad.
Call this regular instance $B$.

Take a connected simple bipartite $k$-regular graph $Q$ of girth at
least $g$ with a proper $k$-edge colouring. Here is an elementary
construction. Start with $K_{k,k}$, coloured by cyclic differences of
vertex indices modulo $k$. From a graph $J$ construct a covering
graph with vertices $(v,S)$ for $v\in V(J)$ and $S\subseteq E(J)$.
Above an edge $e=uv$, join $(u,S)$ to $(v,S\mathbin{\triangle}\{e\})$
for each $S$, retaining its colour.
The covering is simple, bipartite and $k$-regular, and so is each
component. A cycle of length at most the girth of $J$ would project
to a closed walk without immediate reversals of that length, hence
to a shortest cycle. Indeed a repetition other than closing the walk
would give a shorter cycle. Traversing a shortest cycle changes the
subset coordinate once on every edge of the cycle and cannot close.
Thus taking a component increases girth, and iteration gives $Q$.

Choose an edge $ab$ of $Q$. It lies on a cycle by taking its colour
class together with any other one, so $Q-ab$ is connected.
For each $e=uv$ of $B$ replace $e$ by a separate copy of $Q-ab$ and
the edges $ua,bv$. Give every edge of this replacement, including
the two connectors, the same list $L(e)$. For the ordinary colouring
permute the colours on this copy of $Q$ so that $ab$ has the original
colour of $e$, and give it to both connectors. This gives a simple
connected regular graph with the required ordinary colouring, even if
$B$ has parallel edges.

In any proper list colouring all vertices of a replacement other than
the old vertices use every member of $L(e)$ exactly once. The order
of $Q$ is even. For each member of the list the number of connectors
using it is therefore even, by counting incidences on the copy.
The connectors must agree. Reading off their common colours gives
a list colouring of $B$, impossible.

A path traversing a replacement between old vertices has length at
least $g+1$, since in $Q-ab$ an $a,b$ path has length at least $g-1$.
A cycle either stays inside a copy or traverses one. Only old vertices
can have differing incident lists. Finally every edge has at least one
new endpoint, at which all lists coincide. Thus if both endpoints
belong to a given support the edge belongs to that support too.
Renaming the colour separately in each connected component of its
support preserves this property, agreement of lists at new vertices
and colourability in both directions, since no vertex belongs to
two such components.
\end{proof}

In particular the list edge colouring conjecture is equivalent to its
restriction to the graphs and lists in Theorem~\ref{A:girth} for any
prescribed girth bound, even one depending on $k$. The cases with
at most one ordinary colour are immediate. The construction makes
no assertion about high edge connectivity. Its replacements have
two connectors, and vertices omitting a colour can be adjacent.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}

\bibitem{Cada}
R. \v{C}ada, M. Furuya, K. Kimura, K. Ozeki, C. Purcell and T. Yashima,
\emph{A necessary and sufficient condition for the existence of a properly coloured $f$-factor in an edge-coloured graph},
\href{https://arxiv.org/abs/2311.09042}{arXiv:2311.09042} (2023).

\bibitem{Edmonds}
J. Edmonds,
\emph{Maximum matching and a polyhedron with $0,1$-vertices},
J. Res. Nat. Bur. Standards Sect. B \textbf{69B} (1965), 125--130.

\bibitem{Fleiner}
T. Fleiner,
\emph{A note on restricted list edge-colourings},
Combinatorica \textbf{38} (2018), 1265--1267.
Earlier version: \emph{List colourings with restricted lists},
\href{https://egres.elte.hu/qp/egresqp-17-01.pdf}{EGRES Quick-Proof 2017-01} (2017).

\bibitem{GS}
D. Gale and L. S. Shapley,
\emph{College admissions and the stability of marriage},
Amer. Math. Monthly \textbf{69} (1962), 9--15.

\bibitem{Galie}
A. R. Gali\'e,
\emph{Infinitely many cubic graphs that are $3$-edge-choosable but not $3$-edge-paintable},
\href{https://zenodo.org/records/25488563}{Zenodo 25488563} (2026).

\bibitem{Galvin}
F. Galvin,
\emph{The list chromatic index of a bipartite multigraph},
J. Combin. Theory Ser. B \textbf{63} (1995), 153--158.

\bibitem{GoelRainbowMatchings}
D. Goel,
\emph{Fewer Same-Sign Permutations Guarantee Rainbow Perfect Matchings for Even Sizes Above Four},
version 1, Zenodo, \href{https://doi.org/10.5281/zenodo.25821372}{doi:10.5281/zenodo.25821372} \textperiodcentered{} all versions \href{https://doi.org/10.5281/zenodo.25821371}{doi:10.5281/zenodo.25821371} \textperiodcentered{} \href{https://github.com/david44hello/paper_rainbow_matchings_cyclic_packings}{GitHub} (2026).

\bibitem{GoelDistinctLists}
D. Goel,
\emph{The List Edge Colouring Conjecture Holds for Distinct Incident 3-Lists},
version 1, Zenodo, \href{https://doi.org/10.5281/zenodo.25821409}{doi:10.5281/zenodo.25821409} \textperiodcentered{} all versions \href{https://doi.org/10.5281/zenodo.25821408}{doi:10.5281/zenodo.25821408} \textperiodcentered{} \href{https://github.com/david44hello/paper_list_edge_colouring_local_restrictions}{GitHub} (2026).

\bibitem{GoelCrossingsCycles}
D. Goel,
\emph{The List Edge Colouring Conjecture Holds Under 3-List Crossing and Cycle Conditions},
version 1, Zenodo, \href{https://doi.org/10.5281/zenodo.25821582}{doi:10.5281/zenodo.25821582} \textperiodcentered{} all versions \href{https://doi.org/10.5281/zenodo.25821581}{doi:10.5281/zenodo.25821581} \textperiodcentered{} \href{https://github.com/david44hello/paper_three_list_edge_colouring_crossings_cycles}{GitHub} (2026).

\bibitem{GoelStarOmission}
D. Goel,
\emph{The List Edge Colouring Conjecture Holds Under Star-Omission and Vertex-Ban Criteria},
version 1, Zenodo, \href{https://doi.org/10.5281/zenodo.25884442}{doi:10.5281/zenodo.25884442} \textperiodcentered{} all versions \href{https://doi.org/10.5281/zenodo.25884441}{doi:10.5281/zenodo.25884441} \textperiodcentered{} \href{https://github.com/david44hello/paper_list_edge_colouring_forbidden_colours}{GitHub} (2027).

\bibitem{GoelTwoCommon}
D. Goel,
\emph{The List Edge Colouring Conjecture Holds When Incident Lists Share at Most Two Colours},
version 1, Zenodo, \href{https://doi.org/10.5281/zenodo.25862403}{doi:10.5281/zenodo.25862403} \textperiodcentered{} all versions \href{https://doi.org/10.5281/zenodo.25862402}{doi:10.5281/zenodo.25862402} \textperiodcentered{} \href{https://github.com/david44hello/paper_list_edge_colouring_two_common_colours}{GitHub} (2027).

\bibitem{GoelRepeatedTriples}
D. Goel,
\emph{Two-Label Cubic Multigraphs with Repeated Triples Satisfy the List Edge Colouring Conjecture Under Circuit Criteria},
version 2, Zenodo, \href{https://doi.org/10.5281/zenodo.25884635}{doi:10.5281/zenodo.25884635} \textperiodcentered{} all versions \href{https://doi.org/10.5281/zenodo.25862476}{doi:10.5281/zenodo.25862476} \textperiodcentered{} \href{https://github.com/david44hello/paper_list_edge_colouring_repeated_triples}{GitHub} (2027).

\bibitem{GoelCommonPalettes}
D. Goel,
\emph{Vizing's (1975) List Edge Colouring Conjecture Holds Across Common-Palette Three-Site, Vertex-Cover, and Multi-Hub Regimes},
version 2, Zenodo, \href{https://doi.org/10.5281/zenodo.25892441}{doi:10.5281/zenodo.25892441} \textperiodcentered{} all versions \href{https://doi.org/10.5281/zenodo.25886582}{doi:10.5281/zenodo.25886582} \textperiodcentered{} \href{https://github.com/david44hello/paper_common_palettes_multi_hub_list_edge_colouring}{GitHub} (2027).

\bibitem{GoelPreferenceSplits}
D. Goel,
\emph{Vizing's (1975) List Edge Colouring Conjecture Holds Under Preference-Split, Local-Repair, and Mod-3 Criteria},
version 1, Zenodo, \href{https://doi.org/10.5281/zenodo.25885191}{doi:10.5281/zenodo.25885191} \textperiodcentered{} all versions \href{https://doi.org/10.5281/zenodo.25885190}{doi:10.5281/zenodo.25885190} \textperiodcentered{} \href{https://github.com/david44hello/paper_list_edge_colouring_preference_splits}{GitHub} (2027).

\bibitem{Hall}
P. Hall,
\emph{On representatives of subsets},
J. London Math. Soc. \textbf{10} (1935), 26--30.

\bibitem{JMS}
M. Juvan, B. Mohar and R. \v{S}krekovski,
\emph{On list edge-colorings of subcubic graphs},
Discrete Math. \textbf{187} (1998), 137--149.

\bibitem{Rado}
R. Rado,
\emph{A theorem on independence relations},
Quart. J. Math. Oxford Ser. \textbf{13} (1942), 83--89.

\bibitem{RW}
O. E. Raz and A. Wigderson,
\emph{Subspace arrangements, graph rigidity and derandomization through submodular optimization},
\href{https://www.math.ias.edu/~avi/PUBLICATIONS/RazWi2019.pdf}{manuscript} (2019), Theorem 5.2 and Section 7.

\bibitem{Tan}
J. J. M. Tan,
\emph{A necessary and sufficient condition for the existence of a complete stable matching},
J. Algorithms \textbf{12} (1991), 154--178.

\bibitem{Tutte}
W. T. Tutte,
\emph{The factorization of linear graphs},
J. London Math. Soc. \textbf{22} (1947), 107--111.

\bibitem{Ulam}
Ulam.ai,
\emph{Hall reductions for list edge coloring},
\href{https://www.ulam.ai/archive/hall_reduction_list_edge_coloring.pdf}{preprint}

\bibitem{WP}
P. Wu and Q. Peng,
\emph{Counterexamples and cube-root bounds for edge coloring with announced absences},
\href{https://zenodo.org/records/24991452}{Zenodo 24991452} (2026).

\end{thebibliography}
\end{document}